\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[a4paper,textwidth=159mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{10,72,86}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdfauthor={Wenxuan Chen},pdflang={en},
 pdftitle={The strong Tate conjecture for products of abelian varieties of dimension at most three},
 pdfsubject={Algebraic cycles and joint Frobenius distributions over number fields}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\OO}{\mathcal O}

\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}

\newcommand{\dd}{\mathrm d}
\newcommand{\HH}{\mathbb H}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\clip}{clip}
\newcommand{\oaurl}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/build/main.tex}
\newcommand{\oapdf}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}
\DeclareRobustCommand{\oasource}[3]{%
 \href{\oapdf\#page=#1}{\ifnum#1=#2 p.~#1\else pp.~#1--#2\fi, #3}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip8pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip8pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\DeclareMathOperator{\Sp}{Sp}

\DeclareMathOperator{\Num}{Num}
\DeclareMathOperator{\Hg}{Hg}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Res}{Res}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}

\newcommand{\PP}{\mathbb P}

\title[The strong Tate conjecture for mixed powers]{The strong Tate conjecture for products of abelian varieties of dimension at most three}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{21 December 2026, revised 23 December 2026}
\begin{document}
\begin{abstract}
\normalsize
Let $X$ be an abelian variety over a number field. Suppose that
every simple factor of $X$ over an algebraic closure has dimension
at most three. We prove the strong Tate conjecture for every power
of $X$ in every codimension, using the arithmetic intersection
theory of OpenAI. For a fixed cohomological degree and a fixed
twist of finite image, the sum of the normalized Frobenius traces
over prime ideals of norm at most $x$, after subtraction of the
invariant part, is $O(\sqrt{x}\log(2x))$. The proof constructs
a full quaternionic frame for the product and compares the same
endomorphisms at two primes. It also applies to certain factors
of higher dimension, including arbitrary CM factors. For divisors
and curves we obtain the pole formula on every abelian variety
over a number field.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{in:section}

Let $X$ be an abelian variety over a number field $k$. For a
codimension $c$ the strong Tate conjecture equates the pole order
of $L^S(H^{2c}(X),s)$ at $s=c+1$ with the rank of the classes of
algebraic cycles defined over $k$ \cite{Tate}. On a product, the local factor
contains traces from all the factors at the same place. The first
obstruction to computing the pole by separating the factors is
already visible for two abelian surfaces $B$ and $B'$. A summand
of $H^4(B\times B')$ is
\[
               \bigwedge\nolimits^2 H^1(B)\otimes
               \bigwedge\nolimits^2 H^1(B').
\]
The two traces have to be multiplied before averaging. If the
surfaces become isogenous only over an extension, the action on the
space of isogenies affects the answer over the original field.

We study this problem for any finite number of factors. Our main
case allows every geometric simple factor of dimension at most three.
Both the number of factors and their multiplicities are arbitrary.
The distinction between a bound on the dimensions of the factors
and a bound on the dimension of the product will be useful throughout.

\subsection{Statements}

Fix a prime $\ell$ and an identification
$\overline{\Q}_\ell\simeq\C$. Write $\Gamma_k=\Gal(\bar k/k)$ and
$H^r(Y)=H^r_{\mathrm{\acute et}}(Y_{\bar k},\overline{\Q}_\ell)$.
At a good place $v\nmid\ell$ write $q_v=Nv$ and use geometric
Frobenius on cohomology. We omit a finite set $S$ containing the
bad places, those above $\ell$, the archimedean places and the
places ramified in a twist under consideration.
Let $Y=X^n$ with $n\ge1$ and let $\tau$ be a continuous finite
dimensional representation of $\Gamma_k$ over $\overline{\Q}_\ell$
with finite image. Set
\begin{equation}\label{in:normal}
 \begin{aligned}
 M&=H^r(Y)\otimes\tau,\qquad T_{v,r,\tau}=q_v^{-r/2}\Frob_v|_M,\\
 e_{r,\tau}&=
 \begin{cases}
   \dim M(r/2)^{\Gamma_k}& r\ \text{even},\\
   0& r\ \text{odd}.
 \end{cases}
 \end{aligned}
\end{equation}
The partial function $L^S(M,s)$ uses the unnormalized action,
with factor $\det(1-q_v^{-s}\Frob_v|_M)^{-1}$ at $v\notin S$.

\begin{theorem}\label{in:main}
Suppose that over $\bar k$ the variety $X$ is isogenous to a
product of elliptic curves, abelian surfaces and abelian threefolds.
More generally, the geometric simple factors may be any of the
types of Section~\ref{cy:section}. The following assertions hold
over $k$ and over every finite extension of $k$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In every codimension $0\le c\le\dim Y$ we have
\begin{equation}\label{in:pole}
 \begin{aligned}
 -\ord_{s=c+1}L^S(H^{2c}(Y),s)
   &=\dim H^{2c}(Y)(c)^{\Gamma_k}\\
   &=\dim_\Q\Num^c(Y/k)_\Q .
 \end{aligned}
\end{equation}
The last space consists of rational cycles modulo numerical
equivalence. One gets the same dimension modulo homological
equivalence.
\item In every degree and for every $\tau$ as above,
\begin{align}
 \sum_{\substack{v\notin S,\ j\ge1\\q_v^j\le x}}
       (\log q_v)\big(\Tr T_{v,r,\tau}^j-e_{r,\tau}\big)
      &\ll \sqrt{x}\log^2(2x),\label{in:powers}\\
 \sum_{\substack{v\notin S\\q_v\le x}}
       \big(\Tr T_{v,r,\tau}-e_{r,\tau}\big)
      &\ll \sqrt{x}\log(2x).\label{in:primes}
\end{align}
The constants depend on the fixed variety, field, degree, power,
twist and omitted set.
\item The quotient
\begin{equation}\label{in:unit}
                  \frac{L^S(M,s+r/2)}{\zeta_k^S(s)^{e_{r,\tau}}}
\end{equation}
extends to a holomorphic nonvanishing function on $\Re s>1/2$.
\end{enumerate}
\end{theorem}

Theorem~\ref{cy:main} and Corollary~\ref{cy:small} prove the
second equality of \eqref{in:pole} independently of the arithmetic
realization. The analytic assertion concerns the indicated
half-plane. No functional equation or continuation across its
boundary is required. The example in Section~\ref{ex:section}
exhibits a product of dimension twelve over $\Q$ for which the
common value in middle degree is $570$.

A joint version for varieties defined over $k$ is
Corollary~\ref{ds:conditional}. For any fixed polynomial in
the coefficients of their normalized Frobenius polynomials,
the prime sum after centering is $O(\sqrt x\log(2x))$ in each
conjugacy class of a given finite Galois extension. The mean is
computed in the corresponding part of the joint monodromy group.

There is a further case in which no restriction on the factors
is necessary. For \emph{every} abelian variety $Y$ over a number
field we obtain \eqref{in:pole} for divisors and for cycles of
dimension one, together with the corresponding twisted prime
estimates. This is Corollary~\ref{div:any}. In this case it
suffices to recover the endomorphisms commuting with the connected
group. The choice of two primes uses the relative factorization
theorem of S.~Chen \cite{divChen} and the zero-free region of
Cureton and Thorner \cite{divCT}.

\subsection{Related work}

Li and Zhang \cite[Theorem~1.4]{LZ} prove the strong Tate conjecture
for several products of elliptic curves and, over a totally real
field, for an abelian surface and its square. In \cite{JF} and \cite[Theorem~1.2]{NF} we treated
abelian varieties over arbitrary number fields that become isogenous
over a finite extension to products of elliptic curves with arbitrary
multiplicities.

Our study of joint Frobenius distributions in higher dimensions
led us to the case of full real multiplication, now a special case of
Theorem~\ref{in:main}. In preparing this paper we found an independent
proof in our earlier working notes.\footnote{The local timestamp on
this unpublished draft is 20 December 2026, 12:04 UTC (20:04 Beijing time).}
The draft treats mixed products of CM factors and factors of Albert
types I and II of relative dimension one. Over any number field,
it gives the pole formula in every codimension and the corresponding
square-root estimates for sums over prime ideals.

Here we also treat geometrically simple abelian surfaces and
threefolds with geometric endomorphism ring $\Z$. Their standard
symplectic representations have dimension four or six and admit
no splitting into planes by real multiplication. We handle these
representations by constructing a full quaternionic frame.

Goel \cite[Theorem~C]{GoelAS} treats products of two arbitrary
abelian surfaces over a totally real field and up towers of cyclic
extensions, allowing specified multiplicities and CM factors.
He also obtains functional equations for the completed $L$-functions
in that setting. In subsequent work, Goel
\cite[Proposition~2.1, Theorems~2.2 and 3.4--3.6]{GoelRM} combines
our restriction construction \cite[Appendices A--F]{WT} with our
estimates \cite[\S12]{NF} for full self-adjoint real multiplication
over totally real or CM fields, allowing further finite extensions
in the prime estimates and pole formula. His mixed product theorem
\cite[Theorems~1.1--1.3]{GoelK3} allows such models, elliptic and
CM factors, and families of K3 surfaces and related varieties.

Our proofs are independent of these results of Goel.

\subsection{The comparisons in the proof}

We put the Weil restriction of the entire product in one symplectic
space. Fixed quaternionic coordinates read the geometric
endomorphisms and the Frobenius operator. Moving columns give
functions to which the prime estimate applies. The distinction
matters already on a surface. One moving column can detect every
irreducible representation of the compact symplectic group in
rank two, although the image of one vector does not determine a
matrix. Section~\ref{fr:section} explains this case. For the joint
argument we use the entire frame.

Two comparisons then have different purposes. Mixed traces against
endomorphisms determine a simultaneous conjugacy at a single prime,
even with multiple eigenvalues. Comparing two primes in one fixed
frame detects the commutant of the connected group. This recovers
the derived group in the cases at hand. Determinant characters
keep track of the relations with the CM factors. Averaging on
each finite component before inducing back to $\Q$ gives the
multiplicity over $k$, including the action on repeated copies.

The geometric part of the argument is easiest to locate by
following its length formula. In the notation of
Section~\ref{gs:restrsec}, on $d$ copies of a polarized abelian
variety of dimension $g$ the normalized number of sections at
matrix width $T$ is $(\det T)^g$. A single elliptic direction has
degree one along a square. Our first task is to extract such a
direction from this polynomial. The intermediate object in
Proposition~\ref{gs:boundary} has length
\[
          \det\begin{pmatrix}S&C\\ C^t&T\end{pmatrix}
                              (\det T)^{g-1}.
\]
The block $S$ carries an elliptic section action. To repeat the
operation we must still be able to evaluate at points of the
original variety. Sections~\ref{gs:actual} and \ref{gs:jets}
prove this by returning to separated coordinates and comparing
jets there. Theorem~\ref{mc:main} then gives the ranks after
each successive operation. For example, after $g$ steps a
common horizontal shift by $H$ produces the factor
$\prod_{i=1}^g\det(S_i+H)$, with the \emph{same} $H$ in every
determinant. Only the position at which a measurement is made
contributes to the estimate of Proposition~\ref{mc:cost}.

The two formulas \eqref{ca:same} and \eqref{ca:second} extract
different information from these determinants. The first
makes measurements at distinct widths agree in sign and
direction. The second detects the squared quaternionic inner
product of two columns. Their common orthonormality permits
transport of the entire frame in Proposition~\ref{ca:action}.
Theorem~\ref{an:main} turns the resulting action into the estimate
for prime powers. For the algebraic identification of its main
term one can read Sections~\ref{gr:selection}--\ref{ds:section}
using only that estimate and the two comparisons
\eqref{nf:mixedtrace} and \eqref{or:joint}.
The cycle calculation in Section~\ref{cy:section} is independent
of the construction of the frame.
\section{Algebraic cycles on mixed powers}\label{cy:section}

We determine the cycle ranks independently of the estimates at
primes. The point requiring care is the interaction between a
unitary group and the CM factors. Its determinant can supply a
character that cancels a character on another factor.

For an abelian variety over a number field we take the Hodge group
of the rational first cohomology at a fixed complex embedding.
We write $\Hg$ for the connected group generated over $\Q$ by the
Hodge circle. We use the following three kinds of geometrically
simple factors, up to geometric isogeny. All endomorphism algebras
in the list are geometric.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cy:symp} For a factor $B$ of Albert type I or II write
 $D_B=\End^0 B$, $F_B=Z(D_B)$, $b_B^2=[D_B:F_B]$ and
 $h_B=\dim B/(b_B[F_B:\Q])$. Thus $F_B$ is totally real and
 $D_B$ is $F_B$ or a totally indefinite quaternion division algebra.
 We require $\Hg(B)$ to be the full connected centralizer of $D_B$
 in the symplectic group, and the Mumford--Tate conjecture for $B$.
 Both conditions hold if $h_B$ is odd or equals two
 \cite[Theorem~3.7]{cyHR}.
\item\label{cy:uni} For a factor $A_i$ we require
 $\End^0 A_i=E_i$ to be an imaginary quadratic field. The
 multiplicities of its embeddings on $H^{1,0}$, in decreasing
 order, are
 \[
           (r_i,s_i)\in\{(2,1),(3,1),(3,2)\}.
 \]
 Write $d_i=r_i+s_i$ and $a_i=r_i-s_i$.
\item\label{cy:cm} We allow arbitrary CM factors.
\end{enumerate}

\begin{theorem}\label{cy:main}
Let $X$ be an abelian variety over a number field $k$ with all
geometric simple factors in this list. For every $n\ge1$ all
rational Hodge classes on $X_\C^n$ are algebraic. For every finite
extension $K/k$, every prime $\ell$, and $0\le c\le n\dim X$,
the cycle map induces an isomorphism
\begin{equation}\label{cy:iso}
 \Num^c(X_K^n)_{\Q}\otimes_\Q\Q_\ell
     \ \xrightarrow{\ \sim\ }\
 H^{2c}_{\mathrm{\acute et}}(X_{\bar k}^n,\Q_\ell(c))^{\Gal(\bar k/K)} .
\end{equation}
Here $\Num^c$ denotes cycles over the indicated field modulo
numerical equivalence. With rational coefficients numerical and
homological equivalence coincide on these cycles.
\end{theorem}

We use the CM Hodge theorem \cite[Theorem~1.1]{CMH} on the CM
part of an enlarged product. If the original CM factors are all
elliptic, the elementary argument below suffices in its place.
For the unitary factors we give the determinant argument explicitly,
following the method of \cite[Theorem~2.5 and Lemma~3.3]{cyWeil}.
It isolates the use of the sixfold theorem to signatures $(3,1)$
and $(3,2)$.

\subsection{A determinant as a correspondence}

We work first over $\C$ with Betti cohomology and allow algebraic
coefficients in correspondences. In each $H^1(A_i)$ let $V_i$
be the eigenspace for the embedding of $E_i$ with multiplicity
$r_i$ on holomorphic forms. Denote the other eigenspace by
$\overline V_i$. Choose an elliptic curve $C_i$ with CM by $E_i$
and with action arranged so that the same embedding selects its
holomorphic line $L_i$. Write $\overline L_i$ for the other line.
These elliptic curves have models over a number field. Coordinates
belonging to a repeated imaginary quadratic field may use the
same elliptic curve with either choice of action.

\begin{lemma}\label{cy:bridge}
There are isomorphisms given in both directions by algebraic
correspondences
\begin{equation}\label{cy:det}
 \bigwedge^{d_i}V_i\simeq L_i^{\otimes a_i}(-s_i),\qquad
 \bigwedge^{d_i}\overline V_i\simeq
                \overline L_i^{\otimes a_i}(-s_i).
\end{equation}
\end{lemma}
\begin{proof}
Suppress $i$. On $Y=A\times C^a$ act by $E$ in the given way
on $A$ and by the conjugate action on each copy of $C$.
The selected part of $H^1(Y)$ is $V\oplus\overline L^{\oplus a}$,
of Hodge multiplicities $(r,s+a)=(r,r)$. The dimension of $Y$
is $2r$. A product polarization is compatible with the action,
since a positive involution of $E$ is complex conjugation.

Fix a purely imaginary generator of $E$ to identify the alternating
form with an $E$-Hermitian form. Its determinant in an $E$-basis
is a rational number $b$ of sign $(-1)^r$, well defined modulo
norms from $E^\times$. Each elliptic summand has $E$-dimension
one. Since $a>0$, multiplying the last elliptic polarization by
$(-1)^r/b>0$ makes the determinant $(-1)^r$. Clearing denominators
on the whole product multiplies it by a $2r$th power, a norm.

For $r=2$ apply the theorem of Markman in
\cite[Theorem~1.1]{cyFF}, and for $r=3$ apply
\cite[Theorem~1.5.1]{cyMarkman}. These apply to Weil type of
discriminant $1$ and $-1$, respectively. The rational plane
of Weil classes in $H^{2r}(Y)$ is algebraic. After extending
coefficients its two lines are
\[
   \bigwedge^d V\otimes\overline L^{\otimes a}
       \quad\text{and}\quad
   \bigwedge^d\overline V\otimes L^{\otimes a}.
\]
The first line, twisted by $r$, is the space of maps from
$L^{\otimes a}(-s)$ to $\bigwedge^d V$, since
$L^\vee=\overline L(1)$ and $s+a=r$. The other line gives the
conjugate map. The two lines pair perfectly by the determinant
of the polarization pairing. Dualizing the conjugate map and
twisting therefore gives the inverse of the first up to a nonzero
scalar.

For clarity, the cohomological operations here are algebraic.
The projectors onto degree $j$ are polynomials in $[2]^*$ with
eigenvalues $2^j$, and the embedding projectors come from $E$.
Exterior products of degree one classes are realized by pullback
to the diagonal. In the opposite direction, pullback by addition
followed by projection to degree one in every factor gives the
alternating tensor, with the usual factorial normalization.
The pairing on $H^1$ uses cup product with a power of a
polarization followed by integration. Its inverse tensor is a
scalar multiple of the degree $(1,1)$ K\"unneth component of the
Poincar\'e class pulled back by the polarization isogeny. This
follows by identifying $H_1$ with the dual of $H^1$ and writing
the alternating form in a symplectic basis. Hence the contractions
and the maps in both directions are correspondences.
\end{proof}

\subsection{The joint group}

Enlarge the product by the $C_i$ and retain one representative of
each geometric simple class. Repeating a factor repeats its
representation with diagonal action, by the graphs of the
identifications. Let $T$ be the Hodge group of the entire CM
product, including the auxiliary curves, and let $\lambda_i$ be
its character on $L_i$. We use the actual torus of this product,
so that relations among its characters are retained.

\begin{proposition}\label{cy:group}
Over algebraically closed coefficients of characteristic zero
the Hodge group of the enlarged product has the following image
on first cohomology:
\begin{equation}\label{cy:fibre}
 \prod_{B,\tau}\Sp(W_{B,\tau})\ \times\
 \left\{((u_i)_i,t)\in\prod_i\GL(V_i)\times T:
                 \det u_i=\lambda_i(t)^{a_i}\ \text{for all }i\right\}.
\end{equation}
Here $\tau$ runs over the embeddings of $F_B$,
$\dim W_{B,\tau}=2h_B$, and the standard module occurs $b_B$
times per copy of $B$. On $\overline V_i$ the action is dual
to that on $V_i$. The connected $\ell$-adic monodromy group
is obtained by adjoining the common homotheties to this group
and extending scalars. The corresponding groups for the original
product are the projection images.
\end{proposition}
\begin{proof}
Write $J$ for the joint Hodge group. The projection onto the
Hodge group of any subproduct is surjective by the definition
using the Hodge circle. The group is reductive by polarizability.
The commutant on a first cohomology space is the opposite of the
rational endomorphism algebra. Indeed a rational map of the
corresponding weight one structures gives, after clearing
denominators and dualizing, a map of lattices compatible with
the complex structures. The resulting homomorphism of complex
tori is algebraic by projectivity. The same argument identifies
intertwiners between two factors. These commutant identities
extend by scalars, since they are linear equations.

For $B$, splitting $D_B$ at $\tau$ gives the standard
$b_B$-dimensional matrix module tensored with $W_{B,\tau}$.
The Rosati involution on the matrix module is orthogonal,
so the polarization gives a nondegenerate alternating form on
$W_{B,\tau}$. The full centralizer assumption gives precisely
the indicated symplectic projections.

For $A_i$, the commutant over $\C$ is $\C\oplus\C$.
Thus $V_i$ and $\overline V_i$ are irreducible and inequivalent,
and the polarization pairs them. The connected center acts by
scalars, so $V_i$ stays irreducible under the derived Lie algebra.
Subtract the central part from the differential of the Hodge
circle. Its image on $V_i$ has two eigenvalues of coprime
multiplicities $r_i,s_i$. By \cite[Lemma~3.3]{cyXZ} the
semisimple image is $\mathfrak{sl}(V_i)$.

We check independence of these projections. A simple quotient
of a semisimple Lie algebra receives a nonzero map from exactly
one simple ideal. Two symplectic projections from the same ideal
would identify their standard modules, since the automorphisms
of type $C$ preserve the standard representation. The connected
center acts trivially there. This would give an intertwiner
between distinct simple factors or between distinct central
embeddings of one factor, contrary to the commutant calculation.
No $\mathfrak{sl}_{d_i}$ with $d_i\ge3$ is isomorphic to a
symplectic Lie algebra.

If two unitary projections share an ideal, they have equal
$d_i$. The automorphisms of $\mathfrak{sl}_{d_i}$ preserve the
standard representation up to duality. Replacing $V_j$ by
$\overline V_j$ if necessary, we get a line of derived
intertwiners from $V_i$ to $V_j$. It is stable under $J$, and
every nonzero element is invertible. Its Hodge circle character
translates the two weights $\{1,-1\}$ to the same set, so is
trivial. This last observation must hold for all conjugates
of the line. Indeed the eigenspaces and the derived intertwining
equations are defined over $\Qbar$, and every conjugate
eigenspace still has both weights. The span of the conjugates
therefore descends to a nonzero rational space of Hodge maps.
It yields an isogeny, contradicting the choice of representatives.
This argument also applies when $E_i=E_j$.

Hence $J$ contains the full product of the symplectic and
special linear groups, acting trivially on the CM part.
Lemma~\ref{cy:bridge} imposes the determinant equations in
\eqref{cy:fibre}, since Tate twists are trivial on $J$.
The projection onto $T$ is onto and the kernel in the displayed
group is exactly the product just obtained. This proves equality.

For the arithmetic comparison first pass to a finite extension
defining the decomposition, isogenies and endomorphisms. This
leaves the identity component of monodromy unchanged. For $B$
use the stated Mumford--Tate assumption. For the $A_i$ use
\cite[Theorem~6.1]{cyLombardo}. Its possible exceptions involve
a simple fourfold with geometric endomorphism ring $\Z$, excluded
here by the field action and simplicity. For the CM factors and
then the entire product use \cite[Lemma~4.17 and Theorem~10.5]{cyCommelin}.
The Mumford--Tate group is generated by $J$ and the common
homotheties. This gives the asserted comparison, including the
joint center.
\end{proof}

\subsection{Invariant tensors and descent}

\begin{proof}[Proof of Theorem~\ref{cy:main}]
Work in tensor powers of first cohomology with all copies
distinguished. It suffices to treat these tensors since the
cohomology of an abelian variety is the exterior algebra on
$H^1$, with the algebraic projections described above.
Use a splitting field for the endomorphisms. In each symplectic
block the matrix units of $D_B$ select and identify the copies
of the standard module. The polarization and these units give
the alternating tensors between arbitrary copies. For the
unitary blocks the same construction gives the duality tensors
between $V_i$ and $\overline V_i$.

First take invariants of the derived group in
Proposition~\ref{cy:group}. By the multilinear forms of the
first fundamental theorems \cite[\S\S8.4, 10.3]{cyKP}, they
are spanned by products of the preceding tensors, determinant
tensors in $d_i$ standard or $d_i$ dual positions, and unrestricted
tensors in the CM positions. Indeed one takes the part of degree
one in every argument in the polynomial invariant rings, and
the independent groups act on disjoint sets of positions.
Each product gives an equivariant map into the tensor space
from a tensor of lines and CM spaces. Replace each determinant
line by \eqref{cy:det}. The resulting maps are algebraic and
their sources are tensors on the enlarged CM product with
Tate twists. Their direct sum surjects onto the derived
invariants, equivariantly for the remaining torus $T$.

Taking $T$-invariants preserves this surjection by complete
reducibility. Every source tensor in its own distinct positions
is a K\"unneth summand on a power of the CM product. The
invariants there, with twists adjusted to weight zero, are
algebraic by \cite[Theorem~1.1]{CMH} and the algebraic
projectors. Here one first takes the whole rational CM tensor
space and then the images of the embedding projectors after
scalar extension. Thus the target invariants are spanned by
classes of cycles after scalar extension. Descent to $\Q$
follows by applying faithful scalar extension to the cokernel
of the rational cycle map. Projecting away the auxiliary
factors and transporting by isogenies proves the Betti claim.

When the CM product consists of elliptic curves, take one curve
per imaginary quadratic field. Each Hodge circle generates
the norm one torus of its field. Their rational character
modules afford distinct quadratic characters of the absolute
Galois group of $\Q$. A subtorus surjecting onto each factor
must be the product, since its rational cocharacter space
projects onto each of these pairwise distinct simple summands.
Invariant tensors are thus spanned by pairings of opposite
lines in each field. These are algebraic by polarizations and
isogenies, giving the asserted alternative to the CM theorem.

Set $Y=X^n$. By comparison and Proposition~\ref{cy:group},
the connected monodromy invariants in $H^{2c}(Y)(c)$ are the
scalar extension of the rational Hodge classes. The Tate twist
cancels the homotheties. The cycles spanning these classes
may be taken over $\bar k$. Indeed on the constant variety
$Y_{\bar k}$ spread each complex subvariety over a connected
component of its Hilbert scheme. The cohomology class of the
flat family is constant on this component, which has a
$\bar k$-point. A finite spanning set is therefore defined over
a common finite Galois extension of $K$. For a class fixed by
$\Gal(\bar k/K)$ average a representing linear combination
over that extension. Proper pushforward divided by the degree
realizes this average over $K$.

The two complementary cohomology spaces with their twists
pair perfectly by Poincar\'e duality. The pairing on their
Galois invariants is still perfect, since the connected group
is reductive and the component group is finite. Both invariant
spaces are spanned by cycles over $K$. A rational cycle
numerically equivalent to zero thus pairs to zero with every
complementary invariant and has zero class. The converse
follows from compatibility with intersection numbers. Finally
the intersection matrix of finite spanning lists on the two
sides has rational entries and rank equal to the invariant
dimension over $\Q_\ell$. Its rank over $\Q$ is the same,
giving injectivity after scalar extension in \eqref{cy:iso}.
\end{proof}

\begin{corollary}\label{cy:small}
Theorem~\ref{cy:main} applies whenever all geometric simple
factors have dimension at most three.
\end{corollary}
\begin{proof}
For a simple factor of dimension $g$ its endomorphism division
algebra acts on rational homology, so its rational dimension
divides $2g$. If it is a field, positivity of Rosati makes
it totally real or CM. In the real case each embedding space
is symplectic, so the degree divides $g$ and the relative
dimension is $1,2$ or $3$. Apply \cite[Theorem~3.7]{cyHR}.
A field of degree $2g$ gives CM. The remaining field case is
imaginary quadratic in dimension two or three. Both Hodge
multiplicities are positive, since otherwise the rational
Hodge structure splits into copies of that of a CM elliptic
curve, contrary to simplicity. In dimension three the signature
is therefore $(2,1)$ up to order. In dimension two signature
$(1,1)$ would make the determinant on each embedding space
trivial on the Hodge circle and on all its conjugates, hence
on the Hodge group. The two dual planes would be isomorphic,
contradicting the commutant calculation.

The only possible noncommutative case is a quaternion algebra
over $\Q$ in dimension two, by the square of its degree over
its center. Over $\C$ the first cohomology is the tensor of
the two-dimensional matrix module and an irreducible plane
for the Hodge group. A definite quaternion algebra has
quaternion conjugation as its positive involution, of symplectic
type. Indeed any other involution is obtained by twisting
conjugation by a pure imaginary unit, making a perpendicular
imaginary unit self-adjoint in violation of positivity.
The alternating polarization would then induce a symmetric
form on the irreducible plane. A connected subgroup of the
orthogonal group of a complex plane preserves its two isotropic
lines, a contradiction. Thus the algebra is indefinite, with
relative dimension one, as required.
\end{proof}
\section{Arithmetic realization and the order of the constructions}
\label{rz:section}

This section records the arithmetic results we use and fixes the
conventions for the proof. We use the arithmetic categories and
Gaussian construction of \cite[Chapters 4--6]{OA}, including the
realization and extension theorems there. We need their constructions
with prescribed matrices. A theorem about the zeros of a single
elliptic $L$-function would give no joint matrices. For the reader
following the sources, references to numbered statements of
\cite{OA} use the printed numbers. The linked page numbers locate the
passages in the PDF. The line numbers refer to the fixed \TeX{}
source in the bibliography.

\subsection{Length, degree and evaluation}

Use a trimmed dense arithmetic system with the data of
\cite[\S5.8]{OA}. Its generic category is abelian with faithful
additive real length $|\,\cdot\,|$. A rank is the length of an
image. A cut is a generic subobject. Two cuts in a common object
have distance $|U+V|-|U\cap V|$. A rational cut uses its saturated
representative for the degree $d$. We use both orientations. A
condition on sections gives a kernel $Z$ in the space $B$ of
sections and the cut of the corresponding rows on the dual side.
Its cost is $d(B)-d(Z)$. In a neutral bundle, which is semistable
of slope zero, this cost is nonnegative. Cost is submodular in
the rows. In limits we use its lower semicontinuous relaxation
\cite[Theorem~5.62]{OA}. In particular a bound on the sum over
a filtration need not give the same bound on each quotient
after normalization.

Fix a cofinite set $\mathcal P$ of rational primes at the outset,
omitting $2,3$ and the exceptional primes of the fixed data.
The designated places are pairwise coprime and of weight one.
An interval at $p$ has duration $t$ when its local realization
uses $p^j$ with $j\log p/K\to t$ at matrix scale $K$. The local
length of a bundle on it is $t$ times the generic rank. For
an integral map $f:B\to B'$ with generic image $Y$ and kernel
$Z$, on one interval $I_p$ at each of finitely many such places
we use
\begin{equation}\label{rz:loss}
 \sum_p\int \left(|I_p|\,|Y|-|\im f[I_p]|_\omega\right)
       \,\dd\Pr_p(\omega)
       \le d_B(Z)+d_{B'}(Y)-d(B).
\end{equation}
This is \cite[Lemma~5.24]{OA} with the mean formula of
\cite[Theorem~6.66]{OA}. The local image lies in the specialization
of $Y$. In particular one evaluation can bound a generic rank
from below. To bound it from above we shall use a positive mass
of evaluations and control the right hand side.

Here $\Pr_p$ is the Radon probability on the compact space of
local evaluations. We use extended specialization and the tensor
rule for lattices of flags, both part of the ambient category
in \cite[\oasource{550}{550}{lines~33450--33456}]{OA}. Under these hypotheses every
specialized cut has its ordinary length at each evaluation.
Each evaluation chooses one place in each finite field of
definition. The mass of the sector of $v$ in $L$ over $p$ is
\begin{equation}\label{rz:sector}
                       [L_v:\Q_p]/[L:\Q].
\end{equation}
Indeed apply the mean formula to the disjoint summands of the unit
interval. These choices are compatible under restriction of fields,
and the evaluation probabilities push forward under strong extensions
\cite[\oasource{594}{594}{lines~36223--36235}]{OA}. For each evaluation we use also
the residue category of \cite[Lemma~9.21]{OA}. Its lengths for
the reduced diagrams are computed by dividing the evaluated length
by the duration and then taking durations $2^{-j}\downarrow0$.
The tensor product is exact and multiplies lengths.

\subsection{The scalar restriction and fixed data}

We recall the scalar conventions of \cite[Definition~6.25,
Lemma~6.55 and Theorem~6.58]{OA}. A full restriction family of
multiplier $\rho$ has a neutral source of rank $\rho w$ for
$w\ge0$, called the tape of width $w$. Its evaluation on a box
of log frequencies $t\in I$ and ages $0\le u<h$ is called a slot.
It has rank $\rho h|I|$ and exists at every real width. We use
intervals of length at most $0.54$. Generic evaluation on a finite
disjoint list of bands has rank
$\rho\min(w,\sum_I h_I|I|)$. The degree of the slot is affine
in $w$, with slope $\rho h\int_I e^t\,\dd t$. Fullness includes
the vanishing, as $w\to\infty$, of the sum of the degrees of the
slot and the evaluation kernel. The local crossing at $p$ compares
the bands $I$ and $I+j\log p$. A thickness increase $\Delta$
allows duration $\Delta(\inf_I e^t)\log p$ in either direction.
The two paths compose to the inclusion at the increased thickness.
These maps respect restriction to intervals, subdivision of time
and the prescribed changes of width.

For each application fix a polarized $A/\Q$, a finite normal
field $L/\Q$ containing fields of definition of the geometric
endomorphisms, and any further finite data. For instance, in
Section~\ref{ds:section} one first includes the normal closures of
the counting field and the field killing the twist. One may repeat
the construction with any larger fixed $L$. A colour is an element
$\gamma\in\Sigma=\Gal(L/\Q)$ indexing an embedding on the scalar
side. A horizontal point $P$ has vertical label $\gamma^{-1}P$.
For extra algebraic labels first refine to a finite normal field
containing them, then sum over the refined colours. The sectors in
\eqref{rz:sector} describe which place is chosen by a local
evaluation. They are distinct from the colours on which the slot is
partitioned. After grading, a colour of zero slot mass is allowed.

\subsection{Common arithmetic data}

We detail how the underlying categories in the proof are chosen.
The first system in \cite[\S\S6.12--6.14]{OA} allows calculations
on coefficient matrices. A finite request consists of the models,
orders of jets, maps, compositions, local intervals, finite tests
and an error tolerance. In the second system keep the specified
levels of their Gaussian lifts. The comparison on quotients uses
\cite[Lemma~6.85 and Proposition~6.87]{OA}. Its input is equality
of the test laws and the prescribed comparisons on the same initial
cut. Section~\ref{gs:restrsec} verifies these requirements for the
ordinary sections by the covering argument of \cite[Appendix A]{WT}
and an additional quotient. In particular the restrictions for a
product have just one scalar parameter.

We use the realization with prescribed graphs of \cite[\oasource{629}{629}{lines~37301--37312}]{OA} and the change of system in \cite[\oasource{637}{638}{lines~37525--37530}]{OA}. The component fields contain each fixed
number field eventually, by exhausting them in the finite
requests. At each index the lift of \cite[Theorem~4.41 and \oasource{644}{644}{lines~37730--37733}]{OA} retains the integral matrix graphs, the separating
flags with common thresholds and the binary permutations. The
matrix scale $K=D^2$ can differ from the search level $n$.
In the iterated filter $D$ is eventually divisible by every
fixed integer, and the coordinate and sector rules persist in
this same filter \cite[\oasource{638}{638}{lines~37540--37546} and \oasource{644}{644}{line~37730}]{OA}. In
the construction of \cite[\S\S6.35--6.40]{OA} the initial cut
used in the comparison has limiting height zero in total units.
The additional strict levels are imposed on this cut. They do
not change the choice of the cut in the search. The comparison
in \S\ref{rst:base} verifies this point for the extra base
test. The realization preserves the finite lattice operations,
including on bounded local intervals, and the ring action on the
unit. In particular the ordinary horizontal model of
\S\ref{nf:residue} is available with its matrix graphs. It is
used for all the local comparisons.

For the fixed quaternion units we use the construction of
\cite[Theorem~8.2(1), \S\S8.6--8.9]{OA}. We explain why it works
in this same system. Its paired modules are built in the neutral
category from ordinary sections of a fixed auxiliary elliptic
curve $E/\Q$ and $M:y^2=x^3-x$, with the extra indices of
\cite[\oasource{849}{851}{lines~43546--43578}]{OA}. Include these ordinary models
at the outset. The wall and triangle conditions there are the
ones imposed on those elliptic sections. The comparison of
the two conjugate actions on $M$ uses the neutral matrices,
the inert places for $\Q(\mathrm i)$ and \eqref{rz:loss}.
These data remain available after the fixed finite deletions.
Specifically, the rational tensor wall system $W$ to which
\cite[Theorem~7.2, \oasource{714}{714}{lines~39754--39765}]{OA} is applied is formed
from the indexed horizontal sections. The separating flags and
binary objects supply the neutral inputs to this transfer
\cite[\oasource{836}{836}{line~43220} and \oasource{854}{855}{lines~43656--43676}]{OA}. The full vertical
restriction system for $E$ enters the separate construction in
\cite[Theorem~8.2(2), \S8.10]{OA}.
The subsequent limits use strong extensions retaining the old
data \cite[\oasource{857}{857}{lines~43713--43719}]{OA}. Thus this part of the proof
of the auxiliary theorem uses only the ordinary elliptic models
and the stated arithmetic data. It does not require an elliptic
marking on the vertical variables of $A$. The latter is constructed
in Sections~\ref{gs:volume}, \ref{gs:actual} and \ref{mc:section}.

For clarity, take limits of bounded diagrams with a countably
incomplete ultrafilter containing each final segment of the finite
requests, as in \cite[\S5.9]{OA}. The requests used to assemble
the initial restriction have cardinality at most the continuum.
Lengths are computed before killing objects of limiting length
zero. Hence the graph of an approximate identification becomes
the graph of an isomorphism when its projection defects on both
sides have length tending to zero. At later stages use strong
extensions, retaining this restriction as the reference in
\cite[Theorem~6.58]{OA}. Its multiplier is a fixed positive
number and the joint kernel ranks of all finite scalar rectangle
tests are unchanged. Thus exactness at tapes, slots and fixed
local intervals passes to the bounded diagrams. To rescale an
object first tensor the entire calculation with a neutral
coefficient of the requisite length. External copies get separate
such factors. The argument with the successive degrees in
\S\ref{mc:oneflag} compares different coefficients by actual
maps before comparing costs.

This order allows one to fix the neutral basis first, to retain
the ordinary graphs and origin jets for both primes, and to
take the local evaluations last. The same matrices will occur in
Proposition~\ref{nf:coordinates}, the crossing of
Proposition~\ref{ca:action} and the two rank comparisons of
Section~\ref{or:main}.
\space
\section{One restriction family for ordinary sections}
\label{gs:restrsec}

We first explain how to use the \emph{whole} space of ordinary
sections. In \cite[Appendix A]{WT} small perturbations of rank one
forms at the real embeddings give a polynomial box of almost the right
volume. With $\End X=\Z$ that argument is unavailable. Here the box
on one axis has $g!$ times the required volume. We specify its kernel
by one additional flag on the base of a projection to projective space.

\subsection{Widths and the assertion}

Let $X$ be a polarized abelian variety of dimension $g$ over a
number field, and $\Theta$ a symmetric rigidified ample line bundle
with $\chi(\Theta)=\kappa$. We use additive notation for line bundles.
A rational symmetric matrix $A$ of size $s$ specifies the line
$L_A$ on $X^s$ by sending $vv^t$ to $(v^t)^*\Theta$.
The theorem of the cube gives the identities in rational rigidified
lines. Clear denominators and torsion at the divisible levels.
For $A>0$ the line is ample and
\begin{equation}\label{rst:rr}
             h^0(X^s,n L_A)=n^{gs}\kappa^s(\det A)^g.
\end{equation}
Indeed a rational change of variables diagonalizes $A$. An integral
change of full rank $Q$ has isogeny degree $|\det Q|^{2g}$, by
Smith normal form. Riemann--Roch and the vanishing for ample lines
on an abelian variety give the formula, also on good fibres. The
latter vanishing follows by pulling back by a sufficiently large
integer prime to the characteristic and splitting by trace.

Use the notation of Section~\ref{rz:section}. On the dual side a
condition of order $<nb$ is the span of the Taylor coefficient
functionals of these orders. Along a whole fibre we take all
coefficients transverse to it, with the other variables free.
Products on separate blocks use separate order bounds. We divide
dimensions on $s$ axes by $\kappa^s n^{gs}$ and use the same
normalization for all widths in a diagram. A \emph{wall} is
multiplication by a section on a row, together with its positive
rational powers, interpreted on sufficiently divisible levels.
We take the scaled pullbacks of these sections described below.

\begin{proposition}\label{gs:restriction}
One may use a finite list of polarized varieties over $\Qbar$,
one common scalar restriction, the finite Galois labels, and all the
following diagrams at once, by a limit over finite lists of tests.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The multiplier of the ordinary restriction $W(A)$ is
$(\det A)^g$ for $A\succ0$ and zero otherwise. For separate
blocks the multipliers multiply. The
wall maps are saturated quotients in the dual direction, and are
compatible with the prime quotients.
\item Let $V$ be an integral $r$ by $s$ matrix of rank $r$. Write
$E_V(P,b;A)$ for the cut of depth $b>0$ along $Vy=P$ in $X^s$.
Use a fixed $c$
with $c\Theta$ very ample. When $A-cbV^t V>0$, its length,
divided by the slot mass, is
\begin{equation}\label{rst:fibre}
       \frac{b^{gr}}{(gr)!\,\kappa^r}
              \{\det A\det(VA^{-1}V^t)\}^{g}.
\end{equation}
Here and below the whole inverse image is used. We can take
strict weighted simplex levels in age and the orders on separate
blocks, as well as rectangular prefixes within the indicated
ranges. The lengths, pair laws, projections at remaining widths,
point costs and fixed local comparisons are those specified below.
\item With $l,L$ auxiliary integers use the two sets of labels on
$[l]y$ and $[lL]y$, measuring orders in units $n/l^2$ and
$n/(lL)^2$, respectively. The corresponding cuts on the full tape
are neutral. Independent lists stable under a small decrease of
the polarization have arbitrarily full completions, also when this
stability requires shortening the list by arbitrarily small rank.
These data can be imposed together with the tests in (ii) in the
original variable $y$.
\end{enumerate}
The same assertions hold for finitely many readings $y_i=[kd_i]x_i$
with $d_i\in2^\Z$ and $k$ a sufficiently divisible power of two.
Use the additional divisor $k^{2gs}$ in the normalization and
multiply the lengths in these coordinates by $\prod_i d_i^{2g}$.
\end{proposition}

We prove the proposition in the next five subsections. The proof uses
the search, movement and comparison arguments of
\cite[\S\S A.4--A.12]{WT}. We give the changes to their input and
the volume and cost computations, since replacing $\det A$ by its
$g$-th power only in the answer there would give an incorrect
construction.

\subsection{Projective coordinates with room for jets}
\label{rst:proj}

Start with an ample symmetric line $H$ on one copy of $X$.
For a top width $T$ take $H=k^2T\Theta$, clearing denominators.
Take $a$ with $aH$ very ample. General sections $s_0,\ldots,s_g$
of $aH$ have no common zero and give a finite surjective map
$q:X\to\PP^g$. Indeed a positive dimensional fibre would contain a
curve of degree zero for $aH$. For a positive integer $m$ and a
torsion point $T_0$ put
\[
  \varphi(x)=[m]x+T_0,\quad q_m=q\varphi,\quad
  R=(am^2)^{-1},\quad N=nR,\quad d=\deg q_m=R^{-g}g!\chi(H).
\]
Use levels at which $q_m^*\OO(N)=nH$ with the rigidified canonical
metrics induced by $aH$. Here $N$ denotes a polynomial degree,
local to this proof.

Use $z_i=(s_i/s_0)\circ\varphi$ on the affine chart. The associated
map to the product of $g$ projective lines has degree $d$ on
function fields. Over a dense open set it is finite \'etale. After
fixing the first $g-1$ general parameters the last curve is the
complete intersection of the pullbacks of $s_j-t_j s_0$ for $j<g$.
It is smooth by Bertini and \'etaleness of $\varphi$, and connected
by the Koszul resolution and vanishing for negative ample lines in
degrees below $g$. For $g=1$ use $X$ itself. The last coordinate
has degree $d$ on this curve, since $s_0,s_g$ have no common zero
on it after pullback. This verifies the integral curve condition in
the search on products of covers.

Take a basis $e_1,\ldots,e_d$ over the function field of the base,
regular and a basis of the direct image on a smaller open set.
Over a field $F$ of definition put
\begin{align*}
 S_n&=\bigoplus_{j=1}^d e_j F[z_1,\ldots,z_g]_{\deg_i<N},\\
 U_n&=\bigoplus_{j=1}^d e_j
             \Span_F\{z^\alpha:|\alpha|<N\}.
\end{align*}
Thus $n^{-g}\dim S_n=g!\chi(H)$ whereas
$n^{-g}\dim U_n=d n^{-g}\binom{N+g-1}{g}\to\chi(H)$.
We need the polynomial box $S_n$ for the search and the total
degree space $U_n$ for the final coefficient space.

Here is the jet reserve for the box. Clearing a common denominator
in the coordinates of this basis gives an injection of sheaves
\[
              (q_m)_*\OO_X\longrightarrow\OO_{\PP^g}(b_0)^d
\]
invertible over an open set. In the affine trivialization recombining
the coordinates with the $e_j$ multiplies by a single function which
is a unit there. By the projection formula, sections of $nH/2$
give polynomials of total degree $\le N/2+b_0<3N/4$ for large $n$.
For a fixed very ample $H_0$ take $\rho>0$ with
$H/2-2\rho H_0$ ample. Sections of $nH/2$ give all Taylor rows
through orders $<n\rho$ at a point. Indeed, homogenize monomials
in local parameters coming from $H_0$ and multiply by a nonvanishing
section of the remaining line, eliminating in increasing degree.
In particular $\rho$ can be taken proportional to $k^2T$,
independently of $m$. A further factor $(z_i-t)^j$, $j<N/4$,
preserves the old prefix at $z_i\ne t$ while vanishing on the
new thin fibre to order $j$. This is the reserve used for the
reverse ordering in \cite[\S A.6]{WT}.

These statements hold on models outside a finite set for each
chart. Spread out the fixed sheaf injection, a generating set at
one sufficiently divisible level of $H/2-\rho H_0$ and the
embedding by $H_0$. Products give the same surjections at every
multiple of that level. For a prescribed finite set of points
precompose the entire construction by one more torsion translation.
The intersection of the finitely many required translates of the
good open set is dense and contains such a point. Open conditions
on complete fibres are imposed on the base by removing the image
of the bad locus under the finite map.

\subsection{A specified kernel on the base}
\label{rst:base}

In each coefficient polynomial in $S_n$ use the reciprocal frame
at $(\infty,\ldots,\infty)$, that is, replace $F(z)$ by
$\prod_i x_i^{N-1} F(1/x_1,\ldots,1/x_g)$. This permutes the standard
basis, sending $\alpha_i$ to $\beta_i=N-1-\alpha_i$. Consequently
$U_n^\perp$ is the span, in \emph{all} $d$ coefficient polynomials,
of the rows
\[
                         |\beta|\le (g-1)N-g .
\]
These are base rows. We need no branch of $X$ over this point.
When $g=1$ the kernel is zero.

We record why these base rows can be specified along with the
single branch tests of \cite[Lemma A.2 and \S\S A.5--A.6]{WT}.
On each axis the polynomial represents a section of
$\OO_{\PP^1}(N-1)$. In the reciprocal frame translation by $1/t$
and the inverse translation are integral wherever $t$ has positive
contact with infinity. The Taylor coefficient comparison in
\cite[proof of Lemma 6.118(2), (6.79), \oasource{658}{659}{lines~38090--38103}]{OA}
applies with contact $v(1/t)$. A change of frame by
a unit preserves the prefix at a point. The polynomial has no
rows past degree $N-1$ in this frame. Thus the base test uses the
truncated uniform variables of \cite[Chapter 6]{OA} even when its
aperture exceeds $R$.

One can move this test and the old branch tests by the same new
parameter. At this move the age is already the reciprocal of the
search parameter, eventually below every fixed positive aperture
on the chart. For a contact with infinity compare the whole
coefficient prefix in the reciprocal frame. The individual branches
at the new finite parameter enter only in the generic terminal
count for this test. In selecting the parameter, choose a rational coordinate on
$\PP^1$ in which all finitely many old values are finite. Take a
large rational integer in that coordinate, fixing congruences to
bound contacts at the finitely many excluded finite places. For
each old value the sum of normalized contacts at the usable places
is $h(t)+O(1)$ by the product formula. This includes the old
infinite value. Changing back to the original coordinate changes
the height by $O(1)$. New branch parameters still lie in the
required affine open. In the Gaussian search all small trials lie
over finite parameter values. In block $i$ use its degree $d_i'$
after precomposition and multiply the last polynomial width by
$d_i'$ in counting labels. The invertible matrix of values on a
complete fibre gives the Taylor row identity on every lower set
inside the box. On the last curve the fixed basis times polynomials
of degree $<N$ gives a subspace of bounded codimension in the
series with poles $(N-1)D_\infty+E$, where $D_\infty$ has degree
$d_i'$ and $E$ is fixed. This follows from independence over the
last function field and Riemann--Roch on the curve. Eliminating in
increasing order of the earlier indices costs $O(n^{G-1})$ rows in
total, $G$ being the sum of the dimensions. These are precisely
the interpolation and refinement requirements in
\cite[\S A.4]{WT}.

In moving a parameter retain all branches and restore the original
polynomial width. The local contact of one old branch is counted
on the unique matching new branch at that place. For a base test
one uses all the branches at the new parameter. Thus the factor
$1/\prod_i d_i'$ for the terminal group of one branch in
\cite[\S A.5]{WT} is cancelled for a base test. The thin fibre
in the reverse comparison for a genuine point can be separated
by the factor $(z_i-t)^j$ above. Its required thickness tends
to zero at fixed chart. Consequently \cite[(A.9)]{WT} applies
to the branch tests with the untruncated simplex law. For the base
test the direct polynomial comparison applies on every coefficient,
with the truncated law just described. Both arguments estimate the
same starting cut. They allow the same finite list of shifts,
positive dilations, joins and initial minimizers. In particular we
can use \cite[Lemma 6.85 and Proposition 6.87]{OA} on the combined
list. At a fixed search index all candidate parameters and scales
are enumerated before taking a common normal field. The divisible
level $n$ tends to infinity only after this choice.

Here is how to isolate the kernel on the whole tape. Suppose $g>1$
and set $B=(g-1)R$. On a band of length $1/2$ take $j^2$ equal
subbands with ages up to $j$, for $j>2W$ sufficiently large,
where $W$ is the largest scalar width. Require $1/(2j)$ to be
smaller than the least positive width of the request. On each use
the score
\begin{equation}\label{rst:flag}
       \left(1-u/j-\sum_i\beta_i/(n B)\right)_+ .
\end{equation}
Take the join $f_j$ over the subbands. Write $K(w)$ for the
standard coordinate cut $U_n^\perp$ at width $0<w\le W$ in the
rank limit. Every fixed strict level $[f_j>\theta]$, $0<\theta<1$,
lies in $K(w)$ for large $n$, since $nB\theta>g$. Conversely,
for $|\beta|/n<B(1-\theta-2w/j)$ the prefixes of ages $<2w$
on all these subbands are included. Their masses add to $w$, and
they fill the tape on each such coordinate by the band splitting
of \cite[\S6.25]{OA}. For fixed $\beta_2,\ldots,\beta_g$ the
missing interval of $\beta_1/N$ has length at most
$(g-1)(\theta+2w/j)$. It follows that
\begin{equation}\label{rst:loss}
  |K(w)|-|[f_j>\theta]|
          \le w\,g!\chi(H)(g-1)(\theta+2w/j)
\end{equation}
in the normalization by $n^g$. This bound is uniform in $m$.
Let $j$ increase and then let $\theta$ decrease to zero through
continuity values. The strict positive support of the limiting
flag is $K(w)$. This is a coordinate summand of zero cost in the
first system and a specified neutral kernel in the second by the
comparison just proved.

For a product, use the test \eqref{rst:flag} on each factor with
all other coefficient axes free. The join of the kernels is the
annihilator of the tensor product of the $U_n$. All the tests use
the same age and band splitting. The coefficient multipliers before
and after taking the quotient are respectively
$\prod_i g_i!\chi(H_i)$ and $\prod_i\chi(H_i)$ in the normalization
by $n^G$.

\subsection{Identification of the quotient}
\label{rst:ident}

Choose a fixed $\Delta\ge1$ and a section $\xi$ of
$q_m^*\OO(\Delta)$ clearing the poles of all $e_j$. On the open
set in use we can require it to be a unit. For $|\alpha|\le N-\Delta$
the map
\begin{equation}\label{rst:embed}
 e_j z^\alpha\longmapsto
  (\xi e_j)(\varphi^*s_0)^{N-\Delta-|\alpha|}
                    \prod_{i=1}^g(\varphi^*s_i)^{\alpha_i}
              \quad\text{in } H^0(X,nH)
\end{equation}
is injective by function field independence. The source omits
$O_m(n^{g-1})$ coordinates of $U_n$ and the image has codimension
$O_m(n^{g-1})$ in the target. In local frames the map multiplies
by one unit. Its transpose maps every prescribed Taylor prefix
onto the same prefix in the source. On products this also holds
for lower sets in the separate block orders.

Use the simultaneous coordinates of \cite[\S A.2]{WT} for the
target. Their logarithmic distortion is $O(\log^2(n+2))$ in both
directions. The proof there uses symmetry, multiplication, the
polarization kernel and lattice bases, and works for any abelian
variety. Clear the finite denominators of the $s_i$ together and
bound all their archimedean sup norms. The same bounds apply to
the pullbacks with the canonical metrics. For fixed $m$ the
finitely many $\xi e_j$ occur just once. Thus the width increase
in \cite[(6.66)]{OA} for \eqref{rst:embed} is bounded by
\[
                       C R+o_m(1),
\]
with $C$ independent of $m$ and the error tending to zero with $n$.
On dual tapes start at this increased width and use the transpose
and the identity projection to the original width. Both kernels are
neutral by \cite[\S6.23]{OA}. Their ranks and their local lengths
on any fixed duration tend to zero as $n$ and then $m$ increase.
For several factors add their increases.

For any representatives one can first join with the kernel.
Neutrality and submodularity show that this does not increase the
cost. Taking inverse images gives the other inequality on the
interval above the kernel. Thus relaxed costs agree. In this
argument the large kernel $K(w)$ has already been taken out by
\eqref{rst:flag}. Only the two kernels from \eqref{rst:embed} and
the identity, and the omitted coordinate shell, have vanishing
length. Fixed local comparisons can now be made on the original
model of $X$ and its complete sections, even at primes dividing
the auxiliary multiplication $m$.
\subsection{Walls, inverse images and independent supplements}
\label{rst:wall}

Write $y$ for an actual variable after the first isogeny. For
$z=[l]y$ and $z'=[lL]y$, put $M_0=lL$. A wall of thickness $a$
on a row $v^t$ uses
\begin{equation}\label{rst:mult}
          \theta(v^t z')^{na/(e M_0^2)},\qquad
                   \theta\in H^0(X,e\Theta).
\end{equation}
A row denominator $r$ is cleared by using $rv$ and $a/r^2$.
Repetition uses the same section, and the other sections can be
chosen with no common component with it. On independent rows this
follows by surjectivity onto their product. On proportional rows
use the base point free systems avoiding the finitely many old
components. The width cost of \eqref{rst:mult} is
$O(M_0^{-2})+o_n(1)$ by the canonical metric. Distinct labelled
conditions therefore impose the product, with the largest
thickness at each repeated label. At the first nonpositive width
the images have limiting length zero, by approaching the boundary
in \eqref{rst:rr}.

For clarity we give the detection argument behind this use of
multiplication. At fixed data, vanishing to order $j\le Cn$ on a
divisor is detected to accuracy $\delta n$ at finitely many smooth
points, independent of $n$. Divide out the actual order
$i<j-\delta n$. A nonzero leading coefficient on the divisor
would have order at least $\delta n$ on this table. Multiply into
a line of the form $\pi^*\OO(C'n)$, for a finite projection
$\pi$ of the divisor to projective space. One can take $C'$ uniform
in $i$ by using the two endpoints of the interval of possible
lines and increasing it by a fixed margin. The norm gives a
nonzero polynomial of degree $O(n)$. On a sufficiently large fixed
Cartesian grid in the \'etale open it cannot vanish to these
orders. Indeed, successively restrict to parallel coordinate
hyperplanes, counting their common multiplicities, or use the
univariate bound with multiplicities in each variable. In dimension
zero take the points themselves. On a smooth fibre complete the
rows by rational complementary coordinates, as below. Apply this
argument on the free factor to a first nonzero normal coefficient.
For a weighted order on separate blocks divide the deficit by the
largest weight to obtain the required order at a grid point.
This is the test of \cite[\S A.7]{WT} and uses no splitting by a
field of endomorphisms.

On the subbands of a band of length $1/2$ cut into $M_0^2$ pieces,
a required order $nd_Z/M_0^2$ is detected by the score
$(1-u/M_0-M_0^2 y_0/d_Z)_+$ at each grid point, with $y_0$ the
Taylor order divided by $n$. Use accuracy at most $M_0^{-3}$ times
the smallest positive $d_Z$ of the finite table. The age prefixes
through $2w$ fill the tape at width $w$. On each of them a strict
level $\theta>0$ detects at least the fraction
$1-\theta-(2w+1)/M_0-o_n(1)$ of every required order and no more
than the whole order. By \eqref{rst:rr} the loss tends to zero
with the relative error on the finite list. Taking positive supports
as in \eqref{rst:loss} gives the specified neutral wall kernels.
The joins used in this argument are taken on the complete sections,
or equivalently above the kernel of Section~\ref{rst:base}.

For \eqref{rst:fibre} choose an integral matrix $Q$ whose first
$r$ rows are $V$ and whose other rows form a rational basis of the
$A^{-1}$-orthogonal complement. Then
\[
 A=Q^t(C\oplus C')Q,\qquad C=(VA^{-1}V^t)^{-1}.
\]
We explain the comparison under the isogeny $Q$. For a fixed
sufficiently positive symmetric auxiliary line $H'$ on its target,
choose $|\det Q|^{2g}$ sections of $Q_*\OO\otimes H'$ forming a
basis at the generic points of all the required fibres. These
conditions hold on finitely many nonempty open sets in the space
of choices. A section of $H'$ that does not vanish generically
on those fibres gives the left map below. With $d'=|\det Q|^{2g}$
and $L'=L_{C\oplus C'}$ the injections are
\[
 H^0(nL')^{\oplus d'}\longleftarrow
 H^0(nL'-H')^{\oplus d'}\longrightarrow H^0(nQ^*L').
\]
On the right pull back and multiply by the chosen sections.
Both losses are $O_Q(n^{gs-1})$ and both width increases are
$o_n(1)$. Finite flatness identifies the pulled back power of the
fibre ideal with that same power acting on $Q_*\OO$. Membership
can be checked at the generic points since the successive normal
coefficient sheaves on the smooth fibre are locally free.
The first factor has $gr$ regular parameters. Since $C-cbI>0$,
the monomials in $c\Theta^{\boxtimes r}$ with a remaining ample
margin give all coefficients through orders $<nb$. The second
factor contributes $\kappa^{s-r}(\det C')^g$ after division by
$n^{g(s-r)}$. The identity
\[
       |\det Q|^{2g}(\det C')^g=(\det A/\det C)^g
\]
gives \eqref{rst:fibre}. This computation includes all branches,
also for nonprimitive rows. Applying it to $[kd_i]$ on the
individual axes gives the extra factors in the proposition.
At a common finer level one lists all preimages of each test,
using nested prefixes for coincident labels.

For any prescribed state add back the orders of all removed
multipliers to the desired order at that state, separately on each
component. The associated graded ring at a generic smooth point
is a polynomial ring, so these orders add under multiplication.
In $z'$ units the increment from \eqref{rst:mult} at multiplicity
$\mu$ is $\mu a/e$. In $z$ units it is $\mu a/(eL^2)$, and in
$y$ units $\mu a/(e M_0^2)$. Thus the transposed map on prefixes,
after adjoining the preceding kernel, gives the requested cut on
the remaining line. For different orders on the components take
the join after making these adjustments. Arbitrarily small changes
in the depths give arbitrarily small errors in length by the
same argument or by the dimension of the intervening shell.

For each of the two auxiliary scales $l_0=l,M_0$ the comparison
by isogeny in the smaller coordinates precedes the limit in $l_0$.
By \cite[Lemma A.1]{WT} a fixed Taylor map, a right inverse and
the complementary projection cost $O(n/l_0^2)$ in logarithmic
height there, up to $o_n(n)$. Pullback of the entire packet
therefore gives a neutral summand in the limit. To specify it,
use $l_0^2$ subbands with the score
$(b(1-u/l_0)-l_0^2 y_0)_+$ on the preimages. As for the wall test,
the age prefixes through $2w$ fill the tape and the order loss
can be made arbitrarily small. This argument estimates the two
scales independently. A point $P$ chosen at the first scale
is not charged the height of $[L]P$ at the second scale.

For the supplement argument of \cite[\S A.9]{WT}, independence
means surjectivity of the simultaneous jet map up to a defect
of vanishing normalized length. Use lists independent at arbitrarily
close smaller polarizations, after an arbitrarily small loss in
rank if needed. On a prescribed geometric special fibre require
the same condition there with unramified labels. Start just below
the given polarization, within a quarter of the target error in
volume. While the unused normalized dimension exceeds $\delta>0$,
reserve a small positive fraction $a$ of this new line, of volume
loss less than $\delta/2$. At one divisible level there is a
nonzero section on the other fraction satisfying the old conditions,
by dimension. To see this, multiply first by a section of the
reserve which is a unit at the marked points and at the generic
points of the marked fibres, and intersect with the old kernel.
Choose a new point off the divisor of the resulting section.
At all multiples of that level its powers times the reserved
sections interpolate a new independent packet of uniformly
positive normalized length. For two lists of equal
rank avoid both divisors.
At fixed precision this terminates in finitely many steps.
For simultaneous choices on the generic and special fibres use a
transverse intersection of hyperplanes avoiding the forbidden sets,
first over finite extensions of the residue fields and then by
unramified lifting and approximation. The whole finite intersection
is \'etale there, so the choices work for all its conjugates.
Independence witnessed by unit minors holds on the model. For a
whole inverse image the finite flat map pulls back the flat jet
quotient to a flat quotient, so one uses the saturated whole inverse
image even at primes dividing a Smith factor. Individual branch
comparisons require the indicated \'etaleness and unit minors.

\subsection{One cost bound and the order of limits}
\label{rst:assemble}

For a rectangle $Y$ on a band $I$ of length $\lambda$, age bound
$h$, and scalar width $w$, put
$\bar\nu=\lambda^{-1}\int_I e^t\,\dd t$.
For active point factors of lines $L_i$ in fixed compact positive
sets and sufficiently small depths $b_i$, the bound is
\begin{align}
 \frac{C_w(Y)}{|Y|}
 \le\bar\nu\bigg(&w+C h\{\log(2/\lambda)+R_E\} \nonumber\\
 &+\sum_i\{\widehat h_{L_i}(P_i)
  +C b_i(\widehat h_{\Theta_i}(P_i)+\log(e/b_i))\}\bigg),
 \qquad R_E=\frac{\log|\Delta_E|}{[E:\Q]} .
 \label{rst:cost}
\end{align}
Here $E$ contains the fixed data and labels of the cut. Inactive
factors do not enter the constant. In fact the coefficient rows
give \cite[(A.2)]{WT}. For the integral approximation to the
operators preserving the prefixes use the right inverse and the
complement there. The inverse distribution on a point block of
dimension $d_0$ is H\"older of exponent $1/d_0$ up to the last cell,
by \eqref{rst:fibre}. These are the inputs to the proof of
\cite[(A.11)]{WT} using \cite[Proposition 6.121]{OA}. More
explicitly, one compares the sum of the age and point ramps with
the maximum of that sum minus $\epsilon$ and all sums missing a
single term. Their difference is the minimum of $\epsilon$ and all
ramps. Averaging over all translations before choosing its level
charges the age just once. The field term in this bound is for
the point field, since the relative different above the stabilizer
of the point cancels in the local calculation of
\cite[\S A.5]{WT}. The whole inverse image calculation above retains
this field. If the line is rescaled by $v$, use level $nv$ and
depth $b/v$ on that factor and multiply its row bound by $v$.

The projections of the separate rectangular prefixes also agree.
For the ramps and their positive maxima this follows from the order
calculation and the product of the separate row distributions.
The cone argument of \cite[\S A.8]{WT} then applies. In detail, for
an intersection $Z$ of the kernel with earlier levels, integrate
$|Z\cap [f>t]|$ in $t$. Inductively this is additive in the ramp
cone, as the difference of the integrals before and after projection.
The two flag inequality \cite[(6.60)]{OA} and the reverse inequality
from containment and modularity give equality for maxima and minima.
Shifting levels gives the intersection rank identity for one more
level, whence surjectivity on intersections. Taking the slopes in
the order variables to infinity recovers the rectangular prefixes.

For the local assertion we use \cite[Lemma A.3]{WT} after the
entire list of decrements. For a quotient by $B=[g_0>0]$ its
charge on $V$ against a flag $f$ is obtained by taking the
difference of the two charges on the inverse image of $V$ and
on $B$, both against $\widehat f\vee T g_0$, and letting
$T\to\infty$. This is \cite[(A.13)]{WT}. Thus one reduces the
joined cut before projecting. The proof applies to independent
lists modulo an earlier common part on the remaining line. It
uses prescribed durations and bounded dilations first, followed by
rank approximation at those dilations. In particular the calculation
does not require that reduction preserve an arbitrary sum of cuts.

Finally fix the states and finite translations of
\cite[\S6.15]{OA}. Use one group of labelled increments per type
and one scalar group. Represent each state by a signed list with
its given width, using the coordinate and pair squares. Each
arrow then has a discrepancy of total width zero. Average on a
large cube in the free abelian group generated by the finitely
many discrepancies, as in \cite[\S A.12]{WT}. A path of length $b$
misses at most $b\epsilon$ of the cube when a generator misses at
most $\epsilon$. All matched compositions agree. One dominating
initial list is obtained by cancelling off-diagonal entries with
the two signs of a pair and increasing the diagonal entries.
Choose $T$ large enough for the finite apertures and all order
adjustments. At this top width the multiplier after the simplex
quotient is $T^{gs}$ on $s$ axes, independently of $k$.

Choose the labels and sections, the first isogenies, the two
auxiliary scales, then the detecting grids and the projective
charts. After the chart fix the finite band subdivisions, the
search index and all its candidate moves, and the common field.
Pass first to divisible levels $n$, then through those choices
in reverse order. In particular $L$ tends to infinity before
$l$. Use one composed filter for relaxation of costs. The
estimate \eqref{rst:loss} is uniform in the chart multiplication,
and the fixed top ranks before that quotient are bounded by the
product of the factorials times the final top ranks. Take the
specified quotients and translation averages before exhausting
the finite requests. The ranks of retained states are then fixed.
The simultaneous limit and the extension from large scalar
widths use \cite[Theorem 5.62 and Lemma 6.101]{OA} and the scalar
argument of \cite[Proposition A.4]{WT}, with an auxiliary radix
different from the prime of a local comparison. At each prescribed
place use the original models for the surviving cuts. Thus auxiliary
fields, charts and moving grids impose no growing excluded set
on the final evaluations. This proves Proposition~\ref{gs:restriction}.
\section{Ordinary sections, free widths and specialization}
\label{gs:main}

Write $g=\dim X$, $\kappa=\chi(\Theta)$ and $M$ for the auxiliary
elliptic curve. For a column $v$ put $[v]=vv^t$. We use
$\Delta(A)=\det A$ for $A\succ0$, and zero otherwise, with empty
determinant one. Write $F_d(b)=b_+^d/d!$ for $d>0$.
An object at a nonpositive width (a matrix which is not positive
definite) is zero. A wall is a multiplication of grade $h[v]$,
$h>0$, with an assigned label. Its powers of rational thicknesses
add their thicknesses. We write the arrows in the direction of
sections. In the opposite direction a jet condition is the span of
the coefficient functionals of its Taylor expansion. We call this
span a packet. The annihilator of a packet is a vanishing kernel.

We use the restrictions of Proposition~\ref{gs:restriction} with
the conventions of \cite[Chapters 6--8]{OA}. The length in the
restriction category is the multiplier on a scalar tape. A fixed
evaluation on a slot multiplies lengths by the mass of that slot.
A term means the image under a coordinate projection of the solution
of a finite homogeneous system of linear equations between finite
direct sums. A pair of nested terms presents their quotient.
Terms include finite sums, intersections, inverse images and images.
All their lengths are finite linear combinations of matrix ranks:
the length of a projection of a kernel is the difference of the
lengths of two kernels. The distance between subobjects is the length
of their sum modulo their intersection. We use the completions and
simultaneous rank limits of \cite[Chapter 5]{OA}. When working to
arbitrary precision all tests used together, including the diagrams
for auxiliary isomorphisms and their inverses, are included in the
same finite request. A limit is taken along the directed set of
requests ordered by inclusion and decreasing error.

\subsection{The ordinary diagram}

A list of walls is transverse if every sublist of the underlying
divisors before taking powers has smooth intersection of the
expected codimension or empty intersection.

\begin{proposition}\label{gs:ordinary}
On the restriction diagram $W(A)$ of an arbitrary polarized $X$ on
$s$ axes, of length $\Delta(A)^g$, the following assertions hold
also after conditioning by a positive interval of terms on separate
axes and normalizing by its length.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item At span $t=(v^tA^{-1}v)^{-1}$, replacing $t$ by $qt$,
$q\in\Z_{>0}$, gives $q^g$ copies, compatibly with arrows on a
separate factor. Each wall has a left inverse with this compatibility.
\item For any transverse list of walls at strictly positive initial
width the Koszul complex is exact in positive homological degrees.
The last quotient has the corresponding alternating difference of
$\det(A)^g$ as length. For $g+1$ general labels on one column the
whole complex is exact. For two transverse walls the formula for the
intersection of their images holds at every width.
\item The images of individual walls at the separated widths used
in Lemma~\ref{gs:initial} admit approximations by terms using only
the two separate ends. At fixed accuracy the number and sizes of
the equations, relative to the lengths of the ends, are bounded
independently of the number of pairs.
\end{enumerate}
The same assertions about regular sequences and separate equations
apply to the ordinary neutral model with its actual sections.
\end{proposition}

\begin{proof}
We use both scales of auxiliary packets in
Proposition~\ref{gs:restriction}. In actual coordinates $y$ write
$z=[l]y$, $z'=[lL]y$. Their orders are measured in units $n/l^2$ and
$n/(lL)^2$, respectively. One takes the divisible limit in $n$
first, then $L$, then $l$. At a state reached by divisions by
sections, add their actual orders back to the required depth at
the top of the diagram. Products of initial forms are nonzero in
the regular local ring. Thus on dual packets a wall with local order
$a$ maps depth $b$ onto depth $(b-a)_+$. This calculation uses the
join with the whole preceding kernel before projection. In particular
a wall on $z'$ has order tending to zero in $z$ units. These packets
have zero cost. A direct sum which fills the coefficient space gives
projections in the restriction category: intersect each summand
with a scalar box, use its prescribed product length, and sum.
This fills the box. The same argument applies after the prime
projections, as in \cite[\oasource{633}{634}{lines~37424--37438}]{OA}. We use exact
direct sums in a rank limit also when a complement fills up to
arbitrarily small error. When a separate diagram is adjoined, the
two decompositions refine one another: the intersections of their
summands have product lengths and sum to the full length. Hence
the projections commute. We include their extensions on the separate
objects. This explains the naturality needed below.

For (i) choose a finite projection by $mt\Theta$ to $\mathbb P^g$
with $m$ sufficiently large and divisible. Take $g$ families of $q$
hyperplanes. Intersecting one from each gives $q^g$ distinct points
in the \'etale locus. On each complete fibre use depth $1/m$ on
$v^tz$. One fibre fills the width $t$, and all fibres together fill
$qt$. Indeed the second table is the transverse intersection of
the products of the $q$ hyperplanes in each family. At depth
$(1-\epsilon)/m$ use the monomials in these $g$ parameters and
sections of the remaining positive margin to specify their leading
coefficients independently on the finite set. Eliminate by increasing
degree. Passing to the endpoint uses
\[
    g!\kappa(mt)^g F_g(1/m)=\kappa t^g.
\]
For a noncoordinate $v$ this is the calculation after the isogeny
which splits off $v^ty$ by rational orthogonalization. Its degree
multiplies both sides equally. If $e_\alpha$ is the projection onto
one fibre at $qt$ and $D$ is a wall from $t$ to $qt$, the components
$D^\vee e_\alpha$ give an isomorphism onto the direct sum of
$q^g$ copies at $t$. Each component is onto on its own summand by
the order calculation, and the lengths agree. The isomorphism
commutes with all old walls preserving the common free span, by
commutation of the multiplications and preservation of each fibre.
In particular it gives a left inverse to $D$ in the original
direction. For a shorter increment continue with the same label.
For a rational ratio compare at a common integer multiple.
This proves (i) by identities of arrows, also on any separate
interval of terms.

We give details for (ii), since ranks of intersections can change
upon grading. Put $G=gs$, write $L_A$ for the line of width $A$
and work in $z'$ units. A full point packet $E_P(b)$ has length
$F_G(b)/\kappa^s$ when $b$ is small. This equality holds on each
separate interval. Here is the calibration, as in
\cite[Appendix B, Calibrating the small packets]{WT}. Two points
of equal depth have a common near complement by the open
interpolation conditions at a slightly smaller polarization. At a
finite level $n_0$ use depth $a$ in integral units. In regular
parameters $x_i$, deform the quotient by
$(x_1^H-u^H,\ldots,x_G^H-u^H)^j$, where $Hj+GH<a$.
It is flat, with the residues of the monomials of exponents
$<H$ in each coordinate times products of fewer than $j$ of the
displayed generators as basis. At $u=0$ all these degrees are
$<a$. Interpolation with the fixed complement persists by openness,
giving $H^G$ points of depth approaching $b/H$. Conditions of orders
$a_i$ at $n_0$ give orders $k(a_i-1)$ at $kn_0$ by factoring
monomials and eliminating in increasing degree. Hence the errors tend
to zero as $n_0$ increases. The common complement and the deformation
give isomorphisms with inverses. Finally take a complete fibre
of $qL_A$, with $qb$ integral. Its $G!q^G\chi(L_A)$ branches
of depth $1/q$ fill the object. Comparing with $H=qb$ proves the
calibration. All these identities are imposed before conditioning.

Suppose $P$ lies on transverse smooth divisors $Z_i$ of classes
$B_i$, $1\le i\le j$. For orders $\delta_i$ with
$\sum\delta_i<b$ we claim that the intersection of the corresponding
dual wall kernels in $E_P(b)$ has length
\begin{equation}\label{gs:point}
 \kappa^{-s}\sum_{J\subseteq\{1,\ldots,j\}}(-1)^{|J|}
                  F_G\left(b-\sum_{i\in J}\delta_i\right).
\end{equation}
Choose $H$ a sufficiently large integral multiple of
$\Theta^{\boxtimes s}$ so that each $H-Z_i$ is very ample
and $H$ and $H-Z_i$ have the fixed interpolation reserve.
Then $bH$ is an allowed width and the lines
$bH-\delta_iZ_i$ have room for depth $b-\delta_i$.
At width $bH$
choose a finite projection by $H$ with $P$ over the zeroth coordinate
vertex and coordinate $s_i$ equal to an equation of $Z_i$ times a
section nonzero at $P$. Use general remaining hyperplanes through
$P$ with independent differentials there, and a general $s_0$.
Bertini on the finitely many intersections of the fixed divisors
and the moving factors gives transverse fibres at all coordinate
vertices and no base point. Indeed at a common zero of $G$ coordinates
a double choice from a product would give $G+1$ vanishing factors.
For $b$ small, $bH$ lies below the required width.

Let $K_i$ be the annihilator of divisibility by $s_i$ to order
$\delta_i$ and $V_i$ the sum of point packets of depth $b-\delta_i$
over vertex $i$. The $s_i$ here define auxiliary divisors on
$X^s$. We use $K_i$ only as a specified cut. By the finite
point detection of \S\ref{rst:wall} it is a rank limit of
finite joins of neutral point packets on their smooth loci.
These joins are neutral by submodularity and nonnegativity,
and their limits are neutral by lower semicontinuity. Thus no
wall arrow for $s_i$ on the restriction diagram is needed.
In homogeneous coordinates of degree $Nb$,
$N=n/(lL)^2$, the corresponding rows have $\alpha_i<N\delta_i$
and $\alpha_i\ge N\delta_i$, up to bounded endpoint errors. To make
this computation take a basis of the finite pushforward after a fixed
twist, invertible at all the vertices and at the generic points of
the coordinate hyperplanes. Its fixed degree loss costs $O(N^{G-1})$
dimensions. On each branch over vertex zero any union of these
lower conditions is a lower set of exponents, preserved by an
invertible local change of basis over the power series ring.
Thus $K_i\oplus V_i$ is the full object. For two such decompositions
the four intersections fill it, and the projections $k_i$ onto
$K_i$ commute. Also the branch projections $p_P$ at vertex zero
preserve each $K_i$. These assertions transfer using only pair
intersections of specified joins: the four intersections are
independent and their lengths sum to the total, and the intersections
of $K_i$ with the branch summands fill $K_i$. The latter assertion
holds also for each subjoin of the $K_i$. Consequently
$p_P\prod_{i\in J}k_i$ projects onto the indicated common kernel
on the branch. The distributive lattice given by the commuting
$k_i$ restricts to the branch, so inclusion and exclusion there
gives \eqref{gs:point}. The extra factor in $s_i$ is a unit at
$P$ and the single kernel has the same length for $Z_i$ itself.

Increase from $bH$ by walls avoiding $P$. These induce isomorphisms
on the packets and on their contractions, so the kernel projections
transport to $A$. Deleting one condition $i$ gives an exact sequence
from the common kernel into the kernel for the remaining conditions,
then by the dual multiplication onto that same smaller list at
$(A-\delta_i B_i,b-\delta_i)$. Indeed the kernel is the stated
one and the lengths in \eqref{gs:point} subtract to the target
length. Restrict the kernel projection to the middle term and include
the inverse on its complement. These split sequences remain exact
after conditioning and prove \eqref{gs:point} there by induction.

Write $Q_F(A)$ for the quotient at $A$ by the images of the
multipliers of orders $a_i$, $i\in F$. Assume
$A-\sum_F a_iB_i\succ0$. Induct on $j=\#F$. The induction hypothesis
on $F\setminus\{i\}$ gives the alternating difference formula for
$Q_F$ by taking the cokernel of the injection for $i$. Factoring that
injection into two powers filters this cokernel by the corresponding
two smaller cokernels. Refine each order interval this way. We prove
injectivity of another transverse wall on $Q_F$ by summing lower
bounds on the little rectangles of this filtration.

At $A'=A-\sum t_i B_i$ put $Z=\bigcap_F Z_i$, $d=G-j$. Take a
slightly smaller rational polarization $H'$ and on $Z$ intersect
$d$ general hyperplanes of $H'/b$, $1/b$ large and divisible.
The resulting $b^{-d}\int_Z c_1(H')^d$ points avoid the new wall.
Their full packets of depth $b$ are independent with a margin:
use the $j$ fixed equations and the $d$ hyperplanes as parameters,
leaving $L_{A'}-H'-b\sum Z_i$ ample. This holds uniformly by a
finite choice of $H'$ on the compact set of $A'$. The new wall is
invertible on each of these packets and their contracted packets.
By \eqref{gs:point} its rank on a rectangle of sides $\delta_i$
is at least
\[
 \frac{\prod\delta_i}{\kappa^s d!}
 \left(1-\frac{\sum\delta_i}{b}\right)^d\int_Z c_1(H')^d .
\]
Sum first with mesh $o(b)$, then approximate the polarizations
arbitrarily closely. The integral of
$\kappa^{-s}\int_Z c_1(L_{A'})^d/d!$ over the box of $t_i$
is exactly the alternating difference, by Riemann--Roch.
For an empty intersection this difference is zero. Thus the new
wall is injective. Mapping cones prove (ii) at positive initial
width. If the initial width for two walls is outside the positive
cone, shorten one thickness up to the positive threshold from
below, keeping the opposite source fixed. The intersection is
bounded by the length of the initial term there, tending to zero.
The assertion is immediate if either source is zero.

For (iii) write $Z$ for one such wall, $B$ its class, $h$ its
order. We use $A-hB\succ0$, $h$ small enough that
$A-h(B+cI)\succ0$ for a fixed very ample margin $cI$.
Filter $\ker D(h)^\vee$ by $\ker D(a)^\vee$, $0\le a\le h-b$,
with small $b$. A step of length $\delta<b$ is the dual wall
kernel for order $\delta$ at $A-aB$. Use the preceding transverse
table on $Z$ there. Its contribution in the step lifts from
packets of depths $a+b$ at $A$, by the split contraction above
with $H=Z+cL_I$. Summing the lower bounds just proved for $j=1$
and letting $b$ decrease shows that a finite join of full packets
on $Z$, of depths at most $h$, fills the kernel to any prescribed
accuracy on every separate interval. The table sizes at fixed
accuracy depend only on the classes and margins.

At a split width, a full packet $E$ of depth $u+w$ contains the
product of the two separate packets $U,V$ of depths $u,w$.
Indeed the ordinary coefficient calculation gives
$|E\cap U|+|E\cap V|-|E|=|U\cap V|$.
Only pair lengths occur and the left side bounds the triple
intersection from below. This inclusion is an identity of
projections. Rectangles with $u+w\le b$ fill the point packet:
for block dimensions $G_1,G_2$ the integral of
$F'_{G_1}(u)F'_{G_2}(w)$ over $u+w<b$ is $F_{G_1+G_2}(b)$.
A fixed fine mesh suffices. Taking the common vanishing of the
dual rectangles gives the required separate equations.
The neutral coefficient model has the same calculation directly
on its sections. Its ordinary walls are the multiplications by
the actual equations at the chosen scales.
\end{proof}

\subsection{Choosing labels on subsequent diagrams}\label{gs:labels}

We specify the supply of walls used in later applications. Let $Y(A)$
have length $\Delta(A)^r$ on all powers, with compatible external
products at block sums. Here $1\le r\le g$. We can also use
$\mathcal H_\lambda(A)$ of length $c_\lambda\Delta(A)^r$,
$c_\lambda>0$, with parameters attached to designated sets of
coordinates. At a separated sum the corresponding coefficients
multiply. Suppose that on a column there are arbitrarily many
commuting labels of which every $l$ independent ones give a complete
Koszul sequence at every strictly positive start, including the
powers and shifts under consideration. We allow $l>r+1$ initially.
For a diagram of actual $X$ sections with exact generating complexes,
take $l=g+1$ and a sufficiently divisible fixed level. A general
list in a base point free system on $X$ has this property: at each
choice avoid containing any component of any earlier intersection.
The same choice works on each prescribed pullback to a column.
Here and below the multiplication relations are those of the
rigidified lines on the division tower.

\begin{lemma}\label{gs:extract}
In a common rank limit one may choose arbitrarily many labels with
all prescribed sublists regular, in the sense of exactness before
the last term at positive initial width. This permits different
columns and any prescribed powers. On a common column $r+1$ such
labels give a complete sequence. Where the labels are indexed by
a rational vector space and independence means linear independence,
one may make the choices by a single linear map on every finite
space of new labels.
\end{lemma}

\begin{proof}
For $k$ commuting arrows write $K_J$ for the intersection of their
kernels on the same source, $J$ the set of labels. If every $k+1$
have zero common kernel, the $K_J$ for sets of size $k$ in a finite
pool are in direct sum. For fixed $J$ multiply by the product of
all labels outside $J$. It is injective on $K_J$, using the same
assertion at the successive shifts, and kills the other summands.
This also proves the assertion for a relation between the $K_J$.
For an exchangeable infinite pool in a rank limit the expectation
of $|K_J|$ is therefore zero, by taking arbitrarily large finite
pools. Descend from $l$ to a single arrow, simultaneously at the
finitely many starts and at the further shifts needed for these
arguments. Quotient by this injection. Every other complete
sequence stays exact there, by the short exact sequence of
complexes. Give each successive choice its own exchangeable pool.
The unused pools retain their permutation symmetry after each
choice. Induction and mapping cones give the assertion for each
sublist, hence for all the required sublists. At a fixed grade,
powers of a regular arrow on a quotient are handled by successive
injections. A quotient by its power has a filtration by translates
of the single quotient. This also proves regularity for a list of
powers. At length $r+1$ on one column the last quotient has length
zero by the difference formula for a polynomial of degree $r$.

For precision, the exchangeable argument can be made by taking a
weak limit of joint ranks of finite matrices in independent samples.
The finite presentations of their homology lengths are continuous
in these ranks. On a countable family of tests and shifts, every
point of the support is realized by a rank ultraproduct of the
finite choices. For a fixed finite request it suffices to include
the closure of its tests under the countably many operations above.
Both the direct sum bound and the resulting vanishing of the mean
pass to this limit. Thus the expected errors tend to zero in the
finite samples. With actual sections one can equivalently sample
without replacement in arbitrarily large general pools.

For the linear assertion send a basis of a $p$ dimensional space
independently into the integer box $[-B,B]^d$ in $d\ge\max(p,l)$
old independent coordinates. Any fixed $l$ samples are independent
with probability tending to one, by intersecting the box with
a proper rational hyperplane. For $a$ prescribed independent
linear combinations the probability of each output tuple is at most
$(2B+1)^{-ad}$: an invertible minor determines $a$ basis images
when the others are given. The outputs lie in a box of side $O(B)$
in a fixed rational lattice. Their law is therefore bounded by
a constant times the independent uniform law on that box.
The preceding estimate for nonnegative errors applies to this
tuple. Sum over the finite request and take one simultaneous choice.
\end{proof}

For rational powers take a common step $(k!)^{-2}$ and powers of
one label on each finite table, then a divisible limit. At a
fixed grade where the level of a section matters we make the
fixed level choices first. The regularity assertion extends to
a repeated list on disjoint sets of variables. At split width
this follows by exact tensor product. To pass to a mixed width
take the Koszul complex of the list and append a complete sequence
of an auxiliary grade $P$. Compute homology first in the old
complex. Inducting downwards in positive homological degree $i$,
the first column shows that $H_i(A)$ injects into a direct sum of
copies of $H_i(A+P)$. There is no incoming differential, and
subsequent outgoing differentials land in higher old degrees.
Complete by positive squares to a large scalar matrix and descend.
This proves the assertion for every sublist.

For clarity we describe labels compatible with permutations and
separate equations on the restriction diagram. Take a countable
rational space of parameters $\theta$. On each finite table send
a basis to independent uniform $\ell$ torsion points for an
auxiliary large odd prime $\ell$ clearing no denominator in the
table. Interpret the finite rational relations modulo $\ell$.
Each required nonzero difference is nonzero with probability
tending to one. Use translates by $\tau(\theta)$ of one smooth
even divisor of $m\Theta$. One fixed even $m$ suffices: separate
first jets at any $2(g+1)$ distinct points by products of squares
of separating hyperplanes and one free linear form. Symmetrize
at opposite points. For a fixed list of translates, coincidences
up to sign and points of order two in the translated arguments
occur only at finitely many points, which the divisor can avoid.
Elsewhere a common zero of $j\le g$ translates and failure of
independence of differentials impose at least
$j+(g-j+1)=g+1$ conditions. For $g+1$ translates use just
the values. The incidence dimension bound proves the simultaneous
transversality. For independent columns the map to the corresponding
power of $X$ is smooth and surjective. The torsion differences
of the lines disappear at a common divisible level. One can also
pull back all equations by $[\ell]$ when a projection in one linear
system is wanted. This choice precedes $l,L$.

Reserve a complementary infinite space at each application of
Lemma~\ref{gs:extract}. Give coordinate $i$ an independent index
$\alpha_i$ uniform on $\{1,\ldots,H\}$ and on a primitive column
use the label
\[
                   \theta(v,j)=\sum_i v_i e_{\alpha_i,j}
\]
in a new basis. Take the direct sum over the indices, tensoring
on each axis with a common neutral coefficient of length $1/H$.
This gives the product normalization on separated sets of axes.
On a collision with $\theta(v,j)=0$ set the positive thickness
map for that label to zero. For a fixed number of coordinates
the collision proportion is $O(1/H)$, so all defects supported
there vanish in rank. Off collisions, independent columns with
distinct labels on each column have independent parameters, as is
seen by grouping the coefficients for each $j$. Fresh auxiliary
labels are independent of a prescribed finite list. Reversal of
the column reverses the translation and gives the same wall.
The direct sums commute with permutations and external products.
Crucially, for a column linking two ends the translation is a sum
of the two separate translations, even after successive linear
choices. Translate the detecting table for the original divisor
on the two ends separately, using a coefficient $\pm1$ at each
end of the linking column. The sizes of the separate equations
in Proposition~\ref{gs:ordinary}(iii) are unchanged: their local
arrows are put on the corresponding local summands. This proves
the stated uniformity also for the reserved labels.

\subsection{Faces and free widths}\label{gs:faces}

For independent normal columns $V=(v_1,\ldots,v_h)$ let
$T=\ker V^t$, $\beta=\det(V^tV)$. A face of rectangular thicknesses
$a_{ij}>0$, $1\le j\le r$, is obtained by first increasing the
normal widths until the entire complex is in the positive cone
and then quotienting by the $r$ multipliers on each normal.
Use an additional label on each normal to identify high widths.
Indeed it is injective on the quotient, and the latter has length
\begin{equation}\label{gs:face}
 c_\lambda\beta^r\Delta(A|_T)^r
                       \prod_i\left(r!\prod_j a_{ij}\right).
\end{equation}
This follows by taking $r$ differences on each normal, leaving
only the top determinant coefficient. Restrictions to subspaces
are in orthonormal coordinates. If the tangent restriction is
nonpositive, increasing the normals never enters the positive
cone. Thus the extra multiplication is an isomorphism at high
width and gives evaluation from every width. All comparisons
can be made at one high width. The quotient by several sets of
normal equations is the quotient by the sum of their images, so
the order of stabilization is immaterial.

Here are the shape rules we use. On a normal with $r$ labels
$s_i$ let $R_B$ denote the stabilized box with sides $B_i$.
Multiplication by $s^\alpha$ embeds the box of sides $B-\alpha$
at the lower width into $R_B$, with image the corner $[\alpha,B)$.
For one coordinate this follows by factoring the power on the
quotient by the other $r-1$ equations, where it is injective.
Iterate the calculation. When adding cells in reverse order for
the coordinatewise partial order, the increase at a cell of
sides $\delta_i$ is bounded by the length of the corresponding
$\delta$ box: the adjacent higher corners have already been
removed. The sum of the bounds equals \eqref{gs:face}, hence
all are equalities for any order. Sums and intersections of
upper sets and the complementary lower quotients follow by
inclusion and lengths. The measure in these coordinates is
$r!\,\dd x$. Rational meshes give the same rules on bounded
polyhedral lower sets. They apply on several independent normals
by taking products of the meshes.

Write $\Sigma_b=\{x_i\ge0:\sum x_i<b\}$. If the remaining
length on a ray of span $t$ is $ct_+^r$, evaluation onto the
total order point $\Sigma_b$ has rank
\begin{equation}\label{gs:critical}
                         c\min(t_+,b)^r.
\end{equation}
For every cell $\alpha+[0,\delta)$ strictly inside
$\Sigma_{\min(t,b)}$ use $s^\alpha$ on the lower width and project
to the box $[0,\alpha+\delta)$. The diagonal block fills the
cell since $t-|\alpha|>|\delta|$, where $|\cdot|$ denotes the sum
of coordinates. In a linear extension of coordinate order each
later input dies under this projection. Sum and refine. The
two ambient lengths give the reverse bound. At $t=b$ this is
an isomorphism. Truncation and comparison with an extra label
give the same rules on a face already formed. Fresh walls on a
remaining tangent line have all the regular sublists there, by
forming the old quotient at a common high width and then using
the filtration by boxes. On that line $r+1$ walls with nonzero
tangent increments have zero last difference, even for different
columns. A fresh wall of zero tangent increment is an isomorphism.

\begin{lemma}\label{gs:schur}
A term inside one generator of length $ct_+^r$ occupies a
nondecreasing fraction as its free span $t>0$ increases.
For any fixed matrix of the indicated arrows, evaluations,
truncations and coefficient maps, write $\rho_F(A)$ for its rank.
On adjoining new variables, with common free tangent width $D$,
cross term $C$ and fixed face and parameter factor $b$, one has
\[
 \rho_{F,\mathrm{all}}(A,C,D)
       =b\det(D)^r\,\rho_F(A-CD^{-1}C^t),\qquad D\succ0.
\]
Conversely, on one old generator of tangent width $A_0\succ0$
and factor $b_0$, the rank of a new matrix $G$ is
$b_0\det(A_0)^r\,\rho_G(D-C^tA_0^{-1}C)$, with $C$ restricted
to the old tangent. The new matrix may have different offsets,
faces and coefficients on its different entries.
\end{lemma}

\begin{proof}
Take step $\delta$, generators $M_j$ at $j\delta$ and
$r+1$ fresh multipliers $s_0,\ldots,s_r$. Filter successively
by powers of $s_1,\ldots,s_r$. Retain the pieces indexed by
$\alpha\in\N^r$, $|\alpha|\le j-e$, $e=r+2$. The piece is
$M_{j-|\alpha|}/\sum_{i=1}^r s_i M_{j-|\alpha|-1}$, of length
$b'=cr!\delta^r$. The discarded mass is
$c(j\delta)^r-b'\binom{j-e+r}{r}=O_r(c\delta^r j^{r-1})$.
A term $U_j$ is preserved by every multiplier, using the same
multiplication on witnesses. On its induced pieces the maps to
$(j+1,\alpha+e_i)$ and $(j+1,\alpha)$ are injective. Indeed the
piece at exponent $a$ at a filtration step $s$ is obtained by
taking the inverse image under $s^a$ and then reducing modulo $s$.
Multiplication by $s$ shifts $a$ by one and acts by inclusion.
Earlier or later multipliers commute, and $s_0$ is injective on
the last quotient by regularity.

Complete $\alpha$ to a weak composition of $j-e$ by adding
$\alpha_0=j-e-|\alpha|$. From a uniform composition add one
to part $i$ with probability $(\alpha_i+1)/(j-e+r+1)$.
Summing over predecessors gives a uniform composition at the
next level. Thus the mean fraction on the retained pieces
is nondecreasing. It differs from the full fraction by $O_r(1/j)$.
Use this error only at the two endpoints and let $\delta$ decrease.
A fixed offset less than $\delta$ at the origin gives the same
estimate. This proves the first assertion.

If all nonzero vertices on a ray have lengths $c_jt^r$, apply
this argument to the kernel and image of the matrix in their
respective direct sums. Their lengths divided by $t^r$ sum to a
constant, so both are constant. Ranks and kernel lengths are
nondecreasing under any common positive addition by a fresh
injective multiplier. Their increments are bounded by the source
length increment and are locally Lipschitz. A common normal block
can be erased: compare to a common upper bound with arbitrarily
small tangent increase and arbitrarily large normal increase.
Set $A_*=A-CD^{-1}C^t$ and write the full matrix as
$(A_*\oplus0)+\sum t_i[v_i]$ where the projections of $v_i$ to
the new tangent are a basis. This is rational elimination with
denominators cleared. At each old vertex its offset changes only
the first summand. Each $t_i$ is therefore a common free span.
Replace all $t_i$ by $\tau t_i$. Ranks multiply by
$\tau^{r\dim D}$. For small $\tau$ the resulting center lies
between
\[
   (A_*\pm\epsilon I)\oplus \tau(1\pm\epsilon)D
\]
with corresponding signs, by the Schur complement of the second
block in each difference. At split widths tensor exactness gives
the rank. Divide by $\tau^{r\dim D}$ and let $\epsilon$ decrease.
Interchanging the old and new blocks proves the converse. Real
centers follow by continuity.
\end{proof}

For a fixed matrix with kernel $K$, the quotient of $K$ by one
fresh wall injects into the corresponding quotient of the source:
the multiplier is injective on the target. A second fresh wall is
injective on the latter quotient by the two image intersection
formula. Thus for positive additions $P,Q$,
\[
 |K(A+P+Q)|-|K(A+P)|-|K(A+Q)|+|K(A)|\ge0.
\]
For general positive additions sum over rational squares and pass
to limits. The argument of \cite[Lemma 7.43, \oasource{766}{766}{lines~41315--41324}]{OA}
now gives a linear first variation from below for each kernel
and hence for each term. This argument applies with arbitrary
fixed parameters and any prescribed finite number of further
stabilizations.
\section{Pairing an arbitrary exponent with an elliptic direction}
\label{gs:pairing}

We give the modifications to the separation argument of
\cite[Chapter 7]{OA}. In a tensor category of characteristic zero
with a faithful additive length, exact tensor product and the
separating permutations of \cite[Lemma 7.12]{OA}, the two blocks
will have exponents $r$ and $1$. Separating data are retained
under the exact length preserving functors in that lemma. We use
the two sorts of first block described above: actual sections with
complete generating sequences, or an ordinary diagram with the
regular wall sequences and separate tests just proved. For a
successive application it suffices to have those sequences and
tests on the new first block. The second block is the marked
elliptic system of \cite[Chapter 7]{OA}.

\subsection{Two layers of equal length}

A high normal quotient admits the ordinary homogeneous symbol
calculation. We give the details because the first layer of the
separating flag must already be testable at the two ends.
Let $C(t)$ denote a generator of length $ct_+^r$ on one ray,
possibly on an earlier face. Take $r+1$ labels $s_0,\ldots,s_r$ of
step $\delta$. Write $R=\Q[T_1,\ldots,T_r]$, $\mathfrak m=(T_i)$,
with $T_i$ acting by $s_i$. When $I\supset\mathfrak m^D$ is
homogeneous, the stable quotient by $I$ has successive pieces
\begin{equation}\label{gs:symbol}
          (R/I)_a\otimes Q_{\mathfrak m}(t-a\delta),
       \qquad 0\le a<D,\qquad |Q_{\mathfrak m}|=cr!\delta^r .
\end{equation}
Indeed at $t>(D+r)\delta$ the degree filtration for
$\mathfrak m^D$ has natural surjections from these terms, and
the cells $|\alpha|<D$ in the rectangular calculation of
\S\ref{gs:faces} give equality in the sum of their lengths.
To compute a further homogeneous ideal, split the projection onto
$Q_{\mathfrak m}$ at $t-D\delta$ for this length calculation in
the exact extension of \cite[\oasource{722}{723}{lines~40035--40043}]{OA}. Transport
the splitting by $s_0$ and multiply by the monomials. This is a
splitting of the truncated polynomial filtration, simultaneously
for the sources at $t-j\delta$ truncated at $D-j$. Multiplication
by a degree $j$ polynomial acts on these coordinates by ordinary
truncated multiplication. This proves \eqref{gs:symbol} by lengths.
The extra label is an isomorphism at high width on all these
quotients. Further independent faces, regular lists and comparisons
are allowed by applying the same construction on the finitely many
pieces in \eqref{gs:symbol}.

Take now $\delta=1/m$, $k=2^{r-1}$ and
$I_m=(\ell_\alpha^m:\alpha\in\{0,1\}^{r-1})$, where
$\ell_\alpha=T_1+\sum_{j=2}^r\alpha_{j-1}T_j$. In the divisible
limit the row of the $k$ multipliers and the stable quotient give
\[
 C(t-1)^{\oplus k}\xrightarrow{p} C(t)\xrightarrow{q} L_+(t),
 \quad |L_+|=kc,\quad \ker q=\im p,\qquad
 \frac{\rank q}{c}=
 \begin{cases}
 t_+^r-k(t-1)_+^r&t\le2,\\ k&t\ge2 .
 \end{cases}
\]
To check this, dualize the map
$\bigoplus_\alpha R_{a-m}\to R_a$ by polarization. It evaluates
jets of order through $a-m$ at the binary grid. If
$a\ge 2(a-m)+r-1$, these can be specified independently by
monomials in $u_i(u_i-1)$ times multiaffine interpolants, in order
of increasing degree. If $a\ge2m-1$ their common kernel is zero:
a nonzero polynomial of degree $a$ on a grid with $Q$ entries
in each of $d$ variables has sum of multiplicities at most
$aQ^{d-1}$. Indeed take the leading coefficient of degree $j$
in the last variable. At a prefix take a lowest nonzero Taylor
term of that coefficient of order $b$. The multiplicity sum
above this prefix is at most $Qb+j$. Induct on $d$.
For $r=1$ the multiplier is a single power. Thus the normalized
partial sums $r!m^{-r}\sum_{a\le mt}\dim(R/I_m)_a$ have exactly
the displayed limit, with at most $O_r(1)$ intervening degrees
of dimension $O_r(m^{r-1})$.

At the actual lower width first project to a much larger truncated
quotient at high width using $s_0$. For each $a<mt-r$, all the
degree $a$ symbols are filled from the lower width, by
\eqref{gs:symbol} at $t-a/m$. The symbols in $(I_m)_a$ come from
the row and the complementary dimensions are filled in the stable
quotient. The sum of the two lower bounds tends to $ct_+^r$ and
the composite vanishes. This proves the formulas. At $t=2$ both
layers have half the length, and near $2$ the kernel of $p$ and
cokernel of $q$ have total length $O_r(c|t-2|^2)$. The latter
estimate follows from $k=2^{r-1}$ and is zero nearby for $r=1$.
The inverse image of the row image after any increase by $s_0$
is the old row image, by the isomorphism on $L_+$.

\begin{lemma}\label{gs:initial}
There are bordered data and a flag of terms as in
\cite[Lemma 7.50]{OA}, with equal first variations per unit mass
in the two blocks,
\[
             c_\pi(u,u')=R^{-1/2}\sum_i u_i u'_{\pi(i)} .
\]
For genuine section diagrams one may delete a set of matched pairs
recorded in the flag, of expected proportion tending to zero.
The trace derivative against the two identities is at least
$-o(\sqrt n)$, where $n$ here is the separation parameter.
\end{lemma}

\begin{proof}
Use $R$ positions and the filtration $U_t$ of
\cite[Lemma 7.12]{OA}, of normalized length $r(t)$ and displacement
$L$ for the events $E_{ij}=\{\pi(i)=j\}$, so $L\sqrt R=O(\sqrt n)$.
Choose a small fixed rational $0<\eta<1/(20r)$. At one pair take
left coordinates $x,v$, right coordinate $y$ and put
\[
 A=\diag(4,\eta,4-\eta),\quad w=v-y,\quad z=x+v,\quad
 b=\eta(4-\eta)/4 .
\]
Here a linear form also denotes its coefficient column.
Evaluate on the total order face for $w$ of effective thickness
$b$. At this center evaluation $e$ is an isomorphism by
\eqref{gs:critical}. On $v=y$ the remaining width in $(x,y)$
is $4I$, the span of $z$ is $2$, and the length factor from the
normal is $b^r$. The negative layer is $e^{-1}\im p$ for the
binary row on $z$. To test it, put $A'=A+[z]$. The test on $a$
is
\begin{equation}\label{gs:separate}
 \exists(a_\alpha)_\alpha:\quad
   s_0(1)a-\sum_\alpha \ell_\alpha(s)^m a_\alpha\in\ker e_{A'},
\end{equation}
where the row means its rank limit and $s_0(1)$ has thickness one.
This follows from the inverse image assertion and surjectivity at
$A$. The row acts on the left alone, with bounded source and target
length ratios for fixed $\eta$. At $A'$ the span of $w$ exceeds
$1/2$, so $A'-rb[w]\succ0$. Approximate $\ker e_{A'}$ by the sum
of images of monomials of degree $J$ in $r$ normal labels of step
$b/J$. The error tends to zero by the cells along the boundary
of $\Sigma_b$. Each monomial image is the intersection of its
individual power images by the two wall formula and induction.
Proposition~\ref{gs:ordinary}(iii) applies to these powers using
a sufficiently large fixed bottom multiple $m_0\Theta$ and order
at most $b/m_0$. The same test suffices whenever those separate
approximations are supplied on a later diagram. Inverse image
and projection are contractions for rank distance. Thus at given
accuracy the test in \eqref{gs:separate} has bounded size before
the separation parameter is chosen.

We describe the first variation of this test. Put
$a(s)=4/(1+s/(r\sqrt R))$ and vary the diagonal to
$(a(s),\eta,a(s)-\eta)$. The image of evaluation on a pair now
has relative size $p(s)=(1-\eta s/((4-\eta)r\sqrt R))^r$ in the
stable face for $s\ge0$ small. On the sum of the sector faces
take the image of $U_t$ tensored with the whole diagram. Add for
each $i,j$ the image of $U_t\cap E_{ij}$ tensored with the full
face on this pair, evaluating the remaining pairs. These are
nested terms at all centers and give the original cut at zero.
Filter each pair by the image of evaluation. The piece with no
missing pair and those with precisely one missing pair give the
lower bound
\[
 p(s)^Rr(t)+R(1-p(s))p(s)^{R-1}r(t+L).
\]
Indeed $\sum_j|U_t\cap E_{ij}|\ge r(t+L)$, and the single missing
pair pieces split by $(i,j)$. There is equality at zero. The
integrated derivative loss is at most $\eta L\sqrt R/(4-\eta)$.

For a genuine section diagram at smaller exponent the auxiliary
face can instead be taken at a fixed division level as follows.
Set $\delta=b/(J+2r)$, fix $J$ large and use the quotient by
$\mathfrak m^J$ in $r$ genuine sections on $w$ of step $\delta$.
Evaluation is onto in a neighborhood of $A$ by \eqref{gs:symbol}.
Write $K$ for the kernel and $p$ for the successful proportion.
The two fractions under the same scalar variation are
\[
 p(s)=\frac{\prod_{i=0}^{r-1}(J+i)}{(J+2r)^r}
       \left(1-\frac{\eta s}{(4-\eta)r\sqrt R}\right)^{-r},
 \qquad k(s)=1-p(s).
\]
Use first $K$, then the two binary layers on this quotient.
The two prefixes are tested at $A'$ by \eqref{gs:separate},
omitting the sum there for $K$. Put $h=J\delta$, $w'=v+y$.
Then $A'-h[w]-h[w']\succ0$, by its left block
$\left(\begin{smallmatrix}5&1\\1&1+\eta-2h\end{smallmatrix}\right)$.
Cover up to $A'-h[w]$ by small steps along $w'$ using a
base point free list at a fixed level, with the steps fine enough
to leave positive room for the full complex. Thus $K(A')$ is
the sum of the images of the products of the degree $J$ monomials
on $w$ with these covering products on $w'$. They have split grade
$2h([v]+[y])$. At the common fixed level the K\"unneth formula
expresses them as bounded sums of separate products, also if the
sections vary in that fixed finite dimensional space.

Record the failed positions on both ends first and freeze those
variables, including the corresponding elliptic variables, at
the initial width. More explicitly, on the coarse record $\rho$
take the image of $(U_t\otimes Y_{\rm all}+P_{<\rho})\cap D_\rho$
in the product of the $K$ on the failed pairs and of the stable
quotients on the other pairs. Here $P_{<\rho}$ is the sum of
earlier prefixes and $D_\rho$ is the sum over compatible sectors
of the products of the current prefixes. In earlier prefixes
use the separate equations just proved. This makes the frozen
arrows coefficient maps even when an earlier permutation paired
a frozen variable with an active variable. Terms extend to mixed
centers by the same equations and remain nested.

To bound the price of freezing, vary just right position $j$.
The cuts
$\bigoplus_i(U_t\cap E_{ij})\subset U_t\subset
 \bigoplus_i(U_{t-L}\cap E_{ij})$
have outer lengths $r^-,r^+$ between $r(t+L)$ and $r(t-L)$.
For either outer cut the chosen pair factors completely on
each event, hence its failed records have relative mass
$k(s)r^\pm$. For the middle cut the failed records have relative
mass $k(s)r^-+b_t(s)$, with $0\le b_t\le k(s)(r^+-r^-)$.
Before normalization this excess is nondecreasing in the width
of $y_j$: a fresh wall is injective on $K$ and on the successful
quotient, and modulo the lower outer cut it remains injective
since on each fixed event that cut takes the entire pair factor.
The logarithmic derivative of the whole mass is
$-\gamma=-4/((4-\eta)\sqrt R)$. Thus $b_t'(0+)\le
\gamma k(0)(r^+-r^-)$. After normalizing on the successful
records the loss is bounded by
$(p'(0)+\gamma k(0))(r^+-r^-)$. The $x$ factor is separate,
and $v$ is fixed. Sum over $j$ and integrate in $t$ to obtain
$O_r((\eta+J^{-1})L\sqrt R)$. Linearity of the first variation
justifies summing the separate directions.

Apply \cite[Proposition 7.17]{OA} to the two signs, recorded on both
ends, with the elliptic sign as in \cite[Lemma 7.50]{OA}.
For each record the graded term is
$q(p^{-1}(\mathcal U_t+P_-))$ with the maps on the indicated
positive and negative positions, $\mathcal U_t$ the cut just
constructed and $P_-$ the earlier prefix. Use the literal first and
last endpoints. The error compared with the actual graded mass
is $O_{n,\eta,J}(s^2)$ by the row calculation on each pair.
Take the derivative before increasing $n$. On active positions use
\[
 C(u,u')=\frac{2}{\sqrt r\,R^{1/4}}((\epsilon_i u_i)_i,0_v,
                                   (u'_j)_j),\qquad
 D=\frac{I}{r\sqrt R},
\]
zero on frozen positions, with $\epsilon_i$ the recorded sign.
The scalar shift gives the variation above. The determinant
multiplier cancels the varying mass of the faces. Restrict first
to $v=y$, then subtract $[x+y]$ for a negative sign or restrict
to $x+y=0$ for a positive sign. The Schur complement is
$(c_\pi+\delta_\epsilon)/r$ on the active pairs, where
$\delta_\epsilon=(2\sqrt R)^{-1}\sum_i\epsilon_i(u_i^2+
(u'_{\pi(i)})^2)$. Subtract $\delta_\epsilon/r$ from $D$.
The resulting trace correction is the expectation of the record
mean score times $R^{-1/2}\sum_i\epsilon_i$. Conditional on the
sector and failures the latter is centered with variance at most
one, so the conditional mean estimate of Proposition 7.17 there
bounds this by $o_{\eta,J}(\sqrt n)$. The other block uses $r=1$
without the extra coordinate.

In the version with failures, deleting the recorded pairs changes
the average of $n$ independent Gaussian charges in mean square by
$k(0)/n$, by conditioning on the failed set in each sector.
The same holds for signs. Since the score norm is $O(\sqrt n)$,
the width changes by $O(\sqrt{k(0)})$. In
\cite[Lemma 7.38]{OA} one can use zero coefficients on the
recorded set: after the bit string grading the charge has zero
width there too, and the required upper bound for its second
moment can only decrease. Thus the positive gap persists. Let
$\eta$ tend to zero and $J$ tend to infinity sufficiently slowly
after the estimates for each fixed pair of parameters. This
proves the lemma.
\end{proof}

\subsection{A fixed comparison for the two endpoint argument}

Before choosing a flag include on every free ray the following
rows, for each integer $N\ge2$:
\begin{equation}\label{gs:grid}
 J_N:C(u)^{\oplus N^r}\longrightarrow C(u+1),\qquad
 \rank J_N=c\min\{N^r u_+^r,(u+1)_+^r\}.
\end{equation}
Use the components $(s_0+\sum\alpha_i s_i)^m$ with step $1/m$,
$\alpha_i\in\{0,\ldots,N-1\}$, in a single divisible rank limit.
For rational $u>1/(N-1)$ put $k=mu$, $d=k+m$, $e=r+1$.
The inequality $N(k-e+1)>d-e$ and the grid multiplicity bound
above imply by polarization that the displayed powers times all
forms of degree $k-e$ span degree $d-e$. The last arrows of
the complete complexes give generation from width $e/m$ by all
monomials of degree $d-e$. Thus the row is onto. By comparison
with a fresh wall, both kernel and image lengths are nondecreasing
and locally Lipschitz with bound given by the source increment.
At equality of the lengths the row is an isomorphism, hence it is
injective for smaller $u$. This proves \eqref{gs:grid} also for
real centers. All row components commute with the old arrows and
act only on the added factor at a split width. Their number for
fixed $N$ is fixed. The proof of Lemma~\ref{gs:schur} and the
kernel difference inequality apply to the enlarged class of
terms since the fresh labels can be chosen before the polynomial
operations on each finite representative.

\begin{lemma}\label{gs:energy}
For exponents $r_i$ the conclusions of
\cite[Proposition 7.53]{OA} hold with parameter $1/r_i$ in
block $i$ and with first variation per unit mass
$c_{ai}=r_i\lambda_{ai}$, where $\lambda_{ai}$ is the Schur
complement of the border on the tangent of summand $a$.
\end{lemma}

\begin{proof}
We specify the changes to that proof. With mass $p_a$ the
multiplier under shift $X$ is $\prod_i\det(I+\lambda_{ai}X_i)^{r_i}$.
The Hessian of total mass is therefore
\[
 e(X,Y)=\sum_a p_a\left(\langle c_a,X\rangle\langle c_a,Y\rangle
       -\sum_i r_i^{-1}\Tr(X_i c_{ai}Y_i c_{ai})\right).
\]
On any summand the fraction of a term can only decrease under
the induced decrease of center, by Lemma~\ref{gs:schur}. Filtering
by summands in decreasing score order gives the upper bound for
the first variation by the slope pairing, with equality for sums
of summands. This gives the three uniform bounds in
\cite[\oasource{773}{773}{lines~41547--41565}]{OA}. In the directed system of
\cite[\oasource{768}{770}{lines~41383--41445}]{OA} include in advance all parameter
groups of additional variables used in subsequent tests. On a
group stabilized to a point divide by its entire fixed factor,
and on a free group by its parameter factor and determinant
power. Erasure of normals and Schur elimination commute with
further additions by Lemma~\ref{gs:schur}. Keep the prescribed
entries inside a group, complete free axes by the inverse Gram
construction there, and allow arbitrary cross entries between
distinct added point groups. This gives a common extension of
any two finite requests. Neither parameters nor the number of
witnesses enter the slope bound.

In the comparison from $Y=X+[v]/L$ to $X$ of
\cite[(7.47)--(7.49)]{OA}, require
$L^r p_a(Y)\le p_a(X)$ on every summand, $r=r_i$ in the chosen
block. For the same two inverse matrices in (7.48) the multiplier
ratio is $(L/N)^r$ and the new spans are $u,u+1$. Thus
$u/(u+1)\le1/N$. Replace the pencil by $J_N$ and divide the
source multiplier by $N^r$. This gives an injection scaling
masses by $L^r$, preserving intersections and sending every old
term into the corresponding target term. At $v=0$ the exact
inverse image is the old term, by the split tensor formula.
The row is fixed as the parameters vary. The shear (7.49)
acts only on centers. In transport to zero the product of the
mass factors is still $1+O(\|X\|)$, by using
$L=1-C\|Y-X\|$ on each of the finitely many spectral steps.

For clarity, in (7.50)--(7.54) keep the geometric shift $[y]/L$.
For the image $P$, write $m_0,m_1$ for its score integrals at the
two endpoints and $r_0,r_1$ for those on the whole object. In
(7.51) subtract $L^r$ times the whole comparison. The mixed
mass difference is now $sL^{r-1}e(D,[y])+o(s)$ and the term for
the fixed flag $G$ contributes at least $sL^{r-1}d_y(G)+o(s)$.
Consequently
\[
 \frac{m_1(f)-L^r r_1(f)}{s L^r}
       \ge \frac{e(D,[y])+d_y(G)}{L}+o(1).
\]
At the source use the same shear with $D_+=D+[y]/L$,
$z=D_+^{-1}y/L$, $L_*=L+y^tD^{-1}y$. The left side equals the
difference quotient of the preimage flag along $D_+$ minus
that of the original flag along $D$, since at the start the
preimage recovers that flag and at the end its joint law scales
by $L^r$. This gives (7.54) unchanged. The variational proof from
(7.54) through line 41770 there uses only the uniform bounds,
the lattice operations and (7.54). It therefore gives the
greatest limiting degree $h$, simultaneous recovery of chains
and the upper bound on every intermediate term after any further
finite stabilization, with the same quantifiers.

The two bounds in the proof of (7.56), obtained by the source
comparison and by splitting the step at $s[y]/L$, now give
\[
              m_j(\psi(f))=L^r r_j(\psi(f))
                        +sL^{r-1}h_y[\psi]+o(s),\qquad j=0,1.
\]
Indeed, subtract $L^r$ times the whole variation in (7.51);
the differences at the endpoints agree to $o(s)$, and the
difference of the two quotient bounds is still $h_y[\psi]/L$.
The change $y'=y-sDb$, $L'=L+s^2 b^tDb$ in (7.57) is unchanged.
Divide the tilted inequality by $s^2 L^{r-1}$ in the moment
difference and integrate against a smooth density in $(y,L)$.
Moving the translation to the density times $L^{1-r}$ costs
$O(s)$ in $L^1$, so the integrated remainder is $o(s^2)$ before
division by $s^2$. The two terms from the expansion are
$2h_{Db,y}[\psi]-r b^tDb\,r[\psi]$, where $r[\psi]$ denotes
score mass. With $D=[x]+\epsilon I$, take $b=tD^{-1}x$.
For each step the lower bound is $2t\Delta h_{xy}-rt^2\Delta r$.
Maximization gives $(\Delta h_{xy})^2/(r\Delta r)$ on positive
steps. The ramp approximation of \cite[\oasource{782}{783}{lines~41830--41849}]{OA}
and its Lemma 7.33 give the energy inequality with parameter $1/r$.
\end{proof}

\subsection{A common filtration on point and curve diagrams}
\label{gs:sphere}

We call a face with zero dimensional tangent a point, and one with
a single free tangent line a curve. These names refer to the diagram
of widths. A point here can be a whole stable quotient on several
columns. Its length factor includes the Gram determinant in
\eqref{gs:face}. We prove the following extension of
\cite[Propositions 7.57 and 7.60]{OA}.

\begin{proposition}\label{gs:distribution}
For every fixed number $d\ge2$ of paired positions there are two
laws of diagrams, with symmetric labels $C^1,C^2$ and $H^1,H^2$,
respectively. Effective widths in each diagram are obtained by
adding its label in the paired coordinates, zero on unpaired
coordinates. In the first law the diagrams are the original
ones on the summands. In the second they are obtained by grading
on one chain. The following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item On orthogonal subspaces the restrictions of the two labels
have the same joint law in both diagrams. The $L^j$ norms of the
entries are at most $5j$ for integers $j\ge2$. For real symmetric
$P,Q$ one has, with $\beta>0$ independent of $d$,
\begin{equation}\label{gs:moment}
 \E\{\Tr(PH^1)\Tr(QH^2)\}-\E\{\Tr(PC^1)\Tr(QC^2)\}
                      =\beta\Tr(PQ).
\end{equation}
\item Every finite matrix on points and curves with the same tangent
has its original rank at the effective width. For a finite system
$D$ involving several tangents, with comparisons between tangents
made on points, the mean kernel length satisfies
\begin{equation}\label{gs:kernel}
                \int|\ker D|\,\dd\mu_1
                        \ge\int|\ker D|\,\dd\mu_0 .
\end{equation}
Here $\mu_0,\mu_1$ denote the first and second laws. The second
diagram retains the tensor identifications at a split unpaired
block and the actions there of any given compatible families
of arrows on the extra parameters.
\end{enumerate}
\end{proposition}

\begin{proof}
We give first the estimate on a single graded step. Write $p_a$
for the masses of the original summands and $s_i$ for those of the
steps. Use the Gaussian frame theorem \cite[Theorem 7.37]{OA}.
Its (7.26)--(7.27) follow from Lemma~\ref{gs:energy}: for the
isometric flag of summand scores the degree is pairing with the
first variation per unit mass, and the coefficient of the square
in the Hessian is $1/r_j$. The two identity tests have sum zero
on the summands. Lemma~\ref{gs:initial}, the upper bound by this
pairing and \cite[Lemma 7.38 and \oasource{784}{784}{lines~41891--41899}]{OA} give the
trace condition and (7.28).

We need a choice in the proof of that theorem which controls the
fourth moment after the linear changes of Gaussian inputs.
Write $\E_{\rm G}$ for expectation in the independent standard
Gaussian vectors $x,y$ and $\|c\|_j^j=\sum_a p_a|c_a|^j$ for the
moment on the original summands. In the minimization of $D_0$ in
\cite[\oasource{749}{750}{lines~40855--40868}]{OA} retain (7.32) there and require also
\begin{equation}\label{gs:fourth}
   S=\E_{\rm G}\|c(x,y)\|_2^2\longrightarrow1,\qquad
     \E_{\rm G}\|c(x,y)\|_4^4\longrightarrow3 .
\end{equation}
Indeed, at any stage write $c_a(x,y)=x^t A_a y$ and put
\[
 \sigma_a=\Tr(A_a A_a^t),\qquad
 \tau_a=\Tr((A_a A_a^t)^2).
\]
Conditioning on $x$ and diagonalizing $A_a A_a^t$ gives
$\E_{\rm G}c_a^2=\sigma_a$ and
$\E_{\rm G}c_a^4=3\sigma_a^2+6\tau_a$. Initially
$A_a=\Pi_a/\sqrt R$, where $\Pi_a$ is a permutation matrix
with $d_a$ recorded deletions. Thus $\sigma_a=1-d_a/R$,
$\tau_a=\sigma_a/R$ and $\sum_a p_a d_a/R=o(1)$ by
Lemma~\ref{gs:initial}. Take $R\to\infty$ as allowed in
\cite[\oasource{718}{719}{lines~39924--39933}]{OA}. The initial refinements leave
the Euclidean comparison space and its bilinear map fixed.
This proves \eqref{gs:fourth} on the sequence giving (7.30) there.

Here is why the extra requirement gives the same minimum zero.
The class is nonempty by the preceding calculation, and the two
additional scalar limits pass through the diagonal selection of
\cite[\oasource{750}{750}{line~40868}]{OA}. On a minimizing sequence the change to
$(Xu,Yv)$ in \cite[\oasource{750}{751}{lines~40880--40907}]{OA} preserves each fixed
even moment in (7.32) up to $o(1)$ in probability over the
sampled columns. To compare the second moments of the averages,
use two independent argument lists with the same columns and
replace the square root of their Gram matrix by the identity. The error
tends to zero by the higher even bounds in (7.32), and the two
resulting lists have independent copies of the old law.
Consequently the second and fourth averages can be retained in
the simultaneous choice at \cite[\oasource{753}{753}{line~40941}]{OA}. The ensuing
refinement changes neither average. Thus the refined sequence
still belongs to the minimizing class after the subsequence
for $B$ there. Minimality bounds the decrease of $D_0$ by $o(1)$,
so the change of the central projection in mean square is $o(1)$.
The comparison with the sample having equal coefficients in
the two halves in \cite[\oasource{755}{756}{lines~41036--41043}]{OA} now gives
$D_0/2\le o(1)$ by (7.33). The covariance and positivity
argument therefore applies on this sequence, with its $\alpha>0$
fixed before choosing the number of columns. In particular the
matrices \emph{after} the changes of inputs satisfy
\begin{equation}\label{gs:contraction}
 \sum_a p_a\big\{(\sigma_a-1)^2+2\tau_a\big\}
 =\tfrac13\E_{\rm G}\|c(x,y)\|_4^4-2S+1=o(1).
\end{equation}

For $B_1 v=z(v,v)$ and
$B_2 v=z(v,-v)$ in the notation of that theorem use actual probes
$Z_j=\sqrt{r_j}B_j$. The geometric Schur complements on them are
the first variations on $B_j$. Both choices of coefficient vector
are isotropic for the form $J$ in (7.29) there and their mutual
pairing is $2v^tw$. Thus the equal block correction vanishes
and the other correction is $4\alpha(v^tw)^2$, giving
$\beta=4\alpha$. The coupling by nonnegative combinations on
orthogonal subspaces and conditional means on the basis vectors
and their pairwise sums in \cite[\oasource{784}{785}{lines~41906--41932}]{OA} now apply
verbatim. Explicitly the squared norms of the old scores and
the graded means agree up to $o(1)$ for such a combination, while
their pairing dominates the old squared norm up to $o(1)$ by
the support inequality. Conditional expectations change each
mean by $o(1)$ in $L^2$. With an entry bound $Cj$ in $L^j$ for
the original forms, Jensen and polarization give $3Cj$ for
the resulting step entries, eventually for each fixed $j$.
Thus each fixed moment is uniformly integrable along the chosen
sequence. Expanding powers in the positive coefficients gives
equality of all joint moments in the limit on orthogonal
subspaces. The resulting exponential moment in fixed dimension
determines the joint laws.

For the rest of the proof fix one block of exponent $r$ and
write $C_a,H_i$ for the actual Schur forms. Recover the chain
by terms $P_i$. For any term $P_{i-1}\le U\le P_i$, even after
further permitted stabilization,
\begin{equation}\label{gs:step}
 d_{Z v}(U)-d_{Z v}(P_{i-1})
       \le r H_i(v)(|U|-|P_{i-1}|)+\epsilon_i(v),
 \qquad \sup_{v\in K}\sum_i\epsilon_i(v)=o(1)
\end{equation}
on each compact set $K$. Indeed on the completed interval
apply the support inequality to its indicator extended by zero.
Replacing the optimizing flag by its mean costs at most
$\sqrt{s_i}$ times its distance from the mean on that interval.
These errors sum to $o(1)$ by Cauchy--Schwarz and (7.29) there.
Replacing the mean by $H_i(v)$ costs its absolute error times
$s_i$. Recovery in Lemma~\ref{gs:energy} has error uniform over
all intermediate terms, so at each finite stage take that error
small enough for the whole chain and for the relative errors of
all its nonzero steps. Passing from $B$ to $Z$ multiplies the
estimate by $r$. On the recovered chain the flag of original
scores $C_a(v)$ still has squared distance $o(1)$ from the step
scores $H_i(v)$. In fact on a sum $V$ of old summands the step
mass is $|V\cap P_i|-|V\cap P_{i-1}|$ and its change is bounded
by the two endpoint errors. There are only finitely many such sums
at a fixed stage. This also proves the assertion after any point
stabilization, dividing by the added factor.

We next show how \eqref{gs:step} determines every evaluation
matrix with one free tangent. Start with $L$ Gaussian columns,
$L\ge d$, to be increased later. For the moment work on a
finite diagram. Let the outputs be points $B_j$ and let $f_j(t)$
be the successive lengths of the image on the coordinate flag
of these outputs in the original diagram. Put $f=\sum f_j$,
$W=\sum|B_j|$. The functions are nonnegative and nondecreasing:
common increases act injectively on each coordinate quotient
by a fresh label, and carry the induced image into the next one.
Also $f\le W$, $f'(t)\ll1+|t|^{r-1}$ by the source lengths.
All tangent offsets are included in $f$. Put the probe column
$Zz$ on this tangent and order the target first by the recovered
chain, then by the outputs. Let $m_{ij}(t,z)$ be the induced
image lengths on that flag. Lemma~\ref{gs:schur} in its two
directions gives
\[
 \sum_jm_{ij}\le Ws_i,\quad m_{ij}(t,0)=s_i f_j(t),\qquad
 \sum_{i,j}m_{ij}(t,z)=\sum_a p_a f(t+C_a(z)).
\]
The lengths are locally Lipschitz by the matrix bounds.
Use $k=(i,j)$ and $\Lambda_k=H_i$. For any bounded increasing
Lipschitz $\psi$, $z=uv$ with $v$ a unit vector, one has
\begin{equation}\label{gs:stochastic}
 \sum_k\psi(\Lambda_k(v))m_k
    \ge\sum_a p_a\psi(C_a(v))f(t+C_a(z))-o(1).
\end{equation}
Indeed the image from a sum of high scoring summands lies in the
intersection with that sum on the target. Its grading is contained
in the intersection of the two gradings. Integrate the thresholds
and use the preceding $L^2$ estimate on this target of length $W$.

We derive the differential inequality used below. Write the old
border as $(A,C;C^t,D)$, absorbing the probes. The extra column
is $Cz$ and its diagonal entry is $t+D(z)$. At the point in output
$j$ the cross entry with a unit probe $w$ can be specified as
$D(z,w)+b$. A shift by $\delta[w]$ gives exactly the old shifted
border with
\[
                       z'=z-\delta bw,\qquad t'=t-\delta b^2 .
\]
Indeed $C'=C-\delta Cw\,w^tD/(1+\delta D(w))$ and
$D'=D-\delta[Dw]/(1+\delta D(w))$. Substitution gives both
new entries. The image in this one coordinate step is a term
between the two recovered endpoints: intersect with the current
target prefix, project to $B_j$ and add the lower endpoint.
All other point coordinates and curve sources are witnesses.
Thus \eqref{gs:step} applies separately with arbitrary $b_k$,
with error at most $|B_j|\epsilon_i(w)$. Move the translation
onto a smooth test function of $(t,z)$ before summing, so the
untranslated derivative is common to all positions. Differentiating
the total rank gives, almost everywhere,
\begin{align}
 &\sum_a p_a\{r C_a(w)f(t+C_a(z))
       - C_a(w,z)^2 f'(t+C_a(z))\}\nonumber\\
 &\hspace{12mm}-\sum_k(b_k\partial_w m_k+b_k^2\partial_t m_k)
              \le r\sum_k\Lambda_k(w)m_k+\epsilon_L .
 \label{gs:variation}
\end{align}
Here $\partial_w$ acts on $z$ and $\epsilon_L=o(1)$ by taking a
sufficiently late stage at fixed $L$. Lipschitz bounds justify
the integrated derivatives at each fixed stage. In prescribing the
cross entry it suffices to use $w$ with $Zw\ne0$, since then a
linear functional on the probe space can take any value there.
The probes in each block are nonzero for the chosen frames by
\eqref{gs:trace} below and the formula for their old Schur forms.
Take a countable dense set of such directions and scalar choices
first, then all $w,b_k$ on one set of full measure by continuity.
In particular $\partial_t m_k\ge0$ and if it vanishes then
$\partial_w m_k=0$.

We describe the choice of Gaussian matrices before using
\eqref{gs:variation}. Take $L$ independent standard Gaussian
columns in each of the two new input spaces, independently
between the spaces, and denote their matrices by $X,Y$.
The original forms are $T_a,-T_a$, where
\[
  T_a=(X^t A_aY+Y^t A_a^t X)/2 .
\]
Independence across columns gives
$\E_{\rm G}(\Tr T_a/L)^2=\sigma_a/L$. By rotation let $v=e_1$.
Conditional on the first columns the transverse components of
$T_a v$ are independent centered Gaussians of variance
\[
 V_a=\tfrac14(\|A_a^t X_1\|^2+\|A_aY_1\|^2),\qquad
 \E_{\rm G} V_a=\sigma_a/2,\qquad
 \operatorname{Var}_{\rm G} V_a=\tau_a/4 .
\]
Thus $\|(1-[v])T_a v\|^2$ has conditional law $V_a\chi^2_{L-1}$.
The mean square error of its quotient by $L$ from $1/2$ is
\[
 \frac{2(L-1)}{L^2}\E_{\rm G}V_a^2+
 \E_{\rm G}\left(\frac{L-1}{L}V_a-\frac12\right)^2 .
\]
By \eqref{gs:contraction}, averaging over summands and the unit
sphere gives $O(1/L)+o(1)$, where the last error tends to zero
at fixed $L$. The corresponding average trace square after
division by $L^2$ is $S/L$.

For a Haar isometry $O:\R^d\to\R^L$ the projected columns have
again the standard Gaussian law in the new spaces. Fix an even
cutoff $J$. For any one projected pair $x,y$ the event
$\|c(x,y)\|_j\le3j$ for all even $2\le j\le J$ has probability
at least $1-\sum_{2\le j\le J,\,2\mid j}3^{-j}-o_J(1)>1/2$
at sufficiently late stages, by (7.32) of \cite{OA}.
For all $d^2$ pairs together the probability is at least
$p_d=2^{-d^2}$: for the indicator $a(x,y)$ of one good pair,
\[
 \E_{x_1,\ldots,x_d}(\E_y\textstyle\prod_i a(x_i,y))^d
       \ge(\E_y(\E_x a(x,y))^d)^d\ge(\E a)^{d^2}.
\]
Consequently with probability at least $p_d/2$ over $X,Y$ the
good isometries have measure at least $p_d/2$. In the choice of
frame in \cite[\oasource{757}{759}{lines~41090--41124}]{OA} retain this event. For
all sufficiently large $L$ and then sufficiently late stages
the failure probability of the two averaged square bounds with
tolerance $L^{-1/2}$ is below $p_d/8$ by Markov's inequality.
Fix an even $p\ge\max(4,r)$ and take $J\ge p$. For each unit
$v$ the pair $Xv,Yv$ has the same law as one column pair, so
the expected weighted spherical $p$th moment is at most
$p^p+o(1)$ by (7.32). Bound this moment by a constant depending
only on $d,p$ with failure probability below $p_d/16$.
For the full $L^2$ column pairs impose $C_{L,d}j$ in place
of $3j$ through the same cutoff. The union bound costs less
than $p_d/16$ for large enough $C_{L,d}$ independent of $J$.
At fixed $L$ the coefficient tightness bounds and the errors
tending to zero in probability in the cited proof can now be
imposed at a further cost below $p_d/8$.

Thus for each fixed sufficiently large $L$ we may send $J$ to
infinity and the frame errors to zero along one sequence. The
identical limiting marginal laws at this $L$ transfer the
trace, transverse and spherical moment estimates to the graded
forms as well. The quantities averaged are polynomials in the
entries after sphere integration, with uniformly integrable
moments by the conditional means above. Choose a stage with
$J\ge L$ so late that the two square bounds hold with tolerance
$2L^{-1/2}$ on both tables. As $L$ grows this gives, on both tables
of matrices $M$ with their respective weights,
\begin{equation}\label{gs:trace}
\begin{gathered}
 \E|\Tr M|=o(L),\qquad
 \int\E\,\big|\|(1-[v])Mv\|^2-L/2\big|\,\dd v=o(L),\\
 \int\E|M(v)|^{p}\,\dd v=O(1),\qquad p\ge\max(4,r).
\end{gathered}
\end{equation}
Here $\dd v$ is normalized sphere measure. At fixed $L$ impose
also the marginal and orthogonal joint moment comparisons through
order $L$, and the mixed second moment identity, to accuracy
$1/L$ uniformly under isometries into $\R^L$. For fixed $L$
these are finitely many polynomial tests in the entries of the
forms with bounded coefficients on the compact sets of permitted
isometries. Convergence of their moments gives the uniform claim
by a finite net. Recovery of the chain can be made sufficiently
accurate for all these estimates at the chosen stage.

For any function of a matrix write
$\langle P\rangle_*=\sum_k P(\Lambda_k)m_k-
 \sum_a p_aP(C_a)f(t+C_a(z))$. Thus $\langle1\rangle_*=0$.
At $z=uv$ put
\[
 A=\langle M(v)\rangle_*,\quad A_0=\langle\Tr M\rangle_*,
 \quad B=\langle\|(1-[v])Mv\|^2\rangle_*,
 \quad B_0=\langle M(v)^2\rangle_* .
\]
By \eqref{gs:trace}, $\int(|A_0|+|B|)\,\dd v=o(L)$ uniformly
in $t,u$, subtracting $L/2$ in $B$. In \eqref{gs:variation}
take $b_k=-\Lambda_k(w,z)$. Put $F_a=p_a f(t+C_a(z))$.
Using $\partial_w F_a=2C_a(w,z)\partial_tF_a$ gives
\[
 \sum_k\Lambda_k(w,z)\partial_w m_k
   -\sum_a C_a(w,z)\partial_w F_a
 \le r\langle M(w)\rangle_*+
             \partial_t\langle M(w,z)^2\rangle_*+\epsilon_L .
\]
Sum over an orthonormal basis perpendicular to $v$ and integrate.
Since $\Delta_S M(v)=-2L M(v)+2\Tr M$, integration by parts on
the sphere gives
\[
 (L+r)\int A\,\dd v\le(r+1)\int A_0\,\dd v
         +u^2\partial_t\int B\,\dd v+(L-1)\epsilon_L.
\]
Test with a nonnegative smooth compactly supported weight in $t$
and divide by $L+r$. The result is at most $o(1)$ for bounded $u$.
On the other hand \eqref{gs:stochastic} with
$x_D=\clip(x,-D,D)$ bounds $\int A_-\,\dd v$ by
$O(D^{1-p})+o_D(1)$, where the last error tends to zero at fixed
$D$. The increasing tests $2D x_D\pm x_D^2$ then bound
$\int|B_0|\,\dd v$ by $2D\int|A|\,\dd v+O(D^{2-p})+o_D(1)$.
It follows on each compact interval $I$ that
$\int\int_I(|A|+|B_0|)\,\dd t\,\dd v=o(1)$ uniformly on bounded
$u$ intervals. These integral inequalities extend from almost
every radius by continuity of the tested quantities.

Take $w=v$ and optimize the $b_k$ separately. Completing squares
in \eqref{gs:variation} gives, with $0/0=0$,
\[
 \sum_k\frac{(\partial_u m_k-2u\Lambda_k(v)\partial_t m_k)^2}
                 {4\partial_t m_k}
 \le rA-u\partial_u A+u^2\partial_t B_0+\epsilon_L .
\]
Integrate from $0$ to $U$, use a smooth weight equal to one on
$I$, and integrate in $v$. Integration by parts, including the
endpoint $-UA(U)$, gives $o(1)$. Since
$\int_\R\sum_k\partial_t m_k\,\dd t\le W$, Cauchy--Schwarz gives
vanishing integrated absolute error in these transport equations.
For $|\Lambda_k(v)|\le D$ integrate along
$(t+(u^2-u'^2)\Lambda_k(v),u'v)$, $0\le u'\le u$, on the
correspondingly enlarged compact interval. This controls the
supremum over $u$ of the integrated error by the same bound.
The discarded terms are controlled by \eqref{gs:trace} and $Ws_i$.
Finally average over a short adjacent $t$ interval. Monotonicity
of all the summands bounds the loss by its length times
$O(1+\sum p_a|C_a(v)|^{r-1}+\sum s_i|H_i(v)|^{r-1})$,
integrable uniformly in $v$. We obtain
\[
 \int\sup_{t\in I,\ 0\le u\le U}
    \sum_{i,j}|m_{ij}(t,uv)-s_i f_j(t+u^2H_i(v))|\,\dd v=o(1).
\]
For finitely many directions in $\R^d$ their images under $O$
are uniform on their respective spheres. Sum the errors and
choose $O$ in the good set of measure at least $p_d/2$.
The same $O$ is used for both blocks. By symmetrization the entries
of $O^t C_a O$ have $L^j$ norm at most $3j$ for even $j\le J$.
Since $J\ge L$, for each fixed even $j$ this bound passes to
both limiting tables by the comparison through order $L$.
For odd $j$ use $3(j+1)\le5j$. Higher even moments give uniform
integrability of every fixed power. Thus the uniform projected
comparisons give \eqref{gs:moment} and equality of the joint laws
on orthogonal subspaces by moment determinacy.

It remains to turn these numerical statements into arrows.
On a bounded range of effective widths choose injective point
coordinates $e_V:V\to B_V$ by \eqref{gs:critical}. Grade both
$\im e_V$ and $\im(e_V,e_{V'}a)$ on the common chain for each
arrow $a:V\to V'$. To compute the rank of a projection after
grading, put its selected coordinates last within each step.
Indeed for an image $G$ and coordinate filtrations $A_i,B_i$
the rank of the projection of its $i$th grade to $A_i/A_{i-1}$ is
\[
 |G\cap(A_i\oplus B_i)|-|G\cap(A_{i-1}\oplus B_i)| .
\]
This is the sum of the corresponding last increments $m_{ij}$.
Thus the projection to the first coordinates of the graph is
an isomorphism in the limit, since its source length, target length
and rank all have the same predicted value. Reversing the order
gives the predicted rank of $a$. Use joint graphs for multiple outputs.
Projection to a subset retains the corresponding graph by inclusion
and the first isomorphism. This proves compatibility with addition,
composition and a change of coordinates. For different tangents
evaluate the entire solution space, including intermediate
variables, and grade it in point coordinates. Its graded pieces
satisfy every graph condition by inclusion, giving
\eqref{gs:kernel}. The total possible loss outside the bounded
range is bounded by the corresponding source lengths there and
the summed coordinate errors. Increase the range using the moment
bounds before taking the next finite request.

For extra parameters include the point actions in the same
construction. A map
$\mathcal H_\lambda(T)\otimes V\to
\mathcal H_{\lambda'}(T+0\oplus K)\otimes V'$,
$K\succeq0$, commuting with the ordinary arrows preserves the
stable point quotients and the old terms, by acting on each
witness. Hence it preserves the intersections of the coordinate
images with every step. The same inclusion on each joint graph
gives all the arrow relations on the graded diagrams. The
unpaired coordinates have zero probe column, so their offsets
and parameters have not been shifted. Split coordinates give the
tensor identity directly by grading the other factor.
Finally record the labels, all relation ranks and solution lengths
on each finite table as in \cite[\oasource{798}{799}{lines~42322--42340}]{OA}.
The vanishing mean errors give the asserted equalities on the
support at finite labels, by continuity. At a support point take
a rank limit over its neighborhoods and the finite requests,
dividing by the step mass. Each prescribed object has bounded
normalized length along this filter. Translate the widths by the
negative of the fixed label to use effective widths throughout.
This gives the simultaneous diagrams of the proposition.
\end{proof}
\section{Compatible sections and the boundary diagram}
\label{gs:volume}

\begin{proposition}\label{gs:boundary}
Let $Y(T)$ be a diagram of length $\Delta(T)^r$ on all powers
with compatible separated products, in the tensor rank category
of \S\ref{gs:pairing}. Assume either the actual section action
with complete generating sequences on each column, or the ordinary
wall and separate equation hypotheses of that section.
In a common extension there is a diagram on any finite number
of leading coordinates $m$ and remaining coordinates $x$, with
\begin{equation}\label{gs:near}
 W=\begin{pmatrix}S&C\\ C^t&T\end{pmatrix}\succ0,\qquad
 |D(W)|=\det W\,\det(T)^{r-1},\qquad
 D(S\oplus T)\simeq D_0(S)\otimes Y(T).
\end{equation}
It has the actual section action of $M$ on $m$ and retains any
given actual action on $x$. All these actions commute with the
ordinary walls. At positive initial width, a base point free
elliptic pencil is exact, as are the prescribed generating
complexes of actual sections on the remaining block. For ordinary
walls one has injectivity and the intersection formula for two
general labels. On a column involving $x$ one can take $r+1$
ordinary labels with complete Koszul complex and all proper
sublists exact before the last term. On a pure leading column
two suffice.

Simultaneously one may use $\mathcal H_\lambda(T)$ of length
$c_\lambda\Delta(T)^r$ on the remaining variables and their
extensions across the active variables as in \S\ref{gs:labels}.
Require the same wall sequences, split products and commuting
parameter maps of Proposition~\ref{gs:distribution} on these
extensions. Then the right hand length in \eqref{gs:near} is
multiplied by $c_\lambda$, the split factor is
$\mathcal H_\lambda(T)$, and each prescribed map, with its
offset on the remaining variables, extends with all its relations.
\end{proposition}

\subsection{Capacity and the compatible section functor}

Here is the proof. On the two blocks put $p_1=r$, $p_2=1$.
For a face $G$ whose two lists of independent normals are $D_j$,
with respective thicknesses $h_v$, write $T_j=\ker D_j^t$ and
\[
 b_G=\prod_j\left(\det(D_j^tD_j)\prod_{v\in D_j} h_v\right)^{p_j},
 \qquad B_G(w)=b_G\prod_j\Delta(w_j|_{T_j})^{p_j}.
\]
Include any fixed parameter factor in the mass. A grid is the
point and curve diagram of Proposition~\ref{gs:distribution}
with these capacities and the evaluation and multiplication
rules there. A morphism commutes with all these maps.
For a grid of mass one let $\mathcal V_G(w)$ be the object of
compatible tuples on its completing curves and points, $V_G$
its length and $f_G=V_G/B_G$ at positive capacity. We omit $G$
for the empty face.

A point with sufficiently thick additional columns detects such
a tuple. In fact \eqref{gs:critical} allows one to go back to
the curve omitting a column when the thickness times the squared
projection on its unit tangent is at least the tangent width.
One can then go forward to any replacement. To reach a prescribed
finite table choose the basis exchanges first, retaining the
inserted columns, and adjust outgoing thicknesses in advance.
At a critical basis, obtained by rational diagonalization of a
positive tangent width, each outgoing column is critical and its
thickness can be adjusted in this way. The same paths work at
finitely many widths starting with a sufficiently thick basis.
Taking joint kernels of the path differences in a detecting
point represents the functor. Equivalently its length is the
infimum of finite kernel lengths after adding the detecting paths.
The critical point gives $V_G\le B_G$. In a nonpositive tangent
direction the same bound follows by increasing to a positive
width with a vanishing eigenvalue in the limit, or directly by
using a completing curve with nonpositive width and approximation.

For specificity, on a finite test choose two ordinary labels with
the same positive square step $P$ acting injectively and with
exact middle term at each vertex. The kernel of the test has the
same two properties: preimages in the middle are unique and
satisfy the equations after multiplying by either label. Hence
$2V_G(w+P)\le V_G(w)+V_G(w+2P)$ by using common refinements
approximating the two outer kernels. This gives continuity by
secant bounds on a slightly larger box in a basis of squares.
On squares in the deleted normal directions convexity and a
global bound give constancy. For a normal $u$ apply the same
argument to $[u+\epsilon v]/\epsilon$, remove $[u]/\epsilon$
and let $\epsilon$ decrease. This also removes all normal cross
terms. These proofs first use rational directions and extend
by the secant bounds. Equivalently, for the nonpositive case of
the capacity bound, in a basis with a direction of arbitrarily
small positive width or nonpositive width use the curve on that
direction and complete the other columns with fixed large
thicknesses. For a null direction take rational approximations in
a bounded chart of bases, absorbing column factors into thicknesses.

On a tangent ray write the width as a rank deficient form plus
$t[v]$ and complete the deficient form by critical columns.
The remaining curve has length $ct_+^{p_j}$ and detects the
sections. Its subobjects of compatible values are preserved by
the comparison multipliers. Lemma~\ref{gs:schur} implies that
$f_G$ is nondecreasing in the positive order. In the elliptic
block $B_G-V_G$ is also nondecreasing on the positive cone,
since a convex function below an affine function has no larger
secant slope on a ray to infinity. In both blocks we have
\begin{equation}\label{gs:continuity}
 0\le f_G(w_+)-f_G(w_-)\le C\epsilon,\qquad
 0<w_-\le w_+\le(1+\epsilon)w_-,\quad 0\le\epsilon\le1 .
\end{equation}
Increase a square basis of $w_-$ one coefficient at a time and
bound the increasing secants by the capacity at $2w_-$. The
constant depends only on the dimensions and exponents.

We need computations on quotients of grids. The rank of a
morphism divided by capacity is constant on each positive curve:
apply the fraction argument of Lemma~\ref{gs:schur} to its kernel
and image. At a point the rank is independent of width by
invertible auxiliary labels. Critical evaluation, changes of
labels and thicknesses, and basis exchange therefore give a common
ratio $\lambda$ on all points and curves. We check that this ratio
also computes every lower quotient in \S\ref{gs:faces}. On
$\Sigma_H$ it follows by evaluation at the critical width and
the extra invertible label. Given a polyhedral upper set and
its lower complement in $\Sigma_H$, pack each with disjoint
interiors of translates $u_i+\Sigma_{h_i}$ up to arbitrarily small
measure. This is possible by filling half the remaining volume
with small cubes and taking the lower simplex of fraction $1/r!$
in each cube, repeatedly. Input by the corner at $u_i$ and
output on the lower closure of $u_i+\Sigma_{h_i}$. In increasing
order of $|u_i|+h_i$ the resulting matrix is triangular: a later
input hitting an earlier output would give a point in both
interiors by taking the coordinatewise maximum. Its diagonal
ranks are $\lambda h_i^r$ times the fixed factors. For the
upper set these are lower bounds on restriction, for the
complement on the quotient. Their sum exhausts the full rank.
It follows that images commute with these truncations and that
kernels, images and cokernels have the same corner calculus.
Indeed equality in the two rank bounds identifies the image
on the upper set with the intersection of the total image with
that set. Sums and intersections now follow by the length formula.
In the quotient by powers of a proper sublist, the new direction
translates the simplex preserving all the previous upper bounds
on coordinates. Thus each such multiplication is injective.
The last auxiliary label is invertible on the full rectangle
at positive start. This proves the complete sequence on each
subquotient. The elliptic sequences are the case of one variable,
with the marked pencil and thickness maps as in
\cite[\oasource{803}{804}{lines~42436--42454}]{OA}. Joint kernels are decreasing limits
of finite kernels, the lost length at each vertex being its
capacity times the lost mass. Grids consequently have pointwise
kernels, images and quotients, and compatible sections are left
exact. Under a finite filtration the weighted mean relative
volume dominates the original one.

\subsection{The two requirements on a grid}

We require fullness $V_G=B_G$ when the two tangent spaces are
orthogonal under the pairing, and $f\to1$ when either width tends
to positive infinity with the other positive and fixed.
To obtain these properties use \eqref{gs:kernel}. On the original
summands every face is full: the original stable object has
the indicated capacity and injects into a sufficiently thick
completion by successive uses of \eqref{gs:critical}. The same
lower bound holds on their support by finite tests. For every
fixed actual width,
\begin{equation}\label{gs:expectation}
      \int V_G(w+H)\,\dd\mu_1\ \ge\ \int V_G(w+C)\,\dd\mu_0 .
\end{equation}
We spell out the approximation since a difference of two kernel
lengths cannot be compared by \eqref{gs:kernel}. On the compact
set $a=1+\|\text{label}\|\le R$, project every finite test to a
common strictly large point $P_R$ with thicknesses proportional
to $R$. The lengths of the projections are continuous rank
coordinates and decrease to the volume. A continuous strict
majorant with small integral excess for the sum of the two
measures exists by regularity, by rounding the upper semicontinuous
volume upwards. Compactness gives one finite refinement below
the majorant. Adjoin paths from $P_{m^2}$ to the test and to
$P_j$, $1\le j\le m$. As in \cite[\oasource{800}{801}{lines~42349--42369}]{OA},
the exchange thicknesses are $O(m)$ and the latter paths are
reversible for $a\le j$. Thus the enlarged kernel itself injects
into $P_R$ on the compact set, and into $P_{\lceil a\rceil}$ when
$a\le m$. The latter bound is $O(a^{r\dim T_1+\dim T_2})$
independently of the first test. For $a>m$ bound the $O(1+m)$
terms with thicknesses $O(m^2)$ by a polynomial depending on
that test. First increase $R$, then $m$, using the moment bounds.
Apply \eqref{gs:kernel} to this single enlarged kernel.

On orthogonal faces the two expected capacities agree by
Proposition~\ref{gs:distribution}. The nonnegative lower
semicontinuous deficit therefore vanishes on the support at
finite labels. With one width $tI$ divide \eqref{gs:expectation}
by the corresponding power of $t$. The limiting capacity depends
only on the other marginal, so the scaled deficit tends to zero
in mean. Pass to a subsequence on a countable dense set of fixed
widths in both orders. Monotonicity proves the second requirement
at every positive fixed width almost surely. This works
simultaneously at the prescribed parameter levels. One can
restrict the effective diagrams to rational widths and normals:
a common thick completion still detects, so the volume can only
increase.

We record a consequence of fullness. In a fixed basis take the
intersection $K_0$ of images of the curves obtained by releasing
one column at a time into a sufficiently thick common point.
When the whole released face is full, this intersection equals
the image of its compatible sections at interior widths strictly
below the diagonal thickness matrix. For diagonal widths increase
each coordinate to its critical value. The fraction of the
intersection in the corresponding curve is nondecreasing by
Lemma~\ref{gs:schur}; at the end the point length bounds the
result by the capacity. For a general interior width increase to
a diagonal interior width by small squares $P$. For each enlarged
test $K_F$ including detecting paths in $K_0$, the two label
comparison gives
\[
       K_0(w)/K_F(w)\hookrightarrow
                       (K_0(w+P)/K_F(w+P))^{\oplus2}.
\]
Indeed two multiples in $K_F$ satisfy its middle relation and
therefore have a unique common preimage. Use steps small enough
to retain the three widths in the interior. Take lengths and
the supremum over refinements, then descend from the diagonal.
This proves the consequence.

\subsection{Splitting a grid}\label{gs:splitgrid}

At a positive rational width a transition is inverse critical
evaluation on a curve followed by evaluation at another point.
It determines compatibility by the paths above. When the width
and the pairing split into groups $I,I'$, transitions in the two
groups commute at separated points: releasing both columns
gives a full face by orthogonality, and both orders evaluate its
unique section from a critical point. Hence paths in one group
are morphisms of the grid in the other. On a curve this follows
from its identification with a critical point, and for an action
between curves it can be checked at a common large point.
Taking the joint kernel of the path differences thus makes the
relative volume on one group independent of the frozen point and
width on the other.

Here is the amplification needed to pass from separated tuples
to all tuples. If a difference $d$ at thickness $H$ is the
restriction of $d_L$ at thickness $LH$, apply to $d_L$ the rows
\[
           s^{H\alpha}z^{H(L-1-|\alpha|)},\qquad
                 \alpha\in\N^r,\quad |\alpha|\le L-1 ,
\]
where $z$ is the auxiliary label. Their total rank is at least
$\binom{L+r-1}{r}\rank d$. Project onto the lower closures of
$H\alpha+\Sigma_H$ in order of increasing $|\alpha|$: the
later rows die and the diagonal rank is $\rank d$. In particular
if all lifts are killed by a fixed wall with nonzero projection
on the curve omitting this column, $d=0$. At the critical tangent
width $t\asymp L$ the kernel of that wall on the point is bounded
by $O((t+c)^r-t^r)=O(L^{r-1})$, by injectivity on the curve.
The auxiliary label identifies the point at the required width.

To extend a separated tuple, first hold a separated elliptic point
fixed and release all first variables. This is a full face and
one critical row determines the extension. A discrepancy in
an elliptic transition on a new row has rank at most the full
deficit: the partially filled table is determined by one entry
of full capacity, and on the subobject coming from global
sections the discrepancy vanishes. This remains so with arbitrary
first width, since one first critical entry recovers the column,
the separated elliptic transitions recover the separated columns
on separated rows, and a sufficiently thick separated row
determines each such column. Enlarge the point thicknesses on
all $d_1$ first columns by $L$ and use the preceding rows in
each coordinate. The enlarged width adds $(L-1)$ times a
positive definite form. The rank grows by at least a constant
times $L^{rd_1}$, while the deficit is $o(L^{rd_1})$. All
the discrepancies vanish. Interchange the two kinds, now using
all first transitions, with exponent one for the elliptic
amplification. This gives the unique extension. This argument
is on maps from an arbitrary source object and so identifies
the representing objects. Consequently sections can be taken
one group at a time, and left exactness gives
\begin{equation}\label{gs:split}
 f_I+f_{I'}-1\le f\le\min(f_I,f_{I'}),\qquad
 \mathcal V(w\oplus T)\simeq\mathcal V(w)\otimes\mathcal H_\lambda(T)
\end{equation}
in the last identity for an unpaired block. Indeed that block
itself has full volume and evaluation at its critical point
is an isomorphism. The identities respect iterated splitting.

An ordinary multiplier is injective on global sections, and
two suitable multipliers have the image intersection formula.
For a fixed elliptic point, release all first variables. On this
full row complete the rank deficient part of a width along the
first multiplier by critical columns. Throughout its ray the
row identifies with the remaining curve, including the zero
case. The second multiplier acts injectively on the first
cokernel there, by the curve rules, or is an isomorphism for
zero tangent projection with an avoiding label. At the increased
width compose evaluation with this curve quotient to test
injectivity. Solve the middle relation on every row. Any
discrepancy of the unique preimages under an elliptic transition
is killed by the first multiplier. It lifts to every larger
thickness. Choose a column whose omission has nonzero projection
on that multiplier and use the amplification above. This proves
compatibility. The argument also applies on a fixed face when
the multiplier has nonzero residual projection. The elliptic
pencil has the corresponding left and middle exactness by the
same row argument and the elliptic point sequences.

A rational change of bases $U,V$ multiplies capacities by
$|\det U|^{2r}|\det V|^2$, by the Gram formula. Rescale mass
inversely. For a proper paired block its relative volume is
independent of the choice of dual bases. Indeed shear an active
basis vector by a complementary one and make the dual shear
on the other block. Take complementary widths $\eta I,RI$.
By \eqref{gs:split} the full relative volumes tend to the
respective active ones as $R\to\infty$. The shears and their
inverses are within $O(\sqrt\eta)$ and $O(R^{-1/2})$ of the
identity in the two metrics. Use \eqref{gs:continuity} and then
let $\eta$ decrease. Reverse the blocks for the opposite shear.
Commutators give the elementary matrices inside either group,
and an arbitrary complementary determinant completes the changes
of bases. Thus on one pair $f(a,b)=h(ab)$ for a continuous
nondecreasing $h$ with $h(\infty)=1$. With extra unpaired axes,
shear into those axes and take their width small. Their own
relative volume is one, so the same argument gives the Schur
complement eliminating the unpaired block. This is a numerical
comparison and requires no action of shears on the parameters.

\subsection{Four curves and the choice of one function}

Take thickness $L$ on each of the first two pairs at the
coordinate point and unit thickness elsewhere. Normalize the
point to length one. At effective widths $L(U,V)$ with
$0\prec U,V\prec I_2$, let $A,B,H,C$ be the four images obtained
by releasing the first, second, third and fourth columns in the
order $x_1,x_2,y_1,y_2$. Write adjacent capital letters for
intersections and set
\[
 a=U_{11}^r,\quad b=U_{22}^r,\quad i=(\det U)^r,\qquad
 h_0=V_{11},\quad c=V_{22},\quad j=\det V .
\]
Let $s_0$ be the normalized length of the solutions
$u\in AC$, $v\in B$, $u-v\in H$, using the four curve sources
and imposing equality on the two representatives of $u$.
Define
\[
             J=L^2\{s_0-ac-bh_0+(a-i)(c-j)\}.
\]
On the original diagrams $J\ge0$. The three families
$(0,v),(u,u),(u,0)$ with parameters in $BH,ABC,ACH$ have
sum of length $bh_0+ic+aj-ij$, since the relation is the
fourfold intersection. Here we used the consequence of fullness
proved above.

On the graded diagrams orthogonal fullness gives $|AB|=i$,
$|CH|=j$. Moreover
\[
 |H\cap(A+B)|\le h_0(a+b-i),\quad |AB\cap(C+H)|\le i(c+h_0-j),
                 \quad |ACH|\le aj .
\]
For the first inequality include the decomposition into $A+B$
in the kernel test and subtract its constant redundancy $i$.
The length is convex in $h_0$ and independent of the remaining
entries of $V$ by the normal invariance argument. Interpolate
between the bounds zero and $a+b-i$ at the two ends.
For the second subtract the redundancy $j$, affine along each
elliptic square. The two bounds are $i$ and $c+h_0-j$.
Fix the eigenvectors of $V$ and interpolate in the eigenvalues
one at a time. The latter bound is separately affine, taking
only zero and one at the four corners. This gives their product.
For the third use the bounds $a$ and $j$ in the same way.
Project $u-v$ to $H/AH$. Its image has length at most
$|H\cap(A+B)|-|AH|$. In the kernel $v\in AB\cap(C+H)$ and the
remaining freedom has length $|ACH|$. Thus
\begin{equation}\label{gs:scorebound}
                      J\le L^2(ah_0-|AH|).
\end{equation}

Write $D_*=\sup_{t>0}t(1-h(t))$. The supremum is a limit
by monotonicity of the elliptic deficit at $(1,t)$. We show
that one fixed rational test, for arbitrarily many pairs, gives
\begin{equation}\label{gs:score}
                    J-D_* /(1536r^2)>\beta/(1024r).
\end{equation}
On the face of the first pair write $X_0,Y_0$ for its two scalar
labels. Under the second law put
\[
 D_a=\lim_{t\to\infty}
 \{(a+X_0)_+^r(t+Y_0)_+-V_{G_1}(a+X_0,t+Y_0)\},\qquad
 D^\circ=\liminf_{a\in\N,\ a\to\infty}D_a/a^{r-1}.
\]
Here the other coordinates are frozen at unit thickness. By
\eqref{gs:expectation} and equality of the first marginal,
$\E_1 D_a\le(\E_1-\E_0)((a+X_0)_+^rY_0)$, using monotone
convergence on the elliptic side. Expand the power, discarding
the tail $X_0<-a$ by the higher moments. The leading difference
vanishes by equality of the other marginal. By \eqref{gs:moment}
and Fatou's lemma $\E_1D^\circ\le r\beta$. Restricting to the
rational grid and to the frozen tests can only increase volume,
since a thick completion still detects it. In that grid the
limiting elliptic deficit at first width $a+X_0>0$ is
$(a+X_0)^{r-1}D_*$. Thus $D_*\le D^\circ$.

Use actual widths $L(U_0,V_0)$, where
\[
 U_0=\begin{pmatrix}u&v\\v&u\end{pmatrix},\quad
 V_0=\begin{pmatrix}1-q&s\\s&q\end{pmatrix},\qquad
 (u,v,q,s)=\left(1-\frac1{2r},\frac1{4r},
                       \frac1{128r^2},\frac1{16r}\right).
\]
Both matrices are strictly between zero and the identity.
Writing $d_0=\det U_0$, the trace gradients of $a-i$ and $c-j$
are $P=r(u^{r-1}e_{11}-d_0^{r-1}\operatorname{adj}U_0)$ and
$Q=e_{22}-\operatorname{adj}V_0$. They satisfy
\[
       \Tr(PQ)=r\left(-qu^{r-1}+\frac{d_0^{r-1}}{32r^2}\right)
                         \ge\frac1{384r},
\]
since $d_0^{r-1}\ge1/3$. On the event that the sum of the two
label norms on these positions is at most a small constant
times $L$, expand the subtracted polynomial in $J$ to second
order about $(U_0,V_0)$. The mean remainder before multiplication
by $L^2$ is $O_r(L^{-3})$. Outside the event use the four source
lengths to bound the unprojected kernel by
$O_r((1+(\|Z_1\|+\|Z_2\|)/L)^r)$ for labels $Z_1,Z_2$.
All tail errors are $O_r(L^{-3})$ by the uniform moments.
The pure terms cancel by identical marginals and the mixed
terms of $ac,bh_0$ cancel by orthogonality of the diagonal
matrix units. Apply \eqref{gs:kernel} to $s_0$ and
\eqref{gs:moment} to the remaining mixed term. On this event
the integral of $J$ under the second law is at least
$\beta/(384r)-O_r(L^{-1})$. Subtracting the integral of
$D^\circ/(1536r^2)$ leaves at least
$\beta/(512r)-O_r(L^{-1})$. Take $L$ large, independently of
the number of pairs. The secant bounds for the finite kernel
on an interior compact set allow a fixed finite rational mesh
of effective tests preserving the strict inequality in
\eqref{gs:score}. One test works for arbitrarily many pairs.

Choose $w_t>0$ for positive rational $t$ with
$\sum w_t<\beta/(2048r)$. Maximize in the limit of arbitrarily
many pairs
\[
           J-\frac{D_*}{1536r^2}-\sum_t w_t(1-h(t)^2).
\]
The allowed grids have the two volume requirements, the split
identifications and the parameter maps already specified.
Freezing outside the first two pairs preserves the score and
$h$. Thus the suprema decrease to a strictly positive limit.
Along a maximizing sequence $D_*$ is bounded by the finite
source bound for $J$. On any fixed $j$ pairs the relative
deficit at scalar widths $a,b$ is at most $jD_* /(ab)$ by
\eqref{gs:split}. This also controls the unpaired levels using
a smaller split width. Take a simultaneous rank limit of
all finite initial segments as in \cite[\oasource{810}{811}{lines~42587--42595}]{OA}.
The infimum description by finite tests shows that the volumes
can only increase in the limit. The score is a finite rank
expression, and the two volume requirements persist by the
uniform bound. Hence the limiting supremum is attained.

After a rational dual change of basis outside the first two
pairs, take sections in a block there as a subgrid on the rest.
We may further filter by the sum of the images of an elliptic
pencil from lower widths in that block. All these operations
are pointwise on the remaining grid and commute with further
freezing. Each parameter map preserves the path equations and
these images. For a map changing the critical width, check
membership at the target critical point using the source tuple
at that point. At a split parameter block each operation is
the old operation tensored with the fixed parameter object:
infinite intersections are approximated by finite intersections
and the error is multiplied by its fixed length. Both volume
requirements pass to each factor of positive mass by left
exactness and the capacity bound. Thus each factor has score
functional at most the limiting supremum. Their weighted mean
$J$ and each weighted mean $h(t)$ can only increase, by the
kernel inequality for filtration. The weighted mean $D_*$
can only decrease, by taking the increasing limit on the
elliptic side. Jensen's inequality forces equality throughout,
and strict convexity of the square at each rational $t$ makes
every positive factor have the same $h$. By continuity this
holds for all $t$. In particular $J>0$ and \eqref{gs:scorebound}
give a strict deficit on one pair.

\subsection{The elliptic pencil and the limit}

At diagonal dual widths the relative volume on a proper paired
block is $\prod_i h(a_i b_i)$. Take sections on all but the last
pair first, then use the equality of $h$ just proved, with zero
mass giving zero on both sides. Work outside the two fixed pairs,
which is enough by independence of the dual bases. Put $p(t)=th(t)$.
At widths $I_2,\diag(s,t)$ the absolute volume is $p(s)p(t)$.
Quotient by the images of a base point free elliptic pencil of
increment $H=\delta[x]$ on the first elliptic coordinate, $s>2\delta$.
The quotient $Q(s,t)$ has length
\[
              (p(s)-2p(s-\delta)+p(s-2\delta))p(t).
\]
It is the object of sections on the second pair of the quotient
grid by those images. Indeed the short filtration gives the
same $h$ on its factors, so left exactness is exactness by
lengths. The resulting surjection kills both images and the
last displayed length is the mass of that quotient grid times
$p(t)$. Thus a base point free pencil on the other elliptic
coordinate $y$ acts jointly injectively on $Q$.

A section of elliptic grade $R$ with $R_{11}>2\delta$ maps to
zero in $Q$. Multiply by either member of a $y$ pencil of grade
$T=\tau[y]$ so large that $R+T-2H\succ0$. On the actual elliptic
tower the pencil sequence expresses both products in the ideal
of the $x$ pencil, by higher cohomology vanishing of the remaining
ample line. Use joint injectivity on $Q$. At $s=t>20\delta$
take a pencil of increment $6\delta[(3x+4y)/5]$. Its images die
since $6\cdot9/25>2$. Rotate both pairs rationally, and use
$20\cdot16/25>12$ to kill the images of the pencil of increment
$20\delta[y]$ in this new quotient and hence in the old one.
Its joint injection from $Q(s,s-20\delta)$ is zero. Therefore
\[
        (p(s)-2p(s-\delta)+p(s-2\delta))p(s-20\delta)=0 .
\]
Local midpoint equality makes $p$ affine on its positive interval.
Since $h$ increases to one and there is a strict deficit,
$p(t)=(t-\gamma)_+$ with $\gamma>0$. This is the pencil argument
of \cite[Proposition 7.82]{OA}, with only the elliptic capacity
affine.

Write $P$ for inclusion of the paired coordinates into the first
block. Simultaneous diagonalization by real dual bases, rational
approximation and the Schur complement for the unpaired variables
now give
\begin{equation}\label{gs:fullvolume}
 |\mathcal V(A,B)|=c_\lambda\Delta(A)^{r-1}
       \Delta\begin{pmatrix} A&\sqrt\gamma P\\
                            \sqrt\gamma P^t&B\end{pmatrix}.
\end{equation}
Indeed on diagonal bases the determinant ratio to
$\det A\det B$ is just the product of the relative factors,
and relative volume is invariant under dual changes. The
parameter factor is restored only after this comparison.

With $b$ paired positions take positive rational
$\epsilon\downarrow0$, $\alpha=\gamma/\epsilon+o(1)$,
$\delta\sim\epsilon/\sqrt\gamma$. For a rational symmetric $R$ set
\[
 A=\alpha PP^t+W-PRP^t,\qquad B=\epsilon I_b+\delta^2R .
\]
Pull the elliptic action back by $\delta$ on the division tower.
Then $\det B/\epsilon^b\to1$, $\gamma B^{-1}=\alpha I_b-R+o(1)$,
and $\Delta(A)/\alpha^b\to\Delta(T)$.
Divide \eqref{gs:fullvolume} by
$\epsilon^b\alpha^{(r-1)b}$ and take a rank limit. This gives
\eqref{gs:near}. The ordinary arrows change $W$ alone, whereas
an elliptic action of grade $H$ adds $(PHP^t,H)$ to $(W,R)$.
Average by normalized direct sum over the boxes
$R_{ij}\in (m!)^{-1}\Z\cap[-m,m]$ on and above the diagonal.
Every fixed translation loses a vanishing boundary fraction,
so setting boundary arrows to zero and taking the limit removes
the index $R$. The unpaired block and all parameter maps use
the same box and remain unchanged on the split diagram.
The elliptic pencil is exact by left and middle exactness and
affinity of \eqref{gs:near} in a leading square. The same argument
gives the assertion on pure leading ordinary columns.
\subsection{Complete ordinary sequences at mixed widths}
\label{gs:koszul}

We finish the proof of Proposition~\ref{gs:boundary}. The remaining
point concerns $r+1$ multipliers in a direction involving a remaining
coordinate. For $r=1$ two suffice by the length formula and the
intersection rule. Assume $r\ge2$. Write the direction as
$u=a^tm+c^tx$, $c\ne0$. Use coordinates $(m,x',u)=(\xi,u)$,
choosing the other covectors in $x$ in $\ker(c^tT^{-1})$.
This is a reindexing of the grid, with the ordinary labels
transported. The pairing with the elliptic block is unchanged.
Absorb the constant determinant of the change of coordinates
and $c_\lambda$ in a factor $J$. In these coordinates write
\[
 W_s(t)=\begin{pmatrix}A_s&k\\k^t&t\end{pmatrix},
 \quad k=(b,0)^t,\quad A_s=A+s[k],\quad
 \rho=k^tA^{-1}k,\quad \lambda_s=\frac{\rho}{1+s\rho}.
\]
Thus $k^t\xi$ is purely leading. With $T'$ the remaining block
of $A$, put $M_s=J\det(A_s)\det(T')^{r-1}=M_0(1+s\rho)$.
For $t>\lambda_s$ the diagram $D_s(t)$ has length
$M_s t^{r-1}(t-\lambda_s)$. When $k=0$ the $u$ direction
splits off at every finite boundary parameter. Taking sections
on the other variables first gives a curve of the grid, so
the assertion follows from the single curve rules.

Suppose $k\ne0$. Fix any sublist of the required powers at
a strictly positive start. For a fresh pure leading multiplier
$p$ along $k$ of increment $d[k]$, the termwise quotient
$D_{s+d}/pD_s$ has lengths independent of all normal entries
of the coordinate $k^t\xi$. This follows by taking the first
difference of \eqref{gs:near} in this coordinate. A different
label on it is invertible on the quotient, and transverse
comparison multipliers are injective by the two image rule.
Consequently every finite matrix rank on this quotient is
independent of those normal entries. Compare both matrices
with a common upper bound, increasing the tangent by only
$\epsilon I$ and the normal by as much as needed. Use the
same increases at every vertex of the $u$ complex. The two
cokernel errors are $O(\epsilon)$. Delete the cross entries
of this leading coordinate. Now $u$ splits off. At every
finite boundary parameter $p$ is a morphism of the $u$ grids
after taking sections in the other variables. It is injective
on the curves, so the pointwise kernel has zero mass. Its
cokernel is a grid and hence has regular sublists on $u$.
This transfers to the rank limit and by the matrix comparison
to the original quotient. The long homology sequence gives
\begin{equation}\label{gs:constant}
              H_j(D_s)\simeq H_j(D_{s+d})\qquad(j\ge1)
\end{equation}
for the given sublist. Here $H_0$ denotes the last cokernel.

Freeze the first $r$ labels on $u$ at total order $H$ before
the boundary limit and take compatible sections on the resulting
face. Denote the result after the same normalization by
$B_{s,H}(t)$. Its length is $M_sH^r$. Indeed face volume ignores
the normal entries, so set the cross term to zero and $t=H$.
At this width global sections inject into the face by critical
evaluation. The latter injects into the grid frozen on the
remaining variables by a common detecting point. The outer
lengths agree by \eqref{gs:split}, since the released $u$ axis
has full relative volume. Thus both maps are isomorphisms.
Moreover
\begin{equation}\label{gs:thick}
       D_s(t)\hookrightarrow B_{s,t}(t),\qquad
       D_s(t)\twoheadrightarrow B_{s,t-\lambda_s}(t).
\end{equation}
The first assertion follows by completing the given point with
sufficiently thick other columns in this basis: the width on
the vector dual to $u$ is $t$, since the large leading addition
does not change it. For the second, first take $H<t-\lambda_s$.
Write $W_s(t)$ as
\[
 \diag\left(A_s-\frac{kk^t}{t-H},H\right)
          +\frac1{t-H}\left[\binom{k}{t-H}\right].
\]
The first term is positive and gives the split isomorphism.
On the fixed face the second direction has nonzero pure leading
projection. Two labels on it have left and middle exactness
by the row argument in \S\ref{gs:splitgrid} and the lengths are
affine there. Split the increase into small steps with positive
room for one backward step. The two images cover at each step,
so restrictions remain onto. Approach the endpoint by truncation
and equality of the limiting lengths.

All ranks of fixed matrices between these frozen faces involving
truncations and powers on $u$ are those of the simplex model
on the $u$ curve. Indeed common upper bounds with arbitrarily
small residual increase allow the normal entries to be changed
as above, using avoiding labels for purely normal increases.
At zero cross and sufficiently high $t$, take sections on the
other variables first and use the split identification just
proved. This applies simultaneously to all thicknesses in a
finite calculation. In particular multiplication by $s^\alpha$
from thickness $h$ to $h+|\alpha|$ is the induced map from the
larger fixed thickness, since its kernel contains the kernel of
truncation to $h$. It translates the corresponding corner.
All diagrams commute with evaluation.

Let $R_s(t)$ be the kernel of the second map in
\eqref{gs:thick} and $G_s(t)$ the kernel of truncation from the
larger to the smaller face there. Then $R_s(t)\subset G_s(t)$.
The powers of the $r$ chosen labels preserve these inclusions
with $t$ increased by their total thickness. With $C_0=M_0\rho$,
\begin{align*}
 |G_s(t)|&=M_s\{t^r-(t-\lambda_s)^r\}\longrightarrow r C_0t^{r-1},\\
 |R_s(t)|&=M_s\{t^{r-1}(t-\lambda_s)-(t-\lambda_s)^r\}
                         \longrightarrow (r-1) C_0t^{r-1}.
\end{align*}
Take a common rank limit of these two bounded diagrams alone.
The corners in $G(t)$ are the intersections of
$T_t=\{x_i\ge0:\sum x_i=t\}$ with $x\ge\alpha$.
Their lengths, including all finite unions and intersections,
are their measures for $r!C_0\,\dd x_1\cdots\dd x_{r-1}$
on eliminating the last coordinate. This follows by subtracting
the two simplex truncations and using $M_s\lambda_s=C_0$.

On a union $E$ of such corners, the sum of the translated
$R(t-|\alpha|)$ is precisely the intersection of $R(t)$
with the corresponding sum in $G(t)$, and has fraction
$(r-1)/r$ of its measure. To see this, pack the interior of
$E$ by small disjoint translated simplices as before, each
inside one of the given corners. On eliminating the last
coordinate these are again corners of $T_t$. Each carries the
specified fraction by the two limits and injectivity of the
translations. Their images are independent in $G(t)$ by the
union formula. Packing the complement gives the opposite bound
and equality. It follows that on $R(t)$ quotienting by the
$i$th powers imposes the bounds $x_i<h_i$. Translation in a
new coordinate preserves all previous bounds and gives an
injection on the quotient. Mapping cones prove regularity of
every sublist among these $r$ powers on the limiting $R$.

The exact sequence with kernel $R_s(t)$ and quotient the
smaller simplex in \eqref{gs:thick} is a sequence of complexes
for those powers, using the changing thickness maps above.
The smaller simplices are regular by the same coordinate
calculation. Thus $|H_j(D_s)|\le |H_j(R_s)|$ for $j\ge1$.
The latter tends to zero while the former is constant by
\eqref{gs:constant}. Return to $s=0$. For the full $r$ powers
the last quotient has length $M_0 r!\prod h_i$ by differences. Evaluate at total
order $\sum h_i$ and truncate to $\prod[0,h_i)$. The map is
onto by \eqref{gs:thick}, kills the powers and gives a quotient
of exactly this length. The remaining auxiliary label is
invertible on that rectangle. Its mapping cone proves complete
exactness for $r+1$ labels. Any proper sublist can be put among
the first $r$.

Finally take a prescribed complex of commuting parameter maps,
including a generating complex of original sections on $x$,
which is exact at all split centers. Its offsets change only the
remaining block. Descend in homological degree and at each degree
induct on the rank of the cross block. Choose a positive square
$P$ cancelling one rank one summand of the cross block at
$W+P$. Append its complete ordinary sequence to each term. The
double complex is exact in this direction. Taking the prescribed
homology first, the leftmost $H_j(W)$ has no incoming
differentials; the first target is zero by the smaller cross
rank and later targets by the higher homological degree.
Thus $H_j(W)=0$, including $j=0$. The proof takes place on
any upper open region containing the required shifts. A single
surjection at a smaller split center propagates upwards by the
last covering arrows, dividing each increase into sufficiently
small steps. This completes the proof of
Proposition~\ref{gs:boundary}.
\section{Returning to the arithmetic restrictions}\label{gs:actual}

A width $W$ is split if its leading and remaining blocks have zero
cross term. A return is a product of ordinary increases from one
split width to another. Intermediate widths can be mixed.
A true point uses order $nb$ in the actual variables of
Proposition~\ref{gs:restriction}. This distinguishes its
evaluation from the stable points used to construct the grids.

\begin{proposition}\label{gs:return}
For finitely many types the diagrams of
Proposition~\ref{gs:boundary} for the original restriction
objects can be realized in one strong extension on the direct
sum of the successive quotients of a single filtration on
separate variables. Their multiplier is the product of
\eqref{gs:near} over types. At a split end one retains the
original true point packets, their independent complements,
the subbands and age prefixes, and the finite Galois colours.
For a return $E:B\to B'$ and a prescribed point of the
remaining block with vanishing kernel $K_P$ and strict room
at both ends,
\begin{equation}\label{gs:preserve}
                        E K_P(B)\subset K_P(B').
\end{equation}
The inclusion holds on the generic evaluation and on each
specified good local interval. A pure ordinary increase on the
point block induces an isomorphism on its full point quotient.
The assertion allows additional split variables and compatible
coefficient diagrams. Cost estimates for a cut transported by
the whole associated graded use its original total cost.
\end{proposition}

\begin{proof}
First fix all the geometric inputs. Average over permutations
in each type and take unused axes from the same tail of identity
widths, as in \cite[\oasource{871}{872}{lines~44036--44046}]{OA}. We use two lists
of rank data. In the first list place the restriction objects
with neutral coefficients, the ordinary arrows, the auxiliary
projections and inverses of Proposition~\ref{gs:ordinary}, and
their extensions alongside all separate generators. Include
reorderings. In the second list put their evaluations on the
prescribed slots, with every required colour including its empty
condition. On the split last block put additionally the true
point kernels, their inclusions and quotients, and the maps
induced by arrows separate from that block. Record all finite
path matrix ranks in each list, dividing evaluated lengths by
the whole slot mass. Only terms in the first list are used to
choose a filtration on separate variables, called spectators.

We verify the functoriality of this procedure. Fix one true
packet on a block of dimension $G$ with line $L$, using ordinary
length units $\chi(L)$. A complementary list of independent
points can be taken to fill arbitrarily closely, also at each
specified reduction. At the generic point these decompositions
are respected by the arrows on separate axes. For the auxiliary
projections this follows from product intersections, and the
inverses respect the decompositions by the defining identities.
At a fixed local interval use the corresponding independent
table and complement. The single packet is preserved by
specialization of the generic inclusion. An inverse between
separate objects commutes with the packet by applying both
inclusions. A different complement may be used for each packet.
In an unscaled limit this gives a direct sum respected by the
whole finite system of spectator equations. Thus taking solutions,
coordinate images and intervals on the other variables commutes
with that summand and its complementary quotient. In particular
the evaluated object, its vanishing kernel and its point quotient
are exact functors on the spectator intervals. Approximate
complements suffice by first fixing the finite formula and
letting the missing length tend to zero.

Here is the length calibration for an arbitrary spectator
interval $V$ in a fixed colour. Two packets of the same small
depth $b$ have a common near complement: in the construction
of Proposition~\ref{gs:restriction} take the next point off the
two nonzero residual sections simultaneously. Hence their
induced lengths on $V$ are equal. A complete fibre of a very
ample $D_b$ with $bD_b<L$ and $bD_b\to L$ bounds this length by
\[
         \frac{|V|}{G!\chi(D_b)}
                \le (1+o_{b\to0}(1))|V|\frac{F_G(b)}{\chi(L)} .
\]
Here $|V|$ includes the new block in the evaluated ambient space.
For an arbitrary completable condition $U$, fill to within
$\epsilon$ of the total length by independent points of depths
at most $\eta$, using a smaller polarization and an ample reserve.
At fixed tolerance the next added depth may be bounded below
by a positive constant, by using that reserve. On $V$ subtract
the preceding upper bounds for these points and the missing
ambient length. Let $\epsilon$ decrease with $V$ fixed and then
$\eta$ decrease. The result is at least the original fraction
of $U$ times $|V|$. Sum over the whole filtration, including
the complementary steps. The lower bounds exhaust the length
of $U$, giving equality step by step. This applies to each
finite independent table. In particular we can take the packet
inside any colour of positive mass. The zero mass case gives
the zero functor. At a refinement $\gamma$ of a colour the
horizontal label $P$ corresponds to the vertical label
$\gamma^{-1}P$, with all inverse images for a whole multiple.

Adjoining an unused identity block does not change either list
of ranks, by the initial averaging. An arbitrary separated
positive block multiplies both lists by its designated length,
by the common multiple isomorphisms of
Proposition~\ref{gs:ordinary}(i). On the second list use
the decompositions just proved, including the old packet and
its complement. Adjoining a neutral factor multiplies all
lengths by its length. Conditioning on one positive spectator
interval, with division by its length, thus gives data of the
same kind. Successive such choices flatten to one filtration by
taking inverse images at the upper endpoints and adding the
lower ones. In both lists every matrix $F$ has
\begin{equation}\label{gs:rankaverage}
             \sum_i \frac{|V_i|}{|V|}\rho_{V_i}(F)\le\rho(F)
\end{equation}
over a filtration of a spectator generator $V$. Indeed the
image of the graded map is contained in the grading of the
image. This uses the exact grading of each single packet just
checked. The image of a joint point table need not have equality
in this inequality.

Take the compact closure of all such data in the product of
the bounded rank intervals. Limits are realized by simultaneous
rank ultraproducts. A positive conditioning is continuous where
the denominator is positive, since terms and interval graphs
are computed by finite rank operations. Minimize both lists
together in a well ordering, taking intersections of compact
minimizer sets at limit ordinals as in \cite[Proposition 8.18]{OA}.
If some conditioning changed a rank, refine to a filtration and
take the earliest rank changed by a positive step. All steps
have the same earlier ranks, so that rank can only increase on
each, strictly on at least one. This contradicts
\eqref{gs:rankaverage}. Consequently at these data adjoining any
separate formula interval multiplies every recorded rank by
the length of the interval. The first list gives the exact tensor
category of intervals of \cite[\oasource{832}{836}{lines~43133--43208}]{OA}, graded by
the vector of arities: products are formed by adjoining the
equations on the two sets of variables and passing to the
respective intervals. Invariance of the ranks makes these
operations exact in each variable, and adjoining three systems
of equations gives associativity. The separation data in the
coefficient category remain available by exact transport.
The second list gives the stated exact evaluation functors.
In particular a given colour has a weight $\lambda_\gamma$
on the empty coefficient and weight $\lambda_\gamma|U|$ on
any first list object $U$. The weights sum to one and may vanish.

Apply Proposition~\ref{gs:boundary} in this tensor category.
We explain \eqref{gs:preserve} before returning to the original
system. At the ordinary level multiplication cannot decrease
order along $x=P$. At the two ends project the top specified
conditions after joining the entire removal kernel and including
the order of the earlier factors. This gives
\eqref{gs:preserve} by Proposition~\ref{gs:restriction}.
On the full point block alone the added order is $O(n/(lL)^2)$,
and the two full point lengths coincide, giving the claimed
isomorphism. On freezing leading coordinates take the two ends
to a common high normal width. Passing to the leading quotient
maps the old vanishing kernel onto the quotient kernel, by the
exact functors just constructed. The inclusion therefore holds
on the frozen points. It passes to earlier equations, their
images and successive grades on variables disjoint from $x$ by
intersection on the upper term and projection to its quotient.
In the recovery of a curve use common thick evaluation coordinates.
At both split ends these are the old leading coordinates tensored
with the evaluation on the unpaired block. On removing the latter
auxiliary coordinates the detecting maps are still monic, since
the old flag acts only on the leading part. Thus the same
inclusion holds for the recovered products; the intermediate
mixed widths need no point quotient. More explicitly, for the
product between two split ends evaluate at a point sufficiently
thick in all leading coordinates at both widths. The vertical
maps in this square are injections of leading objects tensored
with the identity on the respective last blocks. The lower
arrow preserves the kernel by the common high width calculation.
The right vertical map is injective also on the point quotient,
so the upper arrow preserves the kernel. This square works for
the path kernels and the subsequent pencil images on the other
variables by the same exact functors. For every finite boundary
parameter take the square before rescaling. Only the inclusion
on the two split objects passes to the rescaled limit. The
auxiliary point length need not remain bounded. Pure leading
actions are disjoint from $x$ at a split width and commute with
the ordinary arrows, so the rule includes their composites there.

It remains to produce one whole filtration. In each type choose
$A^0=D_0(I)$ of length one, using the number of leading axes
of the finite request. At a leading span $a+b$ the two images
from spans $a,b$ by distinct labels of complementary thicknesses
are independent by the intersection formula and fill by affinity.
Consequently at any rational positive $S$,
$D_0(S)^{\oplus a_S}\simeq(A^0)^{\oplus b_S}$ with
$b_S/a_S=\det S$, by comparison at common rational upper widths.
These are leading isomorphisms, so they intertwine the evaluated
points on adjoining a split remaining block. For several types
take the product of the $A^0$. In choosing finite representatives
normalize by their actual positive lengths. The graded arities
of the other objects differ from that of $A^0$ by their remaining
variables. Pad all finitely many leading arities by unit axes
to a common arity vector and absorb finite sums into coefficients.
The repetition isomorphisms of Proposition~\ref{gs:ordinary}
put the representative of $A^0$ in a single unit generator as
an interval. At the split unit end simply adjoin the actual
remaining variables to this interval.

For a required composite with graph $G_E\subset U\oplus U'$
include the nonnegative defect
\[
 |G_E\cap(K_P\oplus U')|-|G_E\cap(K_P\oplus K'_P)|.
\]
Include the kernel and cokernel of the first graph projection,
the ranks testing equations and homology, and for each colour
the absolute difference between the evaluated length and
the required multiplier times the evaluated length of $A^0$.
All are continuous tests on a positive representative and
subadditive under direct sums. External products with another
fixed type multiply their error bounds by its length, by the
simultaneous minimality. For any starting datum in the compact
closure one can minimize in its own conditioning closure.
The construction gives a positive step meeting the fixed finite
tests with strict error inequalities there. By continuity and
flattening it gives such a step from the starting datum.
The same witness works on a neighborhood with a strictly
positive lower bound for its relative size. A finite cover gives
a uniform lower bound $\eta>0$ for this request. Refine the
unsuccessful steps, preserving earlier successes by adjoining
unit axes and the common coefficients. After $j$ refinements
the unsuccessful mass is at most $(1-\eta)^j$. Use the original
split diagram there and zero for the other relations, of
bounded absolute error in the fixed normalization. Let the
failure fraction and then the test errors tend to zero.
This is the return argument of \cite[\oasource{836}{836}{lines~43209--43217}]{OA}
with the additional tests above.

On the sum of all steps the weight of the empty colour is its
original weight, since the colour projector respects the whole
filtration. Thus after normalization the length on a slot of
mass $m$ in a colour of a normal extension $E/\Q$ is the
multiplier times $m/[E:\Q]$. A specified local interval gives
the further factor of its duration. To check the last assertion
for the points, at a filtration endpoint the saturated reduction
of an intersection lies in the local intersection. Add the
independent complement at that place. The sum of all nonnegative
defects is bounded by the missing length times the duration.
Make the complement arbitrarily full and subtract the two
endpoint equalities. This gives the induced point packet on
the actual local step. A generic inclusion preserved by the
integral arrows now specializes to \eqref{gs:preserve}. For a
mixed width the empty colour also has finite cost: complete to
a split width by ordinary increases, and in the dual direction
take the image of that colour. It maps onto the colour at the
smaller width by the direct sum decomposition and injectivity
in the original direction.

Finally, for dual cost $f$ and a rational cut $Y$, supermodularity
of degree yields
$f(Y\cap U)+f(Y+U)-f(U)\le f(Y)$ at each boundary $U$.
Thus the sum of costs of the induced cuts is bounded by the
original cost. Apply this on the whole filtration and use the
reciprocal neutral factor for the spectator length. The passage
to the actual restrictions and specialization of finite cost
cuts is \cite[Theorems 5.62 and 6.58, \oasource{870}{872}{lines~44022--44046}]{OA}.
This proves the assertions for the same representatives on
all the finitely many tests and hence in their common limit.
\end{proof}

\begin{lemma}[Extension from split ends]\label{gs:extension}
Suppose $U,N$ are two diagrams on a region closed under positive
increases, with injective commuting ordinary walls of the same
names. Suppose for each square $P$ there are two such labels
$p,p'$ with
\[
 0\longrightarrow N(W)\xrightarrow{(p,p')} N(W+P)^2
                     \xrightarrow{(-p',p)} N(W+2P)
\]
exact at the first two terms. Maps $F_B:U(B)\to N(B)$ at split
widths commuting with every return have a unique natural extension.
It is injective if the maps at split ends are. Isomorphisms extend
as isomorphisms if the source also has the indicated exactness.
\end{lemma}

\begin{proof}
For a square $P$ completing $W$ to a split $B$, the maps
$F_B p_U,F_Bp'_U$ satisfy the middle relation. Indeed apply an
additional product cancelling the cross increment of $P$,
commute the resulting returns past $F_B$, interchange $p_U,p'_U$
and cancel the additional injection. Solve by exactness. In
general write a completion as a sum of squares and use the
two choices on each. The same argument gives each pair relation.
Solve in reverse order. The other relations survive by multiplying
back by a cancelled injection. Such completions exist by cancelling
the off diagonal entries individually by signed coordinate
squares. For any two completions $E,E_0$ take $G$ with the
opposite cross increment. Multiply the claimed identity
$E_NF_W=F_{B_E}E_U$ by $(GE_0)_N$ and interchange $E,E_0$.
The two sides coincide by the identity for $E_0$ and commutation
with returns. Cancel to prove independence. A wall followed by
a completion proves naturality. The same cancellation gives
uniqueness, injectivity and preservation of any additional
commuting squares. Apply it to the inverse for the last assertion.
\end{proof}
\section{Jet comparison at a split end and the cost of a match}
\label{gs:jets}

Work on one colour, using horizontal label $P$ and vertical
label $\gamma^{-1}P$ on a finer colour $\gamma$. We include all
preimages in the vertical coordinates. Until we return to the
normalization of \eqref{rst:rr}, use ordinary coefficient lengths
$\chi(L),\chi(H)$ for vertical and horizontal polarizations on
a variety of dimension $G$, possibly a power. Divide by the
slot mass and, on a local evaluation, also by the duration.
Write $Y(P,b)_{\le u}$ for the vertical point packet through
age $u$ and $Z(P,z)$ for its horizontal counterpart. Denote by
$\mathcal D(e)$ the join on subbands of all rectangles
\begin{equation}\label{gs:budget}
 Y(P,b)_{\le u}\otimes Z(P,z),\qquad
            \nu b+z+\lambda(t)u\le e(t),\qquad
                 \nu=\exp t,\quad\lambda(t)\ge\nu .
\end{equation}
The inequality must hold throughout the chosen subband.
Thresholds and prices are continuous on the compact intervals
in use. A single label gives $\mathcal P_P(e)$. Take the join
by finite inner tables and completion in rank distance.

\begin{proposition}\label{gs:matching}
For sufficiently small positive physical depths, uniformly on
compact positive ranges of the two polarizations after common
rescaling, the following hold on the split diagrams.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In a cell shrinking to $(t,u)$ a finite expression in point
packets and external ordinary matrices has its ordinary relative
rank with vertical polarization $\nu L$ and vertical depths multiplied
by $\nu$. This includes sums, intersections, images and inverse
images on the external factors, and the induced expressions on a
fixed spectator interval whose endpoints respect the independent
tables and complements. In a local interval use the actual
integral matrices on that interval.
\item With $F=F_G$ one has
\begin{align}
 |\mathcal D(e)|&=\E_{t,u}\,
               \nu^{-G}\chi(\nu L+H)F(e-\lambda u),\label{gs:mass}\\
 |\mathcal P_P(S)\cap\mathcal D(e)|
  &\ge \E_{t,u}\,\nu^{-G}\int_0^{(e-\lambda u)_+}
                    F'(x)F(S-\lambda u-x)\,\dd x,\quad S\ge e .
 \label{gs:tangent}
\end{align}
The latter is an inequality on the original age interval.
\item On powers the simultaneous tests on one fixed matching of
coordinates have the ordinary joint ranks, with normal order
conditions detected by full point tables. Complete fibres and
independent complements may be taken at a specified good place.
The generated matching cuts there are the saturated specializations
on every fixed positive duration. Contributions on disjoint
split blocks multiply at the same $(t,u)$.
\end{enumerate}
\end{proposition}

\subsection{An upper bound by hyperplane intersections}

We first prove the upper bound in \eqref{gs:mass} before taking
spectator grades. We give the changes to \cite[Appendix D,
Lemma D.1]{WT}, since approximation by independent rays of a
real multiplication algebra is unavailable here. The excess
intersection inequality used below, for rational cuts $U,J$
of dual cost $f=-\deg$, is
\begin{equation}\label{gs:excess}
 \sum_v n_v(|U_v\cap J_v|-D_v|U\cap J|)
       \le f(U)+f(J)-f(U+J)-f(U\cap J).
\end{equation}
Here $D_v$ are durations and $n_v$ the normalized local weights.
This is \cite[(6.34)--(6.35)]{OA}. Single vertical point flags,
their finite joins on age intervals and the detection of divisor
orders have the ordinary ranks before grading. For the age
assertion use the argument of \cite[Appendix D, Conventions and
inputs]{WT}: the sum of the age flag and a one point flag is the
maximum of zero, the two affine entries and their sum. Its pairing
with the indicator of an earlier join is the sum of their
pairings by the model and the midpoint rule of
\cite[(6.60)]{OA}. Supermodularity of intersection gives equality
in the distributivity inequality on strict levels by right
continuity. Iterate and take flat depth limits, then subtract
two prefixes. This argument uses only the transferred pair laws.

First take a constant threshold $T$ with price $b=\inf\nu$ on
a band $b\le\nu\le c$, within a fixed coarser band having rational
upper bound $c_0$. Put $\Omega=c_0L+H$ and take a finite
projection $\pi:X\to\PP^G$ by $m\Omega$ very ample of degree
$d=(m\Omega)^G$. All given targets may be put in a chart over
which every branch is \'etale by a common torsion translation.
Work first on the two enlarged polarizations $BL,BH$, $B=k^2$
for a power of two $k$, before division by the vertical factor
$B^G$. Fix $0<\delta<1/8$ and mesh $s>0$. Set
\[
     N=\left\lceil\frac{B(1/m+s)}{(1-3\delta)s}\right\rceil .
\]
Take $N+2G$ general affine hyperplanes. The $G$ fold intersections
are distinct and have all branches in the good open set. For each
of these $d\binom{N+2G}{G}$ branches take the horizontal rectangle
of sides $s$ in the corresponding hyperplane parameters and
the vertical triangle $b(u+y)\le T+C_{G,\delta}s$. Their sum
is the common comparison cut $J$, using a rational outer age
mesh. Write $q(W)=|W|-|W\cap J|$.

We detail the two comparisons on lines. In an intersection flat
of positive dimension every good point lies on a line meeting
at least $N$ other hyperplanes in distinct good points. For a
line flat this is the original general position condition.
In higher dimension discard the at most $G$ other hyperplanes
through the given point and choose a general direction there.
Each remaining hyperplane meets the open set already at one
of the $G$ fold intersections. On a component of the normalized
inverse image of such a line write $a_1,a_2$ for the degrees of
$L,H$ divided by its degree over the line. Then
$c a_1+a_2\le1/m$, on every component even for a reducible inverse
image. For a moving parameter of height $R$ and a bounded prefix
rectangle $M'$ at a point above it, the slope estimate in
\cite[proof of Lemma D.1]{WT} gives
\begin{equation}\label{gs:heights}
 \limsup_{R\to\infty}
 \left\{\frac{f(M')-f(M'\cap J)}R
                    -B(ca_1+a_2)q(M')\right\}\ll 1+B(c-b).
\end{equation}
We recall the hypotheses of that estimate. The heights of the
two lines on the moving branch are $a_iR+o(R)$ by the degree
comparison on a curve. The point cost of
Proposition~\ref{gs:restriction}, at vertical level $nB$ and
depth divided by $B$, gives leading mean at most $cBa_1$ in
units of $R$. The discriminant term costs $O(1)$ in these units:
the moving point has relative degree at most $d$, and a separating
combination of its coordinates has height $O(R)+O(1)$, so use
the power basis discriminant over the fixed field of the chart.
For the opposite bound on every subcut choose a member of a
fixed very ample multiple $m_1 L$ meeting this branch in simple
zeros over good values. The packets there of depth
$(B-B_0)/m_1$ miss the moving packet generically, by multiplying
by that member to the corresponding power, leaving $B_0L$
for the moving jets. The total contact is $m_1a_1R+o(R)$.
Triangular contact and \eqref{gs:excess} bound subcut cost from
below by $(bBa_1-O(1))R$ per rank up to $o(R)$. The cost
comparison takes place with fixed comparison cuts and bounded
ambient slopes for the lower estimate of their sums. For the
horizontal rectangle the value line contributes $Ba_2$ and
Taylor coefficients of bounded physical order add $O(1)$ in
these units. Inverting an \'etale coordinate system to order
$j$ uses its inverse Jacobian $O(j+1)$ times by expanding the
formal inverse in trees with $j$ leaves. The degrees of all
chart equations are bounded before varying the hyperplanes.
Coefficient heights of a fixed chart contribute only $o(R)$.
The slope polygon and tensor convolution now give
\eqref{gs:heights}. The constants in the leading estimate are
uniform in the line, the number of centers and $B$.

For the high parameter take an integer plus a fixed algebraic
shift $\tau$ in a normal field containing the finite data.
For a center $a$ and each nontrivial automorphism $\sigma$,
exclude $a-\tau+\sigma\tau$ from the conjugate exceptional
values of the cover. These are finitely many proper affine
conditions. Away from finitely many rational primes, contact
with a center then leaves all conjugate covers unramified.
Congruences bound the contacts at the excluded places. The
product formula gives $R+o(R)$ total contact at each center,
on disjoint sets of places for distinct centers, as in the cited
line argument. We may prescribe a further fixed congruence at
a split place before the height limit.

Keep all transverse sides fixed and let the target have
line depth $z_0$, age endpoint $u_0$ and vertical depth $y$.
At neighboring points take line depth $e>0$ and a vertical
outer mesh on $u\le u_0$ with
$b(u+y')\le b(u_0+y)+z_0+2s$, losing at most another $s$.
If the resulting joins on each branch have $q$ at most $E$,
then
\begin{equation}\label{gs:hermite}
       q(\text{target})\le (z_0+s)\,a d E/s,\qquad
           a=\min\{j:je>z_0+s\}.
\end{equation}
Indeed choose $a$ parameters at a large completely split prime
with mutual contact $l_0$ and that same contact with the target,
taking distinct nonzero next digits. At any extension there is
a matching branch at each parameter. After dividing the parameter
differences by this scale, the centers have unit differences.
Hermite interpolation has an integral left inverse through
degrees $K(z_0+s)$ at horizontal level $K$, by the Chinese
remainder theorem. Higher terms gain at least $K(z_0+s)l_0$
in valuation up to rounding. Restoring the coefficients through
$Kz_0$ leaves duration $sl_0$. Vertical contact holds through
$(z_0+s)l_0$. Bound the local image modulo $J$ by that longer
duration times the sum over the branches. Apply
\eqref{gs:excess} to the fixed target and $J$, taking any high
parameter limits first, then $l_0\to\infty$. This proves
\eqref{gs:hermite}.

For a line with $N$ centers take $e=\delta s$. At each center
use line depth $(1-2\delta)s$ and vertical budget
$b(u_0+y)+z_0+4s$ with the same mesh convention. If their
$q$ values are at most $E$, the moving rectangle $M'$ lies
locally in a center cut through $(1-3\delta)s$ times contact.
Subtracting its generic intersection with $J$, the excess per
unit duration is at least $q(M')-E$. Thus
\[
 N(1-3\delta)s(q(M')-E)
       \le B(ca_1+a_2)q(M')+O_s(1+B(c-b))+o(1).
\]
The gap in the two coefficients is at least $Bs$. Sum over the
bounded mesh and use \eqref{gs:hermite}. The target bound becomes
$O_{s,\delta}(E+B^{-1}+c-b)$, with no additional factor of $N$.

We explain the change of coordinates across flats. In a flat of
dimension $j$ keep its $G-j$ defining hyperplanes as normal
coordinates of sides $s$ and allow total order $w$ in the
remaining affine coordinates. Suppose $E_{j-1}$ bounds the
preceding flats with budget $T_{j-1}$ for $b(u_0+y)+w$.
On a line in this flat write the coordinates as $(x,z)$, with
$x$ constant on the line. For $1\le i\le I_*=\lceil G/\delta\rceil$
let $F_i$ bound the rectangles of transverse sides at most $s$
and sum at most $i\delta s$, line side at most $(G+1)s$ and
$b(u_0+y)\le T_{j-1}-i(3G+20)s$. At a center a new normal
coordinate is $z'=az+\sum b_\ell x_\ell$, $a\ne0$. Thus the
old Taylor row $(\alpha,d_0)$ uses rows $(\alpha',d'_0)$ with
$\alpha'\le\alpha$ and $d'_0-d_0=|\alpha|-|\alpha'|$.
For the center depth $(1-2\delta)s$, the rows with $d'_0/K<s$
are covered by the preceding flat, absorbing the remaining
tangential order at most $(j-1)s$. All other rows have transverse
sum less than $(i-2)\delta s$. Round outwards on a mesh
$\delta s/G$ to use $F_{i-1}$. The vertical budget increase
is at most $z_0+5s$. This proves
\[
      F_i\ll_{s,\delta} E_{j-1}+F_{i-1}+B^{-1}+c-b,\qquad F_0=0 .
\]
For $G=1$ use the line estimate directly with no transverse
coordinates. Tangential total order $s$ is now covered. Start
with sides $s/(2G)$ and restore each desired tangential depth
by \eqref{gs:hermite} along that coordinate alone, spending its
depth plus $4s$. Cover the desired tangential simplex by boxes
with excess at most $s$. This gives
\[
   E_j\ll_{s,\delta} E_{j-1}+B^{-1}+c-b,\qquad
   T_j=T_{j-1}-(I_*(3G+20)+4G+1)s.
\]
Take $C_{G,\delta}=G(I_*(3G+20)+4G+1)$, starting at $E_0=0$.
All suprema are taken after the height and interpolation limits
for each target. For $M_1$ original targets use at most $M_1B^G$
lifts, projecting back the horizontal jet at each lift by the
transpose of pullback under $[k]$. Divide just once by $B^G$,
on the vertical side. The center count contributes the factor
\[
       \frac{d\binom{N+2G}G s^G}{B^G}
          \longrightarrow \frac d{G!}
               \left(\frac{1/m+s}{1-3\delta}\right)^G ,
\]
multiplying $b^{-G}\E_u F_G(T+C_{G,\delta}s-bu)$.
The remaining error is $O_{s,\delta}(M_1(B^{-1}+c-b))$.
For endpoints in $[u_0,u_1]$ use
$\sup e-(\inf\lambda-b)u_0$ and truncate at $u_1$, with the
same centers for all these intervals. The centers use one
vertical flag, so the budgets at a given age combine by their
maximum, with excess at most
$(\inf\lambda-b)(u_1-u_0)+C_{G,\delta}s$. Send $B$ to infinity,
refine frequency and age within the coarse band, then decrease
$s,\delta$ and refine the coarse bands. Since
$d/(G!m^G)=\chi(c_0L+H)$, this proves the upper bound on each
fixed list and then on the join.

\subsection{A common divisor on both sides}\label{gs:commondivisor}

Pass to a cell shrinking to $(t,u)$, taking the quotient by the
earlier age prefix. Multiply lengths involving the vertical
block by $\nu^G$ and put $A=\nu L$. Now the two full lengths
are $\chi(A),\chi(H)$, and write $Y_x=Y(P,x/\nu)$ so that both
single point lengths at physical depth $x$ equal $F(x)$.
Write $\mathcal D_h$ for the local budget $h$, measuring age from
the start of this cell. Let $D_i$ be smooth ample divisors with
no common components, $d_i>4h$, and assume
$A-\sum d_i D_i,H-\sum d_i D_i$ ample. Put
\[
 K=\sum_i U_i^v\otimes U_i^h,\qquad
 U_i^v=\bigvee_{P\in D_i}Y_{d_i},\qquad
 U_i^h=\bigvee_{P\in D_i} Z(P,d_i).
\]
The key joint estimate is
\begin{equation}\label{gs:both}
       |\mathcal D_h|-|\mathcal D_h\cap K|
       \le F(h)\chi\left(A+H-\sum_i(d_i-2h)D_i\right).
\end{equation}
Use the preceding proof with $\Omega$ rational strictly above
$c_0L+H-\sum_i(d_i-2h)D_i$ in the ample order. Include the
earlier prefix and $K$ in $J$, using the pulled back divisors
$[k]^*D_i$. A target on such a divisor is already covered.
Choose the projection generally so the full fibres at the other
targets avoid the divisors, and at each divisor generic point
the full fibre is \'etale. These are open conditions obtained by
cutting with general hyperplanes through the given point and
adding a nonvanishing section on the resulting finite set.
The usable lines can be required to meet the images transversely
in their good loci and avoid the images of pairwise intersections:
the exceptional loci have codimension at least two, and projection
from a point outside a hypersurface is generically separable.
Impose these conditions also on the finitely many intersection
flats. For $G=1$ use the full good fibres at the finitely many
divisor points.

At a moving center of the line calculation, the vertical physical
depth above the earlier prefix including its age cost is at most
$h+o(1)+O_{G,\delta}(s)$ and the horizontal total order at most
$Gs$. At contact $l'$ with the divisor the two inclusions hold
simultaneously through $(d_i-2h)l'$ for small cells and then
small mesh. For the vertical one first use the triangle on the
whole prefix and remove the part through its earlier endpoint.
For the horizontal one use total order and ordinary contact.
The tensor product is an inclusion into the reduction of the
corresponding product in $K$, by the exact tensor rule of
\cite[\oasource{495}{495}{lines~31488--31490}]{OA}. Use the saturated sum with the
earlier prefix, which also lies in $J$. The sum of these contacts
on a component is $B\deg_C D_i\,R/\deg(C/\PP^1)+o(R)$ by the
divisor height. The contacts avoid the free centers and are
disjoint at a fixed branch outside a fixed finite set of primes.
Thus in \eqref{gs:heights} the coefficient paid by free centers
can be reduced by
$B\sum_i(d_i-2h)\deg_C D_i/\deg(C/\PP^1)$. It is at most $B/m$
by the new choice of $\Omega$. For a fixed $k$ one may first
approximate $K$ by a finite rational subjoin, including the
finite intersection points on the line under consideration.
This changes $q$ by at most the missing length, uniformly in the
moving rectangle. After projection to the original horizontal
width the divisor terms belong to the prescribed $K$ by whole
inverse images. At fixed cell length $\ell$ the normalization
of the prefix error costs at most $(u+\ell)/\ell$. Take the
large multiple and internal frequency refinement limits first.
The preceding count now gives \eqref{gs:both} after shrinking
the cell and decreasing the strict excess of $\Omega$.

\subsection{A point and two auxiliary quotients}

The proof of \cite[Lemma D.2]{WT} gives \eqref{gs:tangent}
once the upper bound just proved is available. We detail the
argument and its use on age intervals. For $S-e$ constant set
$s=(S-\lambda u)_+$, $C(a)=\E[\nu^{-G}F(s-a)]$ and
$\mathcal D_a=\mathcal D(S-a)$. Temporarily use the large
horizontal line $R D$ with $D=mD_0$ and $R>2\sup S_+$ fixed,
$D_0$ very ample. The upper bound there is
$C(a)\chi(RD)+O(m^{G-1})$ by Riemann--Roch, uniformly for
$a\ge0$. For any ordinary subspace $B$ of sections, projection
of $\mathcal D_a$ to the column over $B^\vee$ has length at
least $C(a)\dim B$: span the ordinary dual by arbitrarily
shallow packets from a high complete projection fibre. Modulo
the full column on the earlier packets each increment contributes
at least $C(a+\epsilon)$ times its horizontal rank increment.
Then let the depth $\epsilon$ tend to zero.

For an \'etale fibre $\Sigma$ of $D$, $m_0=\#\Sigma=G!\chi(D)$,
and $I\subset\Sigma$, write $B_I(b)$ for the sum of horizontal
packets of depth $b$ on $I$, $K_I(b)=B_I(b)^\perp$ and
$P_I=\bigoplus_{Q\in I}\mathcal P_Q(S)$. For the projection of
$\mathcal D_a$ over $K_I(b)$ the excess over the preceding
lower bound is $o(m_0)$ uniformly in $I$, and likewise for
$\mathcal D_a+P_I$ over $K_I(a)$. Indeed on the image of a
multiplier vanishing to depth $b$ on $I$ the transpose maps
to the smaller line with the same threshold, including the
extra $P_I$ when $b=a$. The excess is $O(m^{G-1})$ there.
It is subadditive on sums by the lower bound on their
intersections and submodularity of projected rank. For the
whole fibre round $b$ up on a fixed mesh $\epsilon$ and use all
monomials of that rounded degree in the projection parameters,
in mesh increments. These cover the normalized degrees above
$b+(G+1)\epsilon$ in the ordinary homogeneous coordinate table
with a fixed separating basis on the fibre. This table misses
only bounded degree at the top. For a subset add one multiplier
of width $a'D$, $b<a'<R-b$, vanishing to depth $b$ on $I$ and
a unit on the other points. It exists by interpolation on the
complete fibre at a fixed divisible level and taking powers.
The remaining width supplies all depth $b$ jets on the other
points. Thus the error is $O(\epsilon m_0)+O_\epsilon(m^{G-1})$.
The comparison is uniform in the fibre by using a fixed
globally generated twist of the finite pushforward, choosing
a basis over the prescribed point.

Let $d_a(b)=|\mathcal D_a\cap(V\otimes B_I(b))|$ for the vertical
object $V$, and $l(a)=|P_I\cap\mathcal D_a|$. The projection
bounds give $d_a(b)=\#I\,C(a)F(b)+o(m_0)$ and
$|P_I:(\mathcal D_b+V\otimes B_I(b))|=o(m_0)$, where
$|U:W|=|U|-|U\cap W|$. Thus for $a<b$ the modular law gives
$l(a)-l(b)\le d_a(b)-d_b(b)+o(m_0)$. Sum on a fixed partition
and refine. The total decrease from zero to $\sup S_+$ is
$\#I\,\E[\nu^{-G}F_{2G}(s)]=\#I\int F(b)(-\dd C(b))$.
Hence the upper sums on either side of a prescribed partition
point are sharp in the limit. At $a=S-e$ this gives the integral
in \eqref{gs:tangent} times $\#I$ up to $o(m_0)$.

Project back by multipliers individually isolating each branch,
units there and vanishing through depth $\sup S_+$ at all other
branches. This uses the remaining positive margin of $RD-H$
and the same fibre interpolation. The direct sum is injective
on $P_I$. Take $I$ to be precisely the branches with a positive
deficit in the claimed lower bound, obtaining total deficit
$o(m_0)$. For a prescribed label $P$ shrink both thresholds
by $\xi>0$. In a projection by $D_0$ \'etale at the fibre of
$P$, perturb each base coordinate to $m$ distinct values at
contact at least $l_0$ at a completely split good place.
Products of the linear factors and the $m$th power of the
homogenizing coordinate give a fibre for $mD_0$. On every
extension at least $m^G$ branches are close to $P$. Take $m$
large for the required mean error, and then take $l_0$ large.
A branch with small deficit gives its lower bound after reduction
inside the original fixed rational approximations to the two
cuts, on duration $\gg\xi l_0$. For the vertical contact write
the budget on a prefix ending at $u_0$ as the triangle
$\nu(u+b)\le S-\xi-z-(\lambda-\nu)u_0$, $u\le u_0$, and use
an outer mesh within the slack. The horizontal contact uses
the same slack in ordinary coordinates. Apply \eqref{gs:excess}
to the two fixed approximations and let $l_0$ grow, then remove
the errors and $\xi$. The chosen branch may depend on the local
extension, since the two comparison cuts are fixed. Variable
differences follow by the upper endpoint of $S-e$ on subbands.
For a cell use the quotient by the previous age prefix at fixed
positive cell length before shrinking. This proves
\eqref{gs:tangent} prior to grading.

We now prove the replacement assertion. Work in physical units
with $H=A$, $a=\chi(A)$. Fix arbitrarily many labels with depths
$d$ strictly within the interpolation range on a neighborhood
of $A/3$. Take $(1-\eta)A\prec A'\preceq A$ rational,
$0<\eta<1/4$, and two general members $D_1,D_2$ of $mA'$
avoiding all those points, with $m$ sufficiently large.
Use $d_1=d_2=(1-\eta)/(2m)$ in \eqref{gs:both}. Then
$K_0=\mathcal D_h\cap K$ is killed by the three projections
shortening both divisors on the vertical side, both on the
horizontal side, or one on each side. The latter is injective
on every single $Y_d\otimes Z(P,d)$ because the remaining lines
exceed $A/3$ and the multipliers are units at $P$. We have
\begin{equation}\label{gs:small}
 |\mathcal D_h/K_0|\le
   F(h)\{\chi(2A-(1-\eta)A')+O_m(h)\}.
\end{equation}

Put $w=(1-\theta)h$. Take a finite table $\Sigma$ off the two
divisors with independent packets of depth $b<\theta h$ on
each full axis, with $\#\Sigma\,F(b)>a-\epsilon$. Indeed use
an \'etale fibre of a projection by $qL$, $q$ sufficiently
divisible and $\nu/q<\theta h$. Its $G!q^G\chi(L)$ entries
interpolate on both axes at physical depth just below $\nu/q$,
by the projection parameters and the remaining ample margin.
Use a strict inner depth throughout, also on shrinking cells.
At either extreme shortening take a further quotient of length
between $F(w)$ and $F(w)+\epsilon F(h)$ preserving each packet
of depth $w$ at these points individually. To construct it,
at fixed $\eta,m$ choose $h$ small enough for interpolation in
the remaining ample line. As long as each of the alternative
tables, consisting of the previous shortening and one designated
packet, leaves the specified excess, reserve a small ample part
costing less than this excess. For each table a nonzero section
of the reduced line satisfying its vanishing conditions exists
by dimensions. Choose a new point avoiding all their zero sets
and prescribe jets there from the reserve. This adds the same
positive amount to each independent table. At fixed tolerance
it can be bounded below until the excess is exhausted. One
can specify additional individual packets of depth $w$ in this
construction. Denote the quotients by $V_*,H_*$. We obtain
\[
 V\otimes H_*\ \xleftarrow{p_1}\ \mathcal D_h/K_0\
                     \xrightarrow{p_2}\ V_*\otimes\mathcal H ,
\]
where $\mathcal H$ is the full ordinary factor. At each entry
use the rectangle of sides $b,w$ for $p_1$ and $w,b$ for $p_2$.
Independence on the free side and injectivity on each protected
packet give both images length at least $(a-\epsilon)F(w)$.
By \eqref{gs:small} all four kernel and cokernel lengths are
$o(F(h))$, taking $\eta,\epsilon,\theta$ arbitrarily small
and then $m$ large and $h$ sufficiently small at fixed data.

The cut $T_P=\mathcal D_h\cap\mathcal P_P(d)$ misses $K_0$ by
the third projection. By \eqref{gs:tangent} on shrinking cells
it has length at least $\int_0^hF'(x)F(d-x)\,\dd x
=F(h)(F(d)+O_d(h))$. Its image belongs to both inverse images
of $Y_d\otimes H_*$ and $V_*\otimes Z(P,d)$. Each inverse
image has length at most $F(d)(F(w)+\epsilon F(h))+o(F(h))$.
Their distance is therefore $o(F(h))$. Under an exact external
ordinary tensor product, sums, intersections and coordinate
projections the errors in a fixed finite expression add, including
the kernel and cokernel errors. One may equivalently divide
lengths by $F(h)$ and take the bounded rank limit in which both
maps are isomorphisms. Cancelling the two factors of limiting
length one proves the replacement.

We prove the image bounds again on the spectator grades.
Write $W_j=A_j/A_{j-1}$ for the steps of the flag
$0=A_0\subset\cdots\subset A_k=V$, and $[U]_j$ for the image
of $U\cap A_j$ in $W_j$, using $A_j\otimes\mathcal H$ on the
product. Put $N=\ker(V\to V_*)$, $W_{*,j}=W_j/[N]_j$ and
$C_j=[\mathcal D_h]_j/[K_0]_j$. The actual projections are
\[
 W_j\otimes H_*\ \xleftarrow{p_{1,j}}\ C_j\
                     \xrightarrow{p_{2,j}}\ W_{*,j}\otimes\mathcal H .
\]
Indeed the ambient kernel of shortening by $U,U'$ is
$U\otimes\mathcal H+V\otimes U'$. Its grade is
$[U]_j\otimes\mathcal H+W_j\otimes U'$ by inclusion and
equality of lengths summed over $j$, using exact external
tensor product. Thus $[K_0]_j$ is killed by all three
projections. We use the ranks of the displayed maps themselves.

Write $Y_Q(u)$ for the vertical packet at $Q$ in physical units.
Complete the independent $b$ table to a direct sum up to
arbitrarily small error. Separately for each $Q$, do the same
for $N$ and $Y_Q(w)$ together, and for the vertical divisor
kernel of the third projection and $Y_P(d)$ together. The
supplements are taken on the remaining ample line, decreasing
the orders slightly first if necessary. The spectator arrows
preserve all summands, including the divisor kernels by detection
with finite joins of points. Hence their projections preserve
the flag endpoints, as in Proposition~\ref{gs:return}. Equivalently
one can pass to the limit of the completed tables before taking
the grades. Thus the $[Y_Q(b)]_j$ are independent on each step,
each $[Y_Q(w)]_j$ embeds in $W_{*,j}$, and the third projection
is injective on $[Y_P(d)]_j\otimes Z(P,d)$.

The two rectangles at each $Q$ still lie in $[\mathcal D_h]_j$
after grading, with the ordinary factor unchanged. Their images
are independent on the respective free sides. Consequently
\begin{align*}
 |\im p_{1,j}|&\ge F(w)\sum_{Q\in\Sigma}|[Y_Q(b)]_j|,\\
 |\im p_{2,j}|&\ge F(b)\sum_{Q\in\Sigma}|[Y_Q(w)]_j|.
\end{align*}
Each right hand side sums to $\#\Sigma\,F(b)F(w)$.
The total source length is $|\mathcal D_h/K_0|$, and the
two target lengths sum over $j$ to $a|H_*|$ and $a|V_*|$,
respectively. By \eqref{gs:small},
\[
 \sum_{i=1}^2\sum_j
       \big(|\ker p_{i,j}|+|\operatorname{coker}p_{i,j}|\big)=o(F(h)).
\]
Since the third projection kills $[K_0]_j$ and is injective
on $[T_P]_j$, the latter embeds in $C_j$. Its image lies in
both inverse images of $[Y_P(d)]_j\otimes H_*$ and
$W_{*,j}\otimes Z(P,d)$. For either inverse image the sum of
the lengths is at most $F(d)(F(w)+\epsilon F(h))+o(F(h))$,
whereas $\sum_j|[T_P]_j|=|T_P|\ge F(h)(F(d)+O_d(h))$.
Thus the sum of the nonnegative excesses, and hence the sum of
the distances of the two inverse images, is $o(F(h))$.
For a protected packet $B$ of depth $w$ its image in $W_{*,j}$
has length $|W_j|F(w)/a$ by Proposition~\ref{gs:return},
with total remaining length $o(F(h))$. This proves the
normalized comparison on every positive interval fixed in the
cell limit.

An additional disjoint packet $C$ acts on this diagram by its
projection with an independent complement. Its two inverse images
then differ by at most the sum of the kernel errors. If $N$
is the kernel of the vertical shortening, on each step
\[
 ((C+N)/N)\cap((B+N)/N)=((C\cap B)+N)/N
\]
by projecting a lift in $B$ onto $C$ while preserving $B,N$.
Restrict to $B$ to cancel the small quotient. For any expression
in the remaining axes this restriction multiplies length by
$F(w)/a$, by the same calibration on its inverse images at both
endpoints. This proves successive replacement, including an
arbitrary pair of compatible spectator endpoints. For a varying
number of steps take any subcollection of the direct sum of
the grades. The same nonnegative errors are bounded by the
whole error, and calibration adds over the subcollection.
For a fixed expression let $\Delta_j$ be the discrepancy
on step $j$ in units of the whole cell. Grouping by sign gives
$\sum_j|\Delta_j|=o(1)$. Sum first, then divide by the mass of a
fixed positive interval. For intervals of vanishing mass the
bound is absolute.

At a specified place choose transverse divisors and supplements
also on the geometric special fibre. To see the saturation claim,
let $M_1$ be multiplication by the product of the divisor equations,
and $J_1$ the added Taylor map. The constant rank of $M_1$
and surjectivity of $J_1 M_1$ on that fibre give a left inverse
of $M_1$ and a right inverse of $J_1M_1$ by unit minors. Thus
the dual packet misses $\ker M_1^\vee$ on every thickening.
The same calculation works at the endpoints of an age mesh
with the orders all multiplied by $(1-u/B_0)_+$: omitted
powers are units at the additional points. Use the finite
detection lists on the divisor and the common strict support
comparison of Proposition~\ref{gs:restriction}, as in
\cite[Appendix D, Saturation of a whole divisor condition]{WT}.
At fixed dilation of the detecting flag the rank error is bounded
by that dilation times the duration and the missing rank. Let
the detection error tend to zero first, then exhaust the strict
support and let $B_0$ increase. Use near full complements at
the two age endpoints. This proves the same independence on
the age interval. Take the saturated reductions of the entire
$\mathcal D_h,K_0,T_P$, so their lengths after division by
duration are unchanged. The first contains the two rectangles at
each lifted entry, the second is killed by the three column
quotients by tensor exactness, and the third still embeds by
the split projection. The lifted $b$ table is independent by
the same unit minors. Apply the two image lower bounds on
these actual local grades and sum their defects as above.

\subsection{Full points, several normals and the whole age interval}
\label{gs:normals}

We include the common lower bounds in some detail. For a
coordinate fibre, or one given by an integral change of coordinates,
the packet of total normal order $b$ is the join of the full
point packets of depth $b$ on it. Indeed the first nonzero
normal coefficient below order $(b-\epsilon)K$ would vanish
to order $\epsilon K$ at every testing point. It is a section
of the restricted line of level $K$, since the normal bundle
is trivial. Take a complete \'etale fibre of a projection by
$m$ times that line, $1/m<\epsilon/2$. Embed the finite
pushforward in a fixed twist of a sum of structure sheaves.
Every coordinate polynomial has degree at most $K/m+O(1)$
and would vanish to order $\epsilon K$ at the base point.
This is impossible. At an integral multiple use the whole
inverse image and test the components separately. For a full
table on $d$ axes at width $b_0\eta I$ use a projection by
$b_0\Theta^{\boxtimes d}$, $b_0$ sufficiently divisible, with
a fibre through zero if required. Its $G!\kappa^d b_0^G$
points, $G=gd$, at depth $\eta$ fill by the interpolation
argument of Proposition~\ref{gs:ordinary}(i). First decrease
the depth and then take lengths to the endpoint. To replace
either of two entries by a common new one use the intersection
of the two nonempty open interpolation conditions at an inner
depth. At a fixed successful level the product of monomials
argument in that proposition extends interpolation to all large
divisible multiples with arbitrarily small depth loss.
Over the geometric special fibre choose the same finite open
conditions, then lift the coefficients and the complete \'etale
fibres in an unramified extension. For an open condition on a
point, cut a transverse zero dimensional complete intersection
inside that open set and lift its entire fibre, so all conjugates
are allowed. Finitely many specified places are handled by the
Chinese remainder theorem. The independent complements and their
projections thus respect the same separate arrows and filtration
endpoints at the specified place.

Take $d$ vertical and horizontal coordinates with matrix widths
$A,C$ in the original units, and set
$M=\diag(\nu A,C)$, $w_i=y_i-x_i$, $Q_i$ the row of this
difference. Let $b$ make $\mathfrak m_0(b\Theta)$ generated
and $b\Theta$ very ample. Choose $r_0>0$ with
$M-br_0\sum_iQ_i^t Q_i\succ0$ and with strict room for the
single point comparisons. This is uniform on the specified
compact ranges since the norm of the sum is two. In ordinary
coordinates filter simultaneously by the orders at $w_i=0$
up to $Kr_0$, retaining the last ideals as one additional piece.
The local power series calculation gives the lattice of lower
sets of exponents. Global sections preserve this calculation.
Indeed the last ideal $\mathfrak m_0^j$ admits a partial resolution
of any fixed length by sums of $-(jb+c)\Theta$ with $c$ in
a finite set. To see this, present the graded algebra
$\bigoplus_{j\ge0}\mathfrak m_0^j(jb\Theta)$ as a quotient of
the polynomial algebra on the chosen generators. At each step
take finite homogeneous generators after fixed ample twists
of the finitely many required coefficient sheaves, and take
degree $j$. The finite pieces use fixed resolutions of the
origin sheaf. Take external products in the independent $w_i$
and truncate beyond dimension $2gd$. After twisting by $KM$
all terms are ample for large $K$ by the chosen strict margin.
Vanishing and the successive exact sequences therefore give
acyclicity of the pieces and of their filtered subquotients,
also on the special fibre.

Consequently at fixed $(t,u)$ the ordinary joint rank fractions
are described by a measure on
$([0,r_0]\cup\{\infty\})^d$ with rectangle masses
\begin{equation}\label{gs:minor}
 \Pr(n_i\le z_i,\ i\in S)
     =\kappa^{-|S|}\det\big(((\nu A)^{-1}+C^{-1})_{SS}\big)^g
                       \prod_{i\in S}F_g(z_i).
\end{equation}
Indeed the finite pieces are monomials times the restricted
line on $w_S=0$. Its Euler characteristic divided by the
ambient one is the indicated principal minor, by completing
the difference rows to an integral unimodular matrix.
On the full set and with total depth $r$ the resulting
absolute length in the vertical normalization of
\eqref{rst:rr}, with ordinary horizontal factor, is
\[
                        \det(A+C/\nu)^g F_{gd}(r).
\]
For separate groups of orders multiply their respective
$F_{g|S|}$ factors. With both axes vertical the corresponding
normal factor is $F_{g|S|}(r)/\kappa^{|S|}$ in vertical depth
units. For one vertical block with another arbitrary set of
positive widths the normal calculation only needs the ample
reserve for the normal directions and for the full point tests.
The latter may be checked first at large tangent width. For
$V[y-x]$ this uses $[y_i]\preceq2[x_i]+2[y_i-x_i]$.

For a partial match on $S$ apply the preceding upper bound
on the active coordinates after Schur elimination on each side.
Explicitly, for complementary indices $R$ clear denominators by
an integer $a$ in
$(x_S,x_R)\mapsto(x_S,[a]x_R+a A_{RR}^{-1}A_{RS}x_S)$.
The two split widths are
$A_*=A_{SS}-A_{SR}A_{RR}^{-1}A_{RS}$ and $A_{RR}/a^2$,
and the isogeny degree restores the free factor $\chi(A_{RR})$.
For the vertical height argument compare the whole active
fibres on a common generic basis of the finite pushforward,
as in Proposition~\ref{gs:restriction}. The height bound on
subcuts uses an auxiliary divisor pulled back from these same
active coordinates. On the horizontal side pull back only the
active variables by $[k]$; clearing the cross block still
uses the fixed $a$, with the integral off diagonal entry
multiplied by $k$. Only $B^{g|S|}$ active lifts occur after
cancelling free factors. Thus the upper fraction for an active
total budget $r$ is the coefficient of \eqref{gs:minor} times
$F_{g|S|}(r)$, since $A_*^{-1}=(A^{-1})_{SS}$ and likewise for
$C$.

For the lower bound take any finite list of simultaneous strict
budgets on subsets and choose depths $z_i>0$ in their interior.
On the common graph $w_i=0$ for all used coordinates take the
vertical full point of physical depth $\epsilon$ and horizontal
rectangles of depths $z_i$ in the used coordinates, with depth
$\epsilon$ in the remaining block. Leave slack $2\epsilon$ in
each budget. At a testing point use $x,y_{\rm free}$ as tangent
parameters. Under $y_i=x_i+w_i$ in the group law, the vanishing
of the rectangle implies the vanishing of the coefficients of
tangent degree below $K\epsilon$ and normal orders
$j_i<K(z_i-2\epsilon)$. Indeed a discarded horizontal monomial
in that coordinate must use the remaining degree on tangent
parameters. A unit change of frame preserves all these lower
bounds. The first nonzero normal coefficient is therefore ruled
out by the full fibre detection above. Thus these rectangles
detect the entire indicated inner normal box. Part (i) transfers
their finite joins at each shrinking cell, where only full
vertical points and external ordinary matrices are used.
For disjoint blocks one can also see independence directly:
projection onto the normal jets is onto by the ample margin,
and the leading coefficients on the graph admit simultaneous
tangent jets of depth $a$ at a fibre whenever the graph
polarization exceeds $a$ times its projection line.
The rectangle of orders $a,z$ factors through normal order
$a+z$ since the corresponding ideal power lies in the sum
of the two coordinate powers. This applies also at the
projection endpoint by an inner approximation.

Every such inner rectangle lifts from the age prefix through
the right endpoint of a sufficiently small cell, using the
same label on that subband. For a spectator flag $A_j$
and age prefixes $G_a\subset G_b$ the two orders of grading
give the same quotient
\[
 \frac{A_j\cap G_b}{(A_{j-1}\cap G_b)+(A_j\cap G_a)}
\]
by modularity, and the packet projections preserve both flags.
Thus the lower bound is for the grade of the actual generated
cut. Integrate at common Lebesgue points of the finitely many
rank measures, which are dominated by the ambient measure.
Equivalently fix an inner table at any proposed limit of cells;
its strict slack rules out a persistent normalized shortfall.
For varying flags use the absolute error sum proved above.
No measurable choice of auxiliary fibres is needed. Finite
unions of inner rectangles exhaust the ordinary probabilities,
since each finite threshold has null boundary. For a single
budget the simplex integral of $\prod F'_g(z_i)$ gives
$F_{g|S|}$, attaining the upper bound. For two already exact
expressions their join and meet both have the respective lower
bounds, and the two lengths sum to the sum of their original
lengths. Hence both are exact. Induction proves all stated
joint formulas, including each compatible spectator interval
by summing its lower bounds over the whole flag.

At a specified place the chosen unramified tables give the
same lower bounds by the unit minors on the special fibre.
The saturated generic cuts contain the locally generated
cuts and have the same lengths. The length comparison for
joins and meets gives the same equalities there. In particular
one may use these tables at every fixed local duration.
Real parameters follow by strict rational interior and exterior
approximation; on the ordinary side each rank difference is
bounded by the ambient dimension change on a common enlargement.
Finally the matching cut generated after grading lies in the
grade of the old one and has the same length by \eqref{gs:mass}.
The same holds for a single label by its product flags.
The grade of the original intersection therefore lies in the
new intersection with its original length, proving
\eqref{gs:tangent} after grading. This finishes the proof of
Proposition~\ref{gs:matching}.
\subsection{Average cost for one measurement}

\begin{proposition}\label{gs:cost}
On a band of fixed short length $\ell$ with $N=\inf\nu$ and
$\sup\nu\le2N$, take ages $[0,h]$, scalar width $\ell h$ and
$\lambda\ge\sup\nu$ constant. Use $L=v\Theta$, $H=c\Theta$,
$v\asymp B_*M_0h$, $c\asymp Nv$ and
$0<D_1\le T$, $D_1\asymp T\asymp M_0Nh$.
Fix the ratios and $M_0$, with $B_*$ large enough for the
depth margins. For the whole target length $R$ one has
\[
  \frac1{D_1}\int_{T-D_1}^T\frac{f(\mathcal D(e))}{R}\,\dd e
                   \ll Nh .
\]
The constant is independent of the band position, thickness,
repetition and number of inactive axes. This includes a measured
width $3v$ with the same horizontal range.
\end{proposition}

\begin{proof}
We apply the argument of \cite[Appendix D, Average cost of a
single test]{WT} with the complete fibres just constructed.
Fix a projection by $m\Theta$ and compose with coordinate
$r$th powers on $\PP^g$, $r>1+\sup c/(Nv)$ integral.
A general \'etale fibre off the coordinate hyperplanes consists
of $r^g$ fibres of the first projection. Take all inverse images
$\Sigma_q$ under $[q]$, $q$ a power of two. Put
$b_q=v/(mq^2)$ and $R_q=(\sup\nu)b_q$. Each subtable fills the
vertical axis in direct sum on every prefix by interpolation
from below and $q^{2g}g!\kappa m^gF_g(b_q)=\chi(L)$.
Use the whole table at fixed vertical depth $b_q$, charging
only $\lambda u+z\le e$ to form $J_q(e)$. If $R_q\le D_1/4$
and $e+R_q\le T$, then
\begin{equation}\label{gs:dyadic}
           \mathcal D(e-R_q)\subset J_q(e)
                                 \subset\mathcal D(e+R_q).
\end{equation}

For the first inclusion increase the horizontal line on
$\nu_0\le\nu\le\nu_1$ to $H'=(r-1)\nu_0 L$ and write
$b'=b_q\nu_0/\nu_1$, $t'=e-R_q$. At each label intersect
$\mathcal D(t')$ with $\mathcal P_P(t'+\nu b')$ and the
column over $Y(P,b')$. By \eqref{gs:tangent} on the original
age interval, subtracting the single point triangle outside
the column gives at least $\E[F_g(b')F_g(j)]$, where
$j=(t'-\lambda u)_+$. Indeed with $F=F_g$ and $d=\nu b'$,
\[
  \left(\int_0^j-\int_d^{j+d}\right)
        F'(x)F(j+d-x)\,\dd x=F(d)F(j)
\]
by integration by parts, and both contributions are zero
for $t'<\lambda u$. These intersections lie in the allowed
prefixes of $J_q(e)$. They are independent by
\S\ref{gs:normals}: on the graph
$\nu L+H'\succeq r\nu_0 L\succeq\nu b'(rmq^2\Theta)$.
Decrease $b'$ slightly for a strict margin. The containing
rectangles interpolate in each shrinking cell, and their graded
ranks exhaust their individual lengths on the subband. Summing
gives $\chi(rL)(\nu_0/\nu_1)^g\E F(j)$, approaching the whole
length $\E[\nu^{-g}\chi(\nu L+H')F(j)]$ under refinement.
Project back by the transpose of multiplication by a residual
section nonzero at each member of a fixed target list. This
maps onto its jets and cannot increase the absolute defect.
The $J_q(e)$ pieces extend across the band since $\lambda,e$
are constant. Refine and exhaust the lists. The other inclusion
in \eqref{gs:dyadic} follows from the budget.

Let $B$ be the neutral space of Taylor coefficient indices of
total degree below $KT$ at horizontal level $K$ and $B(z)$ the
prefix of depth $z$, zero for $z\le0$. For the vertical slot
$V$ including all unused factors put
\[
 \mathcal S=(V\otimes B)^{\oplus r^g},\qquad
 C_e=\left(\bigvee_{0<u\le h} V_{\le u}\otimes
                          B(e-\lambda u)\right)^{\oplus r^g}.
\]
The source and flag are independent of $q$ and
$|\mathcal S|/R=r^gF_g(T)/\chi(H)$ is bounded. Each coefficient
grade uses one prefix. The neutral source bound at width $\ell h$,
the prefix estimate of \cite[(6.2), \oasource{889}{889}{lines~44503--44508}]{OA}
and lower semicontinuity give $0\le f(C_e)\ll Nh|\mathcal S|$.
In each copy decompose $V$ by its subtable. On the component
at $P$ send the coefficient indices to the Taylor rows at $P$.
The sum of the branch graphs gives a meromorphic arrow $g_q$
with $g_q C_e=J_q(e)$.

The points have $\widehat h_\Theta(P)\ll q^{-2}$. Their common
normal field has degree polynomial in $q$, by adjoining $X[q]$
and one lift of each fixed point and conjugate. It is unramified
outside a fixed set by good reduction and the dyadic choice.
The local different bound $e_v-1+v(e_v)$ gives logarithmic root
discriminant $O(\log(2q))$. Use level $nv$ and depth $b_q/v$ on
the fixed polarization and multiply the ordinary row budget by
$v$. Age and field are charged on the original slot. By
Proposition~\ref{gs:restriction},
\begin{align*}
 \frac{f(Y(P,b_q))}{|Y(P,b_q)|}
 &\ll N\{h\log(2q)+v\widehat h_\Theta(P)
        +b_q(\widehat h_\Theta(P)+\log(\exp(1)v/b_q))\}\\
 &\ll Nh\log(2q).
\end{align*}
Only the original point field enters for whole inverse images.
At horizontal level $Kc$ the relative order $T/c$ is bounded,
so the Taylor graph costs $O(cF_g(T))$ by the row estimate
on fixed smooth charts. Submodularity on the sum of branch
graphs and the tensor degree formula give
\[
 p(g_q)=f(\operatorname{graph}g_q)-f(\mathcal S)
                     \ll|\mathcal S|Nh\log(2q).
\]
This adds the costs of individual branches, which may use
different local bounds. Unused factors multiply lengths on both
sides. Proposition~\ref{gs:return} gives the estimate on the
whole associated graded. Take the least allowed dyadic $q_j$
with $R_{q_j}\le 2^{-j}D_1/4$, so $\log(2q_j)\ll1+j$.
The summation inequality of \cite[\oasource{888}{888}{lines~44484--44501}]{OA}
applied to \eqref{gs:dyadic} bounds the mean by a constant times
$\sup_e f(C_e)+\sum_{j\ge0}2^{-j}p(g_{q_j})\ll RNh$.
\end{proof}
\section{Neutral sections and a fixed quaternionic frame}\label{nf:main}

We use the auxiliary elliptic curve $M:y^2=x^3-x$ and finitely many
polarized abelian varieties over $\Qbar$. They may include a product of
Weil restrictions. We distinguish the auxiliary type even from a
factor isomorphic to $M$. A mark of type $X$ is a variable in the division
tower of $X$. Its size is $g_X=\dim X$. We use real symmetric width
matrices within a type, rational for constructions with sections.
For a row $x$ of marks of one type write $[x]=x^t x$.
Our convention for products of paths is $vu=v\circ u$.
A column from $M$ to $X$ will be a section functor on two marks with a
prescribed rule for taking traces. No homomorphism $M\to X$ is needed.

The two conclusions of this section are Proposition~\ref{nf:frame},
which fixes the columns before local evaluation, and
Proposition~\ref{nf:coordinates}, which identifies the matrices read
with those columns. We specify the inputs from the arithmetic construction.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item We work in the neutral category with the separating data used in
Proposition~\ref{gs:boundary}. The exact tensor product multiplies lengths,
the length is faithful, and the category admits completion in rank distance.
We retain the division towers, the ordinary models, the separating data,
the old tests and the finite local diagrams under the strong extensions
of \cite[Theorems 8.21 and 8.30, \oasource{857}{857}{lines~43713--43719}]{OA}.
Use the ordinary models of a fixed auxiliary $E/\Q$ and of $M$
as in Section~\ref{rz:section}. The construction in
\cite[Theorem 8.2(1) and Proposition 8.39]{OA} provides the
unit labels on these two types. We use at $M$ the same four tests
$1,\mathrm i,\mathrm j,\mathrm k$ throughout.
\item The application of Proposition~\ref{gs:boundary} is to a diagram
$Y(T)$ of length $\det(T)^r$ on all powers of $X$, with the original
section action, compatible identifications at block sums and the complete
Koszul sequences. We need it for \emph{each} $r=g_X,g_X-1,\ldots,1$,
with any previously fixed neutral tests retained. The construction of
its inputs at the smaller exponents is given below.
\item For the local comparison we use the ordinary model in the same
system, including the integral coordinates at the good places, the
restriction of neutral objects and the local maps on the shrinking
intervals of \cite[Lemma 9.21]{OA}. The model comparison needed for the
geometric endomorphisms is made explicit in
\S\ref{nf:residue}.
\end{enumerate}
Here and below a simultaneous limit is taken over finite requests.
One first includes the entire diagram involved in a request, with
the arrows and the products used to test it. The directed system of
requests allows arbitrarily divisible levels and arbitrarily accurate
approximations at the same time. In a rescaled rank limit we tensor a
whole diagram by a neutral coefficient of the required length. For
external copies we take separate copies of that coefficient. Thus the
normalization of a product is the product of the normalizations. A
rescaling of one diagram alone need only commute with tensoring by
fixed old objects. This is the distinction in the limit construction of
\cite[\S\S5.9 and 8.7]{OA}.

\subsection{Extension and positivity of section functors}\label{nf:extension}

A width $W$ specifies a rigidified line $\mathcal L_W$. On level $m$
the class of $[x]$ is the pullback of the polarization by $mx$. The
theorem of the cube gives additivity of these classes. A symmetric
line of class zero is killed by pullback under doubling, and the
rigidification makes the resulting identifications unique. All diagrams
with finitely many rational rows can therefore be formed at a common
level. We call a set of widths a domain if it is nonempty and stable
under addition of nonnegative diagonal widths.

\begin{lemma}[Extension in arbitrary dimension]\label{nf:extensionlemma}
Let $F$ act linearly on the lines of a domain $\mathcal D$ and all
their section maps, with values in an abelian category. On each axis
of dimension $d$ fix $d+1$ generating sections of a sufficiently ample
power of the polarization. Suppose the associated augmented Koszul
sequence is exact at every starting line in $\mathcal D$.
Let $\mathscr P$ be the closure of the domain lines under finite sums,
summands, extensions and cokernels of subbundle inclusions between
members. Then $F$ extends uniquely up to natural isomorphism to an
exact functor on $\mathscr P$, and has a canonical left exact
extension $F^0$ to all bundles. The following properties hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\mathscr P$ contains $\mathcal L_{W+H}$ for $W\in\mathcal D$
and every positive definite width $H$. A bundle belongs to $\mathscr P$
after a sufficiently large diagonal twist.
\item Natural transformations and their pointwise short exact sequences
extend from the domain lines to $\mathscr P$. External products extend
separately in every variable.
\item Each real additive invariant gives an Euler polynomial $P(W)$
agreeing with its values on positive lines. For a row $x$ of type $X$,
\[
              u(x)^{g_X+1}P=0,\qquad u(x)=\partial_{[x]} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We give the argument of \cite[Theorem 8.7]{OA} and
\cite[Lemma C.1]{WT} in the
form needed here. Work in the ind-category of a small model of the
target. On a product of basic affine opens, let $f$ be the product of the
sections inverted, of degree $D_f$. Use the localization
$\varinjlim_n F(W+nD_f)$ with transition $f$. An arrow on the open
extends after multiplication by a power of $f$ at a common finite level.
Every bundle on this affine open is a summand of a sum of copies of
one invertible sheaf. Thus the localization is defined on all bundles
there and is exact, since the sequences split on this affine open.

Take the total \v Cech complex for the basic covers on all axes.
Its augmentation on a domain line is a quasi-isomorphism. In fact
one can replace each generating section by any positive power with
the corresponding changes in the shifts. The Koszul complex is the
cone, up to shift, of multiplication by that section between the
complexes for the remaining sections. The resulting quasi-isomorphisms
compose. Use a common power $n$, totalize over the axes successively
and pass to the exact filtered colimit. This explains why full Koszul
exactness is used. Vanishing in positive degree and membership of $H^0$
in the original target pass to the defining operations of $\mathscr P$
by the long exact sequence. The resulting $H^0$ is exact on $\mathscr P$.
Embed an arbitrary bundle as a subbundle in a sum of sufficiently high
diagonal twists of a fixed domain line, then embed its quotient in a
similar sum. This realizes $H^0$ as a finite kernel in the given target.
The same localization recovers any exact extension on $\mathscr P$,
since tensoring a basic Koszul sequence with an object of $\mathscr P$
gives intermediate images in $\mathscr P$ by successive cokernels
from the left. It also recovers the transformations. Pointwise short
exactness propagates by the diagram lemma for short exact sequences
and by passage to summands. On split lines the assertion for external
products follows from K\"unneth for the spaces of maps and then from
uniqueness, one variable at a time.

For clarity, a bundle $V$ which is a retract in the derived category
of a bounded complex of positive bundles in degrees $[-i,0]$ is positive.
For $i>0$, embed its leftmost term $W$ in copies $T$ of a high diagonal
twist of $W$ with $\operatorname{Ext}^i(V,T)=0$. The map from $V$ lifts
to the fibre of the map of complexes to $T[i]$. In this fibre the first
differential has the embedding $W\to T$ as one component. Its quotient
is positive, so cancellation shortens the complex with the retraction
retained. This proves the assertion by induction. If the dimension of
the product is $n$, a partial resolution
\[
       0\longrightarrow K\longrightarrow P_n\longrightarrow\cdots
          \longrightarrow P_0\longrightarrow V\longrightarrow0
\]
by positive bundles suffices, since the obstruction to a retraction
lies in $\operatorname{Ext}^{n+1}(V,K)=0$. Successive global generation
of sufficiently high twists and a common twist of this resolution give
the assertion for arbitrary $V$.

For a positive definite increment, work at a high division level with
a fixed very ample product line $H_0$ in level coordinates. The pullback
$L$ of the increment has $L\otimes H_0^{-(n+1)^2}$ regular with respect
to $H_0$. The further subtractions by at most $n$ copies still leave an
ample class, since the given matrix grows as $m^2$. Use vanishing for
ample lines on an abelian variety. At each evaluation of a regular
bundle the kernel becomes regular after twisting by $n+1$ copies of
$H_0$. Indeed multiplication by nonnegative powers of $H_0$ is
surjective on sections by regularity, and the other vanishings follow
from the cohomology sequence and ample vanishing for $H_0$. Thus the
terms $P_j$ for $L$ are sums of $H_0^{(n+1)^2-j(n+1)}$. Tensor with
the domain line and apply the retract argument.

Finally the inclusion into all bundles induces an isomorphism on
$K_0$. Extrapolate the classes of high diagonal twists back to zero,
using the $(d+1)$st difference relation on an axis of dimension $d$
given by its Koszul sequence. Common high twists give additivity, and
the same relations down to zero in the two categories give the inverse
identities. In the full category a generating tuple pulled back along
any rational row gives the same difference relation for the corresponding
square, with an arbitrary positive rational step after passing to a
divisible level. Interpolation along a basis of rational squares gives
a polynomial on the width space. On any rational grid use a common
step in each coordinate and the fixed degrees to compare with the
interpolant at integer steps. The degree assertion extends to real
squares by continuity.
\end{proof}

\begin{lemma}[Positive differences]\label{nf:positive}
Assume length is nonnegative and additive. Wherever the full Koszul
sequences for generating tuples hold at all forward translates, every
iterated difference of length in their directions is nonnegative.
On a domain of exact extension this gives nonnegative mixed derivatives
of $P$ in positive semidefinite directions. For the left exact
extension, length is nondecreasing and convex on every rational
square ray. If it is affine on such a ray and its forward translates
in the domain, the entire Koszul sequence in that direction is exact.
\end{lemma}

\begin{proof}
Let $s_1,\ldots,s_k$ generate a line of increment $H$ and let $V_j$
be the degree $j$ forms in $z_1,\ldots,z_k$. Multiplication by
$s=\sum z_i s_i$ gives a monomorphism
\begin{equation}\label{nf:formal}
   F(W)\otimes V_{j-1}\ \longrightarrow\ F(W+H)\otimes V_j .
\end{equation}
Here tensoring by a finite vector space means taking copies. Indeed,
on the kernel the coefficient maps $v_\alpha$ satisfy
$s_i v_\alpha=-\sum_{h\ne i}s_h v_{\alpha+e_i-e_h}$, with missing
indices zero. The $i$th exponent increases strictly, so $s_i^j v_\alpha=0$.
All monomials of degree greater than $k(j-1)$ kill $v_\alpha$, and the
joint monomorphism for the $s_i$ gives $v_\alpha=0$. Dividing lengths
by $\dim V_j$ and letting $j$ increase proves monotonicity.
The cokernel of \eqref{nf:formal} retains every exact Koszul sequence
available on both rows, by the long exact homology sequence. Iterate
with independent variables and let the ratios
$\dim V_{j-1}/\dim V_j$ tend to one to obtain the difference assertion.
Positive rational step sizes give the derivative statement, first
inside the cone and then on its boundary by continuity.

For a left exact functor the first two terms of a generating Koszul
sequence are exact since the corresponding sequence of bundles is
locally split. In the cokernel of \eqref{nf:formal} the $s_i$ still
give a joint monomorphism. For if $s_i v=s u_i$, injectivity of $s$
gives $s_i u_h=s_h u_i$, hence $u_i=s_i u$, and then $v=su$.
One may do this on the pullback along the quotient map, where the
$u_i$ are unique. A second formal multiplication is therefore
injective, proving convexity on taking lengths twice.

For the last assertion apply both multiplications to the whole Koszul
complex, with the starting width increased by $H$ each time. With
degrees $j,k'$ the second cokernel has term lengths
$o(\dim V_j\dim V_{k'})$ by the zero second difference. Both
multiplications are null homotopic on the corresponding complexes.
Contraction with the vector of variables gives the homotopy, also on
the first cokernel with a new set of variables. The long exact sequence
for the second monomorphism now bounds every homology length of the
first cokernel, divided by $\dim V_j$, by a quantity tending to zero.
In the first long exact sequence the original homology, repeated
$\dim V_{j-1}$ times, is a quotient of the adjacent cokernel homology.
It consequently has length zero. These arguments use only forward
translates in the given domain.
\end{proof}
\subsection{Closed paths and positive forms}\label{nf:paths}

We make a numerical calculation first. It applies both to the
polynomials obtained by separating exchangeable positions below and
to actual external products at a fixed evaluation. A test has an
input $a$ of type $A$ and an output $b$ of type $B$. Its polynomial
on the two diagonal entries is homogeneous of degree $d=g_A$, with
coefficient one at the $d$th power of the input. We also allow the
identity test, with both ends equal to a single ordinary mark $c$ of
length $C^{g_A}$. Each finite list of tests, including repetitions,
has a polynomial in the widths of all its marks. Assume the following
rules.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Relabelling gives the same polynomial. On a split width the
polynomial factors over the separated lists, even when the widths
within those lists are mixed.
\item The square derivative bounds of Lemma~\ref{nf:extensionlemma}
and the mixed positivity of Lemma~\ref{nf:positive} hold. With an
old diagram $P$ present we require positivity near the old width after
padding by zeros on the new marks and adding positive semidefinite
widths, with boundary values taken by continuity.
\item Put $\tau_a=u(a)^{d-1}/(d-1)!$. The numbers
$\lambda_a=\tau_a u(a)P_{ab}$ and $\lambda_b=\tau_a u(b)P_{ab}$,
computed on the individual test, are positive. For an isometry column
with diagonal length $A_0+B_0$ both are one. Constant zero outputs
will be treated separately.
\end{enumerate}
The second rule includes positivity of order zero. It implies that
each test has exactly $2d$ occurrences in every monomial, counting a
diagonal entry twice and a mixed entry once at each end. Indeed,
scale both its marks by $s>0$. At a positive definite width, bound
the entire matrix from above by a diagonal one and apply the same
congruence to that bound. The resulting polynomial is between zero
and $C s^{2d}$ for all $s>0$. Comparison at zero and infinity proves
the assertion, which extends by polynomial identity. For an old
diagram use an upper bound split between old and new marks.

For two marks of the same type write
$e(x,y)=u(x-y)-u(x)-u(y)$. This operator is symmetric bilinear.
For a path $w$ let $(a'_i,b'_i)$ be the ends of its successive steps
in the order traversed. The factor $\tau_i$ always belongs to the
original input, also on a reversed step. Use fresh external positions
for all steps and put
\begin{align}
 t(w)&=-\left[\prod_i\tau_i\prod_{i=1}^l e(b'_i,a'_{i+1})
                                  P_{\rm tests}\right]_0 ,
              &&a'_{l+1}=a'_1, \label{nf:trace}\\
 \mathcal W_w(x,y)P
   &=\left[\prod_i\tau_i\,e(x,a'_1)
          \prod_{i<l}e(b'_i,a'_{i+1})\,e(b'_l,y)P_{\rm ext}\right]_0 .
                                                    \label{nf:open}
\end{align}
In \eqref{nf:trace} the path is closed. In \eqref{nf:open} it runs
between old marks $x,y$. The brackets set the new rows and columns
to zero after differentiation. The symbol $*$ reverses a path. The
trace is cyclic and invariant under $*$, and
$\mathcal W_{w^*}(y,x)=\mathcal W_w(x,y)$. Set $t(1_A)=2g_A$ and
$\mathcal W_{1_A}(x,y)=e(x,y)$. These conventions allow insertion of
an ordinary mark at any junction, since the $st$ coefficient in
$u(c+sx+ty)^{d+1}=0$ gives
\begin{equation}\label{nf:insert}
 \frac{u(c)^{d-1}}{(d-1)!}\,e(x,c)e(c,y)
          =\frac{u(c)^d}{d!}\,e(x,y),\qquad d=g_{\mathrm{type}(c)} .
\end{equation}
The last derivative exhausts $c$ and contributes one by the split rule.

\begin{proposition}[Trace algebra]\label{nf:algebra}
Real paths modulo the radical of
$\langle v,w\rangle=t(w^*v)/2$ form a category of quaternionic
matrices, of size $g_B$ by $g_A$ from $A$ to $B$. Reversal is conjugate
transpose and $t=2\operatorname{Re}\operatorname{tr}_{\HH}$. In
particular the pairing has rank at most $4g_Ag_B$. For any paths $w_i$
ending at the same type, starting at the types of old marks $x_i$,
\begin{equation}\label{nf:gram}
       -\tfrac12\big(\mathcal W_{w_j^*w_i}(x_i,x_j)P\big)_{ij}
                                      \succeq0 .
\end{equation}
It factors through the same radical, also after positive derivatives in
the old widths.
\end{proposition}

\begin{proof}
To join a test traversed from $a'$ to $b'$ to the mark $x$, apply
$\tau_a u(x-a')/\lambda_{a'}$ and keep the new mark
$X=\lambda_{a'}b'$. With new rows finally put to zero this operation
leaves the old polynomial unchanged. If we read $e(X,y)$ as well,
it gives $\mathcal W_w(x,y)$ for the single step. In fact $\tau_a$
leaves two occurrences. In the first calculation only $u(a')$ in
$u(x-a')$ can contribute, and in the second only $e(x,a')$ can
contribute. Apply these operations along disjoint paths from $x_i$
and $x_j$. Reading one bracket between their ends gives the open
operator for $w_j^*w_i$, by eliminating steps in reverse order.
Unused paths disappear by the first calculation.

Make $N$ copies of each path, with terminal marks $X_{ih}$. After all
the joins, apply the positive derivative
$u(\sum_{i,h}c_iX_{ih}/N)$ for arbitrary real $c_i$. Cross terms for
distinct copies give the form in \eqref{nf:gram}. The terms involving
a single copy twice contribute $O(N^{-1})$ in total, since all other
paths can be deleted. This proves \eqref{nf:gram} by passage to the
limit and linearity in the paths. The proof also works after positive
derivatives on the old diagram. Taking every $x_i$ equal to one ordinary
mark of width one gives the trace pairing. The remaining power at that
mark is $C^{g_A-1}$, so evaluation at one is the same as applying its
$\tau$ at zero. Thus $t(v^*v)\ge0$. Cyclicity and reversal show that
the radical is closed under the involution and under composition on
both sides.

We give a dimension argument using only polarization. Polarizing
$u(x)^{d+1}=0$ completely on $2d+2$ ends of a type of size $d$ says
that the sum over all perfect matchings of the products of the
brackets is zero. Indeed every matching occurs with the same nonzero
coefficient. For a formally self-adjoint path combination $b$ at that
type, use $d$ copies of $b$ and two free ends $x,y$. Insert the internal
brackets and the factors $\tau$ before setting the new rows to zero.
Each matching consists of one chain and some cycles. A chain through
all $d$ paths gives $\mathcal W_{b^d}$ and there are $2^d d!$ such
matchings. Each other term is $\mathcal W_{b^i}$ for $i<d$ times a
product of $-t(b^k)$, by the split rule. In particular there is a
monic real polynomial $h_b$ of degree $d$ with
\begin{equation}\label{nf:chain}
                   \mathcal W_{h_b(b)}(x,y)P=0 .
\end{equation}
The same argument closes the two free ends through an arbitrary
additional path $w$ and gives $t(w h_b(b))=0$. Hence $h_b(b)=0$ in
the quotient. Each self-adjoint class has a self-adjoint representative.

For $v$ in the radical take $b=v^*v$. Every closed factor just described
vanishes. Thus $\mathcal W_{b^d}$ is zero, even with arbitrary paths
adjoined at either end. In the real inner product space obtained by
quotienting \eqref{nf:gram} by its null vectors, left composition has
formal adjoint given by reversal, so preserves the null space. The
self-adjoint operator for $b$ has zero $d$th power. To see that it
vanishes, increase the exponent to a power of two and descend using
$\|b^k z\|^2=\langle b^{2k}z,z\rangle$. Then $v$ acts by zero.
This proves the assertion on open paths without assuming that it
follows from the closed trace calculation.

For each self-adjoint projection $p$ apply the same matching identity
to $d+1$ copies and no free ends. Every cycle contributes $-t(p)$.
A new two-ended path either closes on itself or is inserted in one
of the existing joins in one of two orders. This gives
\[
                    \prod_{j=0}^d(-t(p)+2j)=0 .
\]
Thus a nonzero projection has trace at least two. Each identity
decomposes into finitely many minimal orthogonal projections. Every
self-adjoint element of a minimal corner is real scalar. Indeed,
by \eqref{nf:chain} its powers span a finite dimensional space containing
the corner identity, and left multiplication there is self-adjoint
for the trace pairing. Its spectral projections are polynomials in
the element and hence belong to the corner.

In a minimal corner $p$ every nonzero $x$ has $x^*x$ and $xx^*$ equal
to the same positive multiple of $p$, by trace. The skew elements
therefore have negative scalar squares and orthogonal skew units
anticommute. Two such units $i,j$ give the four independent elements
$p,i,j,ij$. A further perpendicular unit would anticommute with
$i,j,ij$ and commute with $ij$, which is impossible. The corner is
$\R,\C$ or $\HH$. Between two minimal projections any nonzero arrow
normalizes to an isometry by the same calculation. Grouping equivalent
projections and choosing these isometries to a representative gives
matrix units. A class whose minimal trace is $2m$ thus acts by $m$
copies of its ordinary matrix representation over a subalgebra of
$\HH$. The trace is $2m$ times the real matrix trace, since off-diagonal
entries and skew elements have trace zero. At object $A$ the total
quaternionic dimension is $t(1_A)/2=g_A$. This proves the proposition.
\end{proof}

\subsection{The determinant and the domain of exactness}\label{nf:domains}

We will use a fixed type $X$ of size $g$ and the elliptic type $M$.
Besides ordinary inputs, allow similarities within either type,
with $q^*q=\nu I$ and length
$(A+\nu B)^d$ at a split position of input size $d$, and columns
$M\to X$ with $q^*q=1$ and length $A+B$. We assume exactness on the
split domains $A+\nu B>0$ and $A+B>0$, respectively. The numerical
argument needs mixed positivity near the width $D_0$ with all inputs
one and outputs zero. The split domains give this by subtracting a
small diagonal and using Lemma~\ref{nf:extensionlemma}. We can include
ordinary blocks with one input and several outputs $q_j$ in the real
span of available forward words. For these we require positivity near
$D_0$, unit leading input coefficient, derivative
$t(q_j^*q_j)/2$ at each output there, and the same two-step trace with
$q_j^*$ as for the corresponding separate word combination. We allow
fixed points of constant length one. Fixed positive factors in the
lengths are divided out.

Write $R$ for substitution of the free input at each input mark, its
image by $q$ at an output, and zero at a fixed point. Define
\[
       \Phi(W)=R^*\,\diag(W_X\otimes I_g,W_M)\, R .
\]
For a quaternionic Hermitian matrix $\det_{\HH}$ denotes the Moore
determinant, normalized to be the product of its real eigenvalues.
On the positive cone it is the positive square root of the determinant
in the complex representation.

\begin{lemma}[Substitution]\label{nf:determinant}
Under the rules of \S\ref{nf:paths}, with all four units available at
$M$, the Euler polynomial is
\begin{equation}\label{nf:moore}
                             P(W)=\det_{\HH}\Phi(W).
\end{equation}
The same formula applies after joining new tests in the forward
direction by taking the leading coefficient in the squares of the
differences between successive marks.
\end{lemma}

\begin{proof}
In the path category define the rectangular blocks $H_W(x,y)$ by
\[
    -t\big(vH_W(x,y)\big)=\mathcal W_v(x,y)P(W).
\]
They exist by Proposition~\ref{nf:algebra} and the nondegenerate trace
pairing on the quotient. The resulting block matrix and all its positive
derivatives are positive semidefinite. Indeed \eqref{nf:gram} tests
its form against arbitrary rows in each simple matrix algebra by taking
one row of each $w_i$ in that block. Positivity over $\R$ or $\C$
persists on extension to $\HH$ by diagonalization. In particular
$t(H_W(x,x))/2=u(x)P(W)$.

At $D_0$ the submatrix on the inputs is the identity. Its diagonal
entries follow from \eqref{nf:insert} and the off-diagonal entries
vanish by the even occurrence count. For a single output $b=qa$,
the block $H_{D_0}(b,a)$ is $q$ by closing the test with $v$.
In the case of several outputs use the two specified readings to
compute the squared norm. In either case we obtain
\[
 t\big(H_{D_0}(b-qa,b-qa)\big)
       =t(q^*q)-2t(q^*q)+t(q^*q)=0 .
\]
Here we extend the form by left matrix multiplication. Thus $b-qa$
is a zero row. A constant mark is a zero row by the diagonal derivative.
They remain zero on an open set just below $D_0$ by monotonicity of
$H$, hence everywhere by polynomial identity. With $K_W$ the input
submatrix, we have
\begin{equation}\label{nf:derivative}
   H_W=R K_W R^*,\qquad K_{D_0}=I,\qquad
   \dd P_W(B)=\operatorname{Re}\operatorname{tr}_{\HH}
                                      (K_W\Phi(B)).
\end{equation}

Join a new test with marks $a_j,b_j$ to a previous row $x_j$ of its
input type by $L_j=[a_j-x_j]$, with $d_j$ its input dimension. Use
successive joins and extract the coefficient
\begin{equation}\label{nf:top}
   \widehat P(W)=[N_1^{d_1}\cdots N_l^{d_l}]\,
                      P_{\rm all}\big(W+\textstyle\sum_j N_j L_j\big).
\end{equation}
On old widths this is $P$, also with old open operators applied.
Indeed the last test needs $2d_l$ occurrences, all of which must
come from its input square. Delete that test and continue backwards.
The highest coefficient of $H$ remains positive on positive definite
widths by taking the corresponding limit. The original zero rows
persist, and the derivative in each $L_j$ now vanishes by the square
degree bound. Its trace being zero, $a_j-x_j$ is a zero row. Thus
\eqref{nf:derivative} holds for \eqref{nf:top} with the substitutions
$a_j=x_j$, $b_j=q_jx_j$. In particular the polynomial factors through
the enlarged map $\widehat\Phi$. Its square degree bounds are unchanged.

Let $\mathcal B\subseteq M_g(\HH)$ be the real algebra generated by
the similarities on $X$. It is closed under $*$ because a similarity
has $q^*=\nu q^{-1}$ and its inverse is a real polynomial in $q$.
Let $V$ be the sum of the $\mathcal B q\HH$ for the given columns.
With $n$ free $X$ inputs and $l'$ free $M$ inputs, attach a finite
list of words separately to each free input. The real spans of the
resulting rows can be made exactly
\[
    X:\ (a,b),\quad a\in\mathcal B^{1\times n},\quad b\in V^{l'},
    \qquad M:\ (0,c),\quad c\in\HH^{1\times l'} .
\]
Only finitely many words are needed since these spaces have finite
dimension. In this construction scaling an input and its descendants
still gives degree twice the input dimension, by subtracting the
occurrences used in \eqref{nf:top}.

On this image write the polynomial as $Q$. Every positive definite
matrix there admits the factorization
\[
 \begin{pmatrix}A&C\\ C^*&B\end{pmatrix}
  =\begin{pmatrix}U&V_0\\0&Z\end{pmatrix}^{\!*}
   \begin{pmatrix}U&V_0\\0&Z\end{pmatrix},\qquad
 U=A^{1/2},\quad V_0=A^{-1/2}C,\quad
 Z=(B-C^*A^{-1}C)^{1/2}.
\]
The rows belong to the indicated spans, by polynomial interpolation
on the spectra and stability of $V$ under $\mathcal B$. Multiply the
$n+l'$ row squares by separate variables. The total degree $gn+l'$
and the individual upper bounds $g,1$ force the unique multidegree
$(g,\ldots,g,1,\ldots,1)$. The last $l'$ rows exhaust all $2l'$
occurrences from the $M$ inputs and their descendants. Therefore
$V_0$ can be deleted from the other rows. We get
$Q(\diag(A,B-C^*A^{-1}C))$, which factors by the split rule after
deleting unused joins. For $M$ the same degree argument in every
orthonormal basis gives the ordinary Moore determinant.

For the $X$ factor write
$\mathcal B=\prod_\alpha M_{h_\alpha}(D_\alpha)$ with
$D_\alpha=\R,\C,\HH$ and representation multiplicities $m_\alpha$,
so $\sum h_\alpha m_\alpha=g$. Use the corner decomposition in the
proof of Proposition~\ref{nf:algebra}. In arbitrary orthonormal bases
of the blocks of sizes $nh_\alpha$, select $h_\alpha$ diagonal places
in each block. An arbitrary positive diagonal on these places is a
single row square over $\mathcal B$. Hence the total degree in the
selected places is at most $g$, since their positive values vary
independently. For every monomial the average over the selections
is $gn/n=g$ when $n>0$, so every selection attains equality.
Apply this to two independent copies, including their joins. On
the doubled set of places, exchanging a selected and an unselected
place forces the exponents to be equal within each block. On split
diagonals the polynomial is the product of the two individual
polynomials in disjoint variables. Any pair of monomials occurs
without cancellation, so the original polynomial has a single
monomial in these bases. Its value and its first derivatives at the
identity in \eqref{nf:derivative} give coefficient one and block
exponents $m_\alpha$. This proves the determinant formula on the
$X$ factor. An empty factor contributes one. The Schur identity
and polynomial continuation prove \eqref{nf:moore}. In particular,
for arbitrary further joins the triangular change replacing each
new free input by its difference from the previous row gives
\eqref{nf:top} with precisely the stated substituted determinant.
\end{proof}

\begin{lemma}[Transfer of exactness by forward joins]\label{nf:shift}
Assume the hypotheses of Lemma~\ref{nf:determinant} for a diagram
and for its external products with the required auxiliary tests, now
with actual section actions on their split domains. Adjoin finitely
many forward tests with input $a_j$ joined to an earlier rational row
$x_j$, output $b_j$ and $q_j^*q_j=\nu_j I$, where $\nu_j>0$ is
rational. Write $\sigma$ for the rows after substitution and joining.
Let $\mathcal R$ be the real span of the widths
\[
  [b_j]-\nu_j[a_j],\qquad
  z^t v+v^t z\quad(\sigma(z)=0,\ \text{$z,v$ of the same type}).
\]
In the first list use only the auxiliary tests. At any rational old
width $D$ admitting a decomposition on the enlarged set of marks
\begin{equation}\label{nf:admissible}
    D=\eta I_{\rm old}+P_++R_0,\qquad
    \eta>0,\quad P_+\succeq0,\quad R_0\in\mathcal R ,
\end{equation}
the left exact extension is exact on the generating Koszul sequences
and has length \eqref{nf:moore}, with the original normalization.
A finite complex of such functors, with fixed shifts and section
natural differentials, exact on a sufficiently high split diagonal
tail, is exact at a common width where each shifted term satisfies
\eqref{nf:admissible} for its own diagram.
\end{lemma}

\begin{proof}
We first give the count of copies needed along a square $L$ of input
dimension $d$. Suppose all strictly positive coefficients are in the
exact domain with the other widths fixed. To change $tL$ to $NL$,
$0<t<N$, choose $\delta>0$ with $k=t/\delta$, $n=N/\delta$ integral,
$k>d+1=e$. At a common level take $d+1$ generating sections of
$\delta L$ pulled back from the input variety and use $V$ for their
formal span. Write $M_j$ for the value at $j\delta$. The last
Koszul arrow at successive steps gives
$\Sym^{n-e}V\otimes M_e\twoheadrightarrow M_n$.
In an affine chart of $\PP(V)$ use a grid of $m$ different values
per variable, with representatives $\ell_\alpha$, where
$m(k-e+1)>n-e$. Then
\[
     \sum_\alpha \ell_\alpha^{\,n-k}\Sym^{k-e}V=\Sym^{n-e}V .
\]
Indeed a functional annihilating the left side is a homogeneous
polynomial vanishing through order $k-e$ at every grid point by
polarization in characteristic zero. A nonzero polynomial of degree
$h$ on such a grid has sum of orders at most $hm^{d-1}$. For the
induction write its leading coefficient in the last variable as
$C$ and its degree in that variable as $j$. Over a point $u$ of
the smaller grid, take a Taylor coefficient in the first variables
of order $\ord_u C$ whose leading coefficient is nonzero. The
resulting polynomial in the last variable has degree $j$, giving
a bound $m\ord_u C+j$ on that fibre. Sum and use $\deg C\le h-j$.
This proves the claim from the one variable bound. The surjection
therefore factors through $m^d$ copies of $M_k$. Taking the least
such $m$, with $\delta/t\to0$ and $N/t\to\infty$, costs
$(N/t)^d(1+o(1))$ copies. The maps are section matrices independent
of the fixed other widths.

In \eqref{nf:admissible} a smaller $\eta$ may be used with $I$ on
all marks. Indeed, from a positive margin on earlier marks set aside
a small multiple of $[x_j]$, replace it by $[a_j]$ modulo the
zero rows and split this between $[a_j]$ and $[b_j]/\nu_j$.
For a vanishing $x_j$ the same conclusion follows from the zero
row $a_j$. Iterate over the joins. Set
\[
 L_j=[a_j-x_j],\quad L=\sum_j L_j,\quad d_*=\sum_j d_j,\qquad
 Z=\sum_i[z_i],
\]
where the $z_i$ form orthonormal bases of the real kernels of
$\sigma$ by type. Take rational positive semidefinite $Z_b$ within
$b^{-10}$ of $Z$ and put $N=2^b$,
$G_b=NL+b^5Z_b+2I/b$. For every fixed admissible $D$ the width
$D+G_b$ eventually belongs to the split domain plus a positive
definite increment. Indeed, the part of $R_0$ containing zero rows
is bounded on vectors $v$ by $C_D Z(v)^{1/2}\|v\|$, absorbed by
$b^5Z_b+I/b$ using the elementary quadratic inequality. A small
positive diagonal together with the remaining combination of
$[b_j]-\nu_j[a_j]$ belongs to the split domain. Approximate its
coefficients by rationals within the remaining strict margin.

The leading coefficient \eqref{nf:top} ignores $Z$ after substitution.
The perturbations $b^5(Z_b-Z)$ and $2I/b$ tend to zero, and all
lower coefficients contribute at most a fixed polynomial in $b$
times $2^{-b}$ after division by $N^{d_*}$. Consequently
\begin{equation}\label{nf:growth}
        N^{-d_*}P_{\rm all}(D+G_b)\longrightarrow P(D).
\end{equation}
We must identify the limit with the given functor, since equality of
Euler polynomials alone would give no assertion about kernels.

First take an old split positive diagonal $D$, put $D'=D+I_{\rm old}/b$,
and use the four widths
\begin{align*}
 W_1&=D+\sum_j t_j\big([a_j]-([a_j]+[b_j])/b\big),&
 W_2&=D'+\sum_jt_j L_j,\\
 W_3&=D'+NL,& W_4&=D+G_b .
\end{align*}
For large $b$, $W_1$ is split admissible. Choose rational
$0<t_j\le 1/b$ successively so small that $W_2-W_1\succ0$.
At each step the two newly added diagonal margins are $t_j/b$
and the mixed entries with earlier marks are $O(t_j)$, so this
follows by the Schur complement. Also $W_4-W_3\succ0$. With all
$u_j>0$, $D'+\sum_j u_j L_j$ is in the positive completion. Starting
with the strict old margin, at each step the new input has positive
margin by the difference square. Subtracting a small split pair
$((1+\nu_j)\epsilon,-\epsilon)$ leaves both a positive output margin
and a positive definite remainder. This proves the claim by induction.
In particular the grid argument applies throughout the middle
comparison. Triangular substitution on the independent inputs gives
\[
        P_{\rm all}\big(D'+\textstyle\sum_j u_j L_j\big)
                           =P(D')\prod_j u_j^{d_j}.
\]

For the first and last comparisons use \eqref{nf:formal} with source
and target multiplicities $a'_i,b'_i$ of ratio tending to one
($i=1,2$). For the middle surjection the number of copies $p$ satisfies
$p\prod_j(t_j/N)^{d_j}\to1$. Take respectively
\[
          a'_1 p a'_2,\quad b'_1 p a'_2,\quad b'_1 a'_2,\quad b'_1 b'_2
\]
copies of the four objects. Dividing by $C_b=b'_1 b'_2 N^{d_*}$,
all their lengths tend to $P(D)$ by the split formula, the last
display and \eqref{nf:growth}. Each comparison is mono or epi, so
its kernel and cokernel have length $o(C_b)$. The matrices are
independent of $D$ and commute with all old section maps.
The first object is the old one tensored with the same object $E_b$
including the multiplicities, with $|E_b|/C_b\to1$. Hence
$J(Y)=\lim_b(Y\otimes E_b)$ for the rank limit divided by $C_b$
is exact, preserves length and reflects exactness. On the high
diagonal tail $J F$ is naturally isomorphic to the limit of the
last object, which is exact on the prescribed domain by construction.
A bundle is a kernel between sums of high diagonal lines, so the
isomorphism extends to the left exact functors by
Lemma~\ref{nf:extensionlemma}. It gives the assertions on lengths
and Koszul sequences in the original category. Different finite
lists of joins may be combined by taking their union.

For the last assertion first work on the tail. Taking successive
cokernels from the left breaks the exact complex into short exact
sequences of section functors, since the cokernels still have complete
Koszul sequences. Thus it is exact also after positive definite
increments there. For each product of basic opens the localized
complex is exact since the widths $D+nD_f$ eventually lie in this enlarged
tail. Compute the total \v Cech complex in the two orders. In each
term the powered Koszul sequences at $D$ and all forward diagonal
translates are exact by the first part, so the augmentation recovers
that term in degree zero alone. Exactness in the other order proves
the result.
\end{proof}
\subsection{Measuring closed paths on one object}\label{nf:events}

We now supply the split rule when positions within one diagram can
be exchanged and frozen but have not yet been made separate tensor
factors. The extra issue in higher dimension is to measure both signs
of a cyclic derivative by subobjects of the \emph{same} object.

\begin{lemma}[Joint measurements]\label{nf:measurement}
Suppose countably many kinds of tests have arbitrarily many positions
within a diagram, with permutation and freezing maps. The same is
assumed for extra ordinary marks. Assume the section actions and
Koszul sequences of Lemma~\ref{nf:extensionlemma} on positive definite
widths, compatible with these maps. Fix a positive diagonal default
width $E$ giving length one per position. Assume the diagonal lengths
are products of the prescribed single position lengths, homogeneous
of the stated input degrees. Write $L(W)$ for the length before
measurement. There are random polynomials $F$ with the split rule,
the diagonal values and the degree and positivity properties of
\S\ref{nf:paths}, satisfying
\begin{equation}\label{nf:moments}
       \E\prod_{i=1}^k F(W_i)=L(W_1\oplus\cdots\oplus W_k)
\end{equation}
on disjoint fresh positions of the indicated kinds. For every Borel
event $B$ in the joint list of closed traces there are integral
projectors on the objects at $V$ with image length
\begin{equation}\label{nf:eventlength}
                         \E\big[\one_B F(V)\big].
\end{equation}
They are natural for the section maps, permutations and freezing and
restrict to the same measurements on natural summands. On external
copies an event using just a sublist gives the cylinder of the projector
for that sublist.

The assertion also holds on an additional open domain of old widths
where the same actions, forward exact sequences and polynomial lengths
are available together with disjoint measurement positions. In
particular this permits the neighbourhood of $D_0$ used for substitution.
\end{lemma}

\begin{proof}
We adapt \cite[Proposition 8.37, \oasource{858}{862}{lines~43750--43818}]{OA}. Here the
symbol $M(W)$ denotes the object at $W$. Taking the cokernel of
\eqref{nf:formal} ending at $W$ gives the normalized length operator
\[
       Q_{H,j}L(W)=L(W)-\alpha_j L(W-H),\qquad
       \alpha_j=\dim V_{j-1}/\dim V_j .
\]
Use a finite sequence $Q$ of these operations, keeping a positive
margin after all subtractions. For $0<W<E$ use the monomorphisms
\eqref{nf:formal} for a square decomposition of $E-W$ to embed copies
of $QM(W)$ in copies of $QM(E)$ with multiplicity ratio $\beta$
arbitrarily close to one. Pull the image back to the copies of $M(E)$.
This is an actual subobject, the lower step of a two step filtration,
of normalized length
\begin{equation}\label{nf:lower}
                   L(E)-QL(E)+\beta QL(W).
\end{equation}
All these operations leave unused positions as parameters.

Here are the intersection rules for these tests. On disjoint sets
of positions the two cokernel procedures commute, since their common
quotient divides out the sum of the two images. Each procedure is
exact on any short exact sequence for which the required Koszul
sequences hold on all three terms, by the snake lemma for the diagram
of termwise monomorphisms. Those sequences persist in
unused positions by taking the corresponding short exact sequence of
Koszul complexes. The lower step of \eqref{nf:lower} is the kernel
of the quotient to the last cokernel, so the same statements hold
for it and its quotient. In particular applying two lower steps
gives their intersection, and the two quotients give the quotient
by their sum. By induction every lower set in a finite product of
the filtrations has length the sum of its cell lengths. Indeed the
two slices in the last coordinate are nested, say $B_0\supset B_1$.
Take the sum of $B_0$ in the lower step and $B_1$ in the full
object. Its intersection with the lower step is the former and its
projection onto the upper quotient is the upper realization of $B_1$.
Unions correspond to sums, and the length formula then forces the
inclusion for intersections to be equality. One may further split
the lower step into the kernel of the map to $QM(E)$ and the image
of $QM(W)$. In particular the latter is a nonnegative grade with
normalized length $\beta QL(W)$.

These cell lengths give consistent finite probability laws. First use
$Q$ empty and rational $0<W<E$, with a fixed $\beta>0$. Repeat on
disjoint positions and divide the empirical lower frequency by $\beta$.
In any joint moment the proportion of repeated indices tends to
zero, and all terms with distinct indices have the same value by
exchangeability. This gives \eqref{nf:moments}. Compactness on each
finite set of bounded variables, polynomial approximation there
and passage to the countable list give the joint law. Two choices of
repetitions or multiplicities have difference of mean square zero
in the joint limit.

Interpolate in a small rational box along a basis of rational squares.
Each linear interpolation error has square expectation zero by
\eqref{nf:moments} and the degree bounds on $L$. The same check gives
the diagonal values, freezing and permutation rules. To check the
split product rule, substitute $F(W\oplus W')$ and $F(W)F(W')$
in the two factors of the squared difference. All three moments agree
by \eqref{nf:moments}. The frequency of any fixed grade above has the
corresponding linear expression in $F$, by the same calculation with
two moments. In particular $\beta QF(W)\ge0$ almost surely. Let the
$\alpha_j$ tend to one and then the steps to zero. This gives mixed
positivity on the small box. The occurrence count from the diagonal
bound applied to $L$ is a polynomial identity, so holds also for $F$.
Simultaneous scaling gives positivity on the whole positive cone.
Use countably many rational tests first and then continuity.

For an additional old width $V$ repeat only in unused positions.
Its finite measure has the moments with $V$ inserted on the right
of \eqref{nf:moments}, hence is the law weighted by $F(V)$, by
polynomial continuation in $V$. This last assertion follows first
for monomials of the small box variables, which determine finite
measures on their compact ranges. It proves $F(V)\ge0$ almost surely
even if $V$ is outside the cone. Applying any fixed sequence of the
cokernel operations in the old positions proves the corresponding
inequality for $QF(V)$. It therefore gives mixed positivity also on
the extra domain. The weights for any fixed finite table are bounded,
by interpolation from finitely many bounded box variables.

To obtain projectors we must approximate both an event and its
complement by lower sets. Insert one new ordinary mark at each
junction of a word of length $l$ using \eqref{nf:insert}. At a small
positive diagonal vary the $2l$ brackets independently by small
nonzero rational parameters $s_j$. Apply all the input derivatives
$\tau$, including those for the inserted marks, with product
$\mathcal T$. There are exactly two occurrences left at each vertex.
An edge occurring once forces all edges to occur once. All other
terms consist of disjoint doubled edges and diagonal terms.
For an inserted ordinary mark $c$ of size $d$,
\[
          \tfrac12\tau_c e(y,c)^2
                       =-\frac{u(c)^d}{d!}\,u(y)
\]
by \eqref{nf:insert}. Thus the doubled terms are determined by the
diagonal polynomial. At the chosen width we have
\begin{equation}\label{nf:signs}
        \mathcal T F(W)=G_0(s_1^2,\ldots,s_{2l}^2)
                                  -t(w)\prod_j s_j ,
\end{equation}
with $G_0$ deterministic. This includes a pair of parallel edges
when $l=1$. Changing one sign reverses the trace term.

Replace the $h$ derivatives in $\mathcal T$ by backward differences
of step $\delta$, with the fixed factorial normalization. For $h>0$
take $1-\alpha_j=o(\delta^h)$ in all $h$ operations. The empirical
limit of \eqref{nf:lower} is $1-QF(E)+\beta QF(W)$, where $QF(E)$
is deterministic since the steps are diagonal. Subtract this known
offset and divide by $\beta\delta^h$ with the factorial normalization,
keeping $\beta\ge1/2$. At fixed $\delta$ take sufficiently many
repetitions first. Then let $\delta$ decrease. For $h=0$ use the
empty procedure. By \eqref{nf:signs} the two inequalities for each
trace at continuity thresholds can thus be approximated in probability
by lower sets, since an increase in the lower frequency defines a
lower set. Dense continuity thresholds, finite intersections and
unions and approximation in measure give all Borel events in the
closed traces. Only the lower step of \eqref{nf:lower} is used in
this passage.

Finally consider two approximations $Y_i\subset M(V)^{\oplus m_i}$
on disjoint positions. In $m_1m_2$ copies the distance between their
repetitions divided by $m_1m_2$ is the measure of their symmetric
difference in the weighted law. For each fixed experiment the mean
square deviation of the frequency from its limit is at most $1/N$
for $N$ repetitions, by the common second moment at distinct indices.
Choose the accuracy before increasing $N$, and use
the bound on $F(V)$. For the subobject distance $d$ of
\S\ref{gs:main}, take the successive grades $Z_j$ of $Y_2$ along the
second copy index. Summing distances over the grades gives at most
the original distance. For nested subobjects use additivity, and for two arbitrary
subobjects pass through their intersection. Consequently
\[
 \frac1{m_2}\sum_{j=1}^{m_2}
       \frac{d(Y_1,Z_j^{\oplus m_1})}{m_1}
 \le \frac{d(Y_1^{\oplus m_2},Y_2^{\oplus m_1})}{m_1m_2}.
\]
Choose a grade below the average, and compare two such choices using a
third disjoint experiment. This gives a Cauchy sequence of subobjects
of $M(V)$ itself. Rank completeness and the intersection rules above
give Boolean operations in the limit, so complementary events yield
complementary summands, with lengths \eqref{nf:eventlength}.

Use identical experiments at the source and target of any old arrow.
The length of the image of the source cut in the quotient by the
target cut is bounded, after normalization, by the sum of the two
approximation errors. It vanishes in the limit, also for the
complements. This proves naturality, including freezing and
permutations. The construction commutes term by term with a given
natural summand and with tensoring by an unused external factor.
This proves the two compatibility assertions.
\end{proof}
\subsection{Making the columns independent of the external copy}
\label{nf:orientation}

Fix a type $X$ of size $g$. For now suppose we have exchangeable
positions with marks $a$ of type $M$ and $b$ of type $X$ and length
$\det(S+T)$ at widths $S,T$ on the two lists of marks whenever
$S+T\succ0$. We require the actual section functors and the freezing
and symmetry of Lemma~\ref{nf:measurement}. We will construct these
diagrams from the boundary calculation. For several such families
use their external products and extend from the separated widths by
Lemma~\ref{nf:extensionlemma}. At positive definite mixed widths the
extension is unique. In particular we may measure any one family,
a finite number of them together, or several copies of their product.
The split domains include a neighbourhood of the input identity and
zero outputs. For a fixed old table there we can repeat on unused
positions, since we can first split off a slightly smaller width on
each part and then add a positive definite increment.

Include the four fixed $M$ tests and ordinary marks in each finite
request, with their own unused copies for measurement. More precisely,
tensor the diagram on $b$ positions with $b$ external copies of each
of these tests, freeze unused factors at length one, and take the
same permutation average and limit as for the original positions.
An event using two families can then be measured on those two alone.
In every joint sample the fixed tests retain their prescribed traces:
their disjoint external products have factorized moments, so all
their individual polynomial readings have zero variance. In particular
the copies $u_1,u_2$ of a fixed unit in any two families agree, since
$t((u_1-u_2)^*(u_1-u_2))=0$.

In a joint sample of Lemma~\ref{nf:measurement}, let $q$ denote the
path for one kind of position. The two cycles alternating between
inputs and outputs on two and four positions give
\begin{equation}\label{nf:twofour}
          \E t(q^*q)=\E t((q^*q)^2)=2 .
\end{equation}
In the two positions the mixed coefficient of $-(s+t)^2$ is $-2$.
In the four positions the only contributions using all four edges
once are the two oriented cycles in the determinant, each with sign
$-1$. The coefficient at the corresponding brackets has the same
sign, and the trace takes its negative. Since $t(1_M)=2$,
$\E t((q^*q-1_M)^2)=0$, giving $q^*q=1_M$ almost surely.
The four unit tests span the $M$ corner by Proposition~\ref{nf:algebra}.
Consequently every entry of the quaternionic Gram matrix of the
columns is a function of the closed traces, with its four coordinates
read by pairing with these units.

\begin{lemma}[Common orientation]\label{nf:orientationlemma}
Within the class of these families and their finite products, allowing
strong extensions which preserve the given data, let $s>0$ be the
greatest column rank attained on a set of positive measure. There are
$s$ independent column tests which can be adjoined as individual
external factors, with the same Gram matrix and the same mutual
coordinates on all their external copies. Each unit vector in their
right quaternionic span has such a test on the whole domain $A+B>0$.
\end{lemma}

\begin{proof}
The rank is bounded by $g$ by Proposition~\ref{nf:algebra}. Rank at
least $s$ is witnessed by a finite Gram minor. Restrict a realizing
finite product to a positive event with $s$ specified columns and
least Gram eigenvalue bounded below by a fixed positive number. This
is possible using countably many lower bounds. Write $Q_i$ for their
matrix on the $i$th copy. On each tensor power the restrictions are
the individual projectors tensored together, by
Lemma~\ref{nf:measurement}. All the column spaces coincide almost
surely there, since otherwise the union has larger rank on a positive
event. Put
\[
 B_i=Q_i(Q_i^*Q_i)^{-1/2},\qquad Z_{ij}=B_i^*B_j\in\Sp(s).
\]
This expression uses just the Gram measurements on the pair.
The projections $B_iB_i^*$ agree, so $Z_{ij}Z_{jk}=Z_{ik}$.
Every cylinder on a tensor power belongs to one joint label, with
commuting event projectors. Apply the splitting theorem of
\cite[Theorem 8.30, \oasource{843}{843}{lines~43364--43368}]{OA} to the restricted nonzero
neutral default object. Its hypotheses are supplied by the full
trimmed extension with infinitely many pairwise coprime places.
We obtain an integral label $s_i$ on a single copy with
$Z_{ij}=s_i s_j^{-1}$.

Here we check that this label can be used away from the default
width. A line at a prescribed width $V$ in the open domain occurs
as a grade of a filtration of copies of the default line $E$ with
positive bundle grades. To go down from $U$ to $V$ with $U-V\succ0$,
embed $V$ in copies of $U$ by generators of $U-V$. To go up from
$U$ to $U+H$, subdivide so finely that $U-nH$ remains in the
domain, $n$ being the dimension of the product. A tuple of $n+1$
generators of $H$ gives a surjection from copies of $U$ to $U+H$.
The preceding Koszul terms, sums of $U-jH$ for $1\le j\le n$,
give a positive kernel by successive cokernels. Go up to a common
strict upper bound and then down. An arrow between two specified
lines can be included by refining their direct sum grade by its
graph, whose quotient is the target line. The constructions apply
also at split widths of positive sum. They use the open domain of
the diagram on those positions, with all measurement positions
separated. For mixed widths use the positive completion.

All these prefixes are preserved by the closed trace projectors.
Indeed the filtration can be taken on the old positions before
repeating on the remaining ones. Its short exact sequences remain
exact there by Lemma~\ref{nf:extensionlemma}, and the lower steps
in the proof of Lemma~\ref{nf:measurement} preserve them. On tensoring
with a second restricted copy, use $s_1=Z_{12}s_2$.
The event projectors of $Z_{12}$ commute with those of $s_2$,
since on the default object $Z_{12}$ is a function of labels on
separate factors. Both preserve the first prefixes tensored with the
second object and commute with the first individual trace projectors.
These conditions are closed under linear combinations, products and
limits in rank distance. Approximation by rectangles therefore gives
them for the event projectors of $s_1$. Tensoring with a nonzero factor
is faithful, so the conditions descend. Passing to grades, with the
graph test for arrows, gives natural projectors at every width. This
is the descent argument of \cite[\S8.8, \oasource{865}{866}{lines~43891--43905}]{OA}.

On a finite product, tensor the individual natural idempotents
first on separated lines. Lemma~\ref{nf:extensionlemma} extends
them uniquely to the mixed positive widths used here, including
the neighbourhood of $D_0$ supplied by the split domains of
positive sum. The idempotent, freezing and permutation identities
extend by the same uniqueness.

Choose a support point of $(s_1,Q_1^*Q_1)$ and restrict each copy
to the same shrinking neighbourhood, keeping the Gram lower bound.
We explain the conditioning of mixed measurements. Each restriction
is now a natural direct summand. All finite experiments on unused
positions preserve it, and their lower steps restrict to the lower
steps of the restricted experiments. On the joint diagram the
product restriction consequently commutes with the joint trace
label. On split scalar diagonals the restricted lengths divided by
default mass are still the prescribed products. To see this, repeat
the diagonal experiment, whose limiting frequency has
zero variance before restriction and hence also on every summand
of fixed positive mass. The same argument with the small box
experiments gives the conditional Euler polynomials. In these
families $F(W)$ is already a bounded Borel function of the closed
traces at each fixed positive width. Indeed $q^*q=1$ has been
proved, the joint Gram entries determine all columns up to a
common isometry, and \eqref{nf:moore} is unchanged by that
isometry. A grade frequency converges in mean square for the full measurement.
Its restriction has squared error bounded by the full error divided
by the mass of the summand. Thus one first repeats at fixed mass,
then shrinks the neighbourhood. This uses no assertion that $s_i$
is itself a function of the joint traces.

For every finite tensor power $Z_{ij}$ tends uniformly to the
identity on the retained sets. In the basis $B_1$ the columns are
$Z_{1i}(Q_i^*Q_i)^{1/2}$, and converge to the same fixed matrix.
Lengths on each fixed finite positive table are bounded by a larger
split diagonal. Open split widths are bounded in the same way by
monotonicity. Take the simultaneous normalized rank limit. All
closed products have the prescribed limiting traces, by continuity
and the occurrence bounds. Equivalently the mixed determinant of
Lemma~\ref{nf:determinant} is continuous in the joint Gram data.
Freeze all positions except the one needed in each copy. This supplies
individual factors which can be used independently.

We give the construction of linear combinations and their full
domain in Lemma~\ref{nf:combination} below.
\end{proof}

\begin{lemma}[Realization of a unit column]\label{nf:combination}
Suppose that finitely many independently usable columns have fixed
joint Gram data on all powers. Each unit vector
$q=\sum_i c_i q_i u_i$, where $c_i\in\R$ and $u_i$ are unit
quaternions, is realized by an independent test with the same
substitution rule and exact section action whenever $A+B>0$.
\end{lemma}

\begin{proof}
Use a free $M$ mark $y$. For each summand join in turn a test for
$u_i$ and one for $q_i$, starting at $y$. Add $N[a_j-x_j]$ at each
join with previous output $x_j$ and new input $a_j$. The new output
mark is the rational combination of the terminal marks with coefficients
tending to the $c_i$. For a positive width on the two endpoints
pull it back to these rows, add all the joins and $N^{-1}I$, and divide
length by $N^{\sum d_j}$. The triangular substitution of
Lemma~\ref{nf:determinant} gives the leading coefficient with output
$qy$. All lower coefficients stay bounded before their powers of $N$,
since the list is fixed and the rows remain bounded. This works for
any finite set of external copies and old tests as well. The endpoint
section maps are the pullbacks at a common level, so the simultaneous
limit gives the actual actions and their Koszul sequences on positive
widths. Single and double lengths there are respectively $A+B$ and
$\det(S+T)$.

Let $\lambda(A,B)$ and $J(S,T)$ denote the lengths of the left exact
extensions for one and two copies. By the kernel description of
Lemma~\ref{nf:extensionlemma}, or by separately taking kernels in the
two factors, we have on every split width
\[
        J(\diag(A,A'),\diag(B,B'))=\lambda(A,B)\lambda(A',B').
\]
We prove the boundary assertion in the argument of
\cite[Proposition 8.39, (8.26)--(8.27)]{OA} with the convexity of
Lemma~\ref{nf:positive}. Take $S_0=\diag(r,-r)$, $T_0=-S_0$,
$r>0$. For small rational $t>0$,
\[
       0\le J(S_0+tI,T_0+tI)-J(S_0,T_0)\le16t^2 .
\]
Indeed $tI$ is the sum of $(t/2)[v]$ for $v=(1,\pm1)$.
For each of the four increments use convexity to bound its gain by
$t/(2L)$ times the value after increasing the same ray by $L$ and
enlarging the other widths to $S_0+tI+L[v],T_0+tI+L[v]$.
For large $L$ both matrices are positive definite, with determinant
$t^2-r^2+2Lt$, and the value is $\det(2tI+2L[v])=4t^2+8Lt$.
Let $L$ tend to infinity and sum the four bounds.

Monotonicity and the positive quadrant give $\lambda(0,-r)=0$.
If $\lambda(r,-r)>0$, convexity in the first entry forces an increase
at least $t\lambda(r,-r)/r$ on adding $t$ to both entries.
In all cases $\lambda(r+t,-r+t)\ge2t$ by extrapolating the affine
positive quadrant in the second entry. The same holds with the entries
reversed. If either boundary value were positive the product would
increase by at least a positive constant times $t$, a contradiction.
Both therefore vanish, and the origin does too by monotonicity.
Convexity on the segment from the boundary to the positive quadrant
gives the upper bound $A+B$ for positive sum. Extrapolation gives the
opposite bound. Lemma~\ref{nf:positive} recovers the complete generating
sequences there. All maps come from one left exact functor. This proves
the assertion for one copy.

We record why the new column also belongs to the class used in
the maximal rank argument. On $k$ external copies with inputs $a_j$
and outputs $b_j$, adjoin a fresh copy on each input and on each
sum $a_j+a_h$. In the notation of Lemma~\ref{nf:shift} their
outputs can be replaced by $b_j$ and $b_j+b_h$ modulo zero rows.
Polarization of the new difference relations therefore gives
$(b_j,b_h)\equiv(a_j,a_h)$ for every pair. At $S+T\succ0$ subtract
$\eta I$ from the original marks. The remaining width is congruent
to $(S+T-2\eta I)[a]$, positive semidefinite for small $\eta>0$,
where $H[a]$ denotes $a^t H a$. Thus \eqref{nf:admissible} applies.
The lengths are $\det(S+T)$ and the section identities on these
copies persist by the left exact extension.
Freezing and permutation are compatible by uniqueness on split
lines and the finite kernel description. Taking the directed limit
in the number of copies gives the exchangeable family. This completes
Lemma~\ref{nf:orientationlemma}.
\end{proof}
\subsection{Eliminating an orthonormal list}\label{nf:remove}

Let $q_1,\ldots,q_s$ be an orthonormal list obtained from an oriented
family by Lemma~\ref{nf:combination}. Let $U$ be its right span, with
$0\le s<g$. For an old row $z$ of type $X$ set
\[
       B_P(q_i^*z)=-\tfrac12\mathcal W_{q_iq_i^*}(z,z)P .
\]
The two copies of the test in this expression are independent.
The value is nonnegative by \eqref{nf:gram}.

\begin{lemma}[Residual diagrams on all powers]\label{nf:complement}
For any number $d$ of ordinary $X$ marks and $T\succ0$ there is a
neutral diagram $Y_U(T)$, with the original $X$ section action,
complete generating Koszul sequences and coherent symmetric external
products at block sums, such that
\begin{equation}\label{nf:residual}
        |Y_U(T)|=\det(T)^{g-s},\qquad
                 B_{Y_U(T)}(q_i^*z)=0 \quad(1\le i\le s)
\end{equation}
for every real row $z$ of these marks.
\end{lemma}

\begin{proof}
For $s=0$ take the ordinary sections. At a divisible level $m$ these
are $H^0(X^d,\mathcal L_{m^2T})$ with lengths divided by
$(\kappa_X m^{2g})^d$, $\kappa_X=\chi(\Theta_X)$. Riemann--Roch
and rational diagonalization give the formula. The claims on sections
and products follow by ample vanishing and K\"unneth.

For positive $s$ take ordinary variables $x_1,\ldots,x_d$ and $sd$
independent column tests with inputs $a_{ik}$ and outputs $b_{ik}$,
where the column at $(i,k)$ is $q_i$. Put $b_k=\sum_i b_{ik}$ and
order $a$ first by $i$, then by $k$. Use the width
\begin{equation}\label{nf:cross}
      x^t T x +2\sum_k x_k b_k+a^t S a,\qquad
             T\succ0,\quad S-L\succ0,\quad L=I_s\otimes T^{-1}.
\end{equation}
Here products of marks denote the symmetric cross terms of widths.
We verify \eqref{nf:admissible} for this possibly indefinite width.

Modulo the relations of Lemma~\ref{nf:shift}, a row can be replaced
by any other row of its type having the same substitution. By adjoining
a test to each basis mark and each pairwise sum, polarization makes
the identity for its square available as a bilinear identity on
arbitrary real combinations. In particular
\begin{equation}\label{nf:orthrelation}
        (q_i v,q_j w)\equiv \delta_{ij}(v,w)
                                    \pmod{\mathcal R}
\end{equation}
for $M$ rows $v,w$. For $i=j$ this is polarization. For $i\ne j$
write the left side as $B(v,w)$. Use the isometry columns
$(q_i+q_j u)/\sqrt2$ for $u=1,\mathrm i,\mathrm j,\mathrm k$,
available by Lemma~\ref{nf:combination}. Replacing their outputs
by equal substituted rows gives $B(v,uv)=0$. Thus $B$ is alternating
and $B(v,uw)=B(uv,w)$ by polarization. Moving $\mathrm i,\mathrm j$
successively and moving their product in one step differ by
$2\mathrm k$, forcing $B=0$. To implement these relations only
finitely many rational joins are needed. We attach the unit and column
tests to the actual basis marks, their pairwise sums and the requisite
unit outputs, then extend the resulting identities over $\R$.
Completing the square in \eqref{nf:cross} now gives, modulo
$\mathcal R$,
\[
       (x+T^{-1}b)^t T(x+T^{-1}b)+a^t(S-L)a .
\]
After subtracting $\eta I_{\rm old}$ the same calculation replaces
$T$ by $T-\eta I$ and $S$ by $S-2\eta I$. Strict positivity persists
for small $\eta>0$. Thus the required section object $\mathcal F(T,S)$
is exact there, with length
\begin{equation}\label{nf:before}
                |\mathcal F(T,S)|=\det(T)^g\det(S-L)
\end{equation}
by Lemmas~\ref{nf:shift} and~\ref{nf:determinant}. The cross terms
use one fixed rigidified line throughout.

We take cohomology in the $a$ directions at $S=0$. Here is a finite
description also fixing its functorial meaning. Use the \v Cech
localizations of Lemma~\ref{nf:extensionlemma} in the elliptic
directions. A resolution by acyclic terms can be used to compute
these groups by the two orders of a finite double complex. In
particular choose large positive steps $H_j$ along the $sd$ input
axes with $\sum H_j\succ L$. In each direction take the two terms
at $H_j,2H_j$, with multiplicities $2,1$ and the last arrow of a
generating elliptic pencil. Totalize these $sd$ two-term complexes,
in degrees zero and one in each direction. Every vertex satisfies
\eqref{nf:cross}. Two choices compare by adding both systems of
pencils, since the second resolves each vertex of the first and conversely.
Adding a third gives the cocycle for these identifications. This
also proves naturality on any finite list with common large pencils.

To compute the groups, diagonalize
$L=C\diag(\lambda_1,\ldots,\lambda_{sd})C^t$ by rational congruence,
$\lambda_j>0$, and take $S=C\diag(u_j)C^t$. Each $u_j$ changes along
a rational elliptic square. With $u_i=0$ for $i\le j$ and
$u_i>\lambda_i$ for $i>j$, the only cohomology is in degree $j$,
of length
\[
   \det(T)^g\det(C)^2
        \prod_{i\le j}\lambda_i\prod_{i>j}(u_i-\lambda_i).
\]
For $j=0$ this is \eqref{nf:before}. Allow $u_{j+1}$ to be arbitrary.
A large pencil returns both positive shifts to the induction range,
so only degrees $j,j+1$ can occur. For every positive step the same
long exact sequence gives a joint monomorphism from degree $j$ to
the two copies in the first shift, since degree $j-1$ vanishes
throughout the ray. The formal multiplication \eqref{nf:formal}
therefore makes its length nondecreasing. The displayed product
tends to zero at $\lambda_{j+1}$ from above, so degree $j$ vanishes
at zero. Subtracting the two shifted lengths gives the next product.
This proves the induction.

Take $Y_U(T)=H^{sd}_a\mathcal F(T,0)$, with the determinant line of
the indexing set $\{1,\ldots,s\}\times\{1,\ldots,d\}$ tensored in.
The length is $\det(T)^g\det L$. On a Koszul sequence for any
generating tuple of $X$ sections take common large pencils.
The double complex is acyclic in the Koszul direction and has only
one cohomology row in the other, giving the asserted exactness on
$Y_U$. All original multiplication and pullback identities descend
by functoriality. At $T=T_1\oplus T_2$ the complexes split as a tensor
product after reordering. The two cohomological degrees give the
sign $(-1)^{s^2d_1d_2}$ under interchange, precisely cancelled by
the determinant line. The resulting maps are compatible with further
splitting and permutations.

Finally put additional old columns at split positive widths and
perturb their outputs by small cross terms with the marks $x$.
Let $Q:\HH^{sd}\to U^d$ be the isometry of the given columns,
$\widetilde T=T\otimes I_g$, $K$ the extra effective width and $R$
the new cross block, so $\im R\subset U^d$. The matrix at a vertex
of the pencil complex is
\[
 \begin{pmatrix}
    \widetilde T&Q&R\\
    Q^*&S&0\\
    R^*&0&K
 \end{pmatrix}.
\]
The alternating calculation still computes the section length after
this perturbation. Indeed on a slightly smaller split open box,
with all needed forward translates, the complex is exact before
its last term. Take the successive cokernels from the left. Their
generating sequences remain exact by the long exact sequence, so
Lemma~\ref{nf:extensionlemma} preserves the short exact sequences
on adjoining the external factors and a positive definite increment.
This covers the small perturbations by starting slightly below the
given split width. Each elliptic diagonal variable occurs at most
once in the determinant. Hence the alternating length is $(-1)^{sd}$
times the value at $S=0$. Then $R=Q(Q^*R)$ can be eliminated by a
shear of the $a$ variables without changing $K$. On $U^d$ the
remaining paired block has determinant $(-1)^{sd}$, and the
orthogonal complement contributes $\det(T)^{g-s}$. The length is
therefore $\det(T)^{g-s}\det_{\HH}K$, independent of $R$. In
particular the two output brackets and the input bracket for two
copies of $q_i$ give zero, proving \eqref{nf:residual}.
\end{proof}
\subsection{The full frame}\label{nf:full}

\begin{proposition}[Fixed neutral frame]\label{nf:frame}
With the separating and boundary data specified at the start of this
section, for each polarized $X$ of size $g$ one can fix, before any
local evaluation, independently usable neutral tests
\begin{equation}\label{nf:units}
         q_{X,i}:M\longrightarrow X,\qquad
         q_{X,i}^*q_{X,j}=\delta_{ij}1_M,\qquad 1\le i,j\le g .
\end{equation}
The identities hold in every finite external product in the trace
category. Any unit quaternionic linear combination also has a test
of length $A+B$ with its section action for $A+B>0$. The same $M$
and its four units may be used for the whole finite list of types.
\end{proposition}

\begin{proof}
Choose a list of maximal positive rank $s$ as in
Lemma~\ref{nf:orientationlemma}, allowing $s=0$ if necessary.
When $s>0$ orient the copies there and orthonormalize by
Lemma~\ref{nf:combination}. Suppose $s<g$ and set $r=g-s$.
Use $Y_U$ of Lemma~\ref{nf:complement}, set to zero off the strictly
positive cone for the boundary construction. This convention is
compatible with section multiplication. A nonzero section has
positive semidefinite increment, since a negative rational direction
would restrict the line to an anti-ample line on every translate
of the corresponding copy of $X$. Thus a path of nonzero multipliers
starting in the positive cone stays there. For $b$ positions apply
Proposition~\ref{gs:boundary} to this diagram. In its notation we
use the mixed object with
\[
 W=\begin{pmatrix}S&C\\ C^t&T\end{pmatrix}\succ0,\qquad
 |D(W)|=\det(W)\det(T)^{r-1},\qquad
 D(S\oplus T)=D_0(S)\otimes Y_U(T).
\]
Here the first block carries the elliptic action, the second carries
the actual $X$ action, and the ordinary walls commute with them.
The residual exponent is $r$, whereas the second group of marks
still has type $X$ and size $g$.

For arbitrary $S+T\succ0$ take
\[
       W_N=\begin{pmatrix}NI_b+S&-NI_b\\-NI_b&NI_b+T\end{pmatrix}.
\]
It is positive for large $N$, uniformly on any fixed sufficiently
small box at such a point. The Schur complement gives
\begin{equation}\label{nf:boundarylimit}
 N^{-rb}|D(W_N)|=\det(I_b+T/N)^r
     \det\big(S+T-T(NI_b+T)^{-1}T\big)\longrightarrow\det(S+T).
\end{equation}
The ordinary walls of increments $N[m_i+x_i]$, where $m_i,x_i$
are the two groups of marks, give a monomorphism
\begin{equation}\label{nf:splitinj}
 D(W_N)\longrightarrow D_0(2NI_b+S)\otimes Y_U(2NI_b+T).
\end{equation}
Use the same walls on the box and its required forward translates.
If the permitted steps are smaller, subdivide the increments.
The maps commute with the old actions. The cokernel therefore has
the complete generating sequences, by exactness on source and target.

We claim that \eqref{nf:residual} holds for the $X$ rows on the left
of \eqref{nf:splitinj}. Adjoin the two old columns defining each
$B(q_i^*z)$ and use Lemma~\ref{nf:extensionlemma} to preserve the
short exact sequence on a small neighbourhood. This reading is
additive and is nonnegative on the source and the cokernel by
\eqref{nf:gram}. It vanishes on the target by \eqref{nf:residual},
so vanishes on the source. This comparison is made \emph{before}
the limit in \eqref{nf:boundarylimit}. For the source all normalized
lengths on a slightly smaller box, including those after adjoining
the old tests with small mixed entries, are bounded by a larger
split positive increment. The required derivatives are fixed finite
interpolations there, by the square degree bounds. Hence the zero
readings pass to the limit. No bound for the rescaled target of
\eqref{nf:splitinj} is necessary.

Take the rank limit on each finite list. The actions have fixed
increments and the complete generating sequences survive. Average
the $b$ positions over all permutations by a normalized direct sum,
freeze unused positions at $S=T=I/2$, and take a joint limit as
$b\to\infty$. Freezing and relabelling are the inclusions of finite
lists and permutations of the summands, compatible on any finite
list in the limit. We have the hypotheses of
Lemma~\ref{nf:measurement} and \eqref{nf:twofour}. Thus the new
column $q$ has $q^*q=1$ almost surely. At its default width the
open form on its output is $qq^*$. Indeed \eqref{nf:derivative}
gives $H(b,b)=qKq^*$, with $K=1$ from the derivative in the single
elliptic input of $A+B$. Taking expectations of the zero readings
just proved gives
\[
      0=\E\,\tfrac12t(q_iq_i^*qq^*)=\E\,|q_i^*q|^2
                                      \qquad (1\le i\le s).
\]
For $s=0$ there is only the unit assertion. In every case the new
joint rank is at least $s+1$, contradicting maximality. Thus $s=g$,
and the orientation and combination lemmas give \eqref{nf:units}.

In particular for a surface the first calculation uses $r=2$.
If only one direction had been obtained, the cohomology in degree
$d$ on $d$ positions would give length $\det(T)$ and the vanishing
against that direction. The calculation at $r=1$ then produces its
orthogonal unit column. The same construction can be applied to
another type retaining the old diagrams. The common $M$ corner
already has dimension four, so all its multiplication identities
survive in the enlarged category. One can retain the unit columns
for all directions at once. Choose the cardinal bound of
\cite[Theorem 8.21]{OA} larger than this parameter set and apply the
same limit functor to their rational approximations. Every required
identity involves a finite list, and all its lengths have the common
split bounds used in Lemma~\ref{nf:combination}.
\end{proof}

\begin{corollary}[Contraction in a full frame]\label{nf:contractlemma}
For marks $x,x'$ of type $A$ and $y,y'$ of type $B$ in any old
positive diagram with the consistent extensions of \S\ref{nf:paths},
put $\mathcal Q=\{1,\mathrm i,\mathrm j,\mathrm k\}$ and
$E_{ij,u}=q_{B,i}u q_{A,j}^*$. At $M$ use the single identity column.
Then
\begin{equation}\label{nf:contraction}
 e(x,x')e(y,y')=-\tfrac12\sum_{i,j}\sum_{u\in\mathcal Q}
         \mathcal W_{E_{ij,u}}(x,y)\,
         \mathcal W_{E_{ij,u}}(x',y') .
\end{equation}
Here the indices $i,j$ range over the output and input frames,
respectively. The two operators use disjoint new copies in the same
polynomial.
\end{corollary}

\begin{proof}
The rank bound of Proposition~\ref{nf:algebra} and \eqref{nf:units}
give $1_A=\sum_jq_{A,j}q_{A,j}^*$, and similarly at $B$.
These are open operator identities by the radical assertion there.
Use them for both brackets, with independent tests for every step.
In each summand the two inner brackets now have only $M$ ends.
Apply \cite[Proposition 8.13, (8.5)]{OA} at $M$, with the other marks
as parameters. Its proof uses the square degree one only on these
elliptic marks and the added elliptic tests. The four contractions
connect the two outer paths through $u$, and reversal gives the
displayed order. All other differentiations commute with this identity.
\end{proof}
\subsection{Models for ordinary graphs at a fixed evaluation}
\label{nf:residue}

We specify the ordinary coordinates retained in the arithmetic system.
Write $\kappa_A=\chi(\Theta_A)$ and take $K=m^2$ at a divisible level.
The mark on the original variable $z$ is $[m]z$. Normal orders and
jets are taken in the original variables. Each ordinary axis of type
$A$ contributes the divisor $\kappa_A K^{g_A}$ in the normalization
of the dimension.

We use the coordinate comparison of \cite[\S A.2]{WT}.
For a fixed symmetric ample line $L$ over a fixed
number field, the canonical sup norms on $H^0(L^n)$ have simultaneous
coordinates of total logarithmic distortion $O(\log^2(n+2))$ in both
directions, with model bases at any prescribed finite list of good
places. In dimension $d$ the initial recursion there uses $d+1$ generators pulled
back by multiplication by $\lfloor\sqrt{n/(2e(d+1))}\rfloor$
from $L^e$. The Koszul terms are ample, so these products span, and
each recursion decreases $n$ by a fixed fraction. Torsion evaluation
gives the opposite shortest vector bound. The finite place comparison
uses the translation kernel of order $h^0(L^n)^2$, and the lattice
reduction at infinity uses only polynomial growth of the dimension.
No field action occurs in that comparison. After clearing fixed
denominators, each width used here is such a fixed line with $n$ a
fixed multiple of $K$. The canonical metric is functorial for pullback
by homomorphisms and multiplication by $m$. Thus each fixed tower
section acts with logarithmic cost $o(K)$, giving the neutral model
of \cite[\S5.8]{OA}. On split widths take product bases. In particular
the ordinary model can be kept in the same finite requests as the
neutral construction. A scalar realization used to make the separating
tests alone would not supply this norm comparison.

Fix a retained good prime $p$, a sector of a field of definition and
an evaluation $\omega$ in that sector. Use the residue category of
\cite[Lemma 9.21]{OA}. We specify the order in which its local maps
are used. On each fixed interval of duration $t>0$ take the model
matrices modulo $p^l$, with $l\log p/K\to t$. The changes of bases
and their inverses lose $o(K)$ in valuation. Keep the maps, their
graphs, the shorter interval maps and the tensor operations through
the common arithmetic realization and subsequent strong extensions
as in \cite[Theorem 5.62, Corollary 5.63 and Theorem 6.66]{OA}.
At the final evaluation take lengths divided by $t$ and then let
$t=2^{-n}$ decrease to zero. A unit minor modulo the maximal ideal
splits off that many free coordinates on every fixed interval,
giving the corresponding lower bound on normalized residue rank.
Entries of valuation at least $\epsilon K$ vanish on intervals of
duration below $\epsilon\log p$, for $v(p)=1$. These statements
apply to the matrices in the common realization. In particular they
do not require choosing a sequence of evaluations representing
$\omega$.

\begin{lemma}[Ordinary thick graphs]\label{nf:thick}
Take a product of ordinary special fibre graphs. A block may have
several outputs $f_iw$ at one input $w$, in which case use this
whole graph as one block. Free inputs and fixed points are allowed.
Let $Z$ be the support, $d$ its dimension, and $c_i>0$ the individual
normal dimensions of the blocks with normal directions. At fixed
positive thicknesses $h_i$ use total normal orders
$r_i=\lfloor h_i K\rfloor$ in those blocks. On widths $W$ whose
line restricts to an ample line on $Z$, the residue section object
has complete generating sequences and length
\begin{equation}\label{nf:thicklength}
   \left(\prod_i\frac{h_i^{c_i}}{c_i!}\right)
         \frac{\chi_Z(\mathcal L_W|_Z)}{\prod_{\rm axes}\kappa_A}.
\end{equation}
At split widths the construction is the actual external product.
On the sufficiently high positive diagonal tail it is a quotient
of the ordinary ambient sections by restriction. Jets at points
reducing to a graph factor through this quotient if their sum of
depths in that block is strictly less than $h_i$.
\end{lemma}

\begin{proof}
Use a fixed unramified extension of the local ring of integers $O$
on which the special fibre data are defined. Further fixed coefficient
extensions may be made by flat base change, retaining the normalization
$v(p)=1$. Write $I_i$ for the ideal of the special fibre graph in
the model and $J_i$ for its ideal in the special fibre. Put
\[
 I(\mathbf r)=\sum_i I_i^{r_i},\qquad J(\mathbf r)=\sum_i J_i^{r_i},
 \qquad \mathbf r(j)=((r_i-j)_+)_i,\qquad
 B(\mathbf v)=\prod_i\binom{v_i+c_i-1}{c_i}.
\]
For a free block use ordinary free coordinates. If all blocks are
free the assertion follows from the ordinary model. Otherwise take
the finite torsion module
\[
    M_W=H^0\big(\mathcal L_{KW}\otimes\OO_{\rm model}/I(\mathbf r)\big).
\]
In the completed local ring at the support, $I_i$ is generated by $p$
and its own independent normal parameters. Indeed subtracting the
given outputs on the special fibre is smooth in the output variables,
also for inseparable maps. The normal bundle is trivial by translation.
A monomial containing $p^k$ belongs to $I(\mathbf r)$ just when the
normal degree in some block plus $k$ reaches $r_i$. It follows that
\[
        (I(\mathbf r):p^j)=I(\mathbf r(j)),\qquad
        I(\mathbf r)/pI(\mathbf r(1))=J(\mathbf r).
\]
Thus the $p^j/p^{j+1}$ grade has a filtration by
$B(\mathbf r(j))$ copies of $\OO_Z$. The kernel of multiplication
by $p^j$ has such a filtration too, by taking differences of the
two monomial truncations. The statements follow globally from
the conormal filtrations, since the normal bundles are trivial.
After twisting by the given line each piece has zero higher
cohomology by ample vanishing on the product of abelian varieties
and points. Exactness on sections, including for the image of $p^j$,
gives
\begin{equation}\label{nf:grades}
 \dim_{\bar k} (p^jM_W/p^{j+1}M_W)_{\bar k}
             =B(\mathbf r(j))K^d\chi_Z(\mathcal L_W|_Z).
\end{equation}

Write $M_W=\bigoplus_i O/(p^{a_i})$ and $b=d+\sum_i c_i$.
The number of summands with $a_i\le\epsilon K$ is at most
\[
   \big(B(\mathbf r)-B(\mathbf r(\lceil\epsilon K\rceil))\big)
                 K^d\chi_Z(\mathcal L_W|_Z)
                   =O_W((\epsilon+1/K)K^b).
\]
Represent each summand by one free coordinate in the residue category
and lift the matrices of morphisms integrally. The difference of two
choices in target row $i$ is divisible by $p^{a_i}$. Outside the
displayed exceptional rows it vanishes in the residue category by
the fixed interval comparison. The other rows have normalized rank
$O_W(\epsilon)$, which tends to zero. This proves independence of
lifts, compatibility with composition, addition and identity maps,
and independence of the decomposition by using inverse changes of
coordinates. Fixed denominators may be cleared first. Equation
\eqref{nf:grades} at $j=0$ gives \eqref{nf:thicklength}.

At a split width the tensor product over $O$ of two such modules maps
onto the joint module, by K\"unneth modulo $p$ and Nakayama's lemma.
At grade $j$ the number of cyclic summands surviving in the tensor
product is the product of the two counts, since the exponent of a
tensor pair is the smaller exponent. This agrees with
\eqref{nf:grades} for the joint diagram. Hence the map is an
isomorphism compatible with the coordinate lifts. A free factor is
handled by the same argument. For a tuple of model generators the
reduced Koszul complex is exact by the normal filtration and ample
vanishing on $Z$. Residue ranks dominate reduced ranks, and successive
maps compose to zero. Their two ranks at each term therefore sum to
the full length. This proves exactness. The joint model and the
extension of its split values agree on the positive completion by
Lemma~\ref{nf:extensionlemma} and hence have the same Euler polynomial.

For the assertion on the ambient quotient, fix a product polarization
$H_i$ on each block and choose $b_i$ so $J_i(b_iH_i)$ is generated.
The graded algebra $\bigoplus_{l\ge0}J_i^l(lb_iH_i)$ is a quotient
of a polynomial algebra in finitely many degree one variables over
the structure sheaf. Take a partial graded free resolution longer
than the total dimension, allowing line twists. At each step finite
generation on a finite affine cover bounds the degrees of the
generators, and high twists of those finitely many coherent pieces
are globally generated. In degree $l$ this resolves $J_i^l$ by
sums of $\OO(-(lb_i+C)H_i)$ with $C$ in a fixed finite list.
Append $\OO$ and take external products of these resolutions on
the separate blocks over the residue field. Removing the final
$\OO$ gives a partial resolution of the sum of the ideals. For
all $\mathbf r(j)$ the subtractions in each block are at most
$b_i h_i K+O(1)$ copies of $H_i$. A sufficiently large fixed
diagonal therefore gives
$H^{>0}(\overline{\mathcal L}_{KW}J(\mathbf r(j)))=0$ for all $j$.
By descending induction on $j$, the two ideal identities above and
base change for the full line give the same vanishing on the model
with $I(\mathbf r(j))$. Ordinary sections thus map onto $M_W$,
also after reduction, hence in the residue category by the rank bound.

Lift a basis of $H^0(\overline{\mathcal L}_{KW}J(\mathbf r))$ to
sections in the model ideal, using the same vanishing. These lifts
are independent modulo $p$ and die in the residue quotient by the
negligible row estimate. Their normalized number equals its kernel
length by the reduction sequence, so they span the kernel. At a
tuple reducing to the graph its model ideal lies in the ideal
generated by a uniformizer and the point parameters. In its $r_i$th
power the Taylor coefficients surviving jets of combined depth $u<h_i$
have at least $(h_i-u)K-O(1)$ uniformizer factors. A fixed ramification
index costs only a fixed factor in this lower bound. Such coefficients
vanish in the residue, proving the factorization.
\end{proof}
\subsection{One set of coordinates for the geometric maps}
\label{nf:onebasis}

\begin{proposition}[Local matrices and fixed endomorphisms]\label{nf:coordinates}
Retain the ordinary models of \S\ref{nf:residue} and the fixed frame
of Proposition~\ref{nf:frame} in one system. At a good evaluation
$\omega$ the ordinary graphs give a faithful $\Q$-linear functor on
the special fibre homomorphisms up to isogeny of the specified
types. In the fixed bases, for $f:\bar A\to\bar B$, its matrix is
\begin{equation}\label{nf:read}
    T_\omega(f)_{ij}=\tfrac12\sum_{u\in\mathcal Q}
             t_\omega(u^*q_{B,i}^* f q_{A,j})\,u .
\end{equation}
It preserves composition, polarization adjoints and the ordinary
Tate trace. For fixed data the entries are Borel functions of the
evaluation and are independent of thickness and further tests.

For a polarized $A/\Q$ of dimension $G$ let
$D=\End^0_{\Qbar} A$. There is one faithful representation
$\rho:D\hookrightarrow M_G(\HH)$, preserving the Rosati involution,
such that $T_\omega(\bar d)=\rho(d)$ for every $d\in D$ at every
retained good sector. With $a$ its arithmetic Frobenius on a normal
field of definition, $\pi_p$ the special fibre Frobenius and
$U_{p,\omega}=p^{-1/2}T_\omega(\pi_p)$, we have
\[
 U_{p,\omega}\in\Sp(G),\qquad
 U_{p,\omega}\rho(d)U_{p,\omega}^{-1}=\rho(a(d)),
\]
and, simultaneously for $j\ge0$ and $\ell\ne p$,
\begin{equation}\label{nf:mixedtrace}
      \Tr_{\C}\!\big(\rho(d)U_{p,\omega}^{\,j}\big)
         =p^{-j/2}\Tr_{V_\ell\bar A}(\bar d\,\pi_p^j).
\end{equation}
The left trace is taken in complex dimension $2G$.
\end{proposition}

\begin{proof}
For a graph with $c$ normal directions divide out the factor
$h^c/(c!\prod_{\mathrm{out}}\kappa_B)$ of \eqref{nf:thicklength}
when taking numerical readings. The free input keeps its own
polarization normalization. The residue functor preserves the fixed
neutral traces by restriction of the diagrams at large split widths,
uniqueness in Lemma~\ref{nf:extensionlemma} and polynomial
continuation. Two external lists have the split rule even for mixed
widths internal to each list. Indeed extend the two separately, take
their external product, and use the same uniqueness in each variable.
For ordinary graphs this also follows directly from the tensor
calculation of Lemma~\ref{nf:thick}. Thus we can apply the trace
calculation directly at this evaluation. Multiplicativity is being
used only for actual external factors. It gives no independence
assertion about vertical positions on the same restriction interval.

We first compute the trace on a cycle of ordinary graphs. Give the
original input of each of its $l$ steps a variable $t_i$ and size
$d_i$. Give each junction a separate parameter $z_i$ multiplying
the bracket direction. On the direct sum of the rational Tate
modules of the free inputs the polarization relative to the product
polarization has matrix $T+E$, with $T=\diag(t_iI_{2d_i})$.
Each junction contributes its two transposed blocks with polarization
adjoints and a minus sign. More explicitly, if its two ends are
the maps $F_i,F'_{i+1}$ from their free inputs, the two blocks are
$-z_i(F'_{i+1})^\dagger F_i$ and its adjoint. Add the two terms also
when both ends are on one input. The polarization degree formula
and the determinant formula on Tate modules
\cite[Proposition 12.9 and Theorem 13.3]{nfMilneAV} give
$P^2=\det(T+E)$ for the normalized Euler polynomial of
\eqref{nf:thicklength}. At $z=0$ the positive branch is $\prod_i t_i^{d_i}$.
Thus
\[
  \frac{P}{\prod_i t_i^{d_i}}
   =\exp\left(\frac12\sum_{k\ge1}\frac{(-1)^{k-1}}{k}
                          \Tr\big((T^{-1}E)^k\big)\right).
\]
A nonempty closed walk using each edge at most once must use the
whole cycle, since a proper nonempty subset has an odd vertex.
Only the term $k=l$ in the exponent contributes to $\prod z_i$.
There are $l$ choices of starting point and two orientations, with
equal traces by adjunction. This counts the four terms for parallel
edges and both terms of a loop. Multiplying the blocks in order
uses the output map on a forward step and its adjoint on a reverse
step. The resulting coefficient is the negative trace of that
ordered composition divided by $\prod_i t_i$. Extracting the remaining
$\prod_i t_i^{d_i-1}$ in $P$ is exactly the input normalization in
\eqref{nf:trace}. Hence
\begin{equation}\label{nf:ordered}
                 t_\omega(f_l\cdots f_1)
                   =\Tr_{V_\ell\bar A_0}(f_l\cdots f_1),
\end{equation}
with $\dagger$ understood for a reverse traversal. In particular the
output derivative after $\tau_a$ is $\Tr(f^\dagger f)/2$, positive
for every nonzero $f$ by Rosati positivity
\cite[Theorem 17.3]{nfMilneAV}, applied on a product if necessary.
The zero homomorphism has a constant output, whose row vanishes by
its zero derivative.

In the joint category the $M$ corner has dimension at most four
by Proposition~\ref{nf:algebra}. The four fixed units are already
orthonormal, so their multiplication rules and the relations
\eqref{nf:units} can be checked by pairing with just those units.
For $A\to B$ the $4g_Ag_B$ elements
$q_{B,i}u q_{A,j}^*$ are orthonormal by cyclicity and
\eqref{nf:units}. Again they exhaust the dimension bound.
Their multiplication and reversal are those of matrix units with
quaternion coefficients. Expansion in this basis gives
\eqref{nf:read}. There is no room for a change of these coordinates
on adjoining new graphs.

Two copies of the same map at different thicknesses have both
squared lengths and their mutual pairing equal to
$\Tr(f^\dagger f)/2$ by \eqref{nf:ordered}. Their matrices coincide.
For $f'+f$ compare its graph with the formal sum, and for $f'f$
compare its graph with the two-step path. The squared norms of the
differences vanish by the same equation. The identity and adjoint
are treated by the identical norm calculation, clearing denominators
for the adjoint. This proves the functor assertions and faithfulness.
For several outputs on one input, set all other output rows and columns
equal to zero. The normalized Euler characteristic and its two-step
trace with an independent copy are then exactly those for the one
map. In particular the two readings required before
Lemma~\ref{nf:determinant} agree, including for polynomial combinations
of Frobenius. The zero rows there hold for these actual graph quotients.

We next identify the fixed maps across the places. Take a basis of
the integral geometric endomorphism ring, with its multiplication
and rational adjoint tables, over a common finite normal field.
Remove the finitely many places of bad models or ramification in
these data. For an integral $f$ take the two ordinary marks
$[m]z,[m]fz$ on the \emph{same} free variable, and at rational
$A_0,B_0>0$ use
\[
  H^0\big(A,\mathcal L_{K(A_0\Theta_A+B_0 f^*\Theta_A)}\big),
                 \qquad\text{dimension divided by }\kappa_A K^G .
\]
This is ample even when $f$ has a kernel of positive dimension.
Pullback preserves generating tuples and ample vanishing gives the
complete section sequences. The coordinate comparison in
\S\ref{nf:residue} applies to these fixed lines. Mixed positive
increments pull back to the actual free factors, and the resulting
mixed functor agrees with the extension from split widths. We may
therefore use \eqref{nf:read} already in the neutral category to
define $\rho(f)$.

At a good sector the free factor just constructed uses the model
pullback by $(1,f)$, whose reduction is $(1,\bar f)$. Adjoin one
ordinary thick graph of a special fibre map $s$. The joint model
calculation in Lemma~\ref{nf:thick} applies with a free factor and
one torsion factor. Only the second contributes a normal multiplicity.
The mixed two-step reading of the free factor with this graph is
$\Tr(\bar f^\dagger s)$, by the same coefficient calculation as
\eqref{nf:ordered}. Set $s=\bar f$. The two squared norms and the
mutual pairing all equal $\Tr(\bar f^\dagger\bar f)/2$. Consequently
$\rho(f)=T_\omega(\bar f)$. This comparison includes idempotents,
matrix units and maps which are not similarities. Clearing
denominators gives the result for all $d\in D$. The trace and
faithfulness in characteristic zero follow also from good reduction
of the prime-to-$p$ torsion and Rosati positivity.

Finally each reading in \eqref{nf:read} is obtained by finite
interpolation of mixed lengths at rational positive widths. Write
each required line as a kernel between sums of high split lines,
using the two subbundle embeddings of Lemma~\ref{nf:extensionlemma}.
The matrices are fixed sections on a common level. Thus the lengths
are Borel by \cite[Lemma 9.21]{OA}, first at fixed thickness and on
each sector, then on their finite union. If a larger strong extension
is taken, retain the fixed model maps at all dyadic durations and
their restriction arrows. Restricting the final evaluation to this
data gives the same finite interval lengths and hence the same residue
lengths. Two realizations on a common divisible tail can alternatively
be compared by the mixed two-step calculation. The jets at the origin
and the graphs at a crossing consequently use the same matrix.

Since $\pi_p^\dagger\pi_p=p$ and
$\pi_p\bar d=\overline{a(d)}\,\pi_p$, composition and
\eqref{nf:ordered} prove the assertions for $U_{p,\omega}$ and
\eqref{nf:mixedtrace}. For distinct transported types use the
relative Frobenius $\pi_{p,A}:\bar A\to\overline{aA}$ with
transported polarization. If $R_{p,\omega,A}=p^{-1/2}T_\omega(\pi_{p,A})$,
then the matrix at the $j$th crossing is
\[
 R^{(j)}_{p,\omega,A}
      = R_{p,\omega,a^{j-1}A}\cdots R_{p,\omega,aA}R_{p,\omega,A}.
\]
The intermediate bases cancel. A comparison at two different primes
chooses one evaluation at each prime with the same preassigned
columns and quaternion units.
\end{proof}
\section{One moving row on an abelian surface}\label{fr:section}

Let $X$ be a polarized abelian surface with
$\End_{\Qbar}X=\Z$. Write $\Theta$ for its symmetric polarization
line and $\kappa=\chi(\Theta)$. We work on one finite Galois colour
at a time, using the corresponding conjugate of $X$ on the
horizontal side. Here $[a]$ denotes the square of a row $a$,
so that $[y-x]$ contributes $-1$ to the off-diagonal entry of a
matrix of widths. The letters $y,x,z$ denote respectively an
elliptic mark, the original vertical surface variable and the
horizontal surface variable.

We use two fixed columns $q_1,q_2$ from the auxiliary elliptic
mark to the surface mark. They furnish a quaternionic orthonormal
basis. The eight columns obtained by right multiplication by
$1,\mathrm i,\mathrm j,\mathrm k$ form an orthonormal basis
$(b_i)_{1\le i\le 8}$ over $\R$. They are fixed before taking
any local evaluation. The variable that we shall construct has
values in the space of unit rows
\[
             \Sp(1)\backslash\Sp(2)
             =\{s\in M_{1,2}(\HH):ss^*=1\}.
\]
We need to measure only one vector. Both fixed columns enter
its measurement and the specification of the Frobenius matrix.

\subsection{The geometric data and the assertion}

We use the dual convention for cuts and write the arrows on
section spaces in the primal direction. The cost of a dual cut
is the degree of the corresponding saturated quotient. A box
consists of a log frequency interval $I$ of length $\ell\leq 0.54$
and an age interval $0<u<h$. Put $\nu=e^t$, $N=\inf_{t\in I}e^t$
and $dm=dt\,du$. On a specified colour multiply $dm$ by its mass.
Lengths in a cell are divided by the mass of that cell, and local
lengths also by the duration of the interval. We use the following
data on the same family.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
Use \ref{gs:restriction}, \ref{gs:ordinary}, \ref{gs:boundary}
and \ref{gs:return}. At a positive rational matrix
\[
 W=\begin{pmatrix}S&C\\ C^t&T\end{pmatrix},
 \qquad L(W)=\det W\det T ,
\]
the object $D(W)$ has multiplier $L(W)$. The first block acts on
elliptic marks and the second on ordinary surface variables.
At $C=0$ the first block splits off. We use the exact Koszul
complexes for ordinary directions and elliptic pencils, including
their translates in the positive domain. A composite with both
ends split preserves the vanishing kernels of the specified
points. This includes an extra free block and the diagrams with
coefficients. The condition concerns the composite, even when
intermediate widths are mixed.
\item
Use the split matching and jet comparisons of \ref{gs:matching}
and the single matching estimate of \ref{gs:cost}. At split
widths take simultaneous rectangles of jets on the two sides,
with budget
\begin{equation}\label{fr:budget}
                \nu b+z_0+\lambda u<e,\qquad \lambda\geq\sup_I\nu .
\end{equation}
Here $b$ is vertical depth and $z_0$ horizontal depth. Take the join
over labels and depths, using strict inner rectangles and then
their closure in rank distance. The same description is used on
each age prefix. At a specified prime we use unramified tables
giving the split quotients on the actual local interval. We
explain below how to retain kernels of return matrices in the
comparison with a free ordinary variable.
\item
Use the fixed frame of \ref{nf:frame} and \ref{nf:coordinates},
with its rules for external products, contraction of two edges,
positivity of square derivatives and positive links. In a residue
evaluation the ordinary thick graph for a shift by $j\log p$
is the graph of $z=p^{j/2}R^{(j)}_p z'$ in this frame.
Here $R_p^{(j)}$ is the product along the successive colours,
with the last map applied on the left. We use a fixed positive
normal thickness, the ordinary section action on this graph
and the vanishing of its first derivative on a row zero on
the graph. The interpretation of $R_p^{(j)}$ uses the fixed
horizontal frame alone.
\end{enumerate}

Only the first mixed width is used. All point conditions are
imposed before taking any intermediate cohomology on the
vertical side. After the stated shifts the Schur complement
$T-C^t S^{-1}C$ and the horizontal width divided by $\nu$
have a common positive lower bound. Depths in vertical units
are sufficiently small relative to this bound. The bounds
can be imposed on blocks of at most two measured positions.

\begin{proposition}\label{fr:row}
Under these geometric inputs the family admits complementary
projections indexed by the Borel sets of a unit row $s=\alpha^*$,
$\alpha\in\HH^2$. They are compatible with restriction to
subbands, age prefixes, radices and fixed tests on unused positions.
At every retained prime, for each allowed duration, the crossing
from a band to its translate by $j\log p$ transports the row by
\begin{equation}\label{fr:transport}
                 s_{\rm high}=s_{\rm low}R_p^{(j)}
\end{equation}
in the corresponding evaluation and colours.
For a real affine function $l$ of the row coordinates and a
bounded interval $J$, at scalar width $\ell h$ we have
\begin{equation}\label{fr:threshold}
 \int_J c\{l(s)-u/h>a\}\,da\ \ll_{X,l,J,\ell,F}\ Nh .
\end{equation}
Here $c$ is cost divided by the length of the whole slot and $F$
is the fixed colour field. The bound is independent of the
position of $I$, of $h$ and of the number of unused positions.
It holds for finitely many prescribed affine functions on
the same family.
\end{proposition}

The argument occupies the rest of this section. We first recover
quotients at mixed widths. We then construct the row and compare
two bands. The degree estimate uses only measurements at widths
a fixed distance from the boundary after rescaling.

\subsection{Recovering the matching quotient from split ends}
\label{fr:matchsec}

Let the ordinary block consist of $d$ copies of $X$, so its dimension
is $G=2d$. Write $F_j(b)=b_+^j/j!$, and put
$W_H=W+\diag(0,H)$. A free horizontal block of width $R$ has
length $\kappa^d\det(R)^2$. When all its coordinates are matched we
shall use the density
\begin{equation}\label{fr:density}
      F_G(r)L(W_H),\qquad
      H=R/\nu,\qquad r=(e-\lambda u)_+ .
\end{equation}
For separate thresholds on disjoint groups, replace $F_G(r)$
by $\prod_i F_{G_i}(r_i)$, with $G_i$ the dimension of the $i$th
group. A return is a path of ordinary increases and mark actions
whose two ends have $C=0$. A return matrix may use linear
combinations of such paths. For this calculation the horizontal
width and depths in the source and target agree.

\begin{lemma}\label{fr:free}
In the split comparison on a shrinking cell one may include the
kernels of finitely many actual dual return matrices acting on
the old variables. More generally, this comparison works for an
ordinary block of $d$ copies of any $g$-dimensional polarized
abelian variety for which the split comparison of
\ref{gs:matching} holds. Set $G=gd$ in this lemma. In
replacing a new free vertical block of width
$H$ by the horizontal block of width $R$, multiply depths by $\nu$
and lengths by $\kappa^d\nu^G$. This holds for the ranks on the
chosen local interval as well as generically.
\end{lemma}

\begin{proof}
We give the detail concerning kernels. In particular, taking the
kernel of a local matrix will not require that it be the
specialization of its generic kernel.

Use physical length units on the new vertical block. Write $A$
for its physical polarization and $a=\chi(A)$. Let $V$ be the
vertical object including the old variables, $v_0=|V|$, and
$\mathcal H$ the ordinary factor of length $a$. We recall the
small quotient comparison used in \ref{gs:matching}. With
$F=F_G$ and an auxiliary depth $\delta$ tending to zero, it gives
\[
 V\otimes\mathcal H_* \ \xleftarrow{\ p_1\ }\ 
 \mathcal D_\delta/K_0\ \xrightarrow{\ p_2\ }\
 (V/P)\otimes\mathcal H ,
\]
where $\mathcal D_\delta$ is the shallow matching cut. In these
units $|\mathcal H_*|=F(\delta)+o(F(\delta))$,
$|V/P|=(v_0/a)F(\delta)+o(F(\delta))$, and the two kernel and
cokernel lengths are $o(F(\delta))$. The inverse images of the
corresponding fixed point cuts differ by $o(F(\delta))$.
We use the version in which the auxiliary point lists are fixed
after the depth is chosen. For clarity, in the construction these
lists impose separate injectivity conditions in the two small
quotients. They need not inject as a direct sum. One can impose
a finite number at once when choosing the complementary points.
Keep a small ample reserve and in the residual line choose
for each required space a nonzero section vanishing on the
previous table and that space. Take the next point off all these
zero divisors. The reserve prescribes the requisite jets there.
This is the only extra choice of points we use.

Let $Z\subset V$ be one of the kernels. The projection of a
complete interpolation table on the new block preserves $Z$.
Indeed a return preserves each primal vanishing condition, so its dual
takes each packet into the corresponding packet. If the condition
was given for full points, hold the new point fixed and vary the
old coordinates to detect every coefficient along its fibre.
The same observation applies to the divisor cuts used in $P$,
by detecting the first normal coefficient. These assertions hold
for actual arrows on the interval.

Take $w=(1-\theta)\delta=\nu/b$, where $b$ is sufficiently
divisible and $\theta$ tends to zero. A complete fibre for the
projection of polarization $bA/\nu$ partitions $V$ into
$m=a/F(w)$ packets $B_i$ of depth $w$. Choose the fibre off the
auxiliary divisors. Take a second fibre of depth at most
$\theta\delta$ with packets $Y_j$. All these tables are finite at
the current stage. Retain each $B_i$ separately in $V/P$ and
each ordinary packet of depth $w$ at a label of $Y_j$ separately
in $\mathcal H_*$. At the endpoint of the depth interval the
partitions follow by slightly decreasing the depth, applying
interpolation and taking lengths to the limit. For a fixed prime
use fibres transverse in the special fibre and lift their labels
over an unramified extension.

Put $\bar Z=(Z+P)/P$. Its intersection with the image of $B_i$
is the image of $Z\cap B_i$. Indeed, if a sum from $B_i$ and $P$
is killed, its two images lie in disjoint subobjects of the
target. Thus both are killed. This argument uses the same
independence in the target of the matrix. The length outside
the image of $B_i$ is at most
$\epsilon_\delta=|V/P|-(v_0/a)F(w)=o(F(\delta))$.
As the $B_i$ split $Z$, averaging gives
\[
 0\le |\bar Z|-|Z|F(w)/a\le\epsilon_\delta .
\]
Now the image of
$\sum_j (Z\cap Y_j)\otimes\mathcal H_j(w)$
in the middle object lies in both inverse images of
$Z\otimes\mathcal H_*$ and $\bar Z\otimes\mathcal H$.
Here $\mathcal H_j(w)$ denotes the horizontal packet with the
same label as $Y_j$. This follows from the rectangular budget.
Its image on the left has length $|Z|F(w)$, since the second
table splits $Z$. Both inverse images therefore differ from
their common subobject by $o(F(\delta))$.

For any fixed lattice expression the errors on the leaves add,
with the kernel and cokernel errors of the two comparison maps.
To remove $V/P$ on the right, restrict the expression to the
image of each $B_i$. The error is at most a fixed multiple of
$\epsilon_\delta$ for each $i$. Average these comparisons.
The $B_i$ split every old leaf and all external arrows, so the
average on the unrestricted side is $1/m$ times the required
length. Dividing by $F(\delta)$ proves the equality of relative
lengths, since $1/m=F(w)/a$. In the original units the ratio
of the two ambient lengths is
$\kappa^d\det(R)^g/\det(H)^g=\kappa^d\nu^G$.
\end{proof}

\begin{lemma}\label{fr:returns}
On a shrinking cell, let $\bar A$ be the action of a return
matrix $A$ on the split matching quotients. There is a diagram
$\mathcal N$ on all the requested vertices, with lengths
$|\mathcal N(W)|=L(W_H)$ and with the original positive
Koszul complexes, such that
\begin{equation}\label{fr:returnrank}
                  \rank\bar A=F_G(r)\rank A_{\mathcal N}.
\end{equation}
The same diagram works for a finite list of matrices at once.
\end{lemma}

\begin{proof}
Start with rational $H$ and $\eta=r/\nu>0$. Adjoin a free
vertical block $x'$ of width $H$. At a split end $B$ take the
quotient $U_0(B)$ along $v=x'-x=0$ to total order $\eta$.
It is detected by full points on the fibre. Thus the returns
induce $\bar A_0$ there. For rational $\epsilon>0$ take
$V=b\eta I_d$ with $b$ a large integer, so
$V\succ H+\epsilon^{-1}H^2$. At every vertex use the diagram
\[
 \mathcal D_\epsilon(W)=D(W_{H+\epsilon I}+V[x'-x]),\qquad
 |\mathcal D_\epsilon(W)|=\det(V)^2 L(W_{H+\epsilon I}).
\]
In this notation $V[x'-x]$ is the form $(x'-x)^tV(x'-x)$
on the block of variables. The length follows by shearing the
two determinants. The same added form at all vertices retains
the positive complexes. Denote the action of $A$ on the
enlarged diagram by $A_\epsilon$.

Use a complete unramified fibre through zero of a finite
projection of $X^d$ by $b\Theta^{\boxtimes d}$. Its size and
the length per label in the normal block are
\[
       m_\epsilon=G!\kappa^d b^G,\qquad
       \det(V)^2/m_\epsilon=F_G(\eta)/\kappa^d=:q .
\]
At split ends the packets for $v$ give a direct sum. Each return
acts diagonally in this decomposition. Moreover the rank of
the \emph{whole matrix} is the same on any two labels. To see
this, replace either of these two points by a common new point.
With a small loss of depth, full interpolation in a fixed
sufficiently divisible layer is a nonempty open condition
for each replacement, since one can restore the removed point.
The two opens intersect. At a chosen prime make the choice in
the geometric special fibre and lift it. Surjectivity persists
on divisible multiples by multiplying sections with assigned
leading monomials and sections nonzero at the labels. The
remaining loss tends to zero with the depth margin. Modulo
the unchanged packets, the old and the new packets then give
isomorphic quotients in the rank limit. The maps intertwine
every return, since the unchanged and the replacement packets
are preserved individually. This proves
$\rank A_{\epsilon,0}=\rank A_\epsilon/m_\epsilon$, where
the subscript $0$ denotes the zero label.

The difference from the free diagram at the split ends is
\[
     \epsilon[x]-2x^tHv+v^t(V-H)v\succ0 .
\]
Use one fixed decomposition into positive squares for this
increase. Multiplication induces a monomorphism
$U_0(B)\to\mathcal D_{\epsilon,0}(B)$ since on each full point of
the fibre the comparison is the equal-depth isomorphism, and
the fibre is detected by these points. Its cokernel has length
$q\{L(B_{H+\epsilon I})-L(B_H)\}$. The squares are independent
of $B$ and commute with the paths in $A$. Restricting the source
of the enlarged matrix therefore gives
\begin{equation}\label{fr:normalerror}
 0\le \frac{\rank A_\epsilon}{m_\epsilon}-\rank\bar A_0
       \le q\sum_{\text{source summands }B}
                     \big\{L(B_{H+\epsilon I})-L(B_H)\big\}.
\end{equation}
The upper bound is independent of the size of the table.

Replace $x'$ by the ordinary horizontal variable. In dual
coordinates the rank on a finite table $J$ is $|J|$ minus
the length of its intersection with the kernel of the ambient
dual matrix. Lemma~\ref{fr:free} applies to this expression.
Approximate the full matching cut by inner tables on both
sides, using the split lengths to bound the error of the images.
Thus $\rank\bar A=\kappa^d\nu^G\rank\bar A_0$.
Divide the entire diagram $\mathcal D_\epsilon$ by $\det(V)^2$
in length and take a rank limit as $\epsilon\downarrow0$.
Equation~\eqref{fr:normalerror} gives \eqref{fr:returnrank}.
In particular the argument needs no point projectors at
intermediate mixed widths.

For several disjoint normal groups take products of the
transverse tables, using a separate $b$ and depth in each
group. In the change of the free block the physical factor
is still $\kappa^d\nu^G$. Thus the constant in
\eqref{fr:returnrank} is the product of the indicated $F_{G_i}$.
One can first use rational parameters. Sandwich a real width
by rational widths, choosing a section of the positive
difference nonzero on the finite inner table. It identifies
jets there and bounds the change in rank by the sum of the
changes of the split lengths. Then exhaust the table. Use
nesting for the depths and continuity at zero. These comparisons
apply to each finite request before taking a common rank limit.
\end{proof}

\begin{proposition}\label{fr:three-matrices}
At a mixed width $W$ the actual matching quotient has length
given by integrating \eqref{fr:density}. It has this description
on every prefix and specializes to the actual quotient on
each retained local interval. Matching on several positions,
including finite joins and intersections of the tests on the
separate positions, has the same properties.
\end{proposition}

\begin{proof}
Take a split lower width with a strict reserve. Increase it to
$W$ by rational squares, subdividing until the negative shifts
needed for each generating system stay in the domain. At each
step take the last surjection of its Koszul complex. The matrix
$L_-$ of all resulting paths covers $D(W)$, and covers the
corresponding object of $\mathcal N$. From $W$ increase to
a split upper width, taking at each step all members
$p_{i,r}$ of a generating system. Denote the column of all
paths by $F_+$, with entries $\prod_i p_{i,r_i}$. It is
monic in $\mathcal N$. Impose on a column of terminal values
the equations
\[
            p_{i,r}u_{\ldots,s,\ldots}
                   =p_{i,s}u_{\ldots,r,\ldots}
\]
in the $i$th index, holding the others fixed. Complete each
target by a further full column to a split end. Write $R_0$
for the matrix of the completed equations. In the ambient
diagram $R_0F_+=0$, and in $\mathcal N$
\[
                      \ker R_0=\operatorname{im} F_+ .
\]
Indeed the further columns are injective. Exactness at the
first two terms of the Koszul complex gives a unique preimage
for one index, and its uniqueness passes the remaining
equations to the preimage. Repeat for all indices.

Define $U(W)$ in the original diagram as the image of $F_+$
in the direct sum of the actual upper matching quotients.
On any age interval $J$ the induced filtration satisfies
\begin{equation}\label{fr:sandwich}
       \operatorname{im}\overline{F_+L_-}_J
                    \subseteq U(W)_J\subseteq\ker\bar R_{0,J}.
\end{equation}
For the first inclusion use the cover on the prefixes and
then take their quotient. For the second use the zero
composition before grading. Both outside terms involve only
returns. Their lengths in every shrinking cell limit agree
by Lemma~\ref{fr:returns}, with common value \eqref{fr:density}.
Here the upper split quotients on a cell are generated by
the strict inner rectangles, using the right endpoint of
the age interval to lift a rectangle and the split length
formula to exhaust the cell.

For any finite filtration the rank of an image is at least
the sum of the ranks of the graded images, and the length
of a kernel is at most the sum of those of the graded kernels.
The difference of the outside lengths in \eqref{fr:sandwich}
therefore tends to zero on the whole box. Otherwise along
meshes tending to zero some cells have a positive discrepancy
per unit mass, contradicting the comparison at a limit of
their centres. This proves equality throughout
\eqref{fr:sandwich} on every prefix.

For naturality on the whole box we need a separate argument.
Every complete column of ordinary paths from a split end to
a split end acts injectively on their matching quotients. Indeed
this follows in a shrinking cell from \eqref{fr:returnrank},
and on each prefix by the kernel bound for a filtration. Given
two upper completions $F_1,F_2$ of $W$, each of their increments
has cross term $-C$. Add a further column $G$ of positive
squares with total cross term $C$. Starting at the split end of
$F_1$, the path formed by $F_2$ and $G$ is a complete return.
Thus appending it does not change the kernel defining $U(W)$.
Commuting $F_1$ and $F_2$ proves independence of the completion.
For an arrow $M:W\to W'$ translate the old completion to $W'$
and add a column cancelling the cross term of the increment of
$M$. Commuting $M$ past the old completion reduces preservation
of the kernel to the split return property. For a mark arrow
without a new cross term no further column is needed. This
proves naturality for the generators, hence also for matrices,
on each prefix.

For clarity, on the cells the rank of $M$ is obtained from
$\overline{F'_+ML_-}$ since the cover is onto and the upper
column is injective. Applying this to the maps of a positive
Koszul complex gives exactness there. On the whole box use
the bound on homology by the sum of graded homology lengths.
At a prime the image of the actual dual completion lies in
the saturated specialization of the generic image, by
integrality and the split assertion. Equality now follows
from the length formula on the two sides. The comparison
used local matrix ranks throughout.

We explain the two further exactness arguments used for the
tests. For a complex of horizontal sections assume vanishing
of homology in degrees $j\ge j_0$ at split ends. This applies
to a generating system, or to a regular sequence up to the
last term, by filtering the split jet quotient by normal order.
Each graded piece uses the ordinary sequence on the free
coordinates. Choose a rank one summand $-hab^t$ in a minimal
rational decomposition of $C$ and put $P=h[(a,b)]$.
The cross rank drops at $W+P$. Form the double complex with
the ordinary Koszul complex in the direction $P$. Its total
homology vanishes. Taking the horizontal homology first,
the term in column zero and degree $j$ has no incoming
differential. Its first target is zero by induction on the
cross rank. Its later targets are subquotients of sums of
$H_{j+i-1}(W+iP)$ for $i\ge2$, zero by descending induction
on $j$. Hence the term itself vanishes. All these enlargements
are positive and preserve the lower reserve.

For conjunctions of matches on separate positions use the
joint rectangles at the split ends. Two such conditions $A,B$
give a natural injection
\[
 U_{A\vee B}\ \longrightarrow\
      \ker\{ U_A\oplus U_B\xrightarrow{(1,-1)}U_{A\wedge B}\}.
\]
The target has exact ordinary complexes by the long exact
sequence, since the displayed difference map is onto. The
injection is an isomorphism at split ends. The last
surjections along the path from a smaller split width then
give surjectivity at every vertex. This proves the meet rule
in dual coordinates as well as exactness for the join.
Induction on unions of conjunctions gives the finite
distributive lattice and the same exactness for differences
of nested events. This argument applies to a repeated
threshold on a given position by first taking the smaller
threshold.

All the paths for disjoint blocks may be taken one block at
a time. In the equations for a given index only its own
block has to be completed again. Commuting actions in
different blocks put the returns in block order, with
all the other blocks split at each return. Thus only the
depths within a coupled block are added. The only coupling
of two measured positions used below is for a mixed second
moment. All other positions can be kept separate. In
particular the depth margin is independent of the number
of repetitions.
\end{proof}
\subsection{Positive tests and their joint lengths}\label{fr:positive}

The matching rule just proved gives multiplicities. To make
observations on the same object we also need the positive and
negative outcomes of each observation. We give the construction
for three increments. The same verification allows any fixed
number of repetitions on separate positions.

For a generating system of $l$ sections of degree $P$, use
the quotient from $l$ copies at the initial width $D$ to
the width $D+P$. A success is the dual cut of this quotient.
The other graded piece is given in primal coordinates by
the kernel. Indeed the kernel bundle on the common layer
is the tensor product of the initial line with
\[
      \ker(\mathcal O^{\oplus l}\longrightarrow \mathcal L_P).
\]
Its Koszul resolution only uses the negative shifts
$-jP$, $1\le j\le l-1$. Take the tensor product of the
two-step filtrations for the increments, twisting by the
initial line once. These filtrations split on a common affine
open cover, including when two increments use one auxiliary
variable. The subquotients have resolutions built from the
shifts $D+\sum_i n_iP_i$ with $-(l_i-1)\le n_i\le1$.
Choose the steps small enough to keep all these widths in the
positive domain, counting both occurrences of a shared end.
By the extension lemma \ref{nf:extensionlemma} the subquotients
and images of these sequences are positive objects, and
the sequences stay exact. The same applies after replacing the
environment by any of the matching quotients and their successive
differences from Proposition~\ref{fr:three-matrices}. In the
commutative diagram with a matching quotient, exactness on its
kernel identifies the joint success with the intersection of
the two success cuts. Thus adjoining the filtration to the
lattice of matching events gives all increasing events. Their
ranks are the sums of their graded lengths. Equivalently, remove
a maximal atom of an increasing set at a time, applying additivity
to the associated short exact sequence. Division by the total
length gives the finite probability law. Differences of events
can be calculated directly on the graded objects.

We check the specialization of this calculation for a surface.
At the split diagonal widths we already have the actual
quotients by Proposition~\ref{fr:three-matrices}. For a
positive vector bundle $B$ in the calculation, realize it as
the kernel of a matrix $M$ between two sums $E_0,E_1$ of
sufficiently high diagonal lines. This is obtained by embedding
$B$ into $E_0$ with locally free cokernel $C$, then embedding
$C$ into $E_1$. Both cokernels stay in the positive domain.
If $K_i$ are the kernels of the matching quotients on $E_i$,
the resulting length is
\[
                        |M^{-1}K_1|-|K_0|.
\]
The specialization of the generic inverse image is contained
in the local inverse image because the diagonal matrix is integral and
respects the specialized cuts. The discrepancy of the local
length from the generic length is therefore nonnegative. Apply
the same proof to $C$. Exactness on $0\to B\to E_0\to C\to0$
makes the two discrepancies sum to zero. This proves equality
for both. The argument applies to each subquotient of the
filtrations. At an intersection the actual local intersection
contains the specialization, and at a sum it is contained in
the specialization. Equality of lengths in the finite lattice
makes all these inclusions equalities. This use of the cokernel
works also for a width whose degree in one square is two.

For the test we need an additional horizontal mark $w$ with
length $2D$ at width $D$. Start with an ordinary surface mark,
normalized to have length $D^2$. Fix $0<a_0<1/2$ rational and
a regular section of degree $a_0[w]$, and take the cokernel
between $D-a_0/2$ and $D+a_0/2$, dividing lengths by $a_0$.
One chooses the section on a fixed layer, keeps its good
reductions and then pulls back by finite flat maps. The lower
width has a strict reserve. The section is monic on split
widths by the regular sequence argument. Its cokernel retains
the generating complexes by the long exact sequence. Exact
extension gives the same cokernel at the mixed widths. For
every length polynomial $P$ concerned this operation is
\[
 \frac{P(D+a_0/2)-P(D-a_0/2)}{a_0}
                         =\partial_{[w]}P(D),
\]
since the degree in $D$ is at most two. It is performed
before choosing the signs in the test.

\subsection{Two moments of the observations}\label{fr:moments}

In a single position write
\[
 W=\begin{pmatrix}s&-\gamma\\-\gamma&T\end{pmatrix},
 \quad \gamma>0,\quad B=T+c/\nu,\quad
 f=F_2(e-\lambda u),\qquad
 \Lambda=\kappa(sT-\gamma^2)Tc^2 .
\]
Here $s$ denotes the width of $y$ and $c$ that of $z$.
The factor $\Lambda$ is the length before imposing the matching condition,
in cell units. The density of the matching quotient and
three derivatives are
\begin{equation}\label{fr:derivatives}
\begin{aligned}
 P&=f(sB-\gamma^2)B, &P_s&=fB^2,\\
 P_c&=(f/\nu)(2sB-\gamma^2), &P_{sc}&=2fB/\nu.
\end{aligned}
\end{equation}
The scale of the mixed term is
\begin{equation}\label{fr:d}
 d=f\gamma B/\sqrt\nu,\qquad
          P_sP_c/d^2=1+2(sB-\gamma^2)/\gamma^2\quad(f>0).
\end{equation}

Choose positive rational squares $a,b$, and a small positive
rational square $\delta$. For a label $b_j$ adjoin its fixed
column with input $y_0$ and output $z_0$, and the mark $w$
constructed above. Each auxiliary width is one, so the column
and the new mark contribute lengths two and two.
For independent uniform signs $\epsilon_i$ apply the three
positive tests with degrees
\begin{equation}\label{fr:increments}
 \delta[\sqrt a\,y+\epsilon_1 y_0],\qquad
 \delta[\sqrt b\,z+\epsilon_2 w],\qquad
 \delta[w+\epsilon_3 z_0].
\end{equation}
Use the same number $l$ of generators by allowing repetitions.
The sections can be pulled back from fixed generating systems
on the division towers. Taking $4l\delta<1/4$ leaves room at $w$
for both negative shifts and the central difference.
The other lower bounds will be imposed at the chosen widths.
Uniform choices are realized by direct sums with equal weights.

Let $I_j$ be the success indicator for matching and all three
increments, conditional on the choice of $j$. Put
$\sigma=\epsilon_1\epsilon_2\epsilon_3$. In the following
moment formulas evaluate $P$ and its derivatives and $d$ at
$s'=s+\delta a$, $c'=c+\delta b$. Retain the original $\Lambda$.
For two marks of one type put
$E(v,w)=\partial_{[v-w]}-\partial_{[v]}-\partial_{[w]}$.
Let $L_j$ be the open contraction given by
\[
                  E(y,y_0)E(z,z_0)P_{\rm ext}=-2L_j
\]
with the widths of the fixed column removed after
differentiating. The polynomial $P_{\rm ext}$ here includes
the fixed column. Write $\omega$ for the frequency, age
and colour. Expectations conditional on $\omega$ may equally
be read as density identities on every cell.

\begin{lemma}\label{fr:two}
For every label $j$,
\begin{align}
 4l^3\Lambda\,\E(I_j\mid j,\omega)
      &=\big(4(1+\delta)(1+2\delta)-\delta^2\big)P
                  -2(1+2\delta)\delta^2aP_s \notag\\
      &\hspace{9mm}{}-2(1+\delta)\delta^2bP_c
                         +\delta^4abP_{sc}=:B_0,\label{fr:even}\\
 4l^3\Lambda\,\E(\sigma I_j\mid j,\omega)
      &=2\delta^3\sqrt{ab}\,L_j.\label{fr:odd}
\end{align}
Choose $j$ uniformly in $\{1,\ldots,k\}$, $k=8$, and put
\begin{equation}\label{fr:V}
          V=\frac{2kl^3\Lambda}{\delta^3\sqrt{ab}}\,\sigma I_j b_j .
\end{equation}
On two distinct positions with their own sets of parameters,
\begin{equation}\label{fr:pair}
                    \E(V_1\cdot V_2\mid\omega)=d_1d_2.
\end{equation}
For the unsigned indicators with prescribed labels the joint
expectation is the product of the separate expectations.
\end{lemma}

\begin{proof}
The three positive outcomes give the length at the sum of
the shifts in \eqref{fr:increments}, divided by $4l^3\Lambda$.
Write $i_1,i_2,i_3$ for the multiplicities of their mixed
entries. The external column and the differentiated mark
each have two ends, counting a diagonal as two. Hence both
$i_1+i_3$ and $i_2+i_3$ belong to $\{0,2\}$. The contraction
rules at a degree one end $w$ are
\[
       E(z,w)E(w,z_0)\ \longmapsto\ E(z,z_0),\qquad
       \tfrac12E(z,w)^2\ \longmapsto\ -\partial_{[z]} .
\]
For $w$ these are the ordinary rules with the extra
$\partial_{[w]}$ already inserted. At $y_0$ they are the
elliptic rules. The case $i_3=2$ gives $-\delta^2P$.
When $i_3=0$ one can square either mixed entry, or both,
giving the two negative derivative terms and the positive
fourth order term of \eqref{fr:even}. With no mixed entries
the external lengths are $2(1+\delta)$ and $2(1+2\delta)$.
For $i_3=1$ all three entries occur once. Each contributes
a minus sign in the convention for $E$, and the remaining
contraction is $-2L_j$. This proves \eqref{fr:odd}.

On two positions the contraction identity \ref{nf:contraction}
gives for the sum over $j$ of the products of the open contractions
\[
       -\tfrac12 E(y_1,y_2)E(z_1,z_2)P_{12}.
\]
Indeed, the real trace pairing of the eight fixed columns is
$-2$ times the identity in the edge convention. Inserting the
identity on this space between the two open paths contracts
them with the inverse matrix $-\tfrac12 I_8$. This uses the
full frame and applies to the polynomial of the simultaneous
success. Equivalently, append the two open paths as a last row
and column to the pairing and take its Schur complement.
With off-diagonal variables $h_1,h_2$ the determinant in
that polynomial is
\[
 \det\begin{pmatrix}
 s'_1&h_1&-\gamma_1&0\\
 h_1&s'_2&0&-\gamma_2\\
 -\gamma_1&0&B'_1&h_2/\nu\\
 0&-\gamma_2&h_2/\nu&B'_2
 \end{pmatrix},
       \qquad B'_i=T_i+c'_i/\nu .
\]
Its $h_1h_2$ coefficient is $-2\gamma_1\gamma_2/\nu$.
The remaining determinant has zero linear term and contributes
$B'_1B'_2$. Multiplication by $f_1f_2$ proves \eqref{fr:pair}.
In the two unsigned averages only diagonal derivatives remain.
The joint diagonal polynomial factors, proving the last assertion.
\end{proof}

\subsection{The common unit column}\label{fr:column}

For each fixed set of parameters take disjoint repetitions.
Freeze unused positions at their default widths and normalize
the additional factors by their lengths. A finite list can be
recovered by retaining the auxiliary factors on its positions
before passing to the limit, as in \cite[\oasource{906}{907}{lines~44966--44982}]{OA}.
One may choose the test at a position from a finite menu with
fixed positive probabilities. In that case set an observable
to zero off its own choice and divide by the probability of
the choice. The law on old positions is unaffected. For the
vertical variables this follows from the split replication
isomorphisms and the comparison with a split width proved in
\S\ref{fr:spectator} below. Thus the finite graded laws are
consistent. Countably many rational choices suffice, followed
by completion for the rank distance.

Take first a batch with $d$ bounded below on the box.
Put $V_i'=V_i/d_i$. For a real linear combination with
$\sum a_i=0$, Lemma~\ref{fr:two} gives
\[
 \E\left(\left\|\sum_i a_iV_i'\right\|^2\mid\omega\right)
        =\sum_i a_i^2\{\E(\|V_i'\|^2\mid\omega)-1\}.
\]
The second moments on this batch are bounded. Its empirical
means therefore converge in $L^2$ to a column $\alpha$ with
$\E(\|\alpha\|^2\mid\omega)=1$. Comparing two disjoint batches
by this identity gives the same limit whenever their joint
test is allowed. For one further position, even if its $d$
vanishes somewhere, averaging the other position of
\eqref{fr:pair} gives
\begin{equation}\label{fr:pairlimit}
       \E(V\cdot\alpha\mid\omega)=d,\qquad
       \frac1m\sum_{i=1}^m V_i\longrightarrow d\alpha
                              \quad\text{in }L^2
\end{equation}
for repetitions of the further position. Expand the square
of the difference for the second assertion. For a prescribed
$j$ the unsigned averages converge by the last assertion of
Lemma~\ref{fr:two}. Using \eqref{fr:V} for the difference
shows that the two frequencies of positive outcomes with
label $j$ and prescribed sign $\pm$ converge to
\begin{equation}\label{fr:frequency}
            \frac{B_0\pm 2\delta^3\sqrt{ab}\,d\alpha_j}
                 {8k l^3\Lambda},
          \qquad \alpha_j=b_j\cdot\alpha .
\end{equation}
Here the label is included in the event. For an additional
choice of test from a menu the actual probability is also
multiplied by its selection probability.

We give the two choices of widths that justify the use of
a common limit. Write
\[
 W_*(v)=v\begin{pmatrix}2&-1\\-1&2\end{pmatrix},
           \qquad v\in4^{\Z},\quad Nv\le c\le2Nv .
\]
Use $a=v,b=c$ in \eqref{fr:increments}, choosing $c$ a
rational square. Changing the units on the elliptic and
surface marks by $d_y,d_x$, powers of two, reads $W$ on
the original object at $DWD$ with $D=\diag(d_y,d_x)$.
The determinant factor is $d_y^2d_x^4$. The same factor
occurs in \eqref{fr:density}, with the shift on the surface
block transformed by congruence. Indeed on a common divisible
layer the polarization on that block is the pullback by
multiplication by the cleared $d_x$. All inverse images of
a point must be taken together. Several readings use the
smallest multiplier and then the corresponding unions of
branches. The multiplication maps are finite étale at the
odd primes under consideration. Taking $d_y=d_x=v^{-1/2}$
therefore reads $W_*(v)$ at the same old width $W_*(1)$.
All factors introduced by the reading cancel in the ratios
of measured lengths to ambient lengths.

At each sufficiently large $v$ reserve reference trials at
$e=\beta Nv$, $\lambda=2N$ with $\beta>0$ fixed and small.
For $v\ge4h/\beta$ the effective depth is at least $\beta Nv/2$.
Two successive scales have ratio four, so after division by the
smaller width the two Schur complements and both horizontal
widths in vertical units stay in a fixed compact positive range.
Choose $\beta$ and the test steps within this two-position
reserve. The equality of limits passes along any finite chain
of successive scales. Every further test needs comparison
only with the reference batch at its own scale. On overlapping
bands use a common reference on the overlap. This proves the
assertion also for subbands and age prefixes. The construction
with disjoint repetitions permits omission of any prescribed
finite set of positions.

For the second choice take fresh copies at
\[
 W_n(A)=n[y-x]+A[y]+T_0[x],\qquad A,T_0>0 .
\]
Take $A,T_0,c/\nu$ comparable to a fixed reference scale,
with a strictly positive depth and fixed diagonal shifts.
The Schur complement is $T_0+nA/(n+A)\ge T_0$, so the
lower reserve is independent of $n$. At each fixed $n$
we compare to that one reference scale. Now
\eqref{fr:d} gives, uniformly on the box,
\begin{equation}\label{fr:normtest}
             \sqrt{P_{n,s}P_{n,c}}/d_n=1+O(n^{-1}).
\end{equation}

Here one has to control the two derivatives also on an event
from earlier positions. Let $E$ be any finite such event and
$P_{i,E}$ the unnormalized diagonal length restricted to it on
a new copy. Insert into the menu of this copy the separate
diagonal tests at $(s',c')$, $(s+4\delta a,c')$ and
$(s',c+j^2\delta b)$ for $j=2,3$. All four are obtained by
positive increments. Choose the common $\delta$ small enough
for their negative shifts. The length is of degree at most
one in $s$ and two in $c$. These four values recover both
derivatives at $(s',c')$. At each value the normalized count,
multiplied by the ambient length and the number of copies in
the generating surjections, has expected value $P_n$ there.
The two-position diagonal formula makes the conditional
variance of the average $O_n(1/m)$. Multiplication by $\one_E$
and conditional expectation preserve convergence in $L^2$.
By interpolation,
\[
 \frac1m\sum_i P_{i,E,s}\longrightarrow
       \Pr(E\mid\omega)P_{n,s},\qquad
 \frac1m\sum_i P_{i,E,c}\longrightarrow
       \Pr(E\mid\omega)P_{n,c}.
\]
By \eqref{nf:gram} the open contraction on a positive grade has modulus bounded
by the geometric mean of the two diagonal derivatives.
To see this, test the nonnegative first derivative on the square of
a linear combination of the two ends, in each real unit
direction of the fixed frame. Summing over the grades of $E$
and then over copies by Cauchy--Schwarz gives
\[
 \|\E(\one_E\alpha\mid\omega)\|
     \le \Pr(E\mid\omega)\sqrt{P_{n,s}P_{n,c}}/d_n .
\]
We used \eqref{fr:pairlimit} at fixed $n$ before varying $n$.
By \eqref{fr:normtest} the right hand side tends to
$\Pr(E\mid\omega)$. Approximation by finite events extends the
inequality to the events of $\alpha$. Apply it to
$\{b\cdot\alpha>1+\epsilon\}$ for a countable dense set of real
unit vectors $b$. This gives $\|\alpha\|\le1$ almost everywhere.
Its conditional second moment is one, so
\begin{equation}\label{fr:unit}
                           \|\alpha\|=1\quad\text{almost everywhere}.
\end{equation}
\subsection{Unmeasured positions and complementary cuts}
\label{fr:spectator}

We justify two compatibility facts used in the empirical
construction. First add an unmeasured block
$W=\left(\begin{smallmatrix}S&C\\C^t&T\end{smallmatrix}\right)$
to a fixed old diagram, with no cross terms to that diagram.
Write $U=S-CT^{-1}C^t$ and let $W_m$ replace $U$ by $mU$,
where $m$ is a positive integer. In any prescribed old quotient
the length is multiplied by $\det U\det(T)^2$. This follows
for a conjunction from \eqref{fr:density} and for a union by
the meet rule. An ordinary increase on the new block is monic
on the old quotients. Take this increase first in a completion
and use Proposition~\ref{fr:three-matrices} on the corresponding
single branch. The same fact also follows by composing with a
full column to a split end and testing the branch in
$\mathcal N$.

Suppose that the first and second blocks of $W$ have respectively
$b$ and $d$ axes. The critical pencil on a pure first direction
identifies width $m$ times the span with $m$ copies at the
original span. Diagonalize $U$ rationally and apply this to
its $b$ directions. On the environment this gives $m^b$ copies.
On each old cut the dual map lands in the corresponding direct
sum, and the lengths already agree by the preceding calculation.
The map and its inverse are integral, so costs scale by $m^b$
as well. For $0<\epsilon<1$, once $m$ is large we have
\[
 (1-\epsilon)(mU\oplus T)\preceq W_m
                        \preceq(1+\epsilon)(mU\oplus T)
\]
by taking the Schur complements. On both split bounds the free
replication maps intertwine the old returns. In primal direction
the ranks of commuting matrices are monotone under the increases
by injectivity on the targets. In dual direction a cut upstairs
maps onto the corresponding old cut downstairs. At scalar width
$\ell h$ all dual costs are nonnegative, so the cost of this
image is at most that of the cut upstairs, by the degree inequality
for the quotient by the kernel. Consequently, after division by
$m^b$, the ranks and costs are squeezed between their values
at the split unit block multiplied by
\[
                  (1\pm\epsilon)^{b+2d} L(W).
\]
The inequalities for costs concern the old cuts on which the
replication isomorphisms act. We will use them for a single old
match. First let $\epsilon$ tend to zero for the fixed finite
diagram and only then increase the number of positions. No
depth is spent on unused variables. In particular an event
obtained by a rank limit on other positions has the same
relative length for every width on this block. This holds
also in the local interval diagrams, including the two-band
diagram below, since the complete columns, the replication maps
and their inverses intertwine the scalar crossings.

Next, the two signs in \eqref{fr:frequency} give actual
complementary cuts. On a fixed compact band take $c=\rho v$,
$e=\beta v$ and $\lambda\ge\sup\nu$ fixed in the last case,
where $\rho$ is a suitable positive rational square and $\beta$
is sufficiently small. With $a=v,b=c$ and $W=W_*(v)$, the
success frequencies at threshold $e+d_0$ have the form
\begin{equation}\label{fr:translated}
   \left(\beta+\frac{d_0-\lambda u}{v}\right)^2
                     \{A(t)\pm B(t)\alpha_j\}.
\end{equation}
For bounded $d_0$ and bounded ages this holds for all large
$v$. The two coefficients are continuous on the band and
$B$ has positive minimum. The error in mean square of a
frequency formed from $M$ trials is $O(1/M)$ uniformly in $v$.
Indeed the unsigned covariance is zero on distinct positions and
the normalized vectors in \eqref{fr:pairlimit} are uniformly
bounded since $\Lambda\asymp v^5$, $d\asymp v^4$ and
$\sqrt{ab}\asymp v$. Moving the threshold by $d_0$ changes
one success by length fraction $O(|d_0|/v)$, by nesting and
\eqref{fr:derivatives}. Thus with $M=\lfloor\sqrt v\rfloor$
the change of any event defined by a count threshold tends
to zero, by summing over the $M$ positions.

For a continuity point $a_0$ of the $j$th marginal, use on
a short subband about $t_0$ the count thresholds
$\beta^2(A(t_0)\pm B(t_0)a_0)$ in the two signs. The resulting
increasing events converge in rank distance to
$\{\alpha_j>a_0\}$ and its complement. Indeed take $v$ to
infinity and then let the oscillation on the subbands tend
to zero. For a finite number of boxes avoid the atoms of
the sum of their marginal measures. Rectangles and regularity
of the measure now give all Borel events in the column and
their complements. The distance between increasing events
is the mass of their symmetric difference by the graded length
calculation. Hence the limiting cuts have zero intersection
and span the slot, giving a projection. The same argument
at the chosen place gives the corresponding complementary
local cuts and their graphs. This is a simultaneous construction
in rank distance. The bounded threshold shifts above show that the same
projections are obtained after restriction to a prefix,
subdivision or change of scalar width by a radix. In particular
we may compute a projection using positions avoiding any
specified finite auxiliary diagram.

\subsection{Commuting the projections on two bands}\label{fr:commute}

Fix a good prime $p$, an integer $j\ge1$, and a duration
$D>0$. Put $q=p^j$ and $\Delta=D/(N\log p)$. In dual
coordinates the crossings in the two directions are injections
if we increase thickness by $\Delta$ each time. Their composition
is the inclusion of thicknesses. For a high projection $P_H$,
consider its action from the low side by
\[
       S_L^\vee(h)\xrightarrow{\ \uparrow\ }
       S_H^\vee(h+\Delta)\xrightarrow{\ P_H\ }
       S_H^\vee(h+\Delta)\xrightarrow{\ \downarrow\ }
       S_L^\vee(h+2\Delta).
\]
Here the slots include the same marked positions and coefficient
objects. Fix one finite low observation. Construct $P_H$ on
positions avoiding that observation. On the split ends use
unramified inner tables in a common fine colour. For arithmetic
Frobenius $f_p$ and a high label $P'$ the identity
\[
                  (f_p^j\gamma)^{-1}f_p^j P'=\gamma^{-1}P'
\]
preserves the vertical label. The two changes of colour cancel.
At high thickness the unused positions retain the vertical
packet and its independent complement, so the high projection
preserves both. A rectangle for \eqref{fr:budget} consequently
returns to the same low match at thickness $h+2\Delta$ and
threshold $e+2\lambda\Delta$. This holds at mixed widths by
using the same completion on the two sides. It also holds after
the positive observations since all generating maps are natural on
the matching quotients and the auxiliary factors are unchanged.
Pass first to the join of inner rectangles, then to finite
increasing expressions.

Apply this inclusion to the two increasing approximations of
a low event and its complement at the two thicknesses. By
\eqref{fr:translated} adding $2\lambda\Delta$ to each threshold
has vanishing effect in the limit. Thus
\begin{equation}\label{fr:commuting}
       (\downarrow P_H\uparrow) P_L(h)
            =P_L(h+2\Delta)(\downarrow P_H\uparrow).
\end{equation}
The order of these limits matters. For each finite low table
we have used a high realization avoiding that table, and the
second moment calculation identifies its limit with the same
$P_H$. Only then does the low approximation vary. The
symmetric assertion follows by interchanging the bands.

Now take the residue evaluation on intervals of duration
$2^{-m}$ as in \cite[Lemma 9.21 and \oasource{913}{913}{lines~45157--45167}]{OA}.
Any fixed positive difference of thickness is available on
the tail. By continuity the slots of equal thickness coincide
in this limit. The two sets of projections commute there
by \eqref{fr:commuting}. Their products define a joint
probability $\mu$ on the two copies of the row space with
the common frequency and age. For countable additivity, approximate
each member of a decreasing sequence of finite unions of
rectangles from within by compact rectangles, with summable
losses controlled by the two marginals. If the intersection
is empty, a finite intersection of the compact approximations
is empty. The total loss can be made arbitrarily small.
In the residue the threshold increment of a fixed unused
match tends to zero. Thus the joint projections act on each
of the two matches. They also act on the ordinary graph
quotient, which uses only the unused horizontal factors.
We have yet to identify the support of this joint measure.

\subsection{A bound for a common image}\label{fr:image}

The following estimate is useful also with several measured
columns. All arrows are natural for the given section actions
and extend over the positive neighbourhoods used in the
calculation. We recall how to compute with images, which need
not themselves have exact Koszul complexes.

\begin{lemma}\label{fr:link}
Let $f:S\to T$ be an arrow between exact section diagrams
and put $R(D)=|\operatorname{im}f(D)|$. Adjoin a separate
positive link with input $a$, output $b$, length
$(A+\nu_0 B)^r$ at widths $A,B$, and exact domain
$A+\nu_0 B>0$. For an old row $x$ of the input type,
\[
    R_{\rm ext}(D+N[a-x])=N^r R(D)\qquad (N>0).
\]
For a unit column with elliptic input $a$ and $\nu_0=1$,
one can also add $c([a]-[b])$ on the left for any real $c$.
\end{lemma}

\begin{proof}
First consider a single variable $t>0$ in which the lengths
of $S,T$ have degrees at most $r$ and $|T(t)|=At^r$.
Take a rational step $h$ and commuting generators $p_j$.
Use independently for each $i$ the formal section
$\sum_j Z_{i,j}p_j$ between the direct sums indexed by
homogeneous monomials of consecutive degrees. It is monic
by the coefficient argument of \ref{nf:positive}. The
cokernel retains the other exact complexes. After dividing
lengths by the numbers of monomials and letting the degrees
tend to infinity, every fixed shift of the degrees has
ratio one. Such shifts can be compared by multiplication
by a fixed monomial, whose cokernel has limiting length
zero. These injections on images and kernels give
monotonicity of their lengths, and bound the increase of
$R$ by that of the source. The same reasoning applies to
positive rational sums of squares, and comparison at a
common upper width gives continuity in the interior.

For $t=(L+1)h$, take $L\ge r$ formal sections. Quotient by
the sum of the images for each $r$-element subset $J$.
The length on either diagram is the $r$th backward
difference, hence is constant. Thus each fresh formal
section induces an isomorphism on this quotient. By
permuting the variables the image length of the induced
arrow is a common number $b_h$ independent of $J$ and of
the point of the grid above $rh$. The map onto the direct
sum of the $\binom Lr$ quotients is surjective in the rank
limit. To see this, multiply from $(r+1)h$ by the sections outside $J$.
The result fills the $J$th quotient and vanishes in all the
others. Comparing source and target now gives
\[
 0\le R(t)-\binom Lr b_h
       \le A\{t^r-L(L-1)\cdots(L-r+1)h^r\}.
\]
For two prescribed rational values use the same grid and
the same formal sections, adding unused variables as necessary.
Since $b_h\le A r!h^r$, letting $h\downarrow0$ gives the
same ratio $R(t)/t^r$ at both values.

Apply this to $t=N$. In the length polynomials the new link
uses exactly $2r$ ends and the degree in $[a-x]$ is at most
$r$, so the new factor is $N^r$ by \eqref{nf:top}. In the
case of an elliptic input and a unit column, a term using
$[a]$ or $[b]$ has exhausted the two ends of the column.
The split length $A+B$ therefore cancels their difference.
To check that the shifted widths are interior, subtract a
small positive reserve from the old widths and start the
column at $c([a]-[b])+\epsilon(2[a]-[b])$, then choose
$\epsilon$ sufficiently small. To identify the constant
of proportionality use
\[
 (1-\delta)[a]-C_\delta[x]\preceq [a-x]\preceq
                         (1+\delta)[a]+C_\delta[x].
\]
Multiply by $N$ and add $D$ and the allowed extra shift.
For small $N$ the two split bounds are admissible.
Divide the corresponding rank bounds by $N^r$ and let
$N\downarrow0$, then $\delta\downarrow0$. This gives the
assertion, with real parameters by continuity.
\end{proof}

For any diagram $B$ write $\widehat P_B$ for its length
polynomial after extracting the highest coefficients of
the auxiliary links as in \eqref{nf:top}. Denote by
$B_i(w)=\partial_{[w]}\widehat P_{M_i}(D)$ the positive
quadratic form on effective rows of a quotient $M_i$.
An effective row here is obtained by substituting the
outputs of auxiliary links into an actual row of marks
of one type. The zero row rule of \ref{nf:determinant}
makes the derivative independent of the lift. Only the
zero row rule for the source, and thus by positivity also
for its quotients, is needed.

\begin{lemma}\label{fr:image-increment}
Suppose $f$ factors through each of the quotients
$S\twoheadrightarrow M_i$, with the factorizations valid
also after adding the links. Let $y$ be an old elliptic mark
of width $A$. Suppose effective rows of the same output type
satisfy $\sum_i w_i=\lambda v y$ for a unit column $v$ with
positive link as above. The lifts and the column are fixed as
$A$ varies. If the diagrams are defined in a neighbourhood of
$A_0-\sigma\le A\le A_1$, $\sigma>0$, then, with $t=A_1-A_0$,
\begin{equation}\label{fr:image-estimate}
 \lambda^2\{R(A_1)-R(A_0)\}
       \le \left(t+\frac{t^2}{2\sigma}\right)
                        \left(\sum_i\sqrt{B_i(w_i)}\right)^2 ,
\end{equation}
where the derivatives on the right are taken at $A_0$.
\end{lemma}

\begin{proof}
If $\lambda=0$ the inequality follows from positivity. Changing
the sign of $v$ if needed, take $\lambda>0$. Adjoin a fresh
copy of $v$ with
input $a$ and output $b$, and put $L=[a-y]$. For $s>0$,
\[
       N^{-1} R_{\rm ext}(D+NL+s[b])\longrightarrow R(D+s[y]).
\]
Indeed write $s[b]=s[a]-s([a]-[b])$ and bound $[a]$ below by
$(1-\delta)[y]-L/\delta$ and above by
$(1+\delta)[y]+(1+1/\delta)L$. Apply Lemma~\ref{fr:link}
and let $N$ tend to infinity before $\delta$ tends to zero.
Any other fixed links give the further exact powers of $N$
by the same lemma, adjoining the fresh copy last.

Take actual lifts $r_i$ of $w_i$, and $r_0=\lambda b-\sum_i r_i$.
It is zero after substitution. For $p_i>0$ with
$\sum_{i\ge0}p_i=1$, use the ordinary square inequality
\[
                   s[b]\preceq s\lambda^{-2}
                                   \sum_{i\ge0}[r_i]/p_i .
\]
Starting at the linked width, add the squares on the right
in order. Bound the first image increment by the source
length increment and each subsequent one by the increment
of $M_i$, since the arrow from $M_i$ onto the same image
has nondecreasing kernel length. The bounds for real rows
follow by rational approximation. Divide by the product
of the link scaling factors, let $N$ tend to infinity and
then divide by $s$ and let $s\downarrow0$. The zero row
contributes zero and the upper right derivative satisfies
\[
          \lambda^2 D^+_A R(D)\le\sum_{i\ge1} B_i(w_i)/p_i .
\]
Optimize by taking the weights proportional to the square
roots, letting the weights of zero terms tend to zero.
Each $B_i$ is nonnegative and affine in $A$, since the mark
$y$ is elliptic. On the stated interval its value for $A\ge A_0$
is at most $(1+(A-A_0)/\sigma)$ times its value at $A_0$.
The source bounds make $R$ locally Lipschitz, so integration
gives \eqref{fr:image-estimate}.
\end{proof}

\subsection{Three quotients and a mean square estimate}\label{fr:three}

Return to the common residue at $q=p^j$ and write
$\nu'=q\nu$, $R=R_p^{(j)}$. Denote the columns on the two
bands by $\alpha,\alpha'$. We work at one evaluation and on
one colour. Normalize the joint measure $\mu$ to mass one.
At a position omitted in constructing both sets of projections
take $W_n(A)=n[y-x]+A[y]+T[x]$ and two horizontal surface
marks $z,z'$ of widths $c,c'$ and lengths $Z,Z'$.
The vertical multiplier of this position is
\[
        L_n(A)=(n+T)^2\big(A+nT/(n+T)\big).
\]
In every joint event $E$ its length is $\mu(E)L_n(A)$
by the unmeasured position argument. In particular the
measure does not vary with $n$. We keep $A_0,T,c/\nu,c'/\nu'$
in a fixed positive range allowing the shifts of the tests.
Choose small positive horizontal depths with packet lengths
$l,l'$ whose sum of depths is less than the thickness of the
ordinary graph. Choose a small upper bound on the vertical depth
so that both rectangular budgets are strict throughout the box.
The choices can be made uniformly for $A\ge A_0-\sigma>0$
and large $n$ since $T+nA/(n+A)\ge T$.

At each $n$ use the ordinary increase $n[y+x]$ to the split
widths $2n+A,2n+T$. Choose a transverse projection fibre
for $b\Theta$ with $b$ so large that $(2n+T)/b$ is below
the vertical bound. At that depth the entire fibre gives a
partition by split interpolation. Pair each label with the
two horizontal labels related by the relative Frobenius.
Take one arrow $f_n$ into the direct sum of these triple
evaluations. It factors through the low matching quotient,
the high matching quotient and the ordinary thick graph
quotient. For the first two this follows from the strict
rectangles and completion. For the third, the defining ideal
of the graph at a pair of corresponding points is contained
in the sum of the two point ideals. Its prescribed power
therefore vanishes in the tensor of the truncated rings.
All arrows can be used as natural section maps. At the split
targets this follows by filtering the point rings by order
and using the regular section complexes, and after the
auxiliary links by \ref{nf:shift}. For any joint event $E$
restrict the source of $f_n$ to its summand. This suffices
even if the target retains the whole table.

Write $R_E(A)$ for its image length. Then
\begin{equation}\label{fr:image-lower}
         ll'\mu(E)L_n(A)\le R_E(A)\le ZZ'\mu(E)L_n(A).
\end{equation}
For the lower bound first use the vertical evaluations only.
Together they are injective on the source, so their dual
images span the event. Add the horizontal conditions one
label at a time. Modulo the previous vertical span tensored
with both whole horizontal factors, the new length is the
vertical increment times $ll'$ by external exactness. The
quotient by that larger span gives a lower bound for the
actual increment. This proves \eqref{fr:image-lower} without
assuming that the packets pulled back to a mixed width
are independent. Choose $A_1$ with
$c_*=ll'A_1-ZZ'(A_0+T)>0$. Then
\[
             R_E(A_1)-R_E(A_0)\ge c_*(n+T)^2\mu(E).
\]

On a finite partition by the frequency and the two columns,
choose representatives $\nu_0,\alpha_0,\alpha'_0$ on a cell.
Apply Lemma~\ref{fr:image-increment} to the effective rows
\[
 \alpha_0y-\sqrt{\nu_0}\,z,\qquad
 R(\sqrt{q\nu_0}\,z'-\alpha'_0y),\qquad
 \sqrt{\nu_0}\,(z-\sqrt q R z').
\]
Their sum is $(\alpha_0-R\alpha'_0)y$. For a nonzero difference
use the normalized difference as $v$, realized by
Lemma~\ref{nf:combination}, and its norm as $\lambda$.
The lifts of the three rows use a fixed list of columns
of the frame and the actual Frobenius link. In these lifts
only coefficients vary with the representatives. The last
derivative is zero on the graph, hence on its event summands
by positivity. The first derivative depends on the low
representative, and the second on the high representative,
since left multiplication by $R$ preserves the row norm.
With $t=A_1-A_0$ the result after summing is
\begin{align}
 c_*(n+T)^2\int\|\alpha-R\alpha'\|^2\,d\mu
  &\le 2\big(t+t^2/(2\sigma)\big)
      \left(\int B_1(\alpha y-\sqrt\nu z)\right. \notag\\
  &\hspace{30mm}\left.{}+\int B_2(\alpha' y-\sqrt{\nu'}z')\right).
                                                \label{fr:ms}
\end{align}
Here $B_i$ are the first derivatives at $A_0$ on the indicated
marginal. Indeed the derivative on a union is additive by
finite interpolation of length polynomials. The coefficients
of the forms are finite measures, by polarization of the
positive forms on finitely many basis rows and continuity in
rank. Thus one can refine the partition for fixed $n$,
using uniform approximation of the representatives in
these integrals. No lower bound on the norm of the sum of
the three rows enters the estimate.

For the first integral put $s=n+A_0$, $B=n+T+c/\nu$,
$f=F_2(r)$. Before measuring this position subtract the two
diagonal test shifts, so the widths \emph{after} measuring
are $s,c$. For an event $H$ on finitely many other low positions
let $L_{j,H}$ denote the open contraction restricted to this
event, omitting the unused factor $Z'$. By \eqref{fr:odd}
and \eqref{fr:V} on its grades,
\[
              L_{j,H}=\E(\one_H\, b_j\cdot V\mid\omega).
\]
This equality passes to the column cuts by increasing event
approximation on the other positions. Each derivative uses
only finite interpolation at fixed $n$. Hence integration of
the mixed term against the coordinates of $\alpha$ gives
$\E(\alpha\cdot V\mid\omega)=d$ by \eqref{fr:pairlimit}. We
use this single inner product after integration over the
column. For the two diagonal terms only total masses at given
frequency and age are needed, since $\|\alpha\|=1$. Writing
$dm_1$ for the probability marginal on frequency and age,
we obtain
\begin{align*}
 \int B_1(\alpha y-\sqrt\nu z)
   &=Z'\int(P_s+\nu P_c-2\sqrt\nu\,d)\,dm_1\\
   &=Z'\int f\{2(sB-n^2)+(B-n)^2\}\,dm_1=O(n).
\end{align*}
The same formula on the high side uses the unused factor $Z$
and gives $O(n)$. The constants do not depend on the number
of points in the fibre. It follows from \eqref{fr:ms} that
\[
              \int\|\alpha-R\alpha'\|^2\,d\mu\ll n^{-1}.
\]
The left side is independent of $n$ and therefore vanishes.
Taking adjoints gives \eqref{fr:transport} in the residue.

Finally consider a product of projections disjoint on this
graph. Apply the product on a fixed interval with the required
increases of thickness, then repeat it with the shifted
thicknesses. Denote these maps by $f,f'$. By
\eqref{fr:commuting} and path compatibility, $f'f=\iota f$
with $\iota$ the thickness inclusion. This inclusion is strict
for subdivision of the interval. On each graded piece the
inclusion maps the grade of the first image injectively into
the image of the second graded map. Indeed restrict $f'$ to the
first image and use the displayed equality. On pieces of
duration $2^{-m}$ this latter length is $o(2^{-m})$ in the
residue limit. Summing over the equal pieces, with the last
remainder bounded by its duration times the ambient rank,
gives zero on the fixed interval. This is the two applications
argument of \cite[\oasource{915}{915}{lines~45206--45212}]{OA}. Approximation by
rectangles now gives the asserted transport on all allowed
durations.
\subsection{A threshold estimate on one interval}\label{fr:cost}

We finish the proof of Proposition~\ref{fr:row}. In this
subsection $c(E)$ denotes normalized dual cost and we write
$c_0$ for a horizontal width. Take scalar width $\ell h$.
The generic surjection from the neutral source implies
nonnegativity of all dual costs. For a subband $I'\subset I$
and an age prefix of length $h'\le h$, the full slot bound
gives
\begin{equation}\label{fr:prefix}
       c(I',h')\le
       \frac{2N |I'|h'}{\ell h}
          \{\ell h+C h'(\log(2/|I'|)+R_F)\}\ll_{\ell,F}Nh ,
\end{equation}
where $R_F=[F:\Q]^{-1}\log|\operatorname{disc}(F)|$.
Here and below a fixed finite number of colours may be used.

Choose $M_0>4$ and a sufficiently large constant $B_*$ for
the common depth reserve. Take
\[
 v\in 4^{\Z}\cap[B_*M_0h,4B_*M_0h),\qquad
 Nv\le c_0\le2Nv,\qquad e=\beta M_0Nh,\qquad \lambda=2N,
 \qquad 1\le\beta\le2 .
\]
Take $c_0$ a rational square. In the measured position add
$v[y+x]$ to $W_*(v)$. This gives $3vI_2$. The matching cut
downstairs is the dual image of the split cut. The ordinary
arrow is integral and dual image cost cannot exceed the cost
upstairs. The ratio of the two ambient lengths is
\begin{equation}\label{fr:nine}
                    L(3vI_2)/L(W_*(v))=27v^3/(6v^3)=9/2 .
\end{equation}
The unmeasured positions contribute just their length factors
by \S\ref{fr:spectator}. Apply \ref{gs:cost} on the split
surface axis of width $3v$, with the whole age interval and
the same $\beta$. This bounds the integral in $\beta$ of the
normalized cost of the match by $O(Nh)$. The constant can
depend on $M_0,B_*$ and $\ell$.

For a positive test on the whole environment its complementary
kernel in primal coordinates is itself the value of a
restriction family, so has nonnegative degree at this width.
The test cost is therefore bounded by the degree of the
whole slot. Intersecting with the matching cut and the
prescribed sign and label summands costs at most the sum
of the separate costs, by submodularity and nonnegativity.
Thus for either of the two success events $E_{i,\pm}(\beta)$
at repetition $i$ with prescribed label,
\begin{equation}\label{fr:avg}
             \int_1^2 c(E_{i,\pm}(\beta))\,d\beta\ll Nh .
\end{equation}
This argument uses positive tests on the full environment
before imposing matching. It does not require a bound by
the whole slot degree for arbitrary subcuts.

Put $x=u/h$, $q_0=c_0/(\nu v)$, $B=2+(1+\delta)q_0$
and $D_0=((2+\delta)B-1)B$. Using $a=v$, $b=c_0$ in
\eqref{fr:increments}, the limits in \eqref{fr:frequency}
are
\[
           (\beta-2x/M_0)^2 D(t)\{A(t)\pm\alpha_j\},
\]
where
\begin{align*}
 D(t)&=\frac{(M_0Nh/c_0)^2\delta^3\sqrt{q_0}\,B}
                        {48k\kappa l^3},\\
 2\delta^3\sqrt{q_0}B\,A(t)
   &=\{4(1+\delta)(1+2\delta)-\delta^2\}D_0
                     -2(1+2\delta)\delta^2 B^2\\
   &\qquad{}-2(1+\delta)\delta^2 q_0(2(2+\delta)B-1)
                              +2\delta^4 q_0 B .
\end{align*}
In particular $A\ge0$ by adding the two frequencies.
Since $q_0\in[1/2,2]$, $q_0'=-q_0$ and
$1/(8B_*)\le M_0Nh/c_0\le1/B_*$, the norms and Lipschitz
constants of $A,D,1/D$ are bounded independently of $M_0$
and of the band position and thickness.

Use the polynomial
\[
        w(\beta)=30\{6(\beta-1)^2-6(\beta-1)+1\}.
\]
Its moments of order zero, one and two on $[1,2]$ are
$0,0,1$. For $\tau=\pm1$ take the nonnegative observable
\[
 Y_{i,\tau}=\int_1^2 |w(\beta)|\,
           \one_{E_{i,\tau\operatorname{sgn}w(\beta)}(\beta)}
                                                         \,d\beta .
\]
For $Y\ge0$ let $\mathcal C(Y)=\int_0^\infty c\{Y>s\}\,ds$.
Sorting by meets and joins as in \cite[\oasource{917}{918}{lines~45278--45296}]{OA}
gives subadditivity for nonnegative sums. Apply it on each
interval of constant sign of $w$, partitioning by
$|w(\beta)|\,d\beta$. In each piece choose a point of cost
at most the weighted average plus an arbitrarily small error.
The events are nested in $\beta$, so the $L^1$ difference of
upper and lower sums is at most the largest piece mass on
each sign interval. The lengths vary continuously by the
matching formula, and the costs are lower semicontinuous.
By \eqref{fr:avg} and Fatou's lemma we obtain
$\mathcal C(Y_{i,\tau})\ll Nh$. The same bound holds for
the empirical average and its limit. Indeed the mesh error
is uniform in the number of repetitions. Its limit is
\[
       D(t)\left\{A(t)\int_1^2 |w(\beta)|
                  (\beta-2x/M_0)^2\,d\beta+\tau\alpha_j\right\},
\]
since the integral with $w$ in place of $|w|$ is one.

Multiply by $1/D(t)$ and remove the term depending only
on time obtained at $x=0$ in the integral. These operations
preserve a bound $O(Nh)$ for the level integral on bounded
intervals by \eqref{fr:prefix} and the bounded variation
rule in \cite[\oasource{918}{918}{lines~45292--45296}]{OA}. This leaves
$\tau\alpha_j+R(t,x)$ where
\[
 R(t,x)=A(t)\int_1^2|w(\beta)|
          \big((\beta-2x/M_0)^2-\beta^2\big)\,d\beta .
\]
We have $R(t,0)=0$ and $-\zeta\le\partial_x R\le0$ for
$\zeta=240\|A\|_\infty/M_0$, using a common upper bound
for the norm. Add
\[
 -\zeta x-R(t,x)=
      \int_0^1(\zeta+\partial_r R(t,r))
                    (\one_{\{x\le r\}}-1)\,dr .
\]
This uses nonnegative weights on age prefixes and a function
of time alone. The weights and their Lipschitz constants in
time are $O(1/M_0)$. Hence the same level estimate holds
for $\tau\alpha_j-\zeta x$. For any fixed finite list of
affine functions choose $M_0$ so large that the sum of
the absolute linear coefficients of each function times
$\zeta$ is at most one. Add the appropriate signs with
nonnegative coefficients and supply the missing nonnegative
multiple of $-x$ by age prefixes. Bounded translations of
the level parameter only require the cost of the full slot.
This proves \eqref{fr:threshold} and completes the proof
of Proposition~\ref{fr:row}.
\section{Successive elliptic marks on the same vertical variables}
\label{mc:section}

Write $X$ for the whole polarized abelian variety, $g=\dim X$ and
$\kappa=\chi(\Theta)$. We use the ordinary restriction diagram
$Y(T)$ of \ref{gs:ordinary}, normalized to have length $\det(T)^g$.
Even for a product, one position $x$ denotes an entire copy of $X$.
A point of that position specifies all its coordinates. On the
horizontal side we use ordinary lengths, so a free block of $d$
positions of width $R$ has length $\kappa^d\det(R)^g$.

The new leading block in Proposition~\ref{gs:boundary}
has degree one. Taking cohomology lowers the exponent of the
ordinary determinant by one, but a match still refers to the original
variable $x$. We keep this variable throughout the construction. We
also keep an independent copy $y$ and compare it with $y-x$.
The comparison will determine the ranks of the matrices acting on
a match, including the differentials used to construct the next mark.

\subsection{The statement and the domain of the point conditions}

Let $x$ be a column of $d$ ordered variables. Write
\[
 b_0=x,\qquad b_i=b_{i-1}-z_i,\qquad
 b=(a,b_j),\qquad e=g-j ,
\]
where $a$ denotes any additional ordinary variables. Here $z_i$ is a
column of elliptic marks, one per position. These are rules for
substituting in quadratic forms. We use $[u]=u^tu$ for a row and
$A[u]=u^tAu$ for a column. Put
\begin{equation}\label{mc:physical}
 G_j=\sum_{i=1}^j\big(S_i[z_i]+2z_i^t\Gamma_i b_i\big)+T[b],
 \qquad
 \mathcal L_j=\det(T)^{g-j}\prod_{i=1}^j\det S_i .
\end{equation}
The domain of the diagram is $S_i,T\succ0$,
$\Gamma_i$ arbitrary. The domains for point evaluation are smaller.

Partition the measured positions as $I=\coprod_\alpha I_\alpha$,
$d_\alpha=|I_\alpha|$, $G_\alpha=gd_\alpha$. Each $I_\alpha$
has its own depth. Collect them into disjoint blocks $B$ of positions.
Widths within a block may mix the different $I_\alpha$. Thus, in
particular, two positions can have distinct thresholds and a common
nondiagonal horizontal width. The other positions are free. Take the
old $S_i,\Gamma_i$ separate between these blocks and the free
positions. Ordinary widths may have cross terms between all blocks.
For each block choose a positive reserve $E_B$ on the original
variables sufficient for the sum of its ordinary jet depths, as in
\ref{gs:matching}. Start with $B_0=\bigoplus_B E_B$. On the
measured part require, successively,
\begin{equation}\label{mc:reserve}
 \begin{gathered}
 S_i-B_{i-1}\succ0,\qquad T\succ 0_{\rm free}\oplus B_j ,\\
 B_i=B_{i-1}+(\Gamma_i-B_{i-1})^t(S_i-B_{i-1})^{-1}
                                      (\Gamma_i-B_{i-1}).
 \end{gathered}
\end{equation}
Indeed, subtract $B_{i-1}[z_i+b_i]$ and eliminate $z_i$ by a
Schur complement. Thus these are precisely the inequalities obtained
by subtracting the reserves in \eqref{mc:physical} and eliminating
the measured marks. The free marks require only the original
$S_i\succ0$. Each reserve is chosen for its own block, independently
of the number of separate tests elsewhere.

\begin{theorem}[Successive marks and matching]\label{mc:main}
Use the ordinary system, the construction with parameters and the
split evaluations of
\ref{gs:ordinary}, \ref{gs:boundary}, \ref{gs:return}
and \ref{gs:matching}. The following diagrams can be obtained in
one extension of the original restriction system, for
$0\le j\le g$ and every finite number of positions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item There are diagrams $\mathcal H_j(\mathbf S,T,\boldsymbol\Gamma)$
of length $\mathcal L_j$, with commuting elliptic section actions
in the $S_i$, ordinary actions in $T$ and the original action on $x$.
An ordinary increment $P[x]$ adds $P$ to every $S_i,\Gamma_i$ and
to the $b_j$ part of $T$. Denote this change by $+P$. The actions
respect separation of positions. With no additional ordinary variables,
\begin{equation}\label{mc:anchor}
 \mathcal H_j((R)_i,R,(R)_i)\simeq P_j^{\otimes d}\otimes Y(R),
 \qquad |P_j|=1 ,
\end{equation}
with one $P_j$ for all $R$, intertwining the original arrows.
\item The actual evaluation at $x_{I_\alpha}=P_\alpha$ to order
$<r_\alpha$ on each group is a quotient on \eqref{mc:reserve}.
In its length one deletes the measured positions from
\eqref{mc:physical} and multiplies by
$\prod_\alpha F_{G_\alpha}(r_\alpha)/\kappa^{d_\alpha}$, where
$F_m(t)=t_+^m/m!$. The same rule holds for matrix ranks on the
remaining variables, with the measured block held fixed.
\item In a limiting cell of frequency $\nu$ and age $u$, use an
ordinary horizontal width $R$ on the measured positions, separate
between blocks and with the analogous jet reserve in each. If
free horizontal variables are present, first
take their Schur complement and factor out their free length.
For group $\alpha$ put $r_\alpha=(e_\alpha-\lambda_\alpha u)_+$
with $\lambda_\alpha\ge\sup\nu$ on its band. The match is generated
in the dual by equal labels with vertical and horizontal depths
$s_\alpha,t_\alpha$ satisfying $\nu s_\alpha+t_\alpha<r_\alpha$.
The labels include the prescribed permutation by the colour.
For a matrix $M$ of the retained vertical arrows at fixed horizontal
width and budgets, its induced map on the matching quotients satisfies
\begin{equation}\label{mc:shift}
 \rank M_{\rm match}
   =\left(\prod_\alpha F_{G_\alpha}(r_\alpha)\right)
                    \rank M_{+R/\nu}.
\end{equation}
The shift has zeros on the free positions. This holds also at the
intermediate positive widths used to calculate the cohomology,
where the increment is made on the old $x$. The arrows include the
ordinary groups, all the old marks, the calculating pencils and
separate coefficient maps. They must carry the indicated positions
in order, with the same reindexing on any auxiliary copies.
\item Lengths integrate over every band and every age prefix, with
measure $\dd t\,\dd u$, $\nu=e^t$, weighted once by the colour mass.
The quotients are generated by the actual rectangles there.
The same statements hold in each specified reduction on every
positive local interval, after division by its duration. The local
dual cuts are the saturated specializations. At separate positions
simultaneous matches give the intersections of the dual cuts, with
the usual inclusion and exclusion rule for finite unions.
\end{enumerate}
In particular, when $j=g$ and every position is measured, the
length at a cell, with free horizontal factors removed, is
\begin{equation}\label{mc:full}
 \left(\prod_\alpha F_{G_\alpha}(r_\alpha)\right)
                    \prod_{i=1}^g\det(S_i+R/\nu).
\end{equation}
\end{theorem}

For example, in dimension three the successive factors at one
position, apart from $F_3(r)$, are
\[
 (T+H)^3,\quad (S_1+H)(T+H)^2,\quad
 (S_1+H)(S_2+H)(T+H),\quad \prod_{i=1}^3(S_i+H),
 \qquad H=R/\nu .
\]
The same label and the same reserve on $x$ occur at every stage.

We prove the theorem in the next subsections. We use the primal
convention for section maps and their quotients. Length is additive
and faithful. In a limit, a relation whose first projection has
kernel and cokernel of length zero is the graph of a map. A
positive primitive interval means a quotient of two nested
projections of solution spaces of finite linear systems, as in
\cite[\S8.3, \oasource{832}{833}{lines~43135--43144}]{OA}. All the ranks of its
induced maps are determined by finite matrix ranks. For instance,
\[
 |B(\ker A)|=\rank\binom AB-\rank A.
\]
We use this also for maps on cohomology, by writing down the
conditions for a cycle and the witnesses for a boundary.

\subsection{Two estimates for commuting sections}\label{mc:estimates}

A complete group of $l$ sections of increment $P$ has exact Koszul
complex at every admissible positive start. We use its first injection,
its first relations, and the surjection onto the last term. In a
sequence of sufficiently short positive steps the latter gives a
cover at each step. All the required translates use the same sections.
Positive rational multiples of squares are allowed.

\begin{lemma}\label{mc:formal}
Let $p_1,\ldots,p_l$ be commuting sections.
If the column of these maps is injective at each forward translate,
then the coefficient map of $\sum Z_i p_i$ from $v_{m-1}$ copies
to $v_m$ copies is injective, where $v_m=\binom{m+l-1}{l-1}$.
Thus the ranks of images and of kernels of commuting matrices
are nondecreasing under such an increment.
Suppose the maps give a cover at each step
$D_{-n}\to\cdots\to D_0\to D_1$. If two tests $F_0,F_1$
at the last two terms satisfy $F_1p_i=p'_iF_0$, then
\begin{equation}\label{mc:cover}
                   \rank F_1\le\frac{n+l}{n+1}\rank F_0 .
\end{equation}
In particular, if $|D_0|=|D_1|=c$, the common kernel of the last
group has length at most $(l-1)c/(n+l)$.
\end{lemma}
\begin{proof}
A homogeneous kernel element $U$ of degree $m-1$ satisfies
\[
             (Z_ip_i)^m U=\left(-\sum_{k\ne i}Z_kp_k\right)^m U .
\] The two sides have
disjoint $Z_i$ degrees. Thus $p_i^m$ kills each coefficient,
so all monomials of degree $l(m-1)+1$ kill them. Successive joint
injectivity proves the assertion. This coefficient argument applies
to maps into the kernel. Restrict the injection to an image or a
kernel and let $v_{m-1}/v_m\to1$.

For the second assertion, filter $\operatorname{im}F_0$ by adding
$F_0p^\alpha D_{-n}$ in lexicographic order, $|\alpha|=n$.
Write $c_\alpha$ for the increments of length and $d_\beta$ for
those at the next degree with $F_1$. By the square at the last step,
$d_\beta\le c_{\beta-e_i}$ when $\beta_i>0$. Multiply by $\beta_i$
and sum over $i,\beta$. The two factors are $n+1$ and $n+l$.
For the common kernel take $F_0$ to be the quotient by that kernel
and $F_1$ the identity.
\end{proof}

\subsection{The index of a complex of sections}

We give the index calculation also for a direction in which the
determinants vanish at different widths. This case occurs below
when we complete a path through a point quotient.

\begin{lemma}\label{mc:index}
On the cone of positive definite rational forms on a space $V$ let
the length be $c\prod_i\det(W|_{V_i})^{m_i}$, for a flag
$V=V_0\supsetneq\cdots\supsetneq V_k\supsetneq0$ and $m_i>0$.
Suppose that on each rational row $u$ there are commuting complete
groups of $1+\sum_{u|_{V_i}\ne0}m_i$ sections at arbitrarily
divisible steps. For a basis of rows use sufficiently large steps
in every direction, discard the initial term of each Koszul complex
and totalize, starting each remaining complex in degree zero.
All terms must lie in the positive cone. The resulting cohomology
at $W$ is independent of these choices. It vanishes when a restriction
$W|_{V_i}$ is singular. Otherwise it occurs only in degree
\begin{equation}\label{mc:inertia}
 \sum_i m_i n_-(W|_{V_i}),\qquad
 \text{with length }\quad c\prod_i|\det(W|_{V_i})|^{m_i},
\end{equation}
where $n_-$ counts negative eigenvalues. The assertion is natural
for commuting maps calculated with common shifts.
\end{lemma}
\begin{proof}
Two choices admit the common double complex. At every term of
either choice the other augmented complex is exact. Its augmentation
gives the comparison, and three choices give transitivity.
A large power of a complete group is allowed, by composing the
two-term complexes one section at a time and using the mapping cone
sequence at positive translates.

First consider a single variable of length $ct^r$ for $t>0$.
For $t=-a\le0$ the complex from a step $H>a$ has terms
$M(t+iH)^{\binom{r+1}{i}}$, $1\le i\le r+1$. We bound its
cohomology by a second complex. Given
$0<u_1<\cdots<u_{r+1}$ rational, choose a common fine step $\delta$
so that $d_i\delta=a+u_i$. Over the polynomial ring in $r+1$
variables take a finite length module with a pure resolution of
degrees $0,d_1,\ldots,d_{r+1}$, with multiplicities $\beta_i$.
This is \cite[Theorem~0.1]{mc:ES}, applied in full codimension.
Transpose the matrices of the resolution and substitute the
sections of step $\delta$, replacing the free summand of degree
$d$ by $M(t+d\delta)$.

At positive starts the augmented complex so obtained is exact.
Indeed filter the module by shifted copies of the residue field,
use shifted Koszul resolutions and the horseshoe construction.
The sequences of resolutions split term by term. Homogeneous
comparison maps and homotopies are polynomial matrices and remain
maps and homotopies after substitution. The deleted complex
therefore computes $\beta_0$ copies of the original answer, by
the same double complex argument. The Herzog--K\"uhl formula
\cite[p.~3]{mc:ES} gives
\[
 |H^{i-1}(-a)|\le c u_i^r\frac{\beta_i}{\beta_0}
       = c u_i^r\prod_{k\ne i}\frac{a+u_k}{|u_k-u_i|}.
\]
Take $u_i=\epsilon^{r+2-i}$ and let $\epsilon\downarrow0$.
For $i\le r$ this is $O(\prod_{k>i}u_i/u_k)=o(1)$.
The Euler characteristic is $ct^r$ by the vanishing of the
$(r+1)$st difference. This proves the assertion on a line.

When all restrictions are nonsingular, choose an orthogonal rational
basis in each $V_i\cap V_{i+1}^{\perp_W}$, putting $V_{k+1}=0$.
In the dual rows the length on the positive orthant is a constant
times a product of single powers. The exponent on a row from the
$i$th summand is $\sum_{h\le i}m_h$. After one calculation the
complete groups on the other rows remain exact by a double complex
with cohomology in just one degree. Iteration gives
\eqref{mc:inertia}. The change of basis merely chooses the rows of
the calculation. If a restriction is singular, use a second set of
small shifts $\epsilon$ on a basis alongside the large shifts.
All the new widths $W+\epsilon D$ have $D\succ0$, with only
finitely many $D$, and are nonsingular on every subspace for small
positive $\epsilon$. The sum of the cohomology lengths is bounded
by the sum, with the fixed binomial multiplicities, of the absolute
products there. It tends to zero.
\end{proof}

\subsection{The induction on the degree}\label{mc:induction}

Suppose $j$ stages have been completed and $e=g-j>0$. Call the
diagram on the $a$ variables alone $Z_j$. Initially $Z_0=Y$.
The variables $a$ supply the old and probing axes of
\ref{gs:boundary}. All $b_j$ positions are appended with zero probe
columns. Put $\Lambda=(S_i,\Gamma_i)_{i\le j}$ and
$c_\Lambda=\prod_{i\le j}\det S_i$. We will need the following
consequences of the induction hypothesis.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item On $(a,b_j)$ the ordinary diagram has length
$c_\Lambda\det(T)^e$, with complete groups of $e+1$ sections and
the transverse lists used in \ref{gs:ordinary}. At a block sum
it separates, with the empty list of parameters on $a$.
\item Each old arrow only changes $\Lambda$ to $\Lambda'$ and
adds a nonnegative increment on $b_j$. It commutes with the
ordinary arrows, acts on the second factor at separation, and
extends beside any disjoint block. We allow coefficients and
their maps.
\item The individual wall images on $Z_j$ used for the initial
flag have equations on the two separate factors, to arbitrary
accuracy with uniform bounds at fixed accuracy.
\end{enumerate}
We justify the passage of all three properties to the next stage.

\paragraph{Parameters and auxiliary arrows.}
In adjoining variables, use a whole block with its parameters as
one request, before optimizing the first variation. For example,
adjoin a block of ordinary width $R$ with parameters $\Lambda$ to
an old matrix $F$ at centre $A$, with cross block $C$. The two
Schur formulas of the free variable construction give, for this
extension and the extension in the opposite order,
\begin{align*}
 \rank F_{\rm ext}
   &=c_\Lambda\det(R)^e\,\rank F(A-CR^{-1}C^t),\\
 \rank B_{\rm ext}
   &=\det(A)^e\,\rank B(R-C^tA^{-1}C).
\end{align*}
In the second line $B$ acts on the appended block, which includes
its own parameters, and the first block is a single free generator.
On a stabilized face one multiplies by its fixed normal factor
and uses the tangential matrices. Indeed in the decomposition into
the Schur complement and the free squares, each nonzero term has
length $c't^e$ on such a square. The relative lengths of the
kernel and image are nondecreasing by Lemma~\ref{gs:schur},
and their sum is constant. Scaling the free
squares by $\tau$ thus multiplies ranks by $\tau^{e\dim R}$.
The centres are squeezed between
$(A-CR^{-1}C^t\pm\epsilon I)\oplus \tau(1\pm\epsilon)R$
for $\tau$ small. At separation the extra factor is $c_\Lambda$.
The same proof applies to the other block. In common normal
coordinates one can first raise the normal widths, allowing an
arbitrarily small tangential increment. The rank change is bounded
by the change in source length by Lemma~\ref{mc:formal}.
The transverse sequences allow the successive normal quotients.
This proves the formulas also in the enlarged language of tests.

Consequently the appended block has the same normalized capacities
and slopes as in \ref{gs:boundary}. In the stabilization by a point
divide also by $c_\Lambda$. For an arrow in (b) the probe slope
is unchanged, since the extra increment lies on the unprobed
positions. To see the compatibility on a curve, take a common
sufficiently thick evaluation $E:V\hookrightarrow B$ and
$E':V'\hookrightarrow B'$ on the source and target. The old
arrow on points carries the image of $E$ into that of $E'$.
It carries each endpoint of the old filtration into the corresponding
endpoint, by applying the arrow to the equations and to their
witnesses. Thus it acts on the consecutive quotients of the
intersections with the two images. For each ordinary arrow $f$
record also the image of $(E,E'f)$. Its first projection is an
isomorphism in the limit of \ref{gs:boundary}, so preservation of
this image gives the commuting square. Comparing two evaluation
tables uses their union. This applies the graph construction in
the proof of Proposition~\ref{gs:distribution} with the stated
parameter factors. For the corresponding curve in degree one
see \cite[Proposition~7.60, (7.68), \oasource{787}{789}{lines~41973--42041}]{OA}. The only rank tests used for these additional
arrows are the graph and incidence tests just described.

In taking compatible sections the arrows preserve the simultaneous
kernel of the path equations. This includes a critical evaluation
used to represent a curve, since a compatible value at that point
lies in the target subobject and the target evaluation is invertible.
Images of the frozen pencils, their sums and quotients also have
the same squares. Infinite intersections can be approximated from
above in rank by finite intersections. At separation each error
is multiplied by the fixed length of the appended factor. We
therefore use the same extremal choice from \ref{gs:boundary} on
the diagram with no appended axes for all the parameters. The
normalized volume tests at separation have precisely the same
values. For every finite request include the auxiliary point
coordinates and the two endpoints together. This gives a diagram
on the new leading variables $p$ and the old ordinary variables
$(a,b_j)$, with
\begin{equation}\label{mc:boundary}
 W=\begin{pmatrix}B&C\\ C^t&T\end{pmatrix}\succ0,\qquad
 |D_\Lambda(W)|=c_\Lambda\det W\det(T)^{e-1},\qquad
 D_\Lambda(B\oplus T)=D_0(B)\otimes\mathcal H_j(\mathbf S,T,\boldsymbol\Gamma).
\end{equation}
Here $D_0(B)$ denotes the pure leading factor. All ordinary
directions meeting the trailing block have complete groups of
$e+1$ sections, and pure leading directions have two. Lemma~\ref{mc:spectator}
below verifies complete exactness on arbitrary new spectator
intervals.

\paragraph{Separation of two mixed blocks.}
We explain how to adjoin another copy of \eqref{mc:boundary},
possibly with its own cross block, to an old matrix. Pad the leading
axes to a common large number by unused axes of identity width,
take the direct sum over their permutations and divide by the
number of permutations. In the limit an extra unused leading axis
preserves every old rank, by identifying it with the next unused
axis. On the other axes the rule is already supplied by (a).
All local arrows extend by the identity on a disjoint block.
For the rank of the extended matrix as a function of the added
$W$, a pure leading row of span $t$ gives a factor proportional
to $t$. In fact two powers of distinct ordinary sections from
spans $t,t'$ to $t+t'$ have disjoint images. Increase all three
spans by $\epsilon$. The middle Koszul relation bounds the
intersection there by the length at $\epsilon$, and a commuting
joint injection bounds the original intersection by twice this
quantity. Let $\epsilon$ decrease to zero. The lengths add to the
target length. The resulting isomorphism on each term commutes
with the matrix, giving additivity in rational spans.

Thus replacing $B-CT^{-1}C^t$ by $\lambda(B-CT^{-1}C^t)$
multiplies the rank by $\lambda^{\dim B}$. For large $\lambda$
the new form lies between $1\pm\epsilon$ times
$\lambda(B-CT^{-1}C^t)\oplus T$. Use Lemma~\ref{mc:formal},
divide by $\lambda^{\dim B}$ and then let $\epsilon\downarrow0$.
At the two split ends we know the multiplier by padding, (a) and
the external coefficient rule. Hence adjoining $W$ multiplies
every matrix rank by the length in \eqref{mc:boundary}. The same
is true for every interval of terms. Conditioning and minimizing
as in \cite[Proposition~8.18, \oasource{834}{836}{lines~43167--43201}]{OA} now gives
an exact tensor product for arbitrary separate blocks. For clarity,
the average of the conditioned ranks on a flag is at most the
original rank, by filtering the image. In the compact closure of
the data on positive steps, minimize all ranks in a well ordering.
At the first rank changed by a further filtration none can decrease,
so the average inequality forbids any change. The extension to
intervals follows by representing them by nested terms and applying
the same test to their defining matrices. Short exact sequences
of coefficient functors pass to intervals by left exactness on
kernels and additivity of their three length factors, then by
taking quotients. In particular leading pencils stay exact.
All uses below of normalized limits with additional generators
may be made before this minimization. The multiplier just proved
holds term by term for a moving generator too, after normalization
to bounded lengths.

\begin{lemma}\label{mc:spectator}
On conditioning by any positive spectator interval the ordinary
groups of \eqref{mc:boundary} remain complete, with all proper
sublists exact before the last term. This holds for the powers
on any given finite table.
\end{lemma}
\begin{proof}
Write $Y$ for a spectator generator, allowing a finite direct
sum, and $V$ for an interval of terms on it. An additional main
object which multiplies every spectator matrix rank by a constant
gives an exact functor on these intervals. Three such functors in
a natural short exact sequence on generators stay short exact,
by the kernel and projection argument above. For a longer
complex we verify the required assertion explicitly.

First consider a ray of span $t$ and length $ct^r|Y|$ from
zero, with $r+1$ sections $p_i$ and their powers. On a spectator
subobject $N\subset Y$ given by a term the fraction is constant,
$\theta=|N|/|Y|$, by the multiplier property. In the simplex
$\sum_{i=1}^{r+1}x_i=t$, $x_i\ge0$, use measure $cr!|Y|$
times Lebesgue measure in the first $r$ coordinates. The image
of $p^\alpha$ from span $t-|\alpha|$ has the measure of the
corner $x\ge\alpha$. Finitely many corners with disjoint
interiors give independent images. Indeed take successive
power filtrations for the first $r$ sections with common
mesh $h$, as in Lemma~\ref{gs:schur}. Away from boundary
cells of total measure $O(h)$, the graded terms have length
$cr!h^r|Y|$. The first $r$ powers shift the corresponding
indices and the last acts isomorphically on the step quotient
by regularity and equality of lengths. Thus each corner fills
its interior graded cells. Summing and refining gives the
asserted independence.

For a union $E$ of the basic corners $x_i\ge h_i$ in a sublist
with $\sum h_i<t$, the length of the corresponding sum of
images on $Y$ is its measure, by the known Koszul sequence
on generators. The same filtration shows that this sum and any
disjoint interior corners of the complement are independent.
Pack $E$ by disjoint smaller rational corners, each inside a
given basic corner, to within arbitrary measure error. This
can be done with interior cubes, taking a fixed fraction of
each cube by a simplex of the given orientation and repeating.
Pack the complement in the same way. Each small image on $N$
has fraction $\theta$ by injectivity. The first packing bounds
the sum on $N$ from below, and the second bounds the intersection
of $N(t)$ with the sum on $Y$ from above. The bounds agree.
Thus the two subobjects coincide with length $\theta$ times
the measure. Quotienting by any such sum embeds the quotient
on $N$ in the one on $Y$. The next section is injective there,
so mapping cones give the required exactness on $N$. For nested
subobjects use the long exact sequence to obtain it on $V$.
This treats in particular a pure leading direction, $e=1$,
and the homogeneous ordinary case.

For the mixed case use the notation of \S\ref{gs:koszul},
with $r=e\ge2$, $k\ne0$. In terms of $W_s(t)$ there write
$C=M_s\lambda_s=M_0\rho$. At positive $t>\lambda_s$ the critical
evaluation on each generator gives
\begin{equation}\label{mc:critical}
 0\longrightarrow D_s(t)\longrightarrow B_{s,t}(t)
                    \longrightarrow Q_s(t)\longrightarrow0 ,
 \qquad |Q_s(t)|=Ct^{e-1}|Y|.
\end{equation}
All the face operations here may be formed with a disjoint
spectator generator already present. In the evaluation coordinates
of \S\ref{mc:induction} freeze the main column only, extending
each spectator arrow on the other coordinates. The restrictions,
powers, and compatible section equations on the main coordinates
commute with these extensions. One can use sufficiently thick
joint evaluation tables at both ends of every such arrow.

We detail the multiplier on a fixed total order face $B_{s,H}(t)$.
For every spectator matrix it is $M_sH^e$. Indeed, at zero
cross entry in the last column and normal width $H$, the
critical evaluation is an isomorphism with the full diagram,
where we know the multiplier. To compare with the prescribed
entries use a common upper form with arbitrarily small increase
$\delta I$ on the tangent and sufficiently large normal increase.
As in \S\ref{gs:koszul} the multiplications on the fixed face
are injective for nonzero tangential projection and an avoiding
label is invertible for zero projection. The discrepancy is
$O(\delta)|Y|$ on each generator since face length ignores the
normal entries. This proves the multiplier and allows the
same comparison for any finite matrix with truncations and
powers. On an interval each fixed formula involves finitely
many ranks, so the comparison error still tends to zero,
with the interval fixed first.

The solid simplex calculation on this face also passes to $V$.
After removing the cross entry take the normal width large.
For $H=nh$ quotient by the monomial images of total degree $n$
in the first $e$ step $h$ sections. At large width the preceding
homogeneous calculation gives length
$M_s e!\binom{n+e-1}{e}h^e |V|$. To see the count, put the
lower set of retained indices inside a box and remove maximal
indices one at a time. Each removed quotient is covered by a
single step box. The full box has its exact difference length
by regularity, so equality holds at each removal. This works
for every lower set and gives the power translations as well.
The quotient is right exact in the spectator variable and
its additive lengths imply exactness. It maps onto the
total order face on generators with error $O_H(h)|Y|$.
For a fixed interval formula the error again tends to zero.
This proves the solid simplex and truncation rules on $V$.

Along the purely leading increment $d[k]$ the two sections
give a short exact sequence on $D$ and on $B$ by the two-image
rule and affinity. Thus on generators they give
$0\to Q_s\to Q_{s+d}^{\,2}\to Q_{s+2d}\to0$ as well.
The equal lengths in \eqref{mc:critical} and the coefficient
injection of Lemma~\ref{mc:formal} show that every matrix rank
on $Q$ using the spectator arrows and the thickening powers
in the last direction is invariant under common increase of $s$.
For a spectator matrix alone decrease $s$ to $1/t-1/\rho$.
Here the $D_s$ length vanishes. The face multiplier therefore
gives precisely $Ct^{e-1}$ on $Q_s$. Now all three terms of
\eqref{mc:critical} give exact functors, and
\eqref{mc:critical} holds on every $V$.

To compute the power images on $Q_s$ first work on $Y$ and
increase $s$ without bound. By \eqref{gs:thick} this is the
quotient $G_s(t)/R_s(t)$ in \S\ref{gs:koszul}. In the limit
the corner images in $G(t)$ are measured on
$\sum_{i=1}^e x_i=t$ by $e! C|Y|$ times Lebesgue measure on
the first $e-1$ coordinates. The intersections with $R(t)$
are precisely its corner sums and have fraction $(e-1)/e$.
Consequently every finite union of corners in $Q$ has $1/e$
times that measure. A single translated corner has the full
source length, so the translation is injective. Invariance of
the joint ranks gives these facts at the original $s$. For
auxiliary smaller spans in a finite packing, first raise $s$
until they are admissible. The ranks on the initial finite
list are unchanged, also on intervals by substitution.
Apply the packing argument above to $Q$ and the constant fraction
for a spectator subobject. It gives the same rule on $V$.
Thus on $Q$ quotienting by the chosen powers imposes $x_i<h_i$,
and translation in another coordinate is injective on that
quotient. All the first $e$ powers together cover this boundary
simplex when $\sum h_i<t-\lambda_s$.

The long homology sequence of \eqref{mc:critical} now gives
exactness before the last term on $D$ for any sublist of these
$e$ sections. For all $e$ their final quotient is that of $B$,
the box $\prod[0,h_i)$, since $Q$ has zero final homology too.
It can be taken in fixed order $\sum h_i$, since all higher
orders have already been removed. The extra avoiding label is
an isomorphism on this fixed face with its inverse commuting
with the spectator equations. Its mapping cone gives full
exactness. Any proper sublist can be put first. This proves
the assertion on each interval. Substitution of terms and
closedness of zero homology length preserve it under repeated
conditioning and in the minimizing limit.
\end{proof}

The old complete groups, including the original $x$ group, also
remain exact. At separated leading width this follows by (b) and
exact tensoring. For an old complex with the same cross block $C$
at all its terms, argue by descending homological degree $h$ and
then by increasing $\rank C$. Choose a rational square whose
cross term cancels one term of a rank decomposition of $C$.
Take its complete ordinary complex alongside the old one, with
differentials directed from smaller to larger width. The total
complex is exact. Computing the old homology first, the entry of
degree $h$ at the smallest width receives no differential. Its
first target vanishes by the decrease of $\rank C$, and its later
targets are subquotients in degrees $h+s-1$ for $s\ge2$.
Thus it vanishes. This argument works on each spectator interval
with the same complete groups.

\paragraph{The new leading pair.}
Write $p=(m,z)$, with $z=z_{j+1}$ of size $d$ and $m$ of size
$q=\dim a+d$. Put $b'=(a,b_j-z)$. Set $S=S_{j+1}\succ0$ and
extend $\Gamma=\Gamma_{j+1}$ by zero on $a$. Use the form
\begin{equation}\label{mc:hyperbolic}
          2m^tb'+S[z]+2z^t\Gamma b'+T[b']
\end{equation}
in the coordinates $(m,z,a,b_j)$. All earlier parameters are
held fixed. This form can be indefinite. Compute with sufficiently
large leading pencils on $(m,z)$, so that all the terms used
in the calculation are positive. The ordinary principal block
is $T$. In the total form the substitution
$m'=m+\Gamma^tz+\tfrac12 Tb'$ leaves $2(m')^tb'+S[z]$, with
both changes of variables of determinant one. The index is $q$
and the determinant is $(-1)^q\det S$. Lemma~\ref{mc:index}
therefore gives exactly $\mathcal L_{j+1}$ in degree $q$.
The leading calculation alone suffices since a full calculation
at each of its positive terms recovers that term. On the leading
variables elliptic pencils can be used in place of ordinary pairs,
by the same double complex comparison.

Call this cohomology $\mathcal H_{j+1}$. For a finite list of
maps choose the same large shifts at all the relevant vertices.
An old $P[x]$ now adds $P[z+b_{j+1}]$ to the last form, as well
as its old changes, proving the rule in (i). A complete sequence
on the resulting positive parameters stays exact by totalizing
with the calculation, since just one cohomology degree occurs.
This also gives exactness in the spectator variable. One can
eliminate successive injections from the left and surjections
from the right of the complex, so the same cohomology is computed
on any interval by substitution of finite terms. For two separate
sets of positions the calculating complexes tensor. Tensor also
with the determinant line of the rational vector space of the
$m$ indices, with the usual exterior identifications, to cancel
the permutation sign for degree $q$.

Keep in particular the ordinary rows
\begin{equation}\label{mc:mixedrow}
 u z_i+w b_i=(u-w)z_i+w b_{i-1}\qquad (w\ne0)
\end{equation}
from the $i$th stage. A unit increment adds $u^tu,u^tw$ to
$S_i,\Gamma_i$, and $w^tw$ to every later $S_k,\Gamma_k$ and to
the final ordinary block. These are the arrows of (b) in every
later step, so their complete groups persist by the preceding
argument. In particular one can remove any specified $\Gamma_i$:
in order of increasing $i$, use $u=e_h^t$ and
$w=-(\Gamma_i)_{h,*}$ for each nonzero row. This changes no earlier
parameter and adds only positive squares to the physical form.
Afterwards all the $S_i$ and the final ordinary block can be
increased separately to a common $AI$. The operation works
inside each measured block.

\paragraph{Recovering the original variable.}
Take $a$ empty and the new $S,T,\Gamma$ all equal to $R$.
Then \eqref{mc:hyperbolic} becomes
$2m^t(b_j-z)+R[b_j]$. First add $(c/n)I$ on $z$, with $c>1$
fixed. This changes lengths by $O_R(n^{-1})$. A comparison with
arbitrarily small kernel can be used simultaneously on a finite
table. Indeed take arbitrarily many pairwise independent linear
combinations of a pencil. The kernels are independent as a family:
on each kernel the product of all the other sections is injective
by joint injectivity at the translates, and kills the other
kernels. Sum the kernel lengths over the table and choose a
common combination. Apply this successively on the $z$ axes.

Use steps $n$ on $m$ only. All terms have bounded length, at
matrices
\[
 \begin{pmatrix}nK&-I&I\\-I&(c/n)I&0\\ I&0&R\end{pmatrix},
 \qquad K=\diag(k_i),\quad k_i\in\{1,2\}.
\]
They are positive for large $n$. Compare with the forms obtained
by deleting the $m,b_j$ entry and its transpose. A common lower
form is the latter with $l_n I$ subtracted from $nK$ and
$2I/l_n$ from $R$, where $l_n\sim\sqrt n$ is rational.
Both increments are positive on $(m,b_j)$, the first having
matrix $\left(\begin{smallmatrix}l_n I&I\\ I&2I/l_n\end{smallmatrix}\right)$.
They are independent of $K,R$. In all three cases the length
tends to $c_\Lambda\det(cK-I)\det(R)^e$, by scaling $m,z$
inversely. Ordinary injections, or the coefficient injections of
Lemma~\ref{mc:formal} with ratio tending to one, give the
comparison simultaneously with every old arrow and every pencil.
For the latter version one keeps the same external copy factors
of length tending to one throughout the table. The separated
$(m,z)$ factor contributes a top quotient of length one,
since its unshifted determinant has absolute value one.
Thus we recover the preceding diagram at $R$ tensored with one
fixed factor of length one per position. Iteration gives
\eqref{mc:anchor}. The comparison also applies to natural
quotients which have been proved to have the same limiting lengths:
the cokernel on a quotient is bounded by the ambient cokernel.
At a semidefinite physical endpoint we use this calculation
with a positive perturbation on all marks and then let the
perturbation decrease. The effective principal widths stay positive.

\paragraph{The new ordinary groups.}
When $e>1$ the residual degree is $e-1$. Apply
Lemma~\ref{gs:extract} to the inherited complete groups of $e+1$
sections. The $e$th difference of $ct^{e-1}$ vanishes, so $e$ of
the new sections form a complete group. Use the reserved label
space of \S\ref{gs:labels}, including every required old translate
and all the extra coefficient diagrams. The linear choice there
ensures that a label meeting two ends still has its translation
equal to the sum of the two local translations. It is thus the
same label in the separate equations below. At $e=1$ a selected
injection on the residual variable is an isomorphism by equality
of lengths. In selecting auxiliary groups we retain the actions
of previously specified labels even when no injectivity is required
of those individual labels.

\paragraph{The equations for the next initial flag.}
For $d$ active variables $a$ only, the new residual diagram
$Z_{j+1}(T)$ is obtained by eliminating $m$ in
$2m^ta+T[a]$. Fix $H$ larger than the largest eigenvalue of
every $T^{-1}$ to be used, including the sources of the walls.
On one leading axis at width $kH$ write the object as $X_k$,
allowing other axes to have been eliminated already. A pencil
$s,t$ gives
\[
 |X_k|=Ak-B,\quad
 0\longrightarrow X_1^{\oplus2}\longrightarrow X_2
       \longrightarrow Q\longrightarrow0,\qquad |Q|=B,
 \quad X_k^{\oplus2}\twoheadrightarrow X_{k+1}\quad(k\ge2).
\]
Indeed eliminating a subset of the indices in the leading Schur
complement $\diag(k_iH)-T^{-1}$ leaves the corresponding Schur
complement of $T^{-1}$ on the remaining indices, still bounded
by $H I$. The index increases by one when the next leading
width is set to zero. For each $n\ge2$ the monomials of degree
$n-1$ on $X_1$ give
\[
 0\longrightarrow X_1^{\oplus n}\longrightarrow X_n
                  \longrightarrow Q^{\oplus(n-1)}\longrightarrow0 .
\]
Indeed $X_n$ is covered by the $n-1$ monomials on $X_2$.
Modulo the displayed image each factors through $Q$, and the
length difference is already $(n-1)B$. Iterating on all axes
gives a natural surjection
\[
 D\begin{pmatrix}nH I&I\\ I&T\end{pmatrix}
            \twoheadrightarrow Z_{j+1}(T)^{\oplus(n-1)^d}.
\]
Tensor by a factor of length $1/n$ per axis. All intermediate
lengths are bounded. Choose $\epsilon_n\downarrow0$ with
$nH\epsilon_n^2>1$. The split width
$(1-\epsilon_n)nH I\oplus(T-\epsilon_n I)$ maps into the source
by a positive increment independent of $T$. Both normalized lengths
tend to $H^d\det(T)^e$. The same comparison on $T-\epsilon_n I$
and $T$ gives, in the limit, a surjection
\[
              A_d\otimes Z_j(T)\twoheadrightarrow
                  Z_{j+1}(T)\otimes B_1^{\otimes d},
 \qquad |A_d|=H^d,\qquad |B_1|=1.
\]
Use the same comparisons on each separate position. They commute
with all ordinary arrows and factor at block sums. Thus the image
of a wall on the right is obtained by taking the image of the
corresponding wall on the left under this local surjection.
An error $\delta$ relative to $Z_j(T)$ increases by at most the
factor $H^d\det T$ in relative rank. Only a fixed local image
operation has been added, independent of $n$ and of the size
of the initial flag. The common factor $B_1$ is allowed by
\cite[\oasource{723}{723}{lines~40055--40061}]{OA}. This proves (c) at the new degree.

These comparisons are made with the full list of old coefficients.
If an interval calculation is needed before choosing the smaller
groups, use the inherited complete groups there and make the
selection in the tensor category after minimization. Exact external
product then preserves the selected complexes beside all its
objects. Each further rank extension is taken with their joint
finite tables. This proves (a)--(c) by induction and establishes
the assertions about the ambient diagrams in Theorem~\ref{mc:main}.
\subsection{An independent variable and a normal variable}
\label{mc:normal}

We now work in the second diagram of \ref{gs:return}, evaluated
on an actual slot, generically or at a specified place and positive
duration. Divide lengths by its scalar mass, and work on a colour
of positive mass, dividing also by that mass. A colour of mass
zero contributes zero. In this and the next subsection $d=|I|$,
$G=gd$, and
\[
 f(t)=F_G(t)/\kappa^d,\qquad
 f_I(\mathbf t)=\prod_\alpha F_{G_\alpha}(t_\alpha)/\kappa^{d_\alpha}.
\]
Keep the ordered $x$ and a further $d$ positions $y$ outside
every probe. In each presentation adjoin $y$ at the original
ordinary level and leave it there. It receives no leading
partner, and no calculating pencil eliminates it. Thus its
ordinary degree stays $g$ even after the degree on the active
variables has fallen. Write $v=y-x$. For a vertical diagram $D$ use
\[
 \mathcal A_H D=D+H[y],\qquad
 \mathcal F_V D=D+V[v],\qquad
 \mathcal N_{\boldsymbol\eta,V}D
              =(\mathcal F_V D)_{v=0,\ <\boldsymbol\eta}.
\]
The notation for addition denotes adjoining the indicated variables
and forms. Take $V=\bigoplus_\alpha b_\alpha\eta_\alpha I$ with
$b_\alpha$ sufficiently large divisible integers. Only the first
two constructions are required as ambient restriction diagrams.
The last is a summand on the actual evaluation.

\begin{lemma}\label{mc:annex}
For every matrix $M$ of the old diagram, extended without changing
the added variables, the three ranks are respectively
\begin{equation}\label{mc:multipliers}
 \det(H)^g\rank M,\qquad \det(V)^g\rank M,\qquad
 f_I(\boldsymbol\eta)\rank M .
\end{equation}
The summands include the specified complements at independent $y$
points. They commute with the old maps, also on intervals of terms.
Any fixed finite number of such additions may be made, with
different $y$ variables. For $H$ positive definite on $I$ and
$\delta>0$ rational, choose $V\succ H+\delta^{-1}H^2$.
There is a natural comparison
\begin{equation}\label{mc:T}
 T_\delta(D):\mathcal A_H D\longrightarrow
       \mathcal N_{\boldsymbol\eta,V}(D_{+H+\delta I}).
\end{equation}
\end{lemma}
\begin{proof}
Initially the first multiplier is the rule for a separate factor.
For the second, the Schur complement eliminating $y$ in
$A+V[y-x]$ is $A$, so Lemma~\ref{gs:schur} gives the assertion.
The point rule needs care when $A$ is small. Start at sufficiently
large $A$. For group $\alpha$ take a complete transverse fibre
through zero of a finite projection on $X^{I_\alpha}$ of class
$b_\alpha\Theta^{\boxtimes d_\alpha}$. The product table has
\[
       m=\prod_\alpha G_\alpha!\,\kappa^{d_\alpha} b_\alpha^{G_\alpha}
\]
entries. At the given place choose transverse fibres in the
geometric special fibre and lift them. In integral coordinates
$(x,v)$ these are independent factors. For fixed $V$ and large
old widths the same calculation in the actual diagram is valid
by \ref{gs:matching}. Indeed $[y_i]\preceq2[x_i]+2[v_i]$, so
the original coordinates have sufficient diagonal reserve for
the combined orders. Use a slight decrease of the orders to
interpolate with the projection parameters and detect the first
normal coefficient on a finite tangential table, then take the
limit. The lengths add to $\det(V)^g$ times the old length.

The matrix acts separately on the summands. To compare two
summands differing in one coordinate group, replace each entry
in turn by a common new one. At an inner depth the two full rank
conditions on the replacement are nonempty opens, since in either
one we can restore the removed point. The finite list of source
and target conditions can be imposed together, also in the
specified special fibre. Use the same replacement on the list.
On the dual side divide by the sum of the unchanged packets.
Both remaining entries identify with the quotient in the limit
of inner depths, compatibly with all old arrows. Thus the ranks
of the entire matrix on the $m$ summands agree. Their multiplier
is $\det(V)^g/m=f_I(\boldsymbol\eta)$.

Here is a finite descent to arbitrary old width. On each old
coordinate choose a complete group $p_{i,r}$ of increment $P_i$,
with $\Delta=\sum_i P_i$ large enough for the preceding calculation
at every $A+\Delta$. The map with entries $\prod_i p_{i,r_i}$
into copies at $A+\Delta$ is injective and its image is defined
by
\begin{equation}\label{mc:relations}
        p_{i,r}u_{(\ldots,s,\ldots)}
            -p_{i,s}u_{(\ldots,r,\ldots)}=0
\end{equation}
for every $i,r,s$ and every choice of the other indices.
Indeed the first two exact positions of the Koszul complex give a
unique common preimage in the last index. Commutativity and joint
injectivity leave the other equations on this preimage. Repeat.
All the equations are at the large widths. Take their kernel
on each summand. The comparisons between summands commute with
the equations. This proves the third multiplier. Two raising
procedures agree by applying both in either order and using
injectivity at the common upper end. For a map on a separate
coefficient first raise only the block containing $x$, and then
the coefficient block. The same uniqueness proves compatibility.
Multiple normal variables are handled by the product tables
at a common large end followed by the same descent.

For \eqref{mc:T}, use ordinary multiplications on the positive
difference in $(x,v)$ coordinates
\[
          \delta I[x]-2x^tHv+(V-H)[v]\succ0 ,
\]
then project to the indicated summand. Decompose the difference
into positive rational squares separately on each block of $H$
and keep the same decomposition throughout the table. The
multiplications commute with the old actions. One may also
increase $V$ and shorten the normal depths. At large width this
follows from ordinary multiplication preserving the normal ideals.
At small width it follows from \eqref{mc:relations}.

For the later stages, apply the three operations to the same
presentations of each old matrix. Formula \eqref{mc:multipliers}
extends to finite equations, graph tests, projections and
quotients by the rank formula for a projected kernel. For a
decreasing intersection the error of a finite approximation
is multiplied by the same fixed number. The global forms
$H[y]$ and $V[y-x]$ are present before each choice in
\S\ref{mc:induction}. The comparison before normal projection is
an old arrow on those appended variables. Its squares therefore
pass through the common evaluation coordinates, the compatible
sections and the calculating complexes. At evaluation the
summands preserve the old equations and their witnesses and
hence each resulting interval. In a rank limit even a graph
specified only up to a rank error gives the same graph on these
summands, since the two projection errors scale by the indicated
constant. This proves the lemma by iteration. The parameters
$H,V,\boldsymbol\eta,\delta$ are fixed during each such comparison.
The connecting multiplication enters only through its
commuting squares.
\end{proof}

\subsection{Preservation of point kernels at separated ends}
\label{mc:return}

We prove (ii) of Theorem~\ref{mc:main} by induction. A return
is a composite of ordinary increments with both ends separated
between the measured old block and the other variables.
Intermediate increments may mix the two blocks. At the start of
a new stage we already have the old point quotients, including
their separated coefficient rule, the endpoint \eqref{mc:anchor}
with points, and joint injectivity on these quotients of complete
groups acting only on measured rows. The assertion includes
finitely many additional normal summands as in
Lemma~\ref{mc:annex}. When such a summand is present we need
the $x$ point assertion only after reserving an arbitrarily large
fixed diagonal width on $x$. The reserve may depend on the added
table. At stage zero these assertions follow by ordinary
interpolation, the independent complements and the multiplication
rule of \ref{gs:matching}. For the extra summands take a large
enough reserve and the integral coordinates
$(x,y_1-x,\ldots,y_k-x)$ of the lemma.

\begin{lemma}\label{mc:shallow}
Before taking the next cohomology, a return $M$ preserves the
kernel $K_{x,\mathbf r}$ of any specified point quotient in the
domain \eqref{mc:reserve}.
\end{lemma}
\begin{proof}
Fix a large scalar $H$ and take $h=H/b_*$ with $b_*$ sufficiently
large and divisible. Put $s_\alpha=r_\alpha-h$,
$t_\alpha=r_\alpha-2h>0$. For \eqref{mc:T} use $HI$, one
normal group of total order $h$ on all $d$ variables, and fixed
$\delta>0$. Abbreviate the map by $T_D$. In the independent
$y$ factor take a complete transverse projection fibre of degree
$G!\kappa^d b_*^G$ through the specified label $P$. The summand
$L_y$ in the primal object vanishing at every other entry to
order $h$ maps onto the whole order $h$ quotient at $P$.
On the extended ambient object consider
\[
 Q_D:\mathcal A_{HI}D\longrightarrow
       \operatorname{im}T_D/T_D(K_{y,\mathbf s}),\qquad
 R_D=J^x_{\mathbf t} T_D ,
\]
where $J$ denotes point evaluation. The first test is natural
for the new return, since the $y$ block is independent. The
second is used only at old endpoints, with one extra normal
summand in the induction hypothesis.

At an original separated endpoint $D_0$ with measured form $L I[x]$,
$L$ sufficiently large, we have
\begin{equation}\label{mc:four}
 Q_{D_0}K_{x,\mathbf r}=0,\qquad
 R_{D_0}K_{x,\mathbf t}=R_{D_0}K_{y,\mathbf s}=0,\qquad
                    R_{D_0}|_{L_y}\ \text{surjective}.
\end{equation}
Here and below a separated coefficient of length $c$ is allowed,
including the old normal multipliers. We give the packet
verification on actual intervals.

For two complementary integral coordinates at the specified point
let $U_a,U'_b$ be their dual packets and $W_{a+b}$ the total
packet in the two coordinates. We have
\begin{equation}\label{mc:packet}
       U_a\cap U'_b\subset W_{a+b}\subset U_a+U'_b .
\end{equation}
Indeed the ordinary calculation in regular parameters gives
\[
 |U_a\cap W_{a+b}|+|U'_b\cap W_{a+b}|-|W_{a+b}|=|U_a\cap U'_b|.
\]
In the actual lattice the left hand side is at most the triple
intersection length, which is at most the right hand side.
Equality gives both inclusions. Only pair lengths enter this
argument. We justify them on the whole interval, including the
case in which the two coordinates occupy only part of a block.
The underlying intersection ideals for the two coordinate
conditions are products. For a coordinate and the total point
the identity is
$I_1^{na}\cap(I_1+I_2)^{n(a+b)}=I_1^{na}(I_1+I_2)^{nb}$.
It follows on monomials and holds in the good fibres. These
ideals have the required vanishing of higher cohomology for
large old polarization. For uniformity over bounded orders,
generate the two ideals after fixed ample twists, then present
their bigraded Rees algebra over the two sets of generators.
Successive finite homogeneous presentations of the kernels,
to more steps than the dimension of the base, have twists in
degree $(na,nb)$ bounded by $C n(a+b)+O(1)$. This follows by
taking the indicated graded pieces of the free summands with
fixed shifts, twisting the finitely many coefficient sheaves
to obtain generators at each step. Ample vanishing gives the
claim. To test the first nonzero coefficient along the fibre,
leave a positive order margin and take a sufficiently dense
finite tangential projection table, then decrease the margin.
Here is the passage to the actual arrows. Before spectator
grading, finite joins of full vertical points on an age interval
have their ordinary lengths by Proposition~\ref{gs:restriction}
and the age pairing argument following \eqref{gs:excess}.
Apply this to the detecting lists on either fibre and to their
union. After grading, the join of the induced packets lies in
the grade of their join, so this gives an upper bound. For the
lower bound refine also in frequency and age. Each full point
induces its own packet by the independent complements in
Proposition~\ref{gs:return}. The join on the smaller grades
lies in the grade of the actual join. On shrinking cells
Proposition~\ref{gs:matching}(i) gives the ordinary inner ranks:
both the polarization and all depths scale by $\nu$, so the
normalized ranks are constant. Sum over the cells, using the
absolute error estimate for varying spectators in the proof
of that proposition, then remove the inner margins. For a
separate coefficient interval put its two endpoints in the
spectator flag. The proportional lower bounds over all steps
exhaust the upper bound on the whole flag, giving equality on
the indicated interval. This proves the two single lengths
and the length of the join, hence also the intersection length.
At a specified place use the saturated
generic join for the upper bound. For the lower bound take the
tangential fibres transverse on the geometric special fibre and
lift them as in \S\ref{gs:normals}. Detection and the ideal
calculation above hold on that fibre, so the required inner
ranks have unit minors and persist on each positive duration.
For old normal summands, intersect each of the two packets with
the independent table. The pair lengths add to its full length,
so the table projections preserve it. This also allows several
such projections successively.

\phantomsection\label{mc:insidepacket}
\paragraph{Several orders at one point.}
On one block let $W_h$ be the full point packet and $C_b$ a
coordinate fibre packet through the point, in any of the
integral coordinate systems being used, $0\le b\le h$.
For the case $b=h$ one has $W_h\subset C_h$ by fibre detection.
The pair calculation just proved gives $|W_h\cap C_b|$
independently of the width with the prescribed reserve: it counts
the monomials of degree $<nh$ and coordinate degree $<nb$,
with the fixed normalization and the separate coefficient.
For an ordinary multiplication increasing the width, the
transpose carries the upper $W_h$ isomorphically onto the lower
one by Proposition~\ref{gs:return}. It carries the upper $C_b$
into the lower one by the same order rule on its detecting
points. Thus it identifies all the marked subspaces
$W_h\cap C_b$ simultaneously by equality of lengths. This is an
isomorphism on the actual packets, including the local ones.
It preserves every finite sum and intersection formed inside
$W_h$.

For complementary coordinate groups of depths $b_i$ with
$\sum b_i\le h$, their intersection lies in $W_h$ by successive
applications of \eqref{mc:packet}, grouping the first two
coordinates and then adjoining one at a time. At a width split
between the groups it is the dual of the joint point quotient
by the independent projections. Raise to such a width by a
complete column. Every component pulls that intersection
isomorphically onto the same lower intersection by the preceding
argument. Thus the joint quotient detected by the column has
precisely this dual packet. This identifies the ordinary
rectangles also in the construction of
\eqref{mc:pointcompletion} below. The argument applies separately
on disjoint blocks, with the other blocks as coefficients.

Denote the particular packets by $X_a,Y_b,V_h$ for $x,y,v$.
The dual image of $T_{D_0}$ lies in $V_h$ by the order rule
on the detecting points of $v=0$. The dual image of $Q_{D_0}$
is its intersection with the joint $y$ packet at $\mathbf s$.
For one group \eqref{mc:packet} gives
$Y_s\cap V_h\subset W_r\subset X_r$ and
$X_t\cap V_h\subset W_s\subset Y_s$. For several groups apply
these inclusions to each group, since the full $V_h$ lies in
each partial order $h$ packet. In primal coordinates these give
the first two vanishings of \eqref{mc:four}. The vanishing on
$K_{x,\mathbf t}$ uses preservation of the $x$ order. The
ordinary completing multiplications induce the simultaneous
isomorphisms just proved at the same total point depth.

For the last assertion let $Y^-$ be the sum over the other
entries of the independent $y$ table. Put $t=\sum_\alpha t_\alpha$,
so the joint $x$ packet is contained in $X_t$. For
$\epsilon=t/m<h$ put $Z=X_t\cap V_{h-\epsilon}\cap Y^-$.
If $Z\subset X_a$ with $a\ge\epsilon$, then
\[
              Z\subset W_{a+h-\epsilon}\subset X_{a-\epsilon}+Y_h .
\]
Projection onto $Y^-$ preserves $X_{a-\epsilon}$, and kills
$Y_h$. Thus $Z\subset X_{a-\epsilon}$. After $m$ steps it
is zero. Continuity in the normal depth gives
$X_t\cap V_h\cap Y^-=0$. The dual of $R_{D_0}$ maps injectively
into $X_t\cap V_h$ by the same rectangular calculation on $(x,v)$.
It remains injective modulo $Y^-$, proving \eqref{mc:four}.

We transfer this information to two large endpoints. First fix
\[
 D_1=D_0+\sum_{i\le j}A_i[z_i]+A_*[b_j],\qquad A_i,A_*\succ0
\]
on the measured variables. Decompose the increment into pure
squares and take all products of the complete groups as one
alphabet. Its cardinality is fixed as $L$ grows. The ambient
diagram can retreat $n\asymp L$ steps of this increment with
covers, since $LI-nA_i$ and $LI-nA_*$ stay positive with a
fixed margin for the extra steps. Point conditions are needed
only at $D_0,D_1$. At the physical boundary of $D_0$ use a
common positive perturbation as in \eqref{mc:anchor}. For fixed
$L$ the ambient comparison has vanishing discrepancy. On each
old point quotient it has the same property by the quotient
bound there and equality of lengths. This includes the three
fixed additions of Lemma~\ref{mc:annex} and the squares of
$T_D$. Thus we may first remove the perturbation at fixed $L$.

Apply \eqref{mc:cover} to the stacked tests $(J^x_{\mathbf r},Q)$
and $(J^x_{\mathbf t},R)$. The first terms alone account for
their ranks at $D_0$ and have unchanged length at $D_1$. Hence
\begin{equation}\label{mc:twoerrors}
   \rank(Q_{D_1}|K_{x,\mathbf r})+
       \rank(R_{D_1}|K_{x,\mathbf t})=O(1/L).
\end{equation}
The implied constant can depend on the fixed table and on $h$.
The target of $R$ has constant length $c f_I(\mathbf t) f(h)$.
The old pure groups act jointly injectively on it, including at
forward translates. Lemma~\ref{mc:formal} on these target groups
shows that $R_{D_1}|_{L_y}$ is still onto. Also
$R_{D_1}K_{y,\mathbf s}=0$, by the cover at the last step,
which restricts to this kernel using the independent complement.
Thus $R_{D_1}$ factors through $Q_{D_1}$. On $L_y$ the kernels
of $R_{D_1}$ and $J^x_{\mathbf t}$ have the same length, and
\eqref{mc:twoerrors} bounds their rank distance by $O(1/L)$.

Now apply these estimates at both ends of the translated return
$M_L$. On $K_{x,\mathbf r}\cap L_y$ the rank of $R' M_{L,y}$
is bounded by that of $Q$ there, by naturality of $Q$ and the
factorization at the target. Replace $R'$ by $J^x_{\mathbf t}$
at a further cost $O(1/L)$. Since $M_{L,y}$ preserves the
independent $y$ summands, the resulting estimate is
\begin{equation}\label{mc:loss}
             f(h)\rank(J^x_{\mathbf t} M_L|K_{x,\mathbf r})=O(1/L).
\end{equation}
Indeed the sum over the whole table supplies the factor $H^G$,
and the common replacement argument of Lemma~\ref{mc:annex}
gives equal ranks on its $H^G/f(h)$ entries.

For the original two separated ends the $\Gamma_i$ are identical
under an ordinary return. Remove them simultaneously by
\eqref{mc:mixedrow}, then add $LI[x]$. Both ends now have the
form used for \eqref{mc:loss}, with possibly different $A_*$.
These increments carry the source kernel into the enlarged
kernel by the old point assertion. At the target the complete
groups on the point quotient are jointly injective, again by
that assertion. The number of paths is bounded independently
of $L$, since each coordinate increase of size $L$ uses a
single group. The squares therefore bound the original rank
by a fixed multiple of the rank in \eqref{mc:loss}. Let $L$
increase at fixed $h$, then let $h$ decrease. The remaining
difference is at most the coefficient length times
$f_I(\mathbf r)-f_I(\mathbf t)$. This proves the lemma.
\end{proof}

For the induction with extra normal summands, the new $x$ tests
in $R$ occur only beyond $(L+H+\delta)I[x]$. Choose $L$ after
the new summand, however large its reserve. If there are $j+1$
stages left, it suffices to allow $j+1$ further summands at the
initial level. In particular none of these auxiliary reserves
is subtracted from the desired point domain. Independent copies
of $y$ with their point complements are retained by
Lemma~\ref{mc:annex}. This specifies the induction for all the
attachments used in the proof.

\subsection{The quotient at a mixed width}\label{mc:deletion}

We complete the induction on points. Before the new cohomology,
write the ordinary width in the form
\[
       W=\begin{pmatrix}A&C\\C^t&B\end{pmatrix}
                 \succ 0\oplus B_j .
\]
The second block consists of the old measured $b_j$ variables,
and the first includes the new leading variables. At $C=0$ the
second block has the point quotient just constructed at the
preceding stage. Its length, including the other factor, is
$j(A)$, independent of $B$. At stage zero use the ordinary
point quotient. At that initial stage take scalar diagonal reserves
within each block, and first split all depth groups. A path with
both ends completely split preserves each individual kernel and
therefore their sum. The argument below extends this joint quotient
to all $B\succ B_0$. In later stages each block, with all its
depths, already carries one joint quotient.

For a mixed $W$ define
\begin{equation}\label{mc:pointkernel}
 K(W)=\bigcap_{F:W\longrightarrow W_F}
           F^{-1}K(W_F),\qquad J(W)=D(W)/K(W),
\end{equation}
where $W_F$ is separated and $F$ runs over ordinary paths.
At a separated width the identity path and Lemma~\ref{mc:shallow}
recover the original quotient. The construction is natural for
ordinary arrows by concatenation, and for old arrows by commuting
them through a completion. The intersection is legitimate in rank:
a finite list of images within $\epsilon$ of the supremal joint
rank loses at most $\epsilon$ on adjoining any other finite list.
Thus we may compare lists, including concatenated paths, in a
common limit. We will prove that a single complete set of paths
suffices.

\paragraph{Ranks on the variables left after evaluation.}
A complete group in a pure measured direction that acts jointly
injectively at separated widths does so on $J(W)$, by applying
every $F$ in \eqref{mc:pointkernel}. Denote its increment by $P$.
For the coefficient injection of Lemma~\ref{mc:formal}, the
cokernel on a separated lower width $W_0$ has length
$(v_m-v_{m-1})j(A_0)$. Cover $W$ from $W_0$ by a fixed number $k$
of small positive squares. Such a lower width is furnished by
\eqref{mc:reserve}. At each step the next cokernel is a quotient
of at most $l$ copies of the preceding one, where $l\le g+1$.
This follows by lifting along the terminal cover on the target.
Consequently
\[
 0\le |J(W+P)|-\frac{v_{m-1}}{v_m}|J(W)|
     \le l^k(1-v_{m-1}/v_m)j(A_0).
\]
Let $m\to\infty$. We can raise the measured diagonal without
changing lengths. The same is true for any commuting matrix rank
by the two injections on source and target and the bound on the
source cokernel. It applies also to ranks on cohomology of a fixed
complex since the cokernel complex has total length $o(v_m)$.

For a matrix on the first variables and their coefficients write
$V(W)$ for its image on $J$, or take $V=J$. The image inherits
the terminal covers. Source and target may have fixed offsets
on the first block, with the same $C$. Let $v(A)$ denote the
separated answer, already with the point multiplier. Raise $B$
by a large scalar matrix, put $\delta=n^{-2}$, and compare from
a separated width and then to a separated width by adding,
respectively,
\[
             \begin{pmatrix}\delta I&\pm C\\
                   \pm C^t&\delta^{-1} C^tC\end{pmatrix}.
\]
Each is a sum of at most $\dim A$ rational squares. If the
measured groups in the initial stage must be mutually separate at the two
ends, add also positive forms on the second block whose cross
entries complete those of the two increments to $\pm B_{\alpha\beta}$
between different groups. This costs at most $\dim B$ further
squares. Each square can be preceded by $n+l$ steps of the
same size since the visible loss is at most $(n+l+1)\delta I$,
and at fixed $n$ a sufficiently large measured diagonal gives
the remaining inequalities by the Schur complement. Thus for a
fixed $k'$ independent of $n$, \eqref{mc:cover} gives
\[
 \left(\frac{n+1}{n+l}\right)^{k'}v(A+\delta I)
 \ \le |V(W)|\le\
 \left(\frac{n+l}{n+1}\right)^{k'}v(A-\delta I).
\]
The separated ranks are continuous by Lemma~\ref{mc:formal}
applied to kernels and images, whose sum is the source length.
It follows that all these ranks are obtained by deleting the
measured variables and multiplying by $f_I(\mathbf r)$.
The argument includes the case of no remaining variables.

\paragraph{A finite completion detects the kernel.}
Consider any complete ordinary group of increment $P=[u+w]$,
where $u$ is on the first block and $w$ on the second. We show
that it acts jointly injectively on $J$. On the diagram left after
deletion the length is a constant times
$\prod_i\det(A|_{V_i})^{m_i}$ for nested coordinate spaces,
by \eqref{mc:boundary}. Let $r$ be the sum of the exponents for
which the restriction of $u$ is nonzero. If $r>0$ choose $H$
greater than the spans of $u$ in all these restrictions.
Take a complete group $q_0,\ldots,q_r$ on $H[u]$, writing $Y_k$
for the degree zero object at $A+kH[u]$. For $k<0$ the
cohomology is entirely in degree $r$, since each affected
restriction acquires one negative eigenvalue. Thus $Y_k=0$
for $k<0$.

The Koszul complex on the $Y_k$ is exact in positive homological
degrees at all translates. Indeed compute the complete complex
after a common large shift and then remove that shift by
Lemma~\ref{mc:index}. The total complex is exact, and in the
spectral sequence with Koszul homological degrees $0,\ldots,r+1$
and cohomological degrees $0,r$ the only possible higher
differential goes from $(r+1,r)$ to $(0,0)$. Removing $q_0$
by the mapping cone shows that $q_0$ is injective on the last
quotient by the other $r$ sections. The positive homology for
those sections propagates isomorphically from arbitrarily
negative translates and hence vanishes. We obtain
\begin{equation}\label{mc:truncation}
 Y_0\lhook\joinrel\longrightarrow
 Y_M\Big/\sum_{i=1}^r q_iY_{M-1},\qquad y\longmapsto q_0^M y .
\end{equation}
At large $M$ the quotient length is the $r$th difference,
$r!H^r[t^r]j(A+t[u])$, including the constant point factor
when computed on $J$.

Raise the measured diagonal sufficiently, then use
\eqref{mc:truncation} on $J$. This injection and its target
length use only the positive widths in the matrix calculation
just proved. Given $n$, both increases can be large enough to
allow $n+l$ backward steps of $P$, since
$[u+w]\preceq2[u]+2[w]$. At those high translates the quotient
has constant length $c_H$, as the leading coefficient is
unchanged by translating along $[u]$. It has terminal covers
induced from the ambient covers. By Lemma~\ref{mc:formal} its
common kernel for $P$ at the last step has length at most
$(l-1)c_H/(n+l)$. The original common kernel maps into this one
by commutation. For the preliminary diagonal increases use the
coefficient injections with ratios tending to one, so no factor
depending on the number of increases remains. Let $n\to\infty$.
For $u=0$ use just the diagonal increase and the constant length
bound. On a residual diagram of degree zero the corresponding
visible increments are isomorphisms and may also be used to
raise the centre. This proves joint injectivity.

In particular for \emph{any} path to a split upper width, taking
all combinations of the chosen complete groups as a column $F$
gives the finite identity
\begin{equation}\label{mc:pointcompletion}
 K(W)=\ker\left(D(W)\xrightarrow{F}\bigoplus_\beta J(W_F)\right).
\end{equation}
This representation preserves every separate coefficient and its
maps. When two point conditions are nested one can use the same
completion and pull back the inclusion at the upper end.

\paragraph{Surjectivity after taking the middle cohomology.}
Use the calculating pencils in \eqref{mc:hyperbolic} on the
ambient diagram and on $J$ with the same large shifts.
For the latter we have just determined every rank involving
these pencils by deletion of $b_{j,I}$, the measured part of
the old tail. Thus in \eqref{mc:hyperbolic} put
$b_{j+1,I}=-z_I$. The pair $m_I,z_I$ is hyperbolic and all its
cross terms with other variables can be absorbed by changing
$m_I$. What remains is precisely the form on the free positions.
The ordinary principal block after deletion is positive.
Consequently both complexes have cohomology only in degree $q$
by Lemma~\ref{mc:index}. The candidate point quotient
$\mathcal J$ there has length $f_I(\mathbf r)$ times the
remaining factors in $\mathcal L_{j+1}$. Let $V\subset\mathcal J$
be the actual image of the ambient cohomology.

When the free and measured positions separate, the free part is
the same exact external factor on both sides. This follows already
on the chain terms by taking the completion on the measured part
and comparing the deletion lengths. On the measured part it
suffices to shift only the $m_I$ axes. Indeed after dropping $m_I$
the form with the old reserve subtracted is positive by
\eqref{mc:reserve}. The same is true after putting
$b_{j+1,I}=-z_I$. The cohomology is then the final cokernel, so
the termwise surjection gives $V=\mathcal J$.

At a mixed width the image $V$ inherits terminal covers from the
ambient diagram. Raise both $[b_{j,I}]$ and $[z_I]$ by $L I$,
coordinate by coordinate. These groups act jointly injectively
with unchanged length on $\mathcal J$. For $b_{j,I}$ use the
coefficient injections on the chain terms. After normalization
the cokernel complex has length tending to zero and the common
kernel in cohomology must vanish. For $z_I$ use the complete
leading pencil on the deleted diagram and the double complex
concentrated in degree $q$. Their restrictions preserve $V$.
At a separated lower width they have relative cokernel tending
to zero on $V$ since $V=\mathcal J$ there. Propagate this bound
to the mixed width by the same fixed sequence of covers as
above. Hence these increases do not change $|V|$.
Repeat the two comparisons with $\pm C$, now for the cross
block in the final $T$. The two increases suffice since
$[(b_{j+1})_i]\preceq2([(b_j)_i]+[(z_{j+1})_i])$ for a
measured coordinate $i$. The separated
values are the full candidate lengths, so $|V|=|\mathcal J|$.

The complete groups in the new measured tail now have terminal
covers on $\mathcal J$. At the raised widths they have common
kernel of length at most $(l-1)|\mathcal J|/(n+l)$, using $L$
large enough for $n+l$ backward steps. The preceding coefficient
injections carry the original common kernel to this one with
ratios tending to one. Hence the common kernel is zero. For
an old measured row, including \eqref{mc:mixedrow} or a row on
$x$, one can instead raise all the pure measured widths to allow
the backward steps. The same proof applies. The groups on old
pure marks already pass through \eqref{mc:pointcompletion}
by commutation and then through cohomology by the coefficient
injections. For visible matrices after cohomology, apply the
deletion rule to the chain maps, cycles and boundaries. If a
new mixed completion is needed, repeat
\eqref{mc:truncation} for the remaining determinant of $T$.
At zero residual degree use the length preserving isomorphisms.

\paragraph{Original endpoints with a point table.}\label{mc:pointanchor}
Finally \eqref{mc:anchor} with these point quotients follows
from its comparison of bounded complexes. At the high chain
terms the quotient lengths on the two sides and on the common
lower diagram have the same limit by deletion, and the cokernel
of each comparison is bounded by its ambient cokernel. Take the
limit at fixed depth before removing a physical perturbation.
All comparisons here preserve the extra normal summands by
Lemma~\ref{mc:annex}. This proves the induction hypothesis of
Lemma~\ref{mc:shallow} for the next stage and part~(ii) of
Theorem~\ref{mc:main}.
\subsection{Point and matching maps when an extra width is zero}
\label{mc:edgesec}

\begin{lemma}\label{mc:edge}
On the measured positions assume that the original width $T$
has strict room for the prescribed ordinary conditions. In
\begin{equation}\label{mc:edgeform}
        T[x]+\sum_{i=1}^j D_i[z_i],\qquad D_i\succeq0 ,
\end{equation}
the point maps of part~(ii) extend to the displayed closed
range of the extra widths. In particular the extension retains
all specified original point tables at $D_i=0$ for every $i$.
It is compatible with a fixed $D_a=m>0$ at a single position
while the other extra widths decrease to zero, and then with
$m$ decreasing to zero. Whenever the matching and interval
assertions of parts~(iii)--(iv) have been obtained at strictly
positive extra widths, they extend in the same way. One may likewise hold an earlier measured form with strict
reserve fixed and let subsequent extra widths on the residual
variable decrease to zero. The maps at the all-zero end
identify with the original maps under
\eqref{mc:anchor}, also at each specified positive local duration.
\end{lemma}
\begin{proof}
We give the argument for points first, independently of the
matching assertion. Fix a finite diagram. At strictly positive
extra widths it suffices to calculate each stage with large
shifts on the $m$ axes in \eqref{mc:hyperbolic} alone. Removing
these axes leaves the strictly positive physical form after
the reserve has been subtracted. The shifts can be taken large
enough simultaneously, since eliminating the raised axes loses
only $O(1/\text{shift})$ on a fixed form. Thus the quotient maps
are onto at their final cokernels. A pencil in a pure mark acts
by an exact sequence on each point quotient. Indeed before the
cohomology this is a visible pencil on the diagram with the old
point columns deleted. The same assertion after cohomology
follows by the double complex with just one cohomology degree.
An old pencil passes by the same argument. The identical
reasoning applies to a matching quotient once its strict
matrix comparison has been proved, using the effective pencil
on the cells and the homology bound on a filtration.

Consider a boundary face and first move into the known domain by
one pure square increment of size $\sigma$. Write $A(t)$ for
the ambient object at distance $t$ on this ray and $U(t)$ for
a specified quotient for $t>0$. The ambient $A(0)$ already
exists since $S_i=T+D_i$ is positive even at $D_i=0$. Choose
a complete elliptic pencil $p,q$ of step $\sigma$. Define the
quotient at zero as
\[
             U(0)=\operatorname{im}
          \big(A(0)\xrightarrow{(p,q)} U(\sigma)^{\oplus2}\big).
\]
Its kernel is independent of the step and of the pencil. Indeed
postcompose both components by a second complete pencil into
a larger width. This leaves the kernel unchanged by joint
injectivity at the positive end. Interchanging the pencils gives
the other definition. The same proof works with a product of
pencils if several directions must be raised. It proves
naturality for the old arrows by using a common completion,
and for maps into the interior by appending the same pencils
and testing there.

The image lies in the kernel of
$(-q,p):U(\sigma)^2\to U(2\sigma)$. This last map is onto by lifting to $A(2\sigma)$
and using the terminal cover starting at
$A(0)$. It follows that
\[
          |U(0)|\le 2|U(\sigma)|-|U(2\sigma)|.
\]
For the reverse bound use the coefficient injection in
Lemma~\ref{mc:formal} on the ambient pencil. Its cokernel has
length $v_m|A(\sigma)|-v_{m-1}|A(0)|$. Composing with the
quotient at $\sigma$ factors through $v_{m-1}$ copies of $U(0)$
by the defining common kernel. Divide by $v_{m-1}$ and let
$m$ increase. This gives
\[
           |U(0)|\ge |U(\sigma)|-|A(\sigma)|+|A(0)|.
\]
Both length functions on the right are affine on the ray,
by deletion for a point, or by the effective determinant for
a match. Letting $\sigma\downarrow0$ proves the asserted length
and equality with the kernel of $(-q,p)$.

For clarity, all other exact sequences and the comparison of
maps pass to this face as well. Use on each term the same
coefficient injection, with ratios tending to one. On normalized
copies the ambient maps have cokernels of length $O(\sigma)+o(1)$.
For a quotient the cokernel is bounded by the ambient cokernel.
The just proved length equality bounds the kernel by the same
order. The two diagrams therefore identify in the common rank
limit, including the natural quotient maps. For any fixed finite
family of subobjects and maps the discrepancies of sums, kernels,
intersections and successive quotients are bounded by the sum
of the corresponding defects with finite multiplicities. This
follows by writing them as projected kernels, or by the kernel
and cokernel sequence. In particular the other pencils retain
their exactness. Induct on the sum of the nullities of the
$D_i$, choosing a square which decreases one nullity, and
use the common upper completion to compare different orders.
On a single position this proves the assertion with one fixed
positive $m$ and then with $m=0$. All estimates here are for the
given finite diagram, including its chosen subbands, age
prefixes, their adjacent intervals and any fixed ordinary
horizontal factors.

It remains to identify the actual tables at the original end.
First let only the last extra width decrease, keeping the
preceding ones strictly positive. In the calculation of
\eqref{mc:anchor} put $D_j=(c/n)I$, $c>1$, and use there the
same two comparisons from the common lower form at every
calculating term. The effective loss on the old $b_{j-1}$
block after eliminating the raised pair is $O(1/n)$, and that
at the common lower form is $O(1/l_n)$. Thus the prescribed
ordinary reserve still fits for large $n$. The comparisons
have vanishing normalized cokernels on the ambient objects.
Their induced maps on the prescribed point quotients do also,
and the three lengths have the same limit by deletion.
For a matching quotient the same assertion follows by adding
the common $R/\nu$ before comparing determinants, then using
the integrated lengths. All these statements apply to the
fixed point maps tensored with ordinary horizontal packets and
to the added normal diagrams of Lemma~\ref{mc:annex}. They
hold on the specified local interval by the same evaluation
there. Consequently the limit of the calculating complexes
with these maps agrees with the separated complex with the
$m,b_{j-1}$ cross term deleted. On that complex the indicated
maps act on the old factor only. Its new leading pair contributes
the same length one factor as in \eqref{mc:anchor}. Now remove
the remaining extra widths in reverse order. If a prescribed
earlier form has strict reserve, stop at its last index. The
same argument uses its residual width on the old block and
the fixed parameters as coefficients. This proves the
identification of the maps, including their joint kernels,
at the all-zero end. For points the argument applies within
each induction step in \S\ref{mc:deletion}. For matches it is
applied after the strict calculation in \S\ref{mc:horizontal}.
\end{proof}
\subsection{A relative bound for kernels}\label{mc:relativesec}

\begin{lemma}\label{mc:relative}
Let $Y$ be an ambient diagram in the induction, or a diagram
whose matrices on the indicated increments have ranks equal to
those in that diagram times a fixed factor. Let $K(W)\subset Y(W)$
be preserved by the forward sections between $W$ and $W+P$.
For an original square increment $P$ on $x$, or a pure ordinary
or leading square increment, one has
\begin{equation}\label{mc:relativeineq}
              |K(W)|\le\frac{|Y(W)|}{|Y(W+P)|}|K(W+P)|.
\end{equation}
This applies to a kernel of evaluations on any fixed finite point
table. For a sum of positive squares apply the estimate successively.
In particular no equality of the initial spans of the marks
is necessary.
\end{lemma}
\begin{proof}
Take the spans on the affected determinant factors, repeated
according to their exponents, in order
$0<\tau_1\le\cdots\le\tau_r$. They are measured in units of $P$,
so the length at $W+tP$ is $c\prod_i(\tau_i+t)$ for $t\ge0$.
We may assume $r>0$. On $W-tP$, the ambient calculation has
degree $\#\{i:\tau_i<t\}$ and vanishes at the roots. This is
Lemma~\ref{mc:index} for the nested factors. For the independent
$S_i,T$ use the same calculation on each factor separately
at fixed cross parameters. The pure actions commute with the
original increment. A degree zero tail may first be raised
arbitrarily far by its isomorphisms.

Choose rational numbers $d_0=0,d_1=1<d_2<\cdots<d_{r+1}$
with $d_i>1+\tau_{i-1}$ for $i\ge2$. Clear denominators by $m$
and take a pure resolution of degrees $md_i$ in $r+1$ variables
as in Lemma~\ref{mc:index}. Substitute the complete group of step
$P/m$ into its differentials, in the direction of the original
resolution, placing term $i$ at $W+(1-d_i)P$. Use common large
pure shifts to calculate every term. The total complex is exact
by the finite length filtration argument of that lemma, taking
the shifts large enough also for the finite comparison homotopies.
In the spectral sequence with resolution degree $i$ and
cohomological degree $h$, the differential on page $s$ goes
to $(i-s,h-s+1)$. Every nonzero term at $i\ge2$ has $h\ge i-1$.
Thus the kernel of the first differential
\[
             Y(W)^{\beta_1}\longrightarrow Y(W+P)^{\beta_0}
\]
has no incoming differential from $(i,i-2)$ and no higher
outgoing differential. It vanishes. Each entry of this matrix
is a sum of forward paths between the stated widths, so the
injection restricts to $K$. By the Herzog--K\"uhl formula
\[
 \frac{\beta_1}{\beta_0}
     =\prod_{i=2}^{r+1}\frac{d_i}{d_i-1}
       \ \longrightarrow\ \prod_{i=1}^r\frac{1+\tau_i}{\tau_i}.
\]
Approach repeated roots by strictly increasing degrees from
above. This proves \eqref{mc:relativeineq}. Where only the
matrix ranks agree up to scale, transfer the finite injection
before taking this numerical limit.
\end{proof}
\subsection{Detection of the match after cohomology}\label{mc:actual}

For now use two vertical blocks, the original $x$ and an
independent $y$ of positive width $H$. Work in one actual
evaluation, also allowing a limit of shrinking cells taken
\emph{after} the diagram of Lemma~\ref{mc:annex} has been fixed.
For any vertex $D$ put
\[
 \mathcal X(D)=\mathcal A_H D,\qquad
 N_\delta(D)=\mathcal N_{\boldsymbol\eta,V}(D_{+H+\delta I}).
\]
Use positive rational data first. Let $J$ range over the joint
point rectangles
\[
 x_{I_\alpha}=P_\alpha,\quad y_{I_\alpha}=P_\alpha,\qquad
 a_\alpha,c_\alpha>0,\qquad a_\alpha+c_\alpha<\eta_\alpha ,
\]
where $a_\alpha,c_\alpha$ are the respective orders. Put
$K(D)=\bigcap_J\ker J$ in $\mathcal X(D)$ and
$U(D)=\mathcal X(D)/K(D)$. Use the point quotients of
\S\ref{mc:deletion} and the independent $y$ projections. Within
each block reserve the sum of its orders on both ordinary sides.

\begin{proposition}\label{mc:normalrank}
At every stage, both before and after calculation by leading
pencils, the map \eqref{mc:T} satisfies
\begin{align}
 \ker T_\delta(D)&=K(D),&
 |\operatorname{coker}T_\delta(D)|&=O_D(\delta), \label{mc:exactnormal}\\
 \rank M_U&=f_I(\boldsymbol\eta)\rank M_{+H}. \label{mc:verticalrank}
\end{align}
The matrix in the last line uses the same $H$ and orders throughout.
\end{proposition}
\begin{proof}
First separate the measured blocks and the free coefficient.
Write $D(A_0)$ for an original endpoint $A_0[x]$ with
that coefficient of length $c$, including all factors of length
one. Allow any block diagonal $A_0$ with the stated strict reserve.
We first need only the lower bound
\begin{equation}\label{mc:originalnormal}
 |U(D(A_0))|\ge c f_I(\boldsymbol\eta)\det(A_0+H)^g .
\end{equation}
Indeed along $v=y-x=0$ the tangent polarization is $A_0+H$
and the normal bundle is trivial. Filter by normal multi-indices
of total order in each $I_\alpha$ below its own threshold.
The normal monomial count supplies $f_I(\boldsymbol\eta)$,
with exactness on ordinary sections by the ample reserve
calculation in \S\ref{gs:normals}.
For a strictly interior normal order leave a small positive
tangential margin and test the first nonzero coefficient on a
sufficiently high tangential projection fibre. In $y=x+v$ a
term beyond the prescribed $y$ order and of that normal order
uses at least the remaining tangential margin. Conversely each
rectangle factors through the normal quotient by the ideal
inclusions. For any prescribed loss this gives one finite inner
table, also on the geometric special fibre using the lifted
projection fibres of \S\ref{gs:normals}.

To use this lower bound after grading, represent each rectangle
by the sum of the transposed images from a split upper width
as in \eqref{mc:pointcompletion}. At that width the joint
packets are products of independent point summands, so they
induce exactly these products on each age grade. The completing
multiplications are the original filtration preserving arrows.
Thus the sum of their images on a finer grade is contained in
the grade of the actual table. In a shrinking cell these images
are the intersections of the coordinate packets in the
\hyperref[mc:insidepacket]{preceding comparison at one point},
with $h$ the sum of the orders in each
block. Approximate the coordinate packets by finite tangential
tables there. Proposition~\ref{gs:matching}(i) now applies to a
fixed finite expression in full points. Its ordinary rank has
the same normalization on every cell since both axes are vertical.
At the specified place the inner table is chosen with the same
ordinary lower bound on the special fibre, giving it on the
whole duration by unit minors. Sum the graded lower bounds
and then let the loss decrease. This proves
\eqref{mc:originalnormal}, using \eqref{mc:anchor} with points
for the length one factors. In particular take $D_0=D(LI)$
with $L$ arbitrarily large.

\paragraph{Detection of an individual rectangle.}
Fix $J$. Choose $m_\alpha\ge2$ and
$t_\alpha=\eta_\alpha/m_\alpha$ so that
$a_\alpha+c_\alpha\le\eta_\alpha-t_\alpha$.
After $T_\delta$ take, for each $1\le k_\alpha<m_\alpha$,
the shorter normal order $(m_\alpha-k_\alpha)t_\alpha$ and
then the $x$ point of order $k_\alpha t_\alpha$ in that group.
Stack all combinations into a map $R$. If necessary first
increase the pure normal width so that all these orders are
available by the divisible projections of Lemma~\ref{mc:annex}.
At large $L$ the additional $x$ point tests are permitted.
We have
\begin{equation}\label{mc:triangle}
       \ker T_\delta\subset\ker R,\qquad
       \ker R(D_0)\subset\ker J(D_0),\qquad
                    \rank R(D_0)=O_{J,\boldsymbol\eta,c}(1).
\end{equation}
Indeed the target lengths are bounded by products of point
lengths, independently of $L$. For the middle inclusion consider
one group and abbreviate $m_\alpha,t_\alpha$ to $m,t$.
In the target with coordinates $(x,v)$ the total packet satisfies
\[
 W_{(m-1)t}\subseteq
   \bigcap_{a=0}^{m-1}\left(X_{at}+V_{(m-1-a)t}\right)
      =\sum_{k=1}^{m-1}(X_{kt}\cap V_{(m-k)t}).
\]
The inclusion is \eqref{mc:packet}. After intersecting through
index $a$ the result is $V_{(m-1-a)t}$ plus the first $a$
summands on the right, by the modular law.

For several groups write $W^\alpha_b$ for the total packet
in the pair $(x_{I_\alpha},y_{I_\alpha})$, equivalently
$(x_{I_\alpha},v_{I_\alpha})$ at the corresponding point.
Put $h_\alpha=(m_\alpha-1)t_\alpha$. The dual image of $J$
is contained in $\bigcap_\alpha W^\alpha_{h_\alpha}$ by
\eqref{mc:packet}. On the target raise the $x$ width further
to split all groups, keeping $v$ separate. There the intersection
of the $W^\alpha_{h_\alpha}$ is contained in the sum of all
the joint $(x,v)$ rectangles in $R$. Indeed the single group
inclusions can be multiplied: the flags $X_{kt},V_{kt}$ on
distinct axes have commuting complementary projections.
Within a nested flag choose the projections successively from
the largest down, composing a projection onto the next smaller
packet with the preceding one. The resulting simultaneous
direct sum gives the expansion over all tuples of indices.

For each block $B$ take $h=\sum_{I_\alpha\subseteq B}\eta_\alpha$.
All the joint rectangles above and the intersection of the
$W^\alpha_{h_\alpha}$ lie in $W_h$. By
the \hyperref[mc:insidepacket]{isomorphism on marked packets}
the further raising maps identify
each of these subspaces and their sum inside $W_h$. Thus the
inclusion holds already before the further raising. Finally
the transpose of the multiplication in \eqref{mc:T} identifies
the intersection of the $W^\alpha_{h_\alpha}$ on the two sides,
since the change $(x,y)\mapsto(x,y-x)$ is integral unimodular
and preserves each pair ideal. The shorter normal projections
followed by $x$ evaluation give exactly the indicated target
rectangles by Lemma~\ref{mc:annex} and the same packet calculation,
also if a pure normal increase precedes the shorter projection.
This proves the middle inclusion in \eqref{mc:triangle} on
the actual evaluation.

Remove the measured $\Gamma_i$ and align the principal widths
as in \eqref{mc:mixedrow}. Write the resulting vertex as $D_+$,
of measured form $\Delta=A\sum_i I[z_i]+A I[b_j]$ for some
fixed large $A$. The two increases meet at
\[
                D_1=(D_+)_{+LI}=D_0+\Delta .
\]
From $D_0$ to $D_1$ the alphabet of pure groups allows
$n\asymp L$ backward steps in the ambient diagram, as in
\eqref{mc:twoerrors}. For $F=(R,J)$, \eqref{mc:cover} gives
$\rank F(D_1)\le(1+O(1/L))\rank R(D_0)$ by
\eqref{mc:triangle}. The targets of $R$ have jointly injective
groups at every forward translate, by the point calculation
with the added normal summands. Therefore
$\rank R(D_1)\ge\rank R(D_0)$ by Lemma~\ref{mc:formal}.
It follows that
\[
       \rank\big(J(D_1)|_{\ker T_\delta(D_1)}\big)=O(1/L).
\]
From $D$ to $D_1$ use the alignment groups and then one complete
group per coordinate of $LI[x]$. They are jointly injective
on the target of $J$ and commute with $T_\delta$. The number
of paths is bounded independently of $L$. Let $L$ increase,
then intersect over $J$, to get $\ker T_\delta(D)\subset K(D)$.

\paragraph{The other inclusion.}
Set $Z(D)=T_\delta(D)K(D)$. Each ordinary comparison carries
$Z$ into $Z$ by naturality of the rectangles. The preceding
inclusion and Lemma~\ref{mc:formal} on the targets of every
finite stacked table give
\begin{align*}
 |Z(D_1)|
  &\le |N_\delta(D_1)|-|U(D_0)|\\
  &\le c f_I(\boldsymbol\eta)
      \{\det(LI+AI+H+\delta I)^g-\det(LI+H)^g\}
          =O_{D,\delta}(L^{G-1}).
\end{align*}
Take the supremum over tables only after comparing their ranks.
The alignment groups are jointly injective on $N_\delta$
by Lemma~\ref{mc:annex}, so it suffices to bound $|Z(D_+)|$.
Apply Lemma~\ref{mc:relative} to $Z$ inside $N_\delta$ along
the successive coordinate increments of $LI[x]$. Its hypotheses
hold by \eqref{mc:multipliers} on the ambient normal summand.
The length ratio is
$\det(AI+H+\delta I)^g/\det(LI+AI+H+\delta I)^g$. Hence
\[
       |Z(D_+)|\ll_{D,\delta} L^{-gd}|Z(D_1)|=O_{D,\delta}(L^{-1}).
\]
Thus $Z(D)=0$. At a mixed ordinary width complete to separated
blocks. By \eqref{mc:pointcompletion} the inverse image of the
sum of the separated kernels under a complete column is the
given kernel for each rectangle, and hence for $K$. The same
holds for $\ker T_\delta$ because the column is injective on
$N_\delta$. This proves equality also at mixed widths.
Before a new cohomology the separated leading block is an
external factor, and the same completion applies.

\paragraph{Cokernels and matrices.}
At an ordinary separated width the kernel equality bounds
$|U(D(A_0))|$ above by $c f_I(\boldsymbol\eta)\det(A_0+H+\delta I)^g$
for every $\delta>0$. Thus \eqref{mc:originalnormal} is an
equality, and the determinant difference gives the required
cokernel bound. At a mixed width cover from
a strict separated lower width. A terminal cover of $l$ sections
on $N_\delta$ bounds the next cokernel by $l$ times the preceding
one. The number of steps is fixed for small $\delta$, since the
effective shifts are positive. The added normal multiplier is
independent of $V$.

Proceed through the successive cohomologies. At separation the
free part contributes the same exact external factor. On the
measured part only the $m_I$ shifts are needed, by
\eqref{mc:reserve}. In top degree the cokernel of a map on
cohomology is bounded by the cokernel on the last terms. Choose
one fixed set of shifts for all small $\delta$. This gives
$O_D(\delta)$ at separation and hence everywhere by the covers
on the new ordinary tail.

For a matrix $M$ the quotient $U$ is now the image of $T_\delta$.
Restrict the matrix on $N_\delta$ to these images at its sources.
By \eqref{mc:multipliers},
\[
 0\le f_I(\boldsymbol\eta)\rank M_{+H+\delta I}-\rank M_U
                \le\sum_{\text{sources}}|\operatorname{coker}T_\delta|.
\]
The shifted rank is continuous from above by
Lemma~\ref{mc:formal} on the image and kernel and continuity
of the source length. Let $\delta\downarrow0$ to obtain
\eqref{mc:verticalrank}. Only the bounded normal summands enter
this last limit.
\end{proof}

\subsection{Horizontal variables and the age filtration}
\label{mc:horizontal}

Take the cell limit with the normalization of \S\ref{mc:normal}.
Put $H=R/\nu$ and $\eta_\alpha=r_\alpha/\nu$.
With $E_y$ the complete column into the upper terms, a fixed finite
dual table $J$ detects rank $|J|-|J\cap Z|$, where
$Z=\ker(M_y^\vee\circ E_y^\vee)$ on the actual interval.
The independent $y$ projections commute with the old maps and
the column by Lemma~\ref{mc:annex}. Hence both fibres of
Lemma~\ref{fr:free} split $Z$ and preserve the old point conditions
by \eqref{mc:pointcompletion}.

For a block $B$ take $G_B=g|B|$ and choose the auxiliary depth $h$
in this limit. In physical units the second fibre gives the two
inverse images for $Z$ a common subobject of length at least
$|Z|F_{G_B}((1-\theta)h)$. Averaging the restrictions to the first
fibre costs at most $C_J\epsilon_h=o(F_{G_B}(h))$, independently
of its cardinality. Sum the projection defects over the grades as
in Proposition~\ref{gs:matching}(i), then divide by $F_{G_B}(h)$.
Successive replacements multiply lengths by $\kappa^d\nu^{gd}$.
On each refined colour $(a_\alpha,c_\alpha)\mapsto(a_\alpha,\nu c_\alpha)$
with the prescribed relabelling identifies the strict inner tables
in both directions. Since taking images contracts rank distance,
the rank on the full join is the supremum of the ranks detected
by these finite tables.
Equation \eqref{mc:verticalrank} now gives \eqref{mc:shift},
since
\[
        \kappa^d\nu^{gd} f_I(\boldsymbol\eta)
                        =\prod_\alpha F_{G_\alpha}(r_\alpha).
\]
Use rational inner and outer depth bounds and ordinary increases
nonvanishing at the given finite table for real widths. The
changes of rank are bounded by the changes in the ambient lengths
and the inner and outer table deficits. The formula extends by
continuity, and vanishes if any active depth is zero.

If there is a free horizontal set $J$ use
$R=R_{II}-R_{IJ}R_{JJ}^{-1}R_{JI}$ from the full horizontal
matrix $(R_{ab})$. Choose $k$ clearing the denominators of
$R_{JJ}^{-1}R_{JI}$ and change the free coordinates to
$[k]y_J+kR_{JJ}^{-1}R_{JI}y_I$. The resulting isogeny leaves
the measured variables fixed and pulls back the block sum of
$R,R_{JJ}/k^2$. At each finite table the finite flat pushforward
can be compared with free copies by a basis invertible at the
prescribed fibre generic points, using a fixed ample twist for
both comparisons. At level $n$ the loss is
$O(n^{g(|I|+|J|)-1})$ by the difference of the Hilbert polynomials.
The ideals of all measured packets pull back from the measured
variables, so the projection formula gives the same comparison
for the table. This works also on the good fibre by choosing the
basis there. The factor is
$k^{2g|J|}\kappa^{|J|}\det(R_{JJ}/k^2)^g
=\kappa^{|J|}\det(R_{JJ})^g$.

We give details of passage to the whole slot. In this step an
arbitrary image need not commute with grading. Before each
cohomology the split upper and lower ends are the preceding
actual quotients tensored with the separated leading factor.
On every age prefix all returns preserve their kernels by
Lemma~\ref{mc:shallow} on each inner rectangle, then by
intersection. Use a complete cover $L_-$ from a split lower
width and a complete column $F_+$ to a split upper width.
The lower width exists by \eqref{mc:reserve}, and the increment
is subdivided so that every terminal cover is available.
The relations \eqref{mc:relations} for $F_+$, each followed by
a further complete column to a split width, give a return
matrix $R_0$. Thus $R_0F_+=0$ and on the effective diagram
$\ker R_0=\operatorname{im}F_+$, by the same unique preimage
argument. The extra effective shift preserves all these positive
complexes.

Define the intermediate quotient by the image of $F_+$ in
the sum of the split upper quotients. By
\eqref{mc:pointcompletion} it is detected by the actual point
rectangles. Indeed for each fixed rectangle the upper column on its
point quotient is jointly injective, and taking preimages
commutes with intersection. In particular its kernel is
independent of the column, and all the arrows act on it.
For an age interval take the kernel between the two prefix
quotients. It satisfies
\begin{equation}\label{mc:interval}
       \operatorname{im}(\overline{F_+L_-})_{\rm int}
        \ \subseteq\ U_{\rm int}\ \subseteq\
                         \ker(\overline R_0)_{\rm int},
\end{equation}
where bars indicate maps between split matching quotients
and subscripts indicate the maps on intervals. The first
inclusion uses the map of prefix diagrams and the second uses
the zero composition before grading. In every shrinking cell
the outside lengths agree by \eqref{mc:shift} for the return
matrices and the exact effective relations. For a finite
filtration the sum of graded image lengths is a lower bound
for the image length and the sum of graded kernel lengths is
an upper bound for the kernel length. If a positive gap remained
on a prefix, arbitrarily fine partitions would have cells with
a positive gap per unit mass. Passing to a limit of their centres
contradicts the cell comparison. Thus both inclusions are
equalities on each prefix. The same argument on a subinterval
applies directly to its induced filtration. For a further matrix
$M$ the cell rank is computed by $\overline{F'_+ML_-}$ since
the lower cover is onto and the upper column injective on the
cell. This proves the integrated length assertion. Only cell
ranks are asserted for general matrices.

To pass a cohomology, first quotient each term of its calculating
complex. By the cell matrix computation it has the same single
degree $q$ as the effective calculation. On a whole prefix use
the bound on homology by the sum of graded homology lengths
in every other degree, then the Euler characteristic in degree
$q$. At separation the map from ambient cohomology is onto by
the top degree calculation on measured positions. At mixed
widths terminal covers on the candidate quotient follow from
the complete ordinary complexes on the effective diagram by
the same graded homology bound. They propagate surjectivity
from a separated lower width. The map from the ambient object
to each rectangle factors through this cohomology by the point
calculation. Therefore the candidate maps onto the quotient
tested by all rectangles after taking cohomology. To see equality
on each cell, apply Proposition~\ref{mc:normalrank} and the
horizontal replacement directly after cohomology. At the level
of prefixes, lift strict inner rectangles on a cell using the
larger endpoint age and the upper frequency bound, then let
the mesh decrease. Their span in the dual interval gives the
same lower bound for the graded length of the quotient detected
by all rectangles. The candidate gives the matching upper bound.
Summing as in \eqref{mc:interval} proves equality. This argument
uses the matrices in the final diagram at fixed auxiliary widths.
It requires no interchange of the limit defining that diagram
with the limit of shrinking cells.

For a specified reduction the integral dual image lies in the
saturated specialization of the generic image. The same calculation
of length on that very local interval proves equality. For the
integral maps through the cohomology use exactness of slot evaluation
and reduction in \cite[Theorem~6.58, \oasource{574}{574}{lines~35340--35359}]{OA}. The split packet comparisons
at the specified place use the unramified tables of \ref{gs:matching}.

Finally, for two conjunctions $E,F$ on separate positions use
the surjection
\[
              U_E\oplus U_F\xrightarrow{(1,-1)}U_{E\wedge F}.
\]
Its kernel has the complete ordinary complexes by the long
exact sequence. The map from the ambient diagram to this kernel
is onto at separation and hence everywhere by the terminal covers.
This is exactly the equality of the dual intersection and the
joint rectangle cut. On taking a cohomology the three quotient
complexes have the same single degree and the difference map
there is still onto, since each component is induced by the
ambient surjection. The long exact sequence gives the kernel
in the same degree. At separation the measured top cokernel
and the free external factor give the required surjectivity
again. Iterate on unions of conjunctions, taking the smaller
depth for repeated conditions on a position. For a complex
of horizontal sections on a conjunction the argument with the
cross rank after \eqref{mc:boundary} also applies, since the
ordinary groups are complete on that conjunction. At the
split ordinary ends one uses the normal order filtration
of \ref{gs:matching}. Thus the generating sequences used on
these cuts and on differences of nested events are preserved.
Only a single conjunction is needed when two positions are
coupled for a mixed derivative.
\subsection{One filtration for all stages}\label{mc:oneflag}

We explain the simultaneous realization used above. Let
$\mathcal B_0$ be the minimizing category of \ref{gs:return}
and $\mathcal B_j$ the category after stage $j$ of
\S\ref{mc:induction}. At one step write $\iota$ for inclusion
of the old coefficients. On a fixed finite diagram the choice
of representatives gives an exact length preserving realization
$\mathcal R$ in a rank limit of the old category, with
\begin{equation}\label{mc:old}
       \mathcal R(V\otimes\iota C)\simeq \mathcal R(V)\otimes C .
\end{equation}
Indeed, on the generators one takes the simultaneous representative
of the leading axes, padded by identity widths, and adjoins $C$
on each summand. Tensoring by $C$ commutes with solutions,
coordinate projections and their intervals, by exactness. The
rank multipliers proved after \eqref{mc:boundary} show that
each normalization and each graph comparison has this property
on the whole finite list. Thus \eqref{mc:old} holds for old
maps and successive old coefficients. We use only this compatibility
of the realization. Products of two new objects are formed in
the new tensor category before choosing representatives.

At separation a point quotient and its kernel are exact in
the coefficient by \ref{gs:return}. In subsequent stages a
finite column \eqref{mc:pointcompletion} realizes the quotient
as an image between such functors. The image on a short exact
sequence has the first map injective and the last map surjective.
The length formula of \S\ref{mc:deletion} adds exactly, proving
exactness in the middle as well. The kernel is then exact, and
the single cohomology degree gives the same property after the
pencil calculation. The added variables and each actual point
table, its independent complements and all specified local times
may consequently be substituted in the same realization.
For each common request choose representatives from the last
step back to the first. At each step the formulas to be
substituted are now fixed and finite, so choose its tolerance
after accounting for all direct sums and length factors already
specified. Temporary unbounded calculating terms are expanded
only at this point for the chosen finite representative.

We may have several reference ends $A_i\otimes Y(T_i)$, with
the actual ordered positions all in the last factor. Normalize
$A_i$ to $A_i^*$ of length one by an old neutral coefficient.
These factors are used for comparison only. Before realization
adjoin the same object to the entire diagram,
\[
 C_L=\bigotimes_{i=1}^s\left(N_{1/L}\otimes
    \bigoplus_{k=0}^{L-1}(A_0^*)^{\otimes k}
                         \otimes(A_i^*)^{\otimes(L-1-k)}\right),
                  \qquad |N_{1/L}|=1/L .
\]
For each $i$, $C_L\otimes A_i^*$ and $C_L\otimes A_0^*$
have mutually inverse partial identifications on $L-1$ of
the $L$ summands in the $i$th factor. Reorder the tensors
of successive summands and put zero on the unmatched terms.
The defects of both composites have length at most $1/L$.
The maps are identities on the actual positions, hence retain
the point and complement tests. In the rank limit they are
isomorphisms with their inverses. We will compare costs only
after obtaining these integral isomorphisms.

It now suffices to realize one representative $A$ of
$C_L\otimes A_0^*$ at the original level, dividing by its
actual length. Choose $n$ at least the number of actual positions
needed at any end, and pad each arity $r$ with $D-r$ unused
original axes, for a common $D$ large enough. For an end with
$k$ actual positions, the reference object becomes
\[
 \left(\bigoplus_d A_d\otimes Y_{D-n-d}(I)\right)
                   \otimes Y_n(T_i\oplus I_{n-k}),
\]
where $A_d$ is the part in arity $d$. This follows from
$D-d-k=(D-n-d)+(n-k)$. Repetition at rational widths in
\ref{gs:ordinary} puts the parenthesis in one spectator
generator as an interval of terms. All other terms use the
same padding on source and target, retaining the ordered
positions $x,y$ in the formulas where they occur.

Apply the last part of the proof of \ref{gs:return} to this
\emph{whole} finite request. It includes every graph, inverse,
projection and point kernel inclusion, every empty colour,
and the length tests on each specified interval. Each starting
datum has a positive step with strict tolerance by the successive
construction just given. Continuity on a positive step and
compactness supply a common lower bound $\eta>0$ for its fraction.
Refine the remaining steps, flattening by substitution of the
terms. The uncovered fraction after $k$ rounds is at most
$(1-\eta)^k$. On it use the original split references and zero
for the other relations. All errors are bounded for the fixed
request and add on direct sums. This proves simultaneous
realization by one filtration, as in
\cite[\oasource{836}{836}{lines~43209--43217} and \oasource{871}{872}{lines~44030--44048}]{OA}.
The weight of a fine colour on a single step may be zero.
Adding all steps restores its original mass $1/|\Sigma|$
for the finite Galois group $\Sigma$. The ordered labels are
unchanged under refinement, since a horizontal label $P$ in
colour $\gamma$ uses $x=\gamma^{-1}P$. This completes the
proof of Theorem~\ref{mc:main}.

\subsection{Cost of measuring one position}\label{mc:costsec}

\begin{proposition}\label{mc:cost}
Use $s\le g$ stages on $n$ positions with default form
\[
          v[x]+v\sum_{i\le s}[z_i]
       \quad\text{at each position},\qquad
          S_i=2v,\quad T=\Gamma_i=v .
\]
Let the band have length $\ell$ and frequencies $N\le\nu\le2N$,
and write $b$ for the age thickness. Use scalar width $\ell b$,
$v\in4^\Z$ with $v\asymp B_*M_0b$, horizontal width $c\asymp Nv$
and threshold $\beta M_0Nb$ with $\lambda=2N$. Take $\beta$ in
a fixed compact subinterval of $(0,\infty)$ of positive length,
$M_0$ fixed and $B_*$ sufficiently large for the jet reserve.
The mean dual cost of a match on any one position, divided by
the length of the entire environment, is $O(Nb)$. The constant
is independent of $n,N,b$ and of the measured position. It may
depend on the fixed data, the displayed ratios and $\ell$.
\end{proposition}

\begin{proof}
Write $f=-\deg$ on the dual slot. Costs there are nonnegative
and for an integral arrow $E$ and a rational cut $U$ we have
\[
        f(EU)+f(U\cap\ker E)\le f(U)
\]
by \cite[\oasource{887}{887}{line~44443} and \oasource{888}{888}{lines~44470--44482}]{OA}. At an unmeasured
position the two sections of a pencil, each of increment $v$,
give an isomorphism $D(v)^{\oplus2}\to D(2v)$ in a single $S_i$.
Indeed after increasing all widths on this ray by $\epsilon$,
the kernel has length $|D(\epsilon)|=O(\epsilon)$ by exactness.
A commuting joint injection bounds the original kernel by twice
this amount, and the lengths agree. On the actual quotient the
induced map is onto by the ambient isomorphism and both quotient
maps. Its lengths also agree by Theorem~\ref{mc:main}.
This calculation uses the range $0<S_i<v$ on the ambient
diagram only. Both arrows of the isomorphism are retained in
the restriction diagram. Thus the unmeasured positions contribute
exactly $2^{s(n-1)}$ to both cost and ambient length when
compared with their widths $S_i=T=\Gamma_i=v$.
At the latter end use \eqref{mc:anchor}.

At the measured position descend from stage $s$ to zero, using
\[
       G_j=v[x]+v\sum_{i\le j}[z_i]+d_jv[b_j],
            \qquad d_j=s-j.
\]
At stage $j$ let $m$ be the axis to be eliminated. Use an integer
$M>4(s+1)$ and a calculating pencil of step $M/v$ on $m$.
Its two terms have forms
\[
              W_k=(kM/v)[m]+2mb_j+G_j,\qquad k=1,2.
\]
They allow a reserve of $v[x]/2$ since eliminating $m$
subtracts $v[b_j]/(kM)$ and
$[b_j]\preceq(j+1)([x]+\sum_{i\le j}[z_i])$.
On the measured part this calculation takes the final cokernel.
The dual cut is the kernel of the transposed differential
restricted to the dual cut at $W_2$. Its ambient embedding
is saturated by \cite[Theorem~6.58, \oasource{574}{574}{lines~35340--35359}]{OA}. Thus its cost is at
most that at $W_2$, by the integral arrow inequality. This
argument also gives rationality whenever the latter cut has
finite cost.

In $(m,z_j,b_{j-1})$ coordinates the cross column at $W_2$
is $(1,-d_jv)^t$. Add the single ordinary square
\[
                    v^{-1}[m-d_jv z_j-v b_{j-1}].
\]
This cancels the cross column and leaves the preceding measured
form $G_{j-1}$. The separated leading matrix and its length are
\[
 B'_j=\begin{pmatrix}
 (2M+1)/v&-(1+d_j)\\
 -(1+d_j)&(1+d_j+d_j^2)v
 \end{pmatrix},\qquad
 b'_j=(2M+1)(1+d_j+d_j^2)-(1+d_j)^2 .
\]
The complete column for this square has $l_j\le g+1$ members.
It is injective on the matching quotient by
\eqref{mc:pointcompletion} on all the rectangles, or by
\eqref{mc:interval}. The lower dual cut is therefore the sum
of the $l_j$ images of the upper dual cut. Its cost is at
most $l_j$ times the latter cost by submodularity and the
integral arrow inequality. Retain the separated leading factor
through every remaining comparison.

At the last end the actual vertical variables have widths
$(1+s)v,v,\ldots,v$. The reference coefficient is
$P_s^{\otimes(n-1)}\otimes\bigotimes_{j\le s}D_{0,j}(B'_j)$,
of length $\prod b'_j$. Changing the measured position only
permutes the factors. The substitution
$x,z_i,b_j\mapsto v^{-1/2}(x,z_i,b_j)$ and
$m\mapsto v^{1/2}m$ makes all the displayed vertical
comparisons those for $v=1$, with unchanged $b'_j$.
Thus the dyadic readings on the same positions use one default
diagram, including the two sides of the pencil. Their point
conditions use the whole inverse images of the original labels.

Apply \S\ref{mc:oneflag} to all these references together.
On the sum of consecutive quotients the split match is the
grading of the original match. Each generating rectangle goes
into the induced cut by compatibility of independent complements,
and the length formula exhausts it. Grading does not increase
total cost, by \cite[\oasource{870}{872}{lines~44022--44046}]{OA}. For the mean use the interval argument in the proof of
Lemma~\ref{cr:limit}. In each cell of a finite dyadic partition
of the $\beta$ interval choose on each representative a threshold
of cost at most the cell average plus an arbitrarily small error.
Pass to the rank limit at this fixed partition and use degree
relaxation. By nesting, the limiting cuts are between the two
endpoint cuts of the cell. The length formula is continuous in
the threshold. Thus the resulting step functions converge in
rank distance as the mesh tends to zero. Apply lower
semicontinuity and Fatou's lemma to this ordinary sequence of
partitions. Thus if
$F$ is the mean cost per ambient length at the ordinary measured
width $(1+s)v$, the final normalized mean is at most
\begin{equation}\label{mc:costfactor}
              \frac{(1+s)^g}{2^s}\prod_{j=1}^s(l_j b'_j)\,F .
\end{equation}
Indeed the original vertical length is $2^{sn}v^{gn}$ and the
reference length, after restoring the repetitions, is
$2^{s(n-1)}(1+s)^g v^{gn}\prod b'_j$. The horizontal and
scalar lengths are common. By \ref{gs:cost} the ordinary
$F$ is $O(Nb)$, as multiplying $v$ by $1+s$ changes only
fixed ratios. This proves the proposition.
\end{proof}
\section{Calibrating all the columns}\label{ca:section}

Let $X$ have dimension $g$ and use $s$ elliptic marks with
$1\le s\le g$, in the notation of Theorem~\ref{mc:main}. On
one position the original variable is
$x=z_1+\cdots+z_s+b_s$. Write $w$ for the ordinary horizontal
variable. All columns will be read in the \emph{same} fixed basis
of Proposition~\ref{nf:frame}. Denote the $4g$ real orthonormal
directions by $q_j$, obtained from the $g$ basis columns by right
multiplication by $1,\mathrm i,\mathrm j,\mathrm k$.
We use a box of frequencies $N\le \nu=e^t\le 2N$, ages $0<u<h$
and a fixed colour $\gamma$. Put $\xi=(t,u,\gamma)$ and
$f=F_g(e-\lambda u)$ with $\lambda\ge\sup\nu$.
For expectations one divides the measure of the box by its mass.

\begin{proposition}\label{ca:calibration}
On the restriction of Theorem~\ref{mc:main} there are simultaneous
complementary projections for all Borel sets of
$A=(\alpha_1,\ldots,\alpha_s)\in M_{g,s}(\HH)$ with
\begin{equation}\label{ca:orth}
                              A^* A=1_s .
\end{equation}
They respect subbands, age prefixes, changes by a radix, the
prescribed local specializations and the diagrams on unused
positions. On a fresh position for column $a$ the signed vector
$V$ of \eqref{ca:vector} and the scale $d$ of \eqref{ca:scale}
satisfy
\begin{equation}\label{ca:mixed}
            \E(V\cdot\alpha_a\mid \xi)=d .
\end{equation}
The two positive frequencies are given in \eqref{ca:frequencies}.
All these assertions hold on the same finite requests for the
different columns. For $s=g$ the variable $A^*$ takes values in
the compact symplectic group $\Sp(g)$.
\end{proposition}

There are two distinct questions. Does a measurement at a new
width give the same oriented vector as before? Are the vectors
for different marks perpendicular over $\HH$? For the first we
use a cross term between two positions of the same mark. For
the second we vary only the common horizontal block.

\subsection{Two choices of width}\label{ca:widths}

For a position assigned to $a$ take one of the following forms,
with $T,m,S,\epsilon>0$:
\begin{align}
 G_1&=T[x]+m[z_a]+\epsilon\sum_{i\ne a}[z_i],
                  & S_a&=T+m,\label{ca:I}\\
 G_2&=T\sum_{i<a}[z_i]+S[z_a]+T[b_a]
                  +\epsilon\sum_{i>a}[z_i],
                  & S_a&=S .\label{ca:II}
\end{align}
In \eqref{ca:II}, $b_a=x-\sum_{i\le a}z_i$. Thus the earlier
marks are separated before the $a$th step. In \eqref{mc:physical}
their diagonal widths are $T$, while the later ones have width
$T+\epsilon$. All these forms arise by the prescribed substitutions.
In the first case subtracting $\eta[x]$ requires $T>\eta$.
In the second, use coordinates $z_1,\ldots,z_a,b_a$ to see that
the reserve is available for
\[
                      \eta<(a/T+1/S)^{-1}.
\]
The other coordinates have separate positive increments. This
verifies \eqref{mc:reserve} and provides a uniform positive reserve
in \eqref{ca:II} for $S$ fixed and $T$ bounded below. Small mixed
increments between two $z_a$'s are allowed with the same strict
margins by applying the inequality to two positions. The limits of
\eqref{ca:I} with zero extra widths use Lemma~\ref{mc:edge}.
When $s=g$ one still works with the displayed physical form
before dropping the factor of degree zero.

Let $c$ be the horizontal width. Write
\[
 B=T+c/\nu,\quad D=S_a+c/\nu,\qquad
 K_1(t)=t^{g-s}(t+\epsilon)^{s-1},\qquad
 K_2(t)=t^{g-s+a-1}(t+\epsilon)^{s-a}.
\]
Use $K=K_i$ on $G_i$ and $p=m$ or $S$, respectively, as the
variable width of the chosen mark. At a cell, write $\Lambda$
for the environmental length before the match and $P$ for its
successful quotient. From \eqref{mc:shift},
\begin{equation}\label{ca:scale}
 \begin{aligned}
 \Lambda&=\kappa c^g S_a K(T), & P&=fD K(B),\\
 P_p&=fK(B), & P_c&=\tfrac f\nu\{K(B)+DK'(B)\},\\
 P_{pc}&=\tfrac f\nu K'(B), & d&=fK(B)/\sqrt\nu .
 \end{aligned}
\end{equation}
If two positions $i,j$ use this same $a$, introduce symmetric
off-diagonal entries $v$ between their $z_a$'s and $h_0$ between
their $w$'s. At $h_0=0$ the other determinants have product
$K_i(B_i)K_j(B_j)$, where the two choices of form and their
parameters can differ. They are independent of $v$. The selected
determinant is $D_iD_j-(v+h_0/\nu)^2$, since the coefficient of
$z_a$ in $x$ is $+1$ in both readings. Consequently
\begin{equation}\label{ca:same}
       -\tfrac12\partial_v\partial_{h_0}P_{ij}\big|_0=d_i d_j .
\end{equation}
Here $P_{ij}$ is the simultaneous success polynomial. The formula
uses one common value of $\nu$.

\subsection{The signed observation}\label{ca:trial}

Use the three successive quotients of \S\ref{fr:positive}, with
the generating systems on the $M$ and $X$ ends. We justify their
use in the present dimension. An auxiliary horizontal mark $d_0$
of ordinary length $C^g$ is first replaced by the operation
\[
                   \frac{u(d_0)^{g-1}}{(g-1)!},\qquad
                         u(v)=\partial_{[v]} .
\]
It has length $gC$. For its realization take $g-1$ successive
cokernels of independent formal sections of step $\rho$ as in
the proof of Lemma~\ref{fr:link}. The monic coefficient maps
preserve the other Koszul sequences on passage to the cokernels,
by the long exact sequence. First let their homogeneous degrees
increase, then divide the resulting backward difference by
$(g-1)!\rho^{g-1}$ and let $\rho$ decrease to zero. The strict
margin suffices at all the finitely many shifts. This is a
construction on the auxiliary object before any observation.
Exact extension and interpolation on the finite list of widths
give the same operation on mixed polynomials. On this mark the
two bracket contractions are those in \eqref{nf:insert} and
its specialization with the two outside marks equal.

On the fixed column $q_j$ denote the input and output by $u_0,v_0$.
Take all three auxiliary widths one, and use $l$ generators in
each of the three increments
\[
 \delta[\sqrt{a_0}\,z_a+\epsilon_1u_0],\quad
 \delta[\sqrt{b_0}\,w+\epsilon_2d_0],\quad
 \delta[d_0+\epsilon_3v_0].
\]
Take rational squares $a_0,b_0,\delta>0$, the last sufficiently
small for all shifts from $-(l-1)$ to $1$ at each increment.
The lower bounds in \S\ref{ca:widths} and positive horizontal
margins allow this. The signs $\epsilon_i$ are independent and
uniform, with product $\sigma$. Choose $j$ uniformly among the
$4g$ directions. Let $I$ indicate success of the match and all
three quotients. Use unshifted $\Lambda$ and evaluate
$P,P_p,P_c,P_{pc},d$ at $p+\delta a_0,c+\delta b_0$.

For the common probability law, apply the two-step filtrations of
\S\ref{fr:positive} to the generating maps. The Koszul resolutions
of their kernels use only the indicated negative shifts. All the
maps on the matching quotients are obtained on the same finite
diagram by \eqref{mc:shift} and \S\ref{mc:horizontal}.
At a separated set of positions take simultaneous matches for
any subset, leaving the others free. The identities on their
intersections give exact sequences on passing to consecutive
quotients. Their extension to the mixed increments uses
Lemma~\ref{nf:extensionlemma}, with the free and matched diagrams
as parameters. The kernel and cokernel comparison of
\S\ref{fr:positive} proves the corresponding local assertions,
since the two discrepancies add to zero also in higher degree.
Thus the joint probabilities are the normalized lengths of
the consecutive quotients. One may use a finite menu of observations,
setting a variable to zero off its own choice and dividing by
the probability of that choice. Summation over the menu leaves
the old law unchanged. We use this construction also on any fixed
finite partition by events on earlier positions.

Put $B_\beta=-\mathcal W_\beta(z_a,w)/2$ for the real open
contraction in a unit direction $\beta$. The calculation in
Lemma~\ref{fr:two}, with auxiliary lengths $2$ and $g$, gives
\begin{align}
 2gl^3\Lambda\,\E(I\mid j,\xi)
   &=\big(2g(1+\delta)(1+2\delta)-\delta^2\big)P
                         -g(1+2\delta)\delta^2a_0P_p \notag\\
   &\quad -2(1+\delta)\delta^2 b_0P_c
                +\delta^4 a_0b_0P_{pc}=:B_0,\label{ca:plus}\\
 2gl^3\Lambda\,\E(\sigma I\mid j,\xi)
   &=2\delta^3\sqrt{a_0b_0}\, B_{q_j}P .\label{ca:minus}
\end{align}
Indeed, if the last mixed entry occurs twice it contributes
$-\delta^2P$. If it occurs once the other two occur once, producing
the signed term. When it is absent, either of the first two can
occur twice. Their two negative contractions together give the
positive fourth order term. Each case uses exactly two ends at
the fixed column and two at the differentiated auxiliary mark.

Set
\begin{equation}\label{ca:vector}
              V=\frac{4g^2 l^3\Lambda}{\delta^3\sqrt{a_0b_0}}\,
                                 \sigma I q_j .
\end{equation}
For distinct positions of the same $a$, equations
\eqref{nf:contraction} and \eqref{ca:same} give
\begin{equation}\label{ca:pair}
                  \E(V_i\cdot V_j\mid\xi)=d_i d_j .
\end{equation}
The dot is the Euclidean scalar product. The two sign averages
without $\sigma$ factor conditionally, since \eqref{ca:plus}
uses only diagonal derivatives and the diagonal polynomials
multiply. This also gives the product identity for two separate
diagonal tests.
\subsection{One orientation at every width}
\label{ca:unit}

We specify the common environment for \eqref{ca:pair}. At each
default position use \eqref{ca:I} with $T=m=\epsilon=v$.
Thus all $S_i=2v$, independently of the selected index $a$.
A fixed physical reading with $v\in4^\Z$ uses the same old
position of unit scale by replacing $x,z_i,b_s$ together by
$v^{-1/2}$ times the mark. The factor introduced by this
congruence on a column of positions with diagonal scaling $D_0$
is $(\det D_0)^{2g}$ on the vertical length. Indeed the $s$
leading determinants contribute exponent $2s$ and the last
determinant contributes $2(g-s)$. The same factor occurs on
\eqref{mc:shift}, with the horizontal shift on $x$ transformed by
congruence. On actual point tables take the entire inverse images
of Proposition~\ref{gs:restriction}. This gives exactly that
factor, also on the primitive point quotients in
Lemma~\ref{mc:edge}. The additional variable compared with $x$
in \S\ref{mc:horizontal} uses the same change of units. Its
extra factor cancels against the ratio of lengths in replacing
that variable by the ordinary horizontal one. At odd
places these changes on complete inverse images are \'etale.

For a fixed finite list, first include the reference positions
needed for both readings. Separate unused positions have their
lengths divided out. At the original end this is the ordinary
replication of Proposition~\ref{gs:ordinary}, with the length
one tensor factors in \eqref{mc:anchor}. From there the pencil
isomorphisms in the proof of Proposition~\ref{mc:cost} give each
default end. They intertwine the old diagrams on the other
positions.

For a general $G_i$ on a free position consider first the kernel
and image of any old matrix, with this position adjoined on both
sides. With the cross parameters $\Gamma_i$ fixed, increase
each leading diagonal or the residual diagonal. Apply
Lemma~\ref{mc:relative} to the kernel and the image. Both relative
ranks can only increase, and their sum is fixed, so each is
constant. For a tail of degree zero use the length preserving
isomorphism. The same argument works on each given local interval.
The form \eqref{ca:I} already has the same cross parameters
as its default at $v=T$. For \eqref{ca:II} the cross parameters
are zero through $a$ and $T$ thereafter. Add $v[x]$ to this form
and $T[b_a]$ to the default. The two lists of cross parameters
then agree. Before these two fixed increases, raise all pure
diagonals to an arbitrarily large common value. The groups on
$x$ and $b_a$ are complete by \eqref{mc:mixedrow} and
\S\ref{mc:induction}. The unnormalized kernel and image ranks
are nondecreasing by Lemma~\ref{mc:formal}, whereas the ratio of
the new ambient length to the old one tends to one. Hence the
two original relative ranks agree. This proves the assertion for
old relations, their projections and all consecutive quotients.
It uses no depth reserve on the unused position.

The choice of a sign or label, the extra generators, the fixed
columns and the differentiated auxiliary objects are supplied by
neutral coefficients on this same family. Adjoin them in batches
with the appropriate length normalization, applying the identity
on every unused coefficient. As in \S\ref{fr:column} and
\cite[\oasource{906}{907}{lines~44966--44982}]{OA}, all finite choices can be retained
in a common strong extension by taking bounded multipliers in
the limit. Thus we may use countably many disjoint batches, or
equivalently take the corresponding limits of the finite laws.

Take a reference batch at each sufficiently large $v$ with
$c/v$ a fixed rational square between $N$ and $2N$,
$a_0=v$, $b_0=c$, $\lambda=2N$ and $e=\beta Nv$ for a
small fixed $\beta>0$. For $v\ge4h/\beta$ we have
$e-\lambda u\ge\beta Nv/2$. In particular $d$ has a positive
lower bound on this box at fixed $v$. Two successive scales have
ratio four. In units of the smaller one the two reserves and
the horizontal widths in vertical units range over fixed compact
positive sets. Choose the common $\beta$ and the generator steps
within these margins. For each label $a$ average $V_i/d_i$.
For any real coefficients with $\sum_i r_i=0$ we have
\[
 \E\left(\left\|\sum_i r_i V_i/d_i\right\|^2\mid \xi\right)
       =\sum_i r_i^2\left(\E(\|V_i/d_i\|^2\mid\xi)-1\right)
\]
by \eqref{ca:pair}. The empirical means are Cauchy in $L^2$,
and the limits agree at successive scales, hence along each
finite chain. Denote the limit by $\alpha_a$. Expanding the
squares, and then comparing any other allowed trial with
disjoint references, gives
\begin{equation}\label{ca:mean}
 \E(\|\alpha_a\|^2\mid\xi)=1,\qquad
 \E(V_i\cdot\alpha_a\mid\xi)=d_i,\qquad
 \frac1M\sum_{i=1}^M V_i\ \longrightarrow\ d\alpha_a
                       \quad\text{in }L^2
\end{equation}
for repetitions of any one trial in the last assertion. This
last comparison does not divide by the new $d$, so it also
holds on the zero set of $f$. One compares a fixed trial with
a reference in the same range of widths. The second choice
\eqref{ca:II} only requires a fixed positive lower bound on
$T$ and fixed $S,c/\nu$ in that range, even as $T$ increases.
For pairs of trials reserve enough for the sum of their
depths in that block. In \eqref{ca:II} choose these depths
using the lower bound of $T$ and the scale of $S,c/\nu$.
Each finite calculation is made at fixed $T$ before taking
$T\to\infty$. For a reference with a smaller depth, work on
shorter age intervals where its effective depth is positive,
or first take a sufficiently large common scale. On overlaps
use a common such trial. Omitting a finite list of occupied
positions leaves the same limits.

We next prove $\|\alpha_a\|=1$. Take the form \eqref{ca:II}
with fixed $S,c,\epsilon$ and fixed small increments.
In a finite event $E$ on old positions measure the two diagonal
derivatives on fresh copies. After averaging over those copies
the results are $\Pr(E\mid\xi)P_p$ and $\Pr(E\mid\xi)P_c$.
To verify this, use two admissible nodes in $p$ and $g+1$
in $c$ on a small positive grid around the point of evaluation.
At each node multiply the observed diagonal frequency by the
environmental length and the number of generating copies, with
the reciprocal selection probability for a menu. The conditional
variance of its mean is $O(1/M)$ by the diagonal product identity.
Multiply by $\one_E$, take conditional expectation and interpolate.
All finite lists and their shifts fit in the same positive margin.
The same averaging of \eqref{ca:minus} gives the open vector
$d\,\E(\one_E\alpha_a\mid\xi)$. By \eqref{nf:gram} and
Cauchy--Schwarz over the copies,
\[
 \|\E(\one_E\alpha_a\mid\xi)\|^2
       \le \Pr(E\mid\xi)^2\frac{P_pP_c}{d^2},\qquad
 \frac{P_pP_c}{d^2}=1+D\frac{K_2'(B)}{K_2(B)}
                         \le 1+\frac{(g-1)D}{B}.
\]
Here take $f>0$ on the box. The widths on the right are the
shifted widths. First take the mean over the copies at each
fixed $T$, then let $T$ tend to infinity. By approximation the
resulting bound with factor one holds for events of $\alpha_a$.
Test the event $b\cdot\alpha_a>1+\eta$ for a countable dense set
of real unit vectors $b$ and rational $\eta>0$. It has measure zero.
Now \eqref{ca:mean} proves the assertion. We can make these choices
for every $a$ using disjoint sets of positions on a common law.

For later use let $\lambda_0$ denote the joint measure on the
original parameters and the moving columns. On an event $E$ in
$\sigma(\xi,\alpha_a)$ use \eqref{ca:I} and then let $\epsilon$
decrease to zero. The diagonal and signed averages give
\begin{align}
 P_E(m,c)&=\int_E f(B+m)B^{g-1}\,\dd\lambda_0,\label{ca:diag}\\
 B_\beta P_E(m,c)&=\int_E
       \frac{f B^{g-1}}{\sqrt\nu}
            \operatorname{Re}(\beta^*\alpha_a)\,\dd\lambda_0 .
                       \label{ca:angle}
\end{align}
We use normalized averages of copies with the environmental
length restored. This convention also applies to the coefficient
functionals of the extended diagrams. At $m=0$ use the same
polynomials as at $m>0$ by Lemma~\ref{mc:edge}. In particular
the mixed reading is independent of $m$, since an elliptic
square and a further bracket at that end give zero. These
identities hold for finite event partitions at all interpolation
nodes together. Approximation by old events is justified by
\eqref{ca:mean} and the bounded second moments at each fixed
node.

\subsection{Projections of the measured columns}\label{ca:events}

For a fixed $j$ the half sum follows from \eqref{ca:plus}
and the product law on two positions. The difference follows
from \eqref{ca:mean}. Thus the limiting frequencies of an actual
success with label $j$ and sign product $\pm1$, including the
random choice of $j$, are
\begin{equation}\label{ca:frequencies}
        \frac{B_0\ \pm\ 2\delta^3\sqrt{a_0 b_0}\,d\,
                    \operatorname{Re}(q_j^*\alpha_a)}
                    {16g^2l^3\Lambda}.
\end{equation}
For the default trials divide by the common factor
$((e-2Nu)/(Nv))^g$. What remains has the form
$A_0(t)\pm A_1(t)\operatorname{Re}(q_j^*\alpha_a)$ with bounded
continuous coefficients and $A_1$ bounded below by a positive
constant on the fixed band. Indeed $\Lambda\asymp N^g v^{2g}$
and $d\sqrt{a_0b_0}$ has this same order for the reference
thresholds. The conditional mean square errors for $M$ trials
are $O(1/M)$ uniformly over these scales. A bounded shift of
$e$ changes one success by relative length $O(1/v)$, by nesting
and \eqref{ca:scale}. With $M=\lfloor\sqrt v\rfloor$ the sum of
these changes tends to zero.

As in \S\ref{fr:spectator}, use both signs at a continuity
threshold of a real coordinate on short subbands. The two count
events are increasing expressions in the positive outcomes.
They approximate the two complementary half spaces in rank,
since their limiting thresholds are separated from the opposite
side away from an arbitrarily small neighbourhood of the cut.
One first sends $v$ to infinity and then the oscillation of the
coefficients on the subbands to zero. For finitely many prescribed
laws avoid the atoms of their sum. Finite intersections and unions
of the approximations use the same graded law, so the rank distance
is the mass of the symmetric difference. Rectangles and measure
approximation give all the joint Borel sets. The complementary
cuts split the slot and define projections with their graphs.
The same finite calculations after specialization, with length
multiplied by the duration, give the local projections. These
are compatible with subbands, prefixes and radix changes by the
bounded shift estimate. To retain any fixed list of arrows,
point tables or their complements use trials avoiding that finite
list. The arrows on unused axes intertwine at every finite stage
by the point completions of \S\ref{mc:deletion} and the common
realization of \S\ref{mc:oneflag}. This passes to the projections
by rank continuity. The two-band version is made explicit in
\S\ref{cr:section}.
\subsection{Directional derivatives at a horizontal position}
\label{ca:horizontal}

We give the additional positivity argument needed to compare two
\emph{different} marks. Only the horizontal variables will be
mixed. For a unit quaternionic column $\beta$ put
\[
       L_\beta=-\tfrac12\mathcal W_{\beta\beta^*}(w,w).
\]
For each positive grade the horizontal block $H$ of its first
derivative form is characterized by
$\beta^*H\beta=L_\beta P$. In this subsection we also apply the
operators to polynomials of grades other than the full match.
For any quaternionic orthonormal basis $(\beta_j)_{1\le j\le g}$
we have
\begin{equation}\label{ca:L}
 \sum_j L_{\beta_j}=\partial_c,\qquad
 L_\beta^2=0,\qquad L_\beta B_\beta=0 .
\end{equation}
The first identity is resolution of the identity in the path
algebra. Here is a proof of the other two. Use four disjoint
copies of the test $\beta$, with elliptic inputs $a_i$ and
outputs $b_i$. Apply $\prod_i e(b_i,w)$ and pair the four
remaining $a_i$ in all three ways. The sum is zero, by full
polarization of $u(a)^2=0$ at the elliptic mark. All three
terms agree by permutation of the identical tests and each is
$4L_\beta^2$. With three copies and the fourth elliptic end
$z_a$ one gets $4L_\beta B_\beta$ in the same way. In both
identities the external marks are set to zero after taking
the derivatives, as in \eqref{nf:open}.

For $t_0\in\R$ the form
\begin{equation}\label{ca:Q}
       Q_{\beta,t_0}=\partial_m+t_0^2L_\beta-2t_0 B_\beta
\end{equation}
is a positive derivative on \eqref{ca:I}. Products of these
forms, $L_\beta$ and ordinary positive derivatives are nonnegative
on every grade where we use them. Indeed the averaging proof of
\eqref{nf:gram} uses actual positive derivatives on independent
copies of the paths. For a finite product take disjoint groups of
copies in the same extended polynomial. In each group the terms
with repeated index have total coefficient $O(1/n)$ for $n$
copies. After deletion of unused paths there are only finitely
many polynomial evaluations to bound, independently of $n$.
All remaining terms give the indicated product. This proves
mixed positivity, also in a limit of the closed faces by
Lemma~\ref{mc:edge}.

We need the following numerical splitting on the successful
positions of a finite list. At any one of them take the two
operators $\tau L_\beta$ and $1-\tau L_\beta$, where $1$ is the
identity operator. Products of any of these choices give
nonnegative values for small $\tau>0$. To see this, leave room
to decrease the horizontal width $c$ by $\eta>0$. Complete
$\beta=\beta_1$ to an orthonormal basis. Then
\[
           1-\tau L_\beta=1-\tau\partial_c+
                                  \tau\sum_{j=2}^g L_{\beta_j}.
\]
Expanding the first two terms at $c-\eta$, the coefficient of
$\partial_c^k$ is
$\eta^k(1-k\tau/\eta)/k!$ for $0\le k\le g$, nonnegative for
$\tau\le\eta/g$. The different positions can be decreased
simultaneously. At $m=m_0>0$ one may in addition use
$\delta_0\partial_m,1-\delta_0\partial_m$ with
$0<\delta_0<m_0$, since the second just evaluates at
$m_0-\delta_0$. Thus all choices give a finite probability law
after division by the environmental length. Summing unused choices
restores the original polynomial. These are numerical splittings
for the moment calculation. The actual event projections have
already been obtained from the three positive observations.

\subsection{Two horizontal positions force orthogonality}
\label{ca:orthproof}

Suppose $g\ge2$. Use the widths \eqref{ca:I} with the unused
extra widths tending to zero. Put
\[
   Z=c+\nu T,\qquad D_0=f/\nu^g,\qquad
   L=\nu D_0 Z^{g-2}=fB^{g-2}/\nu .
\]
Use the same $T,c,f$ for the different labels, with $f$ strictly
positive. All the calculations can first be made at rational
interior widths in a fixed neighbourhood. We differentiate the
interpolated polynomials before taking the boundary values.

Take a real orthonormal basis $\mathcal Q$ of the self-adjoint
quaternionic matrices for
$\langle H,H'\rangle=\operatorname{Re}\operatorname{tr}(HH')$,
starting with $I_g/\sqrt g$. Expand every $Q\in\mathcal Q$ as
$\sum_{\beta\in\mathcal B}r_{Q,\beta}\beta\beta^*$ in a common
finite list of unit columns, by the spectral theorem. For
$Q$ write $L_Q=\sum_\beta r_{Q,\beta}L_\beta$. On two distinct
positions the contraction rule is
\begin{equation}\label{ca:contract}
       \sum_{Q\in\mathcal Q} L_Q^{(i)} L_Q^{(j)}
                 =-\tfrac12\partial_{h_0}^2 ,
\end{equation}
where $h_0$ denotes the symmetric off-diagonal horizontal
entry. This is \eqref{nf:contraction} with both ends at each
position set equal, multiplied by the factors $-1/2$ in the
two open readings. The skew-adjoint operators vanish on equal
ends and $e(w_i,w_j)=-\partial_{h_0}$.

Here are details on interpreting \eqref{ca:contract} on the
measure space. Partition by the matching successes and by any
fixed finite partition on unused positions. On each successful
position choose $\beta$ uniformly from $\mathcal B$ and use the
two choices for $L_\beta$ above. If the first outcome occurs,
record the vector with components
$|\mathcal B|\,r_{Q,\beta}\Lambda/\tau$ and otherwise record
zero, including on failure of the match. We identify this vector
with a self-adjoint matrix. Its expectation on a marginal event
is the horizontal derivative there. If we also select the first
of the two $m$ outcomes and divide by $\delta_0$, we obtain
the $m$ derivative of this matrix. Using separate choices and
summing over the unobserved positions gives the product operators
on the two-position success polynomial. The variables are bounded
at fixed parameters. This procedure needs only a finite probability
law for each finite list. In particular the joint second moments
below are calculated on the whole space.

First take $m=0$ and omit the $m$ observation. The polynomial on
two positions is $D_0^2(Z_iZ_j-h_0^2)^g$ at the common threshold.
The contraction of the traceless components gives zero, since
\[
 \left(-\tfrac12\partial_{h_0}^2
                -\tfrac1g\partial_{c_i}\partial_{c_j}\right)
           D_0^2(Z_iZ_j-h_0^2)^g\big|_{h_0=0}=0 .
\]
Hence the mean of $n$ traceless observations has squared
$L^2$ norm $O(1/n)$. Its integral on any given event tends to
zero. Taking the scalar trace from \eqref{ca:diag}, the limiting
horizontal derivative on $E\in\sigma(\xi,\alpha_a)$ satisfies
\begin{equation}\label{ca:scalar}
                H_E(0,c)=\int_E D_0 Z^{g-1}I_g\,\dd\lambda_0 .
\end{equation}
For precision, the averages here and in \eqref{ca:diag}--%
\eqref{ca:angle} may use the same positions at finitely many
nodes. Interpolate in $m,c$ and take joint limits on a countable
generating algebra of marginal events, using subsequences if
needed. Positivity and the scalar trace bound extend the matrix
coefficients to absolutely continuous measures. The scalar
calculation applies at every interpolation node. Thus
\eqref{ca:scalar} is an identity of polynomials in $c$ on the
given interval.

Let $R_{a,E}=\partial_m H_E(m,c)$. It is independent of $m$.
By mixed positivity and \eqref{ca:diag},
\[
       R_{a,E}\succeq0,\qquad
       \operatorname{Re}\operatorname{tr}R_{a,E}
                        =(g-1)\int_E L\,\dd\lambda_0 .
\]
Write $R_a$ for its density. We claim that $R_a\alpha_a=0$
almost everywhere. In fact \eqref{ca:L} and mixed positivity give,
at $m=0$,
\begin{align}
 0\le\beta^*R_{a,E}\beta
   &=L_\beta Q_{\beta,t_0}P_E(0,c)
       \le\partial_c Q_{\beta,t_0}P_E(0,c) \notag\\
   &=(g-1)\int_E D_0 Z^{g-2}
             \|\sqrt\nu\,\alpha_a-t_0\beta\|^2\,\dd\lambda_0 .
                                                     \label{ca:null}
\end{align}
For the last equality, before differentiating, use
\eqref{ca:diag}, \eqref{ca:angle} and \eqref{ca:scalar}.
Take densities first for a countable dense set of $(\beta,t_0)$.
Off a common null set continuity permits the choices
$\beta=\alpha_a$ and $t_0=\sqrt\nu$. This proves the claim.

Finally take the additional $m$ observations at $m_0>\delta_0$.
Write $F=Z_i Z_j-h_0^2$. For two labels $a,b$, the joint
polynomial from \eqref{mc:shift} is
\[
 P_{ab}=\begin{cases}
 D_0^2 F^{g-1}\big((Z_i+\nu m_i)(Z_j+\nu m_j)-h_0^2\big),
                                                    &a=b,\\
 D_0^2 F^{g-2}\big(F+\nu m_i Z_j\big)
                         \big(F+\nu m_j Z_i\big),&a\ne b .
 \end{cases}
\]
Write $Y_{a,i}$ for the resulting matrix observation, including
the $m$ derivative. For $i\ne j$ equation \eqref{ca:contract}
now gives
\begin{equation}\label{ca:second}
 \E\langle Y_{a,i},Y_{b,j}\rangle
   =\E\left(-\tfrac12\partial_{h_0}^2\partial_{m_i}\partial_{m_j}
                          P_{ab}\big|_{h_0=0}\right)
   =(g-2+\one_{a=b})\E L^2 .
\end{equation}
Indeed the two $m$ derivatives leave
$\nu^2D_0^2 F^{g-1}$ or $\nu^2D_0^2 Z_i Z_j F^{g-2}$.
Use disjoint batches of size $n$ and denote their means by
$\overline Y_{a,n}$. The diagonal terms are bounded. Hence
\[
 \E\|\overline Y_{a,n}\|^2=(g-1)\E L^2+O(1/n),\qquad
 \E\langle\overline Y_{a,n},R_a\rangle\longrightarrow\E\|R_a\|^2 .
\]
The second limit follows from the single-position marginal
calculation, first for simple matrix functions and then by the
second moment bound. Equivalently, on each finite partition use
a simple approximation of $R_a$ in the squared distance and pass
to the limit in the partition. Since $R_a$ is positive with
kernel containing $\alpha_a$, its squared norm is at least
$(\operatorname{Re}\operatorname{tr}R_a)^2/(g-1)=(g-1)L^2$.
Nonnegativity of the mean squared distance forces equality and
\[
 R_a=L(I_g-\alpha_a\alpha_a^*),\qquad
        \E\|\overline Y_{a,n}-R_a\|^2\longrightarrow0 .
\]
For $a\ne b$ the mixed moment in \eqref{ca:second} thus gives
\[
   (g-2)\E L^2=\E\big(L^2(g-2+|\alpha_a^*\alpha_b|^2)\big).
\]
As $L>0$, the columns are orthogonal almost surely. There are
only finitely many pairs. For $g=1$ the unit length already
suffices. This completes the proof of Proposition~\ref{ca:calibration}.
\section{Crossings and the cost of a complete frame}\label{cr:section}

We keep the fixed neutral columns of Proposition~\ref{nf:frame}.
Write $X/\Q$ for the whole polarized variety, $g=\dim X$, and
$\Sigma$ for the Galois group of the chosen finite normal field.
An ordinary horizontal label $P$ in colour $\gamma$ corresponds to
the vertical label $\gamma^{-1}P$. Write $A=(\alpha_1,\ldots,\alpha_g)$
for the matrix of moving columns in Proposition~\ref{ca:calibration}. We take
its adjoint and invert the colour for the same direction of transport.

\begin{proposition}\label{ca:action}
On one full restriction family the coordinates
\[
                 \varrho=(A^*,\gamma^{-1})\in G=\Sp(g)\times\Sigma
\]
have the properties of Definition~\ref{an:input}. At an evaluation
$\omega$ at a retained prime $p$, let $a_p$ be arithmetic Frobenius
at the selected place and put
\[
       k_p=(U_{p,\omega},a_p),\qquad
       U_{p,\omega}=p^{-1/2}T_\omega(\pi_p).
\]
The matrix is that of Proposition~\ref{nf:coordinates}.
For a shift by $j\log p$, $j\ge1$, the upper phase is the lower
phase multiplied on the right by $k_p^j$. All powers use the same
evaluation. The cost estimate holds for affine functions of all the
real entries and the finite label indicators, with constants
independent of the position and thickness of the band.
\end{proposition}

There are two issues in taking limits. The integral of a cost over
thresholds requires control on intervals of thresholds. The local
comparison requires joint information on a varying image and the
fixed graph which measures Frobenius.

\subsection{Rank limits of projections and local comparisons}

All normalizations here are made by tensoring the diagram with the
prescribed neutral coefficient before taking its limit. We use
\cite[Theorem~5.62, Corollary~5.63]{OA} and the exactness theorem
for restriction families \cite[Theorem~6.58, \oasource{574}{574}{lines~35340--35359},
\oasource{871}{871}{lines~44030--44034}]{OA}.
The multipliers are bounded after normalization. For varying strong
extensions the reference family is the pullback of the original
one. It has the same positive multiplier and the same ranks for
every finite collection of scalar rectangle tests, as required in
that theorem. This gives admissible families at all fixed vertices,
including the slope condition \cite[(5.23)]{OA}. The retained set
of primes is fixed through the extensions.

\begin{lemma}\label{cr:limit}
Take a rank limit of such diagrams along a countably incomplete
ultrafilter $\mathcal U$. The phase spaces are a single compact
metric space $Z$ with Borel projections compatible with subbands,
age prefixes and radices. Their laws may vary. Assume the projections
and their graphs have compatible specializations on the diagrams.
The limiting projections and their graphs can be taken with these
same compatibilities.

On a fixed box $I\times[0,h]$ of band length $\ell$, write $c_i,c$
for the dual costs per unit of slot rank at width $\ell h$, before
and after passage to the limit. For continuous $\varphi(t,z)$,
$Y=\varphi(t,z)-u/h$ and a bounded interval $J$, one has
\begin{equation}\label{cr:relax}
     \int_J c\{Y>v\}\,dv
             \le\lim_{\mathcal U}\int_J c_i\{Y>v\}\,dv .
\end{equation}
When these bounds are finite for arbitrary fixed affine tests in
separating coordinates, the Borel projections are visible in the
sense of \cite[\S5.9]{OA}.

Suppose also that at $p$ the diagrams transport the projections
by the action of the same Borel rotation on the evaluation space
of a fixed earlier system, pulled back by restriction. Here a
compact matrix group acts continuously on $Z$. Then the limiting
crossings transport them by that rotation almost surely, with a
Borel version intertwining at every evaluation.
\end{lemma}

\begin{proof}
Take the weak ultralimit $\mu$ of the probability measures $\mu_i$
on the closed box with phase coordinate $Z$. The time and age
marginal is normalized Lebesgue measure. For a phase set with
$\mu$-null boundary take the rank limit of the projections.
Their images and complementary images have the required ranks,
and distance on the Boolean algebra is the mass of symmetric
difference. Approximation in measure and completeness give all
Borel projections. For finite lists of boxes one uses continuity
sets for the sum of the phase marginals. Finite diagrams thus
retain compatibility with all the restriction operations.
Time and age divisions have null boundaries. On a finite grid the
same construction works with age prefixes, and increasing
approximation gives strict subgraphs as in
\cite[\oasource{916}{916}{lines~45230--45236}]{OA}.

To prove \eqref{cr:relax} assume the right side finite.
For each interval $J'$ in a dyadic partition of $J$ put
\[
             a(J')=\lim_{\mathcal U}\int_{J'}c_i\{Y>v\}\,dv .
\]
The costs are nonnegative by generic surjectivity from the neutral
source. In each diagram choose $v_i\in J'$ with cost at most the
average there plus an error tending to zero along $\mathcal U$.
The limiting cut $V_{J'}$ has cost at most $a(J')/|J'|$ by degree
relaxation on its primal annihilator. For $v\in J'$ with
$\mu(Y=v)=0$, the cuts at fixed $v$ converge in the rank limit to
the asserted cut by approximation with time, phase and age grids.
The distance from $V_{J'}$ to this cut is at most
$\mu\{|Y-v|\le |J'|\}$, by nesting and the closed set upper bound
for weak convergence. For almost every $v$ this tends to zero as
$J'=J'_m(v)$ shrinks. Hence
\[
          c\{Y>v\}\le\liminf_m a(J'_m(v))/|J'_m(v)|.
\]
Strict upper cuts are right continuous in the threshold in rank
distance, so lower semicontinuity gives measurability of the cost.
Fatou's lemma for the ordinary sequence of partitions proves
\eqref{cr:relax}, since each step function integrates to $a(J)$.
The proof also applies to nested families of cuts for a bounded
observable with varying laws whenever its continuity levels are
identified in the limit. In that case use its one dimensional
law in the distance bound.

For a coordinate half space with boundary of measure zero, multiply
the coordinate difference by an arbitrarily large fixed positive
number. A level of finite cost between zero and one then gives a
rational cut differing from the half space only in a strip of width
tending to zero. Applying the other sign does the same for the
complement. Thus both summands are in the rank closure of rational
cuts, as is the projector graph, by writing it as the sum of the
diagonal on one summand and the zero map on the other. Finite
rectangles and approximation give the result for all Borel sets.
Specialization commutes with these limits by
\cite[\oasource{533}{534}{lines~32531--32549}, \oasource{871}{871}{lines~44030--44034}]{OA}. For continuity sets this
identifies the specialization with the limit of the given local
graphs. For general sets we use rank continuity. In the systems
with extended specialization one can also take the local limits
of the two complementary summands directly.

We next verify that the rotation and the crossing are compared at
the same evaluation. For a local object $B$ let $B_t$ be the image
of $B[-t]\to B$ and $R_t$ the unit interval of duration $t$.
Write $L_\omega$ for evaluated length, and juxtaposition for local
tensor product. By \cite[Theorem~6.66 and its proof, \oasource{589}{590}{lines~36088--36105}, \oasource{593}{594}{lines~36213--36227}]{OA}, the right derivative
$h_B(t)$ of $L_\omega(BR_t)$ is decreasing with integral
$L_\omega(B)$, and
\[
         h_{B_t}(v)=h_B(t+v),\qquad h_{BC}=h_Bh_C .
\]
Splitting the quadrant along its diagonal therefore gives
\begin{equation}\label{cr:moments}
 L_\omega(B)L_\omega(C)
   =\int_0^\infty L_\omega(B_t C)\,dt+
                      \int_0^\infty L_\omega(B C_t)\,dt .
\end{equation}
For instance the first term integrates $h_B(a)h_C(b)$ on $a\ge b$.
This formula accounts for the difference between local length and
length in the residue category.

For subquotients of bundle intervals of uniformly bounded ranks
and durations both integrands are nonincreasing, have bounded support
and are bounded by a common constant. A grid of spacing $\delta$
therefore has error $O(\delta)$ uniformly in the diagrams and
evaluations. Every grid term passes to the limit in ordinary length.
Indeed, for an interval subquotient $D/E$ with
$M[-d]\subset E\subset D\subset M$ one has $D[-d]\subset E$.
The two intermediate lattices satisfy the slope bounds of the
endpoints. The product of $D/E$ with $D'/E'$ is presented by
\[
                DD'/(ED'+DE')
\]
where images are understood. These operations, the fixed shifts
and their images pass to the limit by \cite[\oasource{533}{534}{lines~32531--32545}]{OA}.
The bounds persist for each fixed finite product. Integrating
\eqref{cr:moments}, using the barycentre identity first at a finite
grid and then letting the mesh tend to zero, thus proves convergence
of the mean of a product of two evaluated lengths. Repetition gives
every fixed mixed moment.

In particular for a varying bounded interval subquotient $B_i$
with limit $B$ and a bounded Borel function $\psi$ on the compact
evaluation space of the earlier system,
\begin{equation}\label{cr:weighted}
 \int\psi(\omega)L_\omega(B)\,d\Pr_p
       =\lim_{\mathcal U}\int\psi(\omega)L_\omega(B_i)\,d\Pr_{p,i}.
\end{equation}
Here $\psi$ is always pulled back by restriction. The mixed moments
prove this for polynomials in fixed local lengths. Such lengths are
continuous and separate evaluations. Stone--Weierstrass gives
continuous functions, then $L^1$ approximation for the fixed Radon
probability gives bounded Borel functions, since restriction
preserves probabilities and the lengths are uniformly bounded.

Take a crossing $F_i$ on a fixed interval. For continuity sets
$C,D$ of the two phase marginals let
$B_i=\im(\Pi_i(D)F_i\Pi_i(C))$. Its limit is the corresponding
image by the local graph comparisons. In \eqref{cr:weighted} take
$\psi$ to be the indicator that the rotation sends $\overline C$
disjointly from $\overline D$. The right side is zero by hypothesis,
hence so is the evaluated image for almost every such evaluation.
Use countable bases of balls with null boundaries. At each evaluation
outside a common null set these tests cover the complement of the
graph of the rotation. For compact subsets of the two sets separated
by the graph, use a finite rectangular cover and refine both partitions.
Inner approximation then gives vanishing for any disjoint pair after
transport. The errors are bounded by duration times the discarded
ranks by \cite[Theorem~6.66]{OA}. Taking both complementary pairs
gives intertwining. Use a countable grid of bands, heights and
durations first, then restriction, strict cutting and continuity
in length for arbitrary endpoints.

For the version on the exceptional set take the support of the joint
law of evaluation and rotation. Its projection is the entire evaluation
space by compactness and full support. The separation tests are open
in the rotation and each fixed image length is continuous in the
evaluation. Hence their vanishing on the separated pairs holds on
the entire support. Select a rotation on each remaining fibre using
nested finite closed covers of the compact rotation group with mesh
tending to zero. The tests for a compact set to meet a fibre are
closed by compact projection, so this gives a Borel choice. The
original rotation is retained on the common Borel set of full
measure, including there all its specified powers.
\end{proof}

\subsection{Removing age from the measured coefficients}\label{cr:age}

Work on $I$ of length $\ell$ and thickness $h$, and put
$\nu=e^t$, $N=\inf_I\nu$, $x=u/h$, so $1\le\nu/N\le2$.
The next calculation gives the estimate for arbitrary affine tests
from the single observation cost. We allow $s$ measured columns
for the calculation, $1\le s\le g$, and use $s=g$ in the proposition.
The integer $a$ denotes the chosen column.

\begin{lemma}\label{cr:layers}
At scalar width $\ell h$, for every fixed bounded interval $J$ and
real affine form $l_0$ in the calibrated coordinates and finite labels,
\begin{equation}\label{cr:bound}
        \int_J c\{l_0-u/h>z\}\,dz\ll_{\ell,J,l_0} Nh .
\end{equation}
The cost is divided by the whole slot rank. The bound is uniform
in the number of unused positions.
\end{lemma}

\begin{proof}
Use the default positions of Proposition~\ref{ca:calibration}, with
\[
 B_*M_0h\le v<4B_*M_0h,\quad v\in4^\Z,\quad
 Nv\le c_0\le 2Nv,\quad e=\beta M_0Nh,\quad \lambda=2N,
                   \qquad 1\le\beta\le2 .
\]
Here $c_0$ is a rational square, $M_0>4$ will be chosen for the
finite list of forms and $B_*$ is fixed large enough for the strict
reserves. In particular the two diagonal shifts of the observation
are allowed throughout this range. For trial $i$, let
$E_{i,\pm}(\beta)$ be success on the chosen real coordinate of
column $a$, with prescribed product of the three signs. Then
\begin{equation}\label{cr:matchcost}
             \int_1^2 c(E_{i,\pm}(\beta))\,d\beta\ll_{M_0,\ell} Nh .
\end{equation}
Indeed Proposition~\ref{mc:cost} bounds the integral for the matching condition
on this one position. The unmeasured positions contribute the
same factors to its cost bound and to the slot rank. The positive
tests on the whole environment have quotient costs at most the
whole cost, since their complementary primal kernels are values of
restriction families and have nonnegative degree at this width.
Submodularity pays for intersection with the match and the prescribed
sign and label summands. The full cost, and the cost of each subband
and age prefix after division by the full rank, are $O_\ell(Nh)$
by \cite[(6.2)]{OA}, as in \eqref{fr:prefix}. This argument also
applies to the fixed finite colours and their complements.

We record the scale of the signed observation. In \eqref{ca:I}
use $m=T=\epsilon=v$, $a_0=v$, $b_0=c_0$. By \eqref{ca:scale}
the shifted data are
\[
 \begin{gathered}
 B=v+(1+\delta)c_0/\nu,\qquad
 D=(2+\delta)v+(1+\delta)c_0/\nu,\qquad
 K_1(B)=B^{g-s}(B+v)^{s-1},\\
 f=F_g(e-2Nu),\qquad
 P=fD K_1(B),\quad P_m=f K_1(B),\\
 P_c=f\big(K_1(B)+D K_1'(B)\big)/\nu,\qquad
 P_{mc}=f K_1'(B)/\nu,\qquad d=fK_1(B)/\sqrt\nu .
 \end{gathered}
\]
Use $B_0$ of \eqref{ca:plus}, including $+\delta^4vc_0P_{mc}$,
and set $L=2\delta^3\sqrt{vc_0}\,d$. The unshifted environmental
length is $\Lambda=\kappa c_0^g 2^s v^g$.
For one real coordinate $y$ the empirical limits of the two events
are $(B_0\pm Ly)/(16g^2l^3\Lambda)$ by \eqref{ca:plus},
\eqref{ca:minus} and \eqref{ca:frequencies}. The factor includes the choice among $4g$
real coordinates and the two products of signs. Hence the limits
are
\begin{equation}\label{cr:raw}
 D_1(t)(\beta-2x/M_0)^g\{A_1(t)\pm y\},\qquad
 A_1=B_0/L,\quad
 D_1=\frac{(L/f)(M_0Nh)^g}{16g^2l^3\Lambda\,g!}.
\end{equation}
The ratio $A_1$ is independent of $\beta$ and nonnegative by
addition of the two frequencies. We have $L/f\asymp v^g$ and
$\Lambda\asymp N^g v^{2g}$. Dividing out these factors leaves
smooth functions of $c_0/(Nv),\nu/N,v/(M_0h)$ on fixed compact
intervals with positive denominators. Thus $A_1,D_1,1/D_1$ have
bounds and Lipschitz constants in $t$ independent of $M_0,N,h$.

For a bounded nonnegative variable $V$ write
$\mathcal C(V)=\int_0^\infty c\{V>z\}\,dz$.
We use the sorting argument of \cite[\oasource{917}{918}{lines~45274--45296}]{OA}.
For sums of indicators with equal weights, pairwise comparisons by
join and meet sort them into the level indicators of the sum.
Each comparison can only reduce the total cost. The finite lattice
of successive outcomes here has this rule by the simultaneous
matching assertion of Theorem~\ref{mc:main} and the positive
filtrations of \S\ref{fr:positive}. For general nonnegative variables
use a grid of equal steps, choosing offsets with cost no larger
than the average up to an arbitrarily small error. The level cuts
converge in rank at continuity levels. Lower semicontinuity and
Fatou give subadditivity, also under bounded convergence in
probability for the corresponding upper bounds. In a rank limit
use the threshold partition argument of Lemma~\ref{cr:limit}.
Bounded shifts of a variable cost at most a fixed multiple of the
full cost on a bounded range of levels.

Choose $g+1$ fixed disjoint closed subintervals of $[1,2]$ of
positive length and with gaps bounded below in terms of $g$.
For each batch of $m$ observations and each such interval choose
$\beta$ there at which the average of the costs in
\eqref{cr:matchcost} for the two signs is $O_{M_0,\ell,g}(Nh)$,
by integration. The same choice can be made for any fixed finite
list of coordinates by adding the costs. Thus the level integrals
of the empirical means have this bound by sorting. Take a common
subsequence, or the common filter, so the choices converge to
$\beta_0,\ldots,\beta_g$ in the respective intervals. Formula
\eqref{cr:raw} still gives the limits at these moving parameters.
Indeed the matching cuts are nested in $\beta$ and the rank of the
difference of two single success cuts is $O(|\Delta\beta|)$ in
slot units by the matching polynomial and the same positive tests.
The $L^1$ difference of empirical means has the same bound. One
can therefore first bracket a chosen parameter by fixed parameters
and then shrink the bracket. At every continuity level the empirical
cuts approximate the limiting cut in rank by convergence in probability
and the graded length formula. The bound on the level integrals
passes to \eqref{cr:raw} by \eqref{cr:relax} in its nested form.

We may add a bounded Lipschitz function of $t$ or multiply by a
nonnegative one, with constants depending on their bounds and total
variations. For addition use signed increments on the band, placing
positive increments on suffixes and negative ones on prefixes up to
a constant. For multiplication first take $V\ge0$ and use
\[
       \mathcal C(V\one_E)\le\mathcal C(V)+\|V\|_\infty c(E).
\]
Integrate this inequality over the levels of the multiplier, using
the addition rule for its level cost and subadditivity. A shift to
make $V$ nonnegative can be undone by adding a function of time.
These arguments use only the bound for subbands and the full box.

Divide \eqref{cr:raw} by $D_1$. The weights
$w_j=1/\prod_{i\ne j}(\beta_j-\beta_i)$ are bounded in terms of
$g$. Comparing leading coefficients in Lagrange interpolation gives
\[
                      \sum_{j=0}^g w_j(\beta_j-z)^g=1 .
\]
To recover $\tau y$ for $\tau=\pm1$, use sign
$\tau\operatorname{sgn}(w_j)$ and positive coefficient $|w_j|$
at level $j$. Subtracting the term depending only on $t$ at
$x=0$ gives $\tau y+R(t,x)$ with
\[
        R(t,x)=A_1(t)\sum_j|w_j|
                       \big((\beta_j-2x/M_0)^g-\beta_j^g\big).
\]
We have $R(t,0)=0$ and $-\zeta\le\partial_x R\le0$ for
$\zeta=C/M_0$ with $C$ independent of $M_0$. Its derivative has
Lipschitz constant $O(1/M_0)$ in $t$. Now add
\[
 -\zeta x-R(t,x)
    =\int_0^1\big(\zeta+\partial_r R(t,r)\big)
                        \big(\one_{\{x\le r\}}-1\big)\,dr .
\]
The coefficients of the age prefixes are nonnegative. The time
terms have the preceding bounds, so positive Riemann sums followed
by lower semicontinuity give the same level estimate. Both
$\tau y-\zeta x$ have thus been obtained. Choose $M_0$ so large
that $\zeta$ times the sum of absolute coefficients of each required
form is at most one. Take the indicated signs with nonnegative
weights and supply the rest of $-x$ by age prefixes. Use the finite
label cuts for their coefficients, with complementary cuts for the
opposite signs. For forms chosen separately in each colour, intersect
each level with its colour and take the finite union. This proves
\eqref{cr:bound}.
\end{proof}

\subsection{Two systems of projections at one prime}\label{cr:commute}

Fix a retained odd prime $p$, one evaluation, $j\ge1$ and $q=p^j$.
Use the bands $I$ and $I+j\log p$ with frequencies $\nu$ and
$\nu'=q\nu$. On an interval of duration $D_0$ put
$\Delta=D_0/(N\log p)$. In the dual direction we have injections
up and down with increase in thickness $\Delta$ at each step.
Their composition is the inclusion of thicknesses. We work at the
chosen evaluation modulo objects of evaluated length zero.

We verify \eqref{fr:commuting} for the simultaneous projections.
For any fixed finite list of lower trials, realize an upper
projection $P_H$ on other positions, as allowed by
Proposition~\ref{ca:calibration}. Consider the composite
\[
 S_L^\vee(h)\xrightarrow{\uparrow} S_H^\vee(h+\Delta)
          \xrightarrow{P_H} S_H^\vee(h+\Delta)
          \xrightarrow{\downarrow} S_L^\vee(h+2\Delta).
\]
At the split ends take the finite unramified tables generating
the prescribed inner rectangles at this prime. Refine the colour
to include the labels of these tables. With upper colour $\gamma$
and upper horizontal label $P'$, the corresponding lower data are
$a_p^j\gamma,a_p^jP'$, so
\begin{equation}\label{cr:vertical}
                    (a_p^j\gamma)^{-1}a_p^jP'=\gamma^{-1}P'.
\end{equation}
All inverse branches in the dyadic changes are used, and the
multiplication maps are \'etale here. The two changes of label
cancel. The unused position stays free for $P_H$, which preserves
its packets and their independent complements. The ordinary
horizontal and neutral factors of these lower trials are external
to the crossings.

A lower rectangle of budget $\nu b+z+\lambda u<e$ therefore returns
inside the rectangle of the same depths at the enlarged prefix
with threshold $e+2\lambda\Delta$. At the mixed positions use
the same columns of completion in \eqref{mc:pointcompletion} at
the two ends. All their arrows commute with the crossings and with
the upper observation on other positions. On each calculating
complex of \eqref{mc:hyperbolic} the same inclusion holds on every
term and hence on the indicated quotient on cohomology. The
generating rectangles and their joins give the actual matched
cuts by Theorem~\ref{mc:main}. The positive tests respect the
inclusion by their construction on the generators and kernels of
\S\ref{fr:positive}. Taking joins and meets gives the assertion
for every increasing expression in the finite list.

Apply the simultaneous approximation of \S\ref{ca:events} to
the two thicknesses $h,h+2\Delta$, choosing continuity points
for the sum of their marginals. The change $2\lambda\Delta$ in
the threshold is fixed as $v\in4^\Z$ increases. With
$m=\lfloor\sqrt v\rfloor$ the change of each count event has
relative length $O(m\Delta/v)=o(1)$, while the two empirical
means have squared errors $O(1/m)$. Thus the increasing expressions
for a coordinate half space and for its complement converge to
the prescribed summands at both thicknesses. Finite rectangles
and approximation give the same conclusion for every Borel set.

For each fixed lower list we first took the upper limit avoiding
that list. Only now take the lower limit. Both summands are
preserved, so
\begin{equation}\label{cr:two}
  (\downarrow P_H\uparrow)P_L(h)
             =P_L(h+2\Delta)(\downarrow P_H\uparrow).
\end{equation}
The reverse argument starts with an upper list. The same reasoning
preserves a match on any one additional free position, with its
threshold increased by $2\lambda\Delta$.

In the residue category of \cite[Lemma~9.21]{OA} every fixed
positive increase of thickness is available on a tail of the
durations $2^{-m}$. Discarding finitely many initial terms makes
no change there. The two equal thickness slots have the same image
in a common thick slot, since their sum lies in every enlargement
of either one. The increase of a fixed matching threshold tends to
zero there as well. Hence the two phase projections commute, and
both preserve either active match on an additional position.
They act on the ordinary horizontal graph quotient by their action
on the common vertical slot. The products of the projections give a
joint probability $\mu$ on the two lists of columns with common
lower frequency and age, after normalizing on a fixed colour.
Countable additivity follows as in \S\ref{fr:commute} by inner
approximation of rectangles using both marginals. We now determine
the support of this joint law.

\subsection{A finite table for each moving column}\label{cr:table}

Fix a column index $1\le a\le s\le g$. Reserve one position not
used by the approximations to either projection. Use the second
form \eqref{ca:II} with $T=n$. As in \eqref{mc:physical}, write
$b_i=x-z_1-\cdots-z_i$ for the ordinary residual variable at that
position. Choose a fixed positive rational $\epsilon$ and take
\begin{equation}\label{cr:width}
 \begin{aligned}
  G_n(S)&=n\sum_{i<a}[z_i]+S[z_a]+n[b_a]
                                +\epsilon\sum_{i>a}[z_i],\\
  K(t)&=t^{g-s+a-1}(t+\epsilon)^{s-a}.
 \end{aligned}
\end{equation}
In particular the original vertical length is $S K(n)$. The
parameters $S_i$ are $n$ for $i<a$, $S$ at $a$ and $n+\epsilon$
after $a$, with $T=n$. The cross parameters $\Gamma_i$ are zero
up to $a$ and $n$ thereafter.

The joint event $E$ in the residue has length
\begin{equation}\label{cr:event}
                  \mu(E) S K(n)
\end{equation}
on this vertical slot, in units with the other positions divided
out. We justify in particular the independence of $\mu$ from $n$.
Realize the two projections away from this position, so both
commute with its section arrows, also in the common enlargement.
With the $\Gamma_i$ fixed, increasing each $S_i$ or the final $T$
preserves the relative length of a summand by
Lemma~\ref{mc:relative} applied to it and to its complement. In a tail of
degree zero use the length preserving isomorphisms. Equivalently for
a commuting matrix with the same free position on both sides,
apply the two bounds to its kernel and its image, whose lengths
add to the source length. This also carries the ranks of the finite
relations defining the projectors to the new widths. The same
argument works in the residue since the complete groups are
retained under the interval comparisons.

To compare the cross parameters with the defaults $\Gamma_i=v$,
add $v[x]$ to \eqref{cr:width} and $n[b_a]$ to the default,
making the two lists of cross parameters equal. Before each of
these fixed increases one can raise all $S_i,T$ to a common
arbitrarily large value. The ordinary groups on $x$ and $b_a$
remain complete by \eqref{mc:mixedrow} and the induction of
\S\ref{mc:induction}. Lemma~\ref{mc:formal} gives monotonicity
of the unnormalized lengths of the summand and its complement,
while the ratio of the two ambient lengths tends to one as the
common value grows. This proves equality of relative lengths at
the two ends. If $a=s$, the increase on $b_a$ changes only $T$.
This proves \eqref{cr:event} on the free position before any of
its point evaluations.

Choose ordinary horizontal marks $w,w'$ of widths $c,c'$ and
lengths $Z,Z'$. Write $R=U_{p,\omega}^j$. Their graph in the
fixed frame has relation
\[
                            w=\sqrt q\,R w'.
\]
Indeed use the graph of the $j$th Frobenius in
Lemma~\ref{nf:thick} and composition in
Proposition~\ref{nf:coordinates}. Fix a positive normal thickness
of the graph and take $c,c'$ on its sufficiently large diagonal
tail. Fix $S_0>\sigma>0$ so that the two tests and their small
preliminary shifts are allowed at $S_0$. More explicitly, choose
the thresholds on both bands so the effective depths
$r=e-\lambda u$ and $r'=e'-\lambda' u$ have a common positive
lower bound. Increase the common scale of $S_0,c/\nu,c'/\nu'$
until the two depth budgets fit with strict margins. On the
vertical side $x=z_1+\cdots+z_a+b_a$, so for $n\ge n_0$ and
$S\ge S_0-\sigma$ the form permits a reserve $\eta[x]$ for
\[
               0<\eta<\big(a/n_0+1/(S_0-\sigma)\big)^{-1}
\]
by the weighted square inequality. The same inequalities hold
after small shifts in the observed widths. Take $n_0$ sufficiently
large. Fix small horizontal jet depths $b,b'$ with positive packet
lengths $l,l'$, and an upper bound $b_*>0$ on the vertical depth.
Require $b+b'$ less than the graph thickness and
$\nu b_*+b<r$, $\nu' b_*+b'<r'$ throughout the box, as well as
the strict vertical reserve for the jets. Now choose a rational
$S_1>S_0$ such that
\begin{equation}\label{cr:gap}
                        c_*=ll'S_1-ZZ'S_0>0 .
\end{equation}
All these choices precede the limit in $n$.

For each fixed large integer $n$ put $L=n^2$. At $L[x]$ choose
a transverse unramified projection fibre $\Pi$ of $k\Theta$ with
$k$ sufficiently large and divisible and $L/k<b_*$. Such a fibre
is obtained from a general complete intersection on the good
fibre over a finite extension of the residue field, then by
lifting to the unramified model as in \ref{gs:matching}. Its
$g!\kappa k^g$ branches of depth $L/k$ fill the original vertical
object, since each has length $F_g(L/k)/\kappa$ and the full
fibre gives the split interpolation of \S\ref{gs:main}. Use the
same table at $G=G_n(S_1)$ and $G+L[x]$, and write $K_\Pi^v$
for the kernel of the vertical evaluations into the direct sum.

From $L[x]$ to $L[x]+G$ the increments are positive squares in
$z_i$ and $b_a$. Their groups act jointly injectively on the
fixed point quotients by \S\ref{mc:deletion}. On the boundary
$L[x]$ use Lemma~\ref{mc:edge}. First add an arbitrarily small
positive width on the $z_i$, then remove
it at the fixed finite table. The ambient length discrepancy tends
to zero and bounds the quotient discrepancy. All the remaining
increments in $G$ are positive. The coefficient injections of
Lemma~\ref{mc:formal} on the point targets give vertical image
length at least $L^g$ at $L[x]+G$. Consequently
\[
                   |K_\Pi^v(G+L[x])|\le(S_1+L)K(n+L)-L^g.
\]
On the forward ray from $G$ the original $x$ sections preserve the
point kernels and their intersection. By \eqref{mc:relativeineq},
\begin{equation}\label{cr:tableloss}
 \frac{|K_\Pi^v(G)|}{S_1K(n)}
    \le 1-\frac{L^g}{(S_1+L)K(n+L)}
    \le \frac{S_1+(g-1)n+(s-a)\epsilon}{L}=O(1/n).
\end{equation}
The last inequality uses $1-\prod(1+t_i)^{-1}\le\sum t_i$ for
nonnegative $t_i$. This estimate applies to the entire table
before any partition by the two phases.

\subsection{The three quotients at the same evaluation}

\begin{proposition}\label{cr:column}
In the common residue the two copies $\alpha,\alpha'$ of the
$a$th calibrated column satisfy
\begin{equation}\label{cr:support}
                         \alpha=R\alpha'\quad\mu\text{-almost surely}.
\end{equation}
The corresponding row projections intertwine on all admissible
intervals under right multiplication by $R$ from low to high.
\end{proposition}

\begin{proof}
On each fine colour pair the vertical table just constructed with
the two horizontal points prescribed by \eqref{cr:vertical}. Take
the sum of the triple evaluations into the direct sum of targets,
denoting the resulting map by $f_n(S)$. Use the same table for
$S_0-\sigma\le S\le S_1$. The map factors through each of the
following three quotients of the full source.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The lower match with $w$, tensored with the free $w'$.
\item The upper match with $w'$, tensored with the free $w$.
\item The vertical slot tensored with the actual thick graph
quotient on $w,w'$.
\end{enumerate}
For the first two use the strict inner rectangles and the actual
generation in Theorem~\ref{mc:main}. For the third use
Lemma~\ref{nf:thick}, since the reductions of the two points lie
on the graph and the sum of their depths is less than its thickness.
The finer field used for a finite table is allowed to depend on $n$.
The phase projections preserve its summands, and the length factors
$l,l'$ are identical on them.

These factorizations are natural for the sections used in
Lemma~\ref{fr:image-increment}. On the two matches the vertical
complexes are exact by \eqref{mc:shift} on the cells and the
graded homology bound of \S\ref{mc:horizontal}. The horizontal
complexes are exact there by the comparison with the filtered
ordinary ends at the end of that subsection. Exactness on the
third quotient follows from Lemma~\ref{nf:thick}.
On the point targets, the two
sections in the pencil on $z_a$ have joint kernel zero and
unchanged point length by \S\ref{mc:deletion}. Their images
span the next term since the coefficient injection in
Lemma~\ref{mc:formal} lands in copies of that span, with ratio of
numbers of copies tending to one. The two endpoint assertions and
equality of the three individual lengths give exactness in the
middle. The ordinary horizontal jets have their original section
action on the chosen tail. Thus the diagrams of sections, their
maps and the exact sequences beginning the factorizations extend
by Lemma~\ref{nf:extensionlemma}. In applying it at the positive
links, start the old widths slightly below the chosen widths.
At a join $N[a-y]$ with auxiliary length $(A+\nu_0 B)^r$
start that test at $2\delta[a]-(\delta/\nu_0)[b]$.
The remaining increment is positive definite for small $\delta>0$,
since the old margin and $N[a-y]$ are together positive on the
old marks and $a$, and the increment on $b$ is positive.
For the link with a width difference use the split start in
Lemma~\ref{fr:link}. This keeps the other marks as parameters.
On the source and the three quotients the joint projections
are natural by \S\ref{cr:commute}. For a joint event $E$ restrict
only the source and these quotients to their summands. Keep the
whole target of $f_n(S)$.

Denote the image length of this restriction by $R_E(S)$ and put
$\Delta_E=|K_\Pi^v(G)\cap E D(G)|$, where $D(G)$ denotes the
vertical environment. For any finite partition by $E$,
$\sum_E\Delta_E\le |K_\Pi^v(G)|$ since the restricted kernels are
independent. One has
\begin{align}
 R_E(S_1)&\ge ll'\big(\mu(E) S_1K(n)-\Delta_E\big),\notag\\
 R_E(S_0)&\le ZZ'\mu(E) S_0K(n),\notag\\
 R_E(S_1)-R_E(S_0)&\ge c_* K(n)\mu(E)-ll'\Delta_E .
                                                   \label{cr:gain}
\end{align}
Indeed, take the dual images of the vertical point quotients in
the event, one at a time. Modulo the earlier vertical span tensored
with both entire horizontal factors, the next triple image has
length the new vertical increment times $ll'$ by exactness and
multiplicativity in the residue category. Quotienting by that
larger span gives a lower bound for the actual increment. The
sum of vertical increments is the rank of the vertical table on
the event. The upper bound at $S_0$ is the length of the full
source there by \eqref{cr:event}.

Let $B_{i,E}$ denote the first derivative in an effective square
direction of the $i$th quotient on $E$ at $S_0$, as in
\S\ref{fr:image}. Partition by the two columns and the lower
frequency. On each cell take representatives $\alpha_0,\alpha'_0,
\nu_0$ and use the three effective rows
\[
 \begin{aligned}
 v_1&=\alpha_0 z_a-\sqrt{\nu_0}\,w,\\
 v_2&=R(\sqrt{q\nu_0}\,w'-\alpha'_0 z_a),\\
 v_3&=\sqrt{\nu_0}(w-\sqrt q\,R w').
 \end{aligned}
\]
Their sum is $(\alpha_0-R\alpha'_0)z_a$. The lifts use the
preassigned neutral columns and the forward Frobenius graph.
For a nonzero sum its normalized coefficient is a unit column
available by Proposition~\ref{nf:frame}. Real rows follow by
continuity from the finite positive comparisons. The last form
vanishes on $v_3$ by the graph relation, hence on every event
by positivity. Put $\lambda_E=\|\alpha_0-R\alpha'_0\|$ and
$t_1=S_1-S_0$. Lemma~\ref{fr:image-increment} gives
\[
 \lambda_E^2\{R_E(S_1)-R_E(S_0)\}
       \le 2\big(t_1+t_1^2/(2\sigma)\big)
                            \{B_{1,E}(v_1)+B_{2,E}(v_2)\}.
\]
At $\lambda_E=0$ this follows directly from positivity.
In the first term sum over the upper cells and in the second
over the lower cells. Indeed, in the form \eqref{nf:gram} common
left multiplication of the paths by $R$ inserts $R^*R=1$ in
every pairing. The second effective square is therefore independent
of the lower column.
The derivative coefficients give finite measures on these marginal
partitions. Indeed finite interpolation at fixed widths gives
additivity and continuity in the rank of events, and polarization
of positive forms gives finite variation. Thus as the mesh tends
to zero at fixed $n$, \eqref{cr:gain} and $\lambda_E^2\le4$ give
\begin{equation}\label{cr:ms}
 \begin{aligned}
 c_*K(n)\int\|\alpha-R\alpha'\|^2\,d\mu
 &\le 2\big(t_1+t_1^2/(2\sigma)\big)(\mathcal B_1+\mathcal B_2)
                                 +4ll'|K_\Pi^v(G)|,\\
 \mathcal B_1&=\int B_1(\alpha z_a-\sqrt\nu\,w),\\
 \mathcal B_2&=\int B_2(\alpha' z_a-\sqrt{\nu'}\,w').
 \end{aligned}
\end{equation}

For the lower marginal, put $B=n+c/\nu$, $D=S_0+c/\nu$ and
$f=F_g(r)$. The polynomial of the match at the active position
is $P=fD K(B)$ by \eqref{ca:scale}. The mixed term with $\alpha$
uses only the scalar product of the observation vector $V$ at this
position with the reference column. The probability in the next
calculation is that of the trials within the fixed evaluation.
Their marginal ranks agree with the generic ones by specialization
of the finite filtrations in \S\ref{ca:trial}. For a fresh
reference $V_i^\circ$ with scale $d^\circ$ bounded away from zero,
\eqref{ca:pair} gives
\[
  \E(V\cdot V_i^\circ/d^\circ\mid\nu,u,\gamma_{\rm low})
                              =d=fK(B)/\sqrt\nu .
\]
Average over disjoint references and take their mean square limit.
This gives \eqref{ca:mixed} with $\alpha$ in place of
$V_i^\circ/d^\circ$. We pretranslate the two observed widths so
the widths after the positive shifts are $S_0,c$.
The strict reserve above permits these fixed tests for every $n$.
For a constant real unit column $v$ the cross term in the
derivative along $v z_a-\sqrt\nu\,w$ is $\sqrt\nu$ times
the open path in \eqref{nf:open}, thus $-2\sqrt\nu$ times
the signed reading in direction $v$. This equality holds after
restriction to events on the other positions by using the same
finite interpolation for the three tests. It passes to the lower
column projection by rank continuity at fixed $n$. Approximating
$\alpha$ by simple functions now gives the integrated cross term
from the single scalar product above.
For the diagonal terms the unit norm of $\alpha$ leaves only
the total derivatives in $S,c$. With $dm_1$ the lower marginal
on frequency and age, we obtain
\begin{align*}
 \mathcal B_1
   &=Z'\int(P_S+\nu P_c-2\sqrt\nu\,d)\,dm_1\\
   &=Z'\int fD K'(B)\,dm_1=O(n^{g-2}).
\end{align*}
The upper calculation has $\nu',c',r'$ and the factor $Z$.
In particular it too is $O(n^{g-2})$. When $g=1$ the derivative
of $K$ is zero. For the last column with $s=a=g$ one simply has
$K(t)=t^{g-1}$. We have used no conditional formula for the
mixed derivative on a joint event.

Since $K(n)\asymp n^{g-1}$, equations \eqref{cr:tableloss} and
\eqref{cr:ms} give
\[
                      \int\|\alpha-R\alpha'\|^2\,d\mu=O(1/n).
\]
The left side is independent of $n$ by \eqref{cr:event}. This
proves \eqref{cr:support}.

To return to positive duration take the product of a lower
projection and the complement of its corresponding upper projection
in the common enlarged slots of \eqref{cr:two}. This product
vanishes in the residue. On an interval of positive integral duration
$D_0$, represent two successive applications by $f:X_0\to X_1$
and $f':X_1\to X_2$, with the same increase $\Delta$ at each
crossing. By \eqref{cr:two} and path compatibility,
$f'f=\iota f$ for the thickness inclusion $\iota:X_1\to X_2$.
Here one must control the grades of the image of $f$.
Filter $X_1$ by intervals of duration $b=2^{-m}$ and give
$\im f$ the induced filtration. On this image $f'$ is the strict
inclusion $\iota$, so each grade of $\im f$ injects into the
image of the corresponding grade of $f'$. By translation and
cutting these latter images have evaluated lengths $o(b)$,
by the residue conclusion and \cite[Lemma~9.21]{OA}.
Summing over $D_0/b$ pieces gives zero in the limit. Cutting gives
the assertion for shorter intervals. For a smaller allowable gap,
include both targets in a common larger slot and use injectivity
of the inclusion. Applying the same proof to the complementary
projections and in reverse gives intertwining in both directions
as in \cite[\oasource{915}{915}{lines~45206--45212}]{OA}. Taking adjoints in
\eqref{cr:support} proves the asserted action on rows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ca:action}]
Use all $s=g$ columns of Proposition~\ref{ca:calibration} on the same
positions and take the finite intersection of the conclusions
of Proposition~\ref{cr:column} at the given evaluation. Thus
$A_{\rm low}=U_{p,\omega}^j A_{\rm high}$. The colour identity
\eqref{cr:vertical} gives
\[
 (A_{\rm high}^*,\gamma^{-1})
   =(A_{\rm low}^*,(a_p^j\gamma)^{-1})(U_{p,\omega},a_p)^j.
\]
For a single surface row the same direction and the cost are
\eqref{fr:transport} and \eqref{fr:threshold}. For a list of rows
the identities hold on intersections of their Borel sets by
commutation, then on all Borel sets by approximation for the sum
of the two transported marginal measures. The packet inclusions
\eqref{an:packet} follow by restricting the two original crossings
to corresponding cells. Their common denominator is $N\log p$
by \cite[(6.4)]{OA}, also at displacement $j\log p$.

The projections and the age and time marginal are those on the
common diagrams of Theorem~\ref{mc:main} and
Proposition~\ref{ca:calibration}.
Lemma~\ref{cr:layers} gives \eqref{an:layers}, including the real
linear change from columns to adjoint rows. The graph readings
\eqref{nf:read} use fixed neutral and ordinary tests. Their Borel
values pull back under all subsequent strong extensions by
Proposition~\ref{nf:coordinates}. Lemma~\ref{cr:limit} therefore
retains both the cost and the crossing law under any further rank
limits over unused positions. In the construction at a final
evaluation the direct residue comparison above uses the fixed
matrix there. In particular the same matrix can be used for every
band and all powers, with the comparisons on a countable grid
extended by restriction and continuity. This proves all parts
of Definition~\ref{an:input}.
\end{proof}
\section{Comparing Frobenius with all endomorphisms present}
\label{tr:comparison}

Let $A/\Q$ be the polarized variety used for the measurements, of
dimension $g$. Eventually $A$ will contain the Weil restriction of the
product under study. Write $D=\End^0_{\Qbar} A$, with Rosati
involution $\dagger$. Choose a finite normal extension $L/\Q$ over
which all these endomorphisms are defined. Further finite data may be
included in $L$. Write $\Sigma=\Gal(L/\Q)$, and denote by $a(d)$ the
action of $a\in\Sigma$ on $d\in D$. It commutes with $\dagger$.

The convention for the compact group $\Sp(g)$ is that it acts on
$\HH^g$ on the left. We use the resulting complex symplectic space $V$
of dimension $2g$. Put $D_{\C}=D\otimes_{\Q}\C$. In the following
lemma the involution on this algebra is extended \emph{linearly}
over $\C$.

\begin{lemma}\label{tr:skew}
Let $D_{\C}$ act on two complex symplectic spaces, with the symplectic
adjoint of $d$ given in each by $d^\dagger$. Let $T$ and $U$ be
semisimple symplectic operators on the respective spaces implementing
the same automorphism $a$ of $D_{\C}$ of finite order dividing $m$.
Suppose that
\begin{equation}\label{tr:moments}
           \Tr(dT^j)=\Tr(dU^j)
                \qquad(d\in D_{\C},\ j\geq 0).
\end{equation}
There is a symplectic $D_{\C}$-isomorphism intertwining $T$ and $U$.
\end{lemma}

\begin{proof}
The powers $T^m$ and $U^m$ commute with the algebra. By the traces
at $d=1$ they have the same eigenvalues with the same multiplicities.
For each such eigenvalue $\lambda$, the projector onto its eigenspace
is given by the same polynomial in these powers. Inserting that
polynomial in \eqref{tr:moments} gives the same identities on the
two eigenspaces. Choose one $\mu$ with $\mu^m=\lambda$.
There the actions of $T/\mu$ and $U/\mu$ make the eigenspaces
modules over
\[
                  D_{\C}\rtimes_a(\Z/m\Z).
\]
This algebra is semisimple. Indeed, a $D_{\C}$-linear projection
onto a submodule exists by semisimplicity of $D_{\C}$. Averaging
its conjugates by the cyclic group gives an equivariant projection
with the same image. The traces agree on every $d$ times every
power of the cyclic generator, hence on the entire algebra. Testing
on the central idempotents shows that the multiplicities of the
simple modules agree. Taking the sum over $\lambda$ gives an
invertible intertwiner $B$.

Let $B^\flat$ be the adjoint for the two alternating forms. Then
$M=B^\flat B$ is invertible and self-adjoint, and commutes with
both $D_{\C}$ and $T$. There is a polynomial $P$ over $\C$ with
$P(M)^2=M^{-1}$, obtained by interpolating the Taylor polynomials
of inverse square roots to the orders in the minimal polynomial
of $M$. Since the adjoint is linear over $\C$, $BP(M)$ remains
an intertwiner and $(BP(M))^\flat BP(M)=1$.
\end{proof}

Fix an isomorphism $\overline{\Q}_\ell\simeq\C$ and omit $p=\ell$
from the retained primes. The polarization
gives a symplectic form on the complexified covariant Tate module
after choosing a generator of the Tate line. The trace identity
\eqref{nf:mixedtrace} at $j=0$ and Lemma~\ref{tr:skew} with both
operators equal to $1$ identify this space with $V$ as a symplectic
$D_{\C}$-module, once for all. Denote the common algebra action by
$\rho$ and set
\[
 C=Z_{\Sp_{2g}(\C)}(\rho(D)),\qquad
 \mathcal N=\{(u,a)\in\Sp_{2g}(\C)\times\Sigma:
          u\rho(d)u^{-1}=\rho(a(d))\ \text{for all }d\in D\}.
\]
Thus every nonempty fibre of $\mathcal N$ is a coset of $C$.
We keep the label even when its action on $D$ is trivial.

\begin{proposition}\label{ca:transport}
For any retained prime $p$ and almost every evaluation $\omega$,
let $w$ be the selected place of $L$ above $p$, with arithmetic
Frobenius $a$. The measured element $(U_{p,\omega},a)$ in
$\mathcal N$ and the normalized action $(T_w,a)$ on the covariant
Tate module are conjugate by one element of $C$. This applies to
all powers at once, also for repeated eigenvalues. In particular
the traces agree on tensor and exterior powers, on the images
of $D$-linear combinations of matrix units preserved by the
corresponding powers, and with any finite representation of the label.
\end{proposition}

\begin{proof}
Choose a place above $w$ in $\Qbar$ to identify the special fibre.
For the $p$-power Frobenius endomorphism $\pi_p$ on that fibre we
have
\[
       \pi_p\bar d=\overline{a(d)}\,\pi_p,\qquad
       \pi_p^\dagger\pi_p=p.
\]
The first identity follows by raising coefficients to their $p$-th
powers. The second follows from the polarization defined over $\Q$.
The representation in Proposition~\ref{nf:coordinates} therefore
gives an element of $\mathcal N$ with first coordinate
$p^{-1/2}T_\omega(\pi_p)$, the very coordinate used in
Proposition~\ref{ca:action}. Good reduction identifies the
prime-to-$p$ Tate modules and the action of $d$ with that of $\bar d$.
The geometric Frobenius on the dual of the covariant module has the
same eigenvalues as arithmetic Frobenius on the covariant module.
We take the positive square root for unitary normalization.

In particular \eqref{nf:mixedtrace} gives \eqref{tr:moments} with
$T=T_w$ and $U=U_{p,\omega}$. The first is semisimple since the
Frobenius endomorphism belongs to the centre of the semisimple
rational endomorphism algebra over the finite field. The second
is unitary. Apply Lemma~\ref{tr:skew} with $m$ the order of $a$.
The intertwiner centralizes every member of $\rho(D)$, so commutes
also with projectors onto individual copies in a multiplicity space.
For a power transporting several copies around a cycle one first
follows the cycle and then projects onto its starting copy. This
proves the asserted trace comparisons.
\end{proof}

One can change the selected place above $p$. If $w'=b w$, a lift
of $b$ on the Tate module, divided by a square root of its multiplier,
gives an element of $\mathcal N$ over $b$ carrying the true action at
$w$ to the one at $w'$. The sign of that square root has no effect
on conjugation. In particular, a fixed finite label in this argument
does not entail a choice of independent matrices on its orbits.
For the same reason it suffices to verify the trace identities on
a basis of $D$ and the countable set of nonnegative powers.
All the equalities at one prime then hold on the same set of full
measure.
\space
\section{Prime powers from a measured frame}\label{an:section}

A single moving column records the image of one vector under a
rotation. The same local crossing acts on every starting vector in
the slot. We use this action to estimate a whole matrix of prime sums.
There are two points to check in passing from \cite[\S\S11--12]{NF}
and \cite[\S4]{WT} to this setting. On a space of rows the orbit of
a point can have a stabilizer. With a complete frame the rotations
can generate a proper subgroup of the group of frames, and the costs
must be controlled again after choosing coordinates on that subgroup.

\subsection{Geometric input and the estimate}

Let $\mathcal P$ consist of all but finitely many rational primes,
$L_p=\log p$. Use a compact matrix group $G$ acting on the right
on a compact space $S_0$. We use finitely many real continuous
coordinates separating its points, including indicators for any finite
labels. The translates of each coordinate polynomial are to lie in a
finite dimensional space of such polynomials. This holds for matrix
entries, for ordered rows under right multiplication, and for these
coordinates on finitely many sectors permuted by the action.

\begin{definition}\label{an:input}
Use one full restriction family of positive multiplier as in
\cite[Definition~6.25]{OA} and \cite[\S2]{NF}. Divide ranks, degrees
and local lengths by this multiplier. The data we use on $S_0$ are
the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On a box of log frequencies $J=(a,a+h)$ and thickness $b>0$,
at width $w$, the slot has rank $hb$. Its Borel projections in
$(t,s)\in J\times S_0$ commute with restriction, age prefixes
$0\le u<b'$ and changes of width. The resulting rank measure
$\lambda$ in $(t,s,u)$ has marginal $dt\,du$. The projections and
their graphs specialize compatibly, with length equal to rank times
duration, also on age subquotients.
\item Each evaluation at $p\in\mathcal P$ supplies a measurable
$k_p\in G$, including the finite action. The crossings intertwine the
projections in both directions on every allowed interval, with shift
\begin{equation}\label{an:shift}
             (t,s)\longmapsto(t+jL_p,sk_p^j),\qquad j\ge1.
\end{equation}
In a common sufficiently thick slot the dual images of the quotients
for matched cells, of thickness $y$ on a prefix of duration $d$,
satisfy
\begin{equation}\label{an:packet}
 J_\pm(y,d)\subseteq J_\mp(y+d/\eta,d),\qquad
             \eta=L_p\inf_{t\in I}e^t,
\end{equation}
where $I$ is the earlier band. We use these inclusions on every
subinterval, with strict restriction on cutting and compatibility
of the paths with evaluation. This is the packet form of
\cite[(6.4), Lemma~6.55(1)]{OA}. The same $k_p$ occurs throughout
one evaluation, including in all powers.
\item At width $w_0=hb$ write $c(E)$ for the degree of the primal
quotient for a dual cut $E$, divided by $hb$, with value $+\infty$
for an irrational cut. For each fixed sufficiently small $h$, every
real affine form $l$ in the measured coordinates and every $B>0$,
\begin{equation}\label{an:layers}
       \int_{-B}^B c\{l(s)-u/b>z\}\,dz
                         \ll_{h,l,B} e^a b .
\end{equation}
The constant works for all $a$ and $b>0$.
\end{enumerate}
\end{definition}

This formulation uses the information in a simultaneous measurement,
including the action on the finite labels. For example, if a moving
column satisfies $\alpha_{\rm low}=R_p^j\alpha_{\rm high}$, its
adjoint row satisfies $s_{\rm high}=s_{\rm low}R_p^j$.
The law in \eqref{an:shift} comes from the actual local matrix, even
when the two rows by themselves leave it undetermined.

\begin{theorem}\label{an:main}
Assume Definition~\ref{an:input}. Use either of the following settings.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G=K$, $S_0=S=H\backslash K$ for a closed subgroup $H$.
The closed group generated by the supports of $(L_p,k_p)$,
$p\in\mathcal P$, acts transitively on $\R\times S$.
\item $S_0=G$ with its matrix coordinates, and
\[
 K=\overline{\langle\supp\operatorname{law}(k_p):
                                p\in\mathcal P\rangle}.
\]
At three distinct retained primes the support contains an element
with algebraic eigenvalues in the given faithful unitary realization.
Put $H=\{1\}$ and $S=K$.
\end{enumerate}
Call an irreducible representation of $K$ visible if it has a
nonzero $H$-fixed vector. For any continuous finite dimensional
unitary representation $U$ of $K$ whose constituents are visible,
let $\Pi_U$ be orthogonal projection onto $U^K$. Then for $x\ge2$,
\begin{equation}\label{an:powers}
 \left\|\sum_{\substack{p\in\mathcal P,\ j\ge1\\p^j\le x}}
   L_p\big(\E_p U(k_p^j)-\Pi_U\big)\right\|
                         \ll_U\sqrt x\log^2(2x).
\end{equation}
The system is fixed. In particular, with $m=\dim U^K$,
\begin{equation}\label{an:euler}
 \exp\left(\sum_{p\in\mathcal P}\sum_{j\ge1}
           \frac{\E_p\Tr U(k_p^j)-m}{j p^{jz}}\right)
\end{equation}
is holomorphic and nonzero on $\Re z>1/2$, with the series in
the exponent taken in order of increasing $p^j$.
\end{theorem}

If the traces at every power are constant almost surely at each
prime, the determinant expansion on $\Re z>1$ identifies
\eqref{an:euler} with the good Euler product divided by
$\zeta_{\mathcal P}(z)^m$, where $\zeta_{\mathcal P}$ retains just
the primes in $\mathcal P$. Thus the good product has pole order
$m$ at $1$, with order zero meaning a regular nonzero value.

We first reduce (ii) to (i), then prove interpolation on $S$.
The estimate will use the gain in degree at the interpolation
threshold, applied to a finite sum of profiles. All scalar estimates
needed for this argument will follow from the behaviour of $\zeta$
on the positive real axis.

\subsection{Profiles and separation}

A profile is a bounded nonnegative Borel function $P(t,s)$ of compact
support. Its condition is vanishing on $0\le u<P(t,s)$.
Write $\mu_\lambda(P)$ and $\nu_\lambda(P)$ for the integrals
of $1$ and $e^t$ over this strict subgraph against $\lambda$.
On the neutral source $T(w)$ of rank $w$ let $K_w(P)$ be the generic
kernel of the conditions, and put $r_w(P)=|K_w(P)|$.
The construction of \cite[(9.33) and the preceding definitions]{OA}
and \cite[\S11.1]{NF} applies with these projections. In fact for
simple profiles one refines on the common Borel cells and uses age
prefixes there. Maxima and minima give intersections and sums of
slot kernels. The distance between the kernels is the measure of
the symmetric difference of the subgraphs. Increasing dyadic
approximation proves the same assertions for general profiles,
including compatibility with specialization. Pullback by evaluation
to $T(w)$ preserves intersections and contracts rank distance. Thus
\begin{equation}\label{an:loss}
 0\le r_w(P)-r_w(Q)\le\mu_\lambda(Q)-\mu_\lambda(P)
                                             \quad(P\le Q).
\end{equation}
For full boxes on disjoint bands the rank of the joint evaluation
is the minimum of $w$ and their total area, by the restriction rules.

For a regular profile, meaning one with rational slot kernels, the
degree $C_w(P)$ of its slot quotient on a single band is
\begin{equation}\label{an:affine}
 C_w(P)=w\nu_\lambda(P)+\xi(P),\qquad
 \xi(P)=\lim_{v\to\infty}\big(-\deg K_v(P)-v\nu_\lambda(P)\big).
\end{equation}
Indeed the width isogenies on subbands give the slope by
\cite[Lemma~6.55(1)]{OA}. As the width tends to infinity the loss
on passing from the saturated evaluation quotient to the slot tends
to zero by fullness, and bounds the loss on every further quotient.
This gives the stated constant independently of the enclosing box.
Regularity is independent of width and subdivision by the same
isogenies and generic surjectivity at large width. Within a box,
degree supermodularity and relaxation give submodularity and lower
semicontinuity of $C_w$, taking infinite cost for irrational cuts.
At $w_0=hb$ all quotient costs are nonnegative by generic surjectivity
from $T(w_0)$. Thus finite maxima, minima and restrictions to subbands
preserve regularity.

If $A\subset O\subset S_0$ with $A$ compact and $O$ open, take a finite
maximum of finite minima of affine forms $\varphi$ with $\varphi>2$
on $A$ and $\varphi<0$ off $O$. For each point of $A$ separate it
from each point off $O$ by an affine form, then use compactness first
off $O$ and then on $A$. Submodularity and nonnegativity give
\eqref{an:layers} for $\varphi$ since the same $-u/b$ occurs in
each test. With $[y]_0^1=\min(1,\max(0,y))$, some $z\in(0,1)$
therefore gives a regular profile
\begin{equation}\label{an:separation}
 b\one_{J\times A}\le P=b\one_J[\varphi-z]_0^1
        \le b\one_{J\times O},\qquad C_{hb}(P)\ll_{h,A,O} e^a b^2.
\end{equation}
No distribution of the phase is needed here.

\subsection{The actual group of a complete frame}\label{an:actual}

Suppose first that $S_0=G$ as in (ii). We give the change of
coordinates of \cite[\S\S4.2--4.3]{WT}, including the cost argument.
For either setting write
\[
 \mathcal M=\sum_{p\in\mathcal P}\frac{L_p}{p}
          \delta_{L_p}\otimes\operatorname{law}(k_p),\qquad
 \mathcal M_Y=((t,k)\mapsto(t-Y,k))_*\mathcal M.
\]
The prime number theorem and partial summation bound the masses of
unit strips uniformly and give first marginal $dt$ for every vague
limit as $Y\to+\infty$.

In (ii) each such limit is supported on $\R\times K$. The frame
lemma \cite[Lemma~11.2]{NF} with this closed subgroup applies on
$\R\times G$. Its hypotheses are the full family, the Borel and
specialization rules, transport and \eqref{an:separation}, all on
the original space. It gives integral idempotents of the family
for all Borel sets of cosets $q=sK\in G/K$. Choose a Borel
representative $\sigma(q)\in q$ and put
\[
                   x(s)=\sigma(q)^{-1}s\in K.
\]
One may choose successively the first member meeting the coset
in nested finite compact covers with diameters tending to zero.
The tests for meeting a compact set are closed in $G/K$.
When $G$ carries a finite quotient onto which $K$ maps surjectively,
take the covers inside the kernel of this quotient, since every
coset meets it. This keeps the original finite label.
As $x(sk)=x(s)k$ for $k\in K$, all projection and crossing identities
pull back under this Borel map.

We check \eqref{an:layers} for $x$. Each event $E$ from $q$ splits
the slot integrally. Its cost and that of its complement add to the
full cost, so $c(E)\ll_h e^a b$ by \cite[(6.2)]{OA}. For a bounded
nonnegative variable $V$ with upper sets given by profile cuts, put
$\mathcal C(V)=\int_0^\infty c\{V>z\}\,dz$. This functional is
subadditive. For sums of indicators with equal step size, sort them
pointwise by pairwise maxima and minima. Every comparison decreases
or preserves the sum of costs, and the sorted indicators are the
levels of the sum. For general $V$ approximate by equally spaced
levels with a common mesh. Averaging over an offset in one mesh
interval gives the exact integral of costs, so offsets can be chosen
with this bound up to arbitrarily small errors. The approximations
converge uniformly. At almost every level the cuts converge in rank
distance, and lower semicontinuity and Fatou give the result.
Also
\[
          \mathcal C(V\one_E)\le\mathcal C(V)+\|V\|_\infty c(E)
\]
by submodularity at each level. Decomposing a bounded Borel weight
$0\le\theta(q)\le1$ into its level indicators now gives the same
bound for $V\theta(q)$ with $c(E)$ replaced by the uniform bound
above.

For a fixed affine $l$ the coefficients of $l(\sigma(q)^{-1}s)$
are bounded Borel functions of $q$. Interpolation in a containing
cube expresses this form as a convex combination of finitely many
fixed affine forms with such weights. Include $-u/b$ at every
vertex and add a common constant making all variables nonnegative.
The weights sum to one. Subadditivity and the preceding estimates
give \eqref{an:layers} for the resulting variable after the shift
is removed. In particular \eqref{an:separation} holds on $K$.

Finally the closed group $L_*$ generated by the supports of
$(L_p,k_p)$ is $\R\times K$ in (ii). Its time projection is closed
by compactness and contains the logarithms of two distinct primes,
hence is onto. Its projection to $K$ is dense. Therefore
$K_0=\{k:(0,k)\in L_*\}$ is normal in $K$, and the fibres define
a homomorphism $\R\to K/K_0$ with dense image, continuous by taking
convergent subsequences of representatives. A nontrivial quotient
would be a positive dimensional torus and a character would give
$\chi(k)=p^{i\tau}$ on each support, with $\tau\ne0$. On the closure
of the powers of a unitary matrix a character is a monomial in the
eigenvalue coordinates, by density of Laurent polynomials and
character orthogonality. The three chosen values would be algebraic.
The six exponentials theorem \cite[Theorem~10]{Wald}, applied to
$1,i\tau$ and the three prime logarithms, contradicts this since
each of the two lists is $\Q$-linearly independent. This proves
the assertion and reduces (ii) to (i).

\subsection{Interpolation on a space of rows}

Put $Z=\R\times K$, $X=\R\times S$ and let $ds$ be the invariant
probability on $S$. Give $K$ a compatible bi-invariant metric, $S$
the quotient metric and $X$ the sum metric. Right translations by
$Z$ are isometries. From now on $\lambda$ denotes the rank measure
on the chosen space $S$, after the change of coordinates in (ii).
For continuous profiles put
\[
          D_P(Y,s)=\int_Z P(Y-t,sk^{-1})\,d\mathcal M(t,k).
\]
The strip bound and uniform continuity of $P$ give a common modulus
of continuity for all translates in $Y$.

\begin{proposition}\label{an:rank}
In the settings of Theorem~\ref{an:main} one has
\[
 d\lambda=dt\,ds\,du,\qquad r_w(P)=(w-\mu(P))_+,\qquad
                  \mu(P)=\int_X P(t,s)\,dt\,ds .
\]
For continuous profiles $D_P(Y,s)\to\mu(P)$ uniformly in $s$ as
$Y\to+\infty$.
\end{proposition}

\begin{proof}
We spell out the changes to \cite[Lemmas~11.1--11.3 and
Theorem~11.4]{NF}. In particular we will use transitivity on $X$,
which need not give generation of $Z$ by the support of a limit.

\emph{The slot measure.}
At a fixed evaluation, the two inclusions \eqref{an:packet} compare
the masses of corresponding cells at equal thickness. Indeed, divide
length by $d$ and let $d\downarrow0$. The extra thickness $d/\eta$
has mass at most $|I|d/\eta$ by the marginal. Thus the masses agree
on every age prefix. Using a countable determining family and then
continuous tests shows that $\lambda$ is invariant under
$(t,s,u)\mapsto(t+L_p,sk,u)$ for every $k$ in the support at $p$.
It is therefore invariant under the generated closed group.
Its subgroup at time zero is compact and transitive on $S$, since
one can carry $(0,s)$ to $(0,s')$. Haar averaging by this subgroup
on bounded ranges of time and age gives $dt\,ds\,du$ by the
$(t,u)$ marginal. In particular the measure on $X$ has full support.

\emph{Loss of rank on a distant band.}
If $D_P(Y,s)>w+\epsilon$ for a continuous profile, $w,\epsilon>0$,
then adjoining the condition of height $b$ on
$(Y,Y+h)\times V$ costs $O(b^2+e^{-Y})$ in $r_w(P)$ for a sufficiently
short fixed $h$, a closed neighbourhood $V$ of $s$ and all sufficiently
small $b$. The constants are uniform for these $Y$. Here are the
estimates justifying the use of \cite[Lemma~11.1]{NF}.
Choose a regular $\widetilde P$ between $(P-\delta)_+$ and $P$ by
\eqref{an:separation} on finitely many short rectangles of small
oscillation covering $\{P\ge\delta\}$, taking maxima. It suffices
to estimate the loss on the larger kernel $K_w(\widetilde P)$.
Map it to a regular test quotient separating $V$ from the complement
of a slightly larger open set $O$ as in \eqref{an:separation}.
At an evaluation at $p$ the map vanishes through duration
\[
     e^Y\frac{L_p}{p}\big(P(Y-L_p,sk_p^{-1})-2\delta-b\big)_+ .
\]
In fact $O k_p^{-1}$ on the earlier band has the same diameter as
$O$. Uniform continuity and the choice of $\widetilde P$ account
for $2\delta$. The specialized vanishing then crosses by
\eqref{an:packet}, using the lower frequency $e^Y/p$.

Write $r$ for the rank of the saturated image. On a sufficiently
long interval at each contributing prime the local cokernel in this
image has length at least $r$ times the indicated duration, by
projection to the suffix. The strip bound controls the truncation
in $D_P$ by $O(2\delta+b)$. The fixed source has finite degree and
its kernel has nonpositive degree by neutrality of $T(w)$.
Thus \cite[Lemma~5.24]{OA} gives the lower bound
$-O(1)+re^Y(w+\epsilon/2)$ for the image degree.
At width $hb$ the image cut has degree at most that of the test
quotient, $O(e^Yb^2)$, because all further quotients have nonnegative
degree there. Transport back to $w$ by one fixed good radix adds at
most $re^{Y+h}(w+O(b))$ by the depth bound on subquotients
\cite[(6.1), Lemma~6.55]{OA}. Taking $\delta$ small, then $h,O$
small, and finally $b$ small, leaves
\[
             r\big(w+\epsilon/2-e^h(w+O(b))\big)\ll b^2+e^{-Y}
\]
with coefficient at least $\epsilon/4$. This proves the loss bound.

\emph{Orbits of a limiting support.}
Let $\mathcal M_{Y_i}\to\gamma$ vaguely with $Y_i\to+\infty$.
Write $L$ for the closed subgroup generated by $\supp\gamma$ and
$c_X:X\to X/L$ for the orbit map. The time projection of
$\supp\gamma$ is closed by compactness and is all of $\R$ by the
first marginal. Every orbit therefore meets $\{0\}\times S$.
Orbits are closed, since a convergent sequence along an orbit uses
bounded time shifts and the rotations belong to a compact group.
The infimum of distances between orbits is the quotient metric
for this isometric action. Hence $X/L$ is compact and $c_X$ is
$1$-Lipschitz. For nonnegative $f\in C_c(\R)$, $\psi\in C(X/L)$
and $P(t,s)=f(t)\psi(c_X(t,s))$ one has, uniformly in $s$,
\begin{equation}\label{an:orbits}
       D_P(Y_i,s)\longrightarrow\psi(c_X(0,s))\int_\R f(t)\,dt.
\end{equation}
Indeed $c_X(-t,sk^{-1})=c_X(0,s)$ on $\supp\gamma$, and
equicontinuity upgrades pointwise convergence to uniform convergence.

We verify the extension of the frame argument of
\cite[Lemma~11.2]{NF} to this orbit space. Fix a Borel set
$B\subset X/L$. At width $w>0$ a frame of boxes consists of disjoint
short bands with constant heights of total area $w$. Evaluation is a
generic isomorphism. Let $U_1,U_2$ impose vanishing over $B$ in two
frames, and $U'_1$ over its complement in the first. We claim
\[
                       (U_1+U_2)\cap U'_1=0.
\]
For the pushforward to $X/L$ of the finite measure in the two frames,
take disjoint compact cores of $B$ and its complement losing arbitrarily
little mass. Choose a continuous $q$ in $[0,1]$ equal to one and zero
on these cores respectively. Replace the indicators by
$\psi=\min(1,2q)$ and $\psi'=\min(1,2-2q)$, whose closed sets of
value one cover $X/L$. Replace the two frame heights by nonnegative
continuous functions of compact support, close in $L^1(dt)$ and of
integral strictly above $w$. These replacements approximate all
three kernels in rank distance by \eqref{an:loss} and the marginal.

On the phase sets where $\psi(c_X(0,s))=1$ or
$\psi'(c_X(0,s))=1$, respectively, \eqref{an:orbits} gives a fixed
excess for the corresponding profiles on all sufficiently late bands.
Use finite neighbourhood covers and a common shorter length $h$ in
the loss bound. On the same $\lceil w/(hb)\rceil$ disjoint late bands
impose height $b$ on the first phase set for the first two kernels
and on the second for the third. The sum of the first two reduced
kernels meets the third in zero by full box interpolation. The
combined rank loss from each original approximating kernel is at most
the sum of the losses measured from that kernel. This is
$O(b)+O(\sum_i e^{-Y_i})$ over the chosen indices. First decrease
$b$, then choose the indices sufficiently late, then let the
approximation errors tend to zero. Continuity of sums and
intersections proves the claim. Since $U_1+U'_1=T(w)_{\rm gen}$,
modularity gives $U_2\subseteq U_1$. Interchanging frames and applying
the same reasoning to the complement proves independence of both
kernels from the frame.

For clarity, the integrality step here uses no group structure on
$X/L$. Comparing single boxes and unions shows that the mass over
$B$ is additive in box area and bounded by that area, hence equals
the area times a probability $\eta(B)$. Move a single box of area
$w$ and fixed shape to left endpoint $y\to-\infty$. Approximate $B$
from within by a compact set and from outside by an open set in
$\eta$-measure. At fixed accuracy their preimages can be separated
at cost $O(e^y)$ by \eqref{an:separation} and \eqref{an:affine}.
Indeed subdivide into equal short bands and use a finite cover of
$S$ by closed neighbourhoods with open enlargements, all diameters
smaller than a third of the distance from the compact set to the
complement of the open set. Use the rectangles meeting the compact
preimage and take a maximum. The Lipschitz bound keeps their
enlargements inside the open preimage. The number of tests and
their constants are independent of $y$. The error in rank is bounded
by $w$ times the discarded probability. Generic surjectivity bounds
the negative degree of the kernel by the slot cost. Upper
semicontinuity of degree and neutrality therefore give degree zero
for both common kernels. Their saturated direct sum maps to $T(w)$
with zero loss, giving an integral splitting.

Every evaluation respects this splitting, since smaller boxes can
be completed to frames after subdivision. Testing in a frame at
the target width gives commutation with radices. By fullness and
\cite[Lemma~6.55(3)]{OA} these source projections extend to integral
endomorphisms of the family. At large width generic surjectivity
identifies their slot maps with the prescribed projections, and
change of width gives the identification everywhere.

\emph{Fixed primes.}
The integral endomorphisms commute with each fixed crossing, whereas
\eqref{an:shift} transports their phase sets. On equal thicknesses
this gives
\[
              c_X(t,s)=c_X(t+L_p,sk_p)
                             \quad\text{for }dt\,ds\text{-almost all }(t,s).
\]
Indeed take finite Borel partitions of $X/L$ of mesh tending to
zero and compare the two projections on each cell. On matched
thicknesses their disagreement has zero mass in the limit
$d\downarrow0$ by \eqref{an:packet}, as in the slot measure argument.
Only countably many partitions and bands are needed on one set of
evaluations of full measure. Full support and continuity give the
identity at every point and then for every rotation in the support.
Transitivity in (i) forces $c_X$ to be constant. Thus the support
of \emph{each} limiting measure generates a group transitive on $X$.

\emph{Propagation.}
Suppose $\limsup_Y D_P(Y,s_0)>w>0$. Choose $Y_i$ increasing with
successive gaps tending to infinity and a fixed excess at $s_0$.
As in \cite[Theorem~11.4]{NF}, pass to a subsequence on which
$\mathcal M_{Y_j-Y_i}\to\gamma'$ as $i\to\infty$, uniformly over
$j>i$. The strip bound gives compact metrizable vague closure.
Colour pairs by a finite cover of that closure of mesh $1/n$,
take nested infinite homogeneous subsequences by Ramsey's theorem
and use a diagonal subsequence. Put $A=\supp\gamma'$. Products
of elements of $A$ are dense in the group they generate topologically.
Indeed for $a\in A$ choose $a'\in A$ of opposite time coordinate.
Then $(aa')^{-1}$ is a limit of nonnegative powers of $aa'$ by
compactness at time zero, and $a^{-1}=a'(aa')^{-1}$.

For continuous $Q$ let
$\mathcal U(Q)=\{(v,s):\liminf_i D_Q(Y_i+v,s)>w\}$, open by
equicontinuity. Given $x=(v,s)\in\mathcal U(Q)$, the loss bound
allows us to adjoin $bB_x(t-Y_i,s')$ for late $i$ at rank loss
$O_x(b^2+e^{-Y_i})$, where $0\le B_x\le1$ is continuous, supported
near $x$ and one on a neighbourhood of $x$. Shift the testing
band slightly to the left first, retaining a fixed excess, to put
$x$ in its interior. For $a\in A$, near $(y,s')=xa$ the contribution
of this bump to $D$ at $(Y_j+y,s')$ is
\[
          b\int B_x(y-t,s'k^{-1})\,d\mathcal M_{Y_j-Y_i}(t,k)
                               \ge b c_{x,a},\qquad c_{x,a}>0.
\]
The integrand is one near $a$ at the centre and admits a common
continuous minorant positive at $a$ in a smaller neighbourhood.
This gives the bound uniformly for late $i$ and $j>i$.

For a compact $C\subset\mathcal U(Q)$ and finite $A_0\subset A$,
cover $CA_0$ by finitely many such neighbourhoods. For each use
$\lceil(w+1)/(bc_{x,a})\rceil$ distinct late indices with all bumps
disjoint in time and clear of $Q$. Their contributions add at all
later indices. The new profile $Q'\ge Q$ has
$C\cup CA_0\subset\mathcal U(Q')$ at arbitrarily small total rank
loss, by first taking $b$ small and then the indices late. All losses
in this step are measured from the same kernel $K_w(Q)$.
Choose a compact neighbourhood of $(0,s_0)$ inside $\mathcal U(P)$.
Transitivity and density of the products imply that translates of
its interior by finitely many such products cover $\{0\}\times S$.
Iterate the preceding step with their letters for at most the maximum
word length. Now every phase has a common excess for all sufficiently
late indices by compactness. Imposing entire late bands of total
area at least $w$ as above kills the kernel at arbitrarily small
loss. We have proved
\[
         \limsup_Y D_P(Y,s_0)>w>0\quad\Longrightarrow\quad r_w(P)=0 .
\]

Since $r_w(P)\ge w-\mu(P)$, this implies $\limsup_Y D_P(Y,s)\le\mu(P)$.
Apply the same bound to $\max_{s'}P(t,s')-P(t,s)$ and use the first
marginal for the reverse bound. Equicontinuity gives uniformity.
Thus continuous profiles of mass greater than $w$ have zero kernel.
Approximation in $L^1(dt\,ds)$ gives the same for all such profiles
by \eqref{an:loss}. For mass at most $w$, enlarge to mass
$w+\varepsilon$ and let $\varepsilon$ decrease to zero in
\eqref{an:loss}. This proves the rank formula.
\end{proof}

\subsection{The gain at the interpolation threshold}

Write $\nu(P)=\int_X e^tP(t,s)\,dt\,ds$ and
\[
 \mathcal R(P)=\sum_{p\in\mathcal P}\sum_{j\ge1} L_p
   \int_X e^t P(t,s)\,\E_p P(t+jL_p,sk_p^j)\,dt\,ds .
\]
The sum is finite for each profile.

\begin{lemma}\label{an:degree}
For regular $P_i$ on finitely many disjoint short bands and
$P=\sum_iP_i$,
\begin{equation}\label{an:gain}
              \mathcal R(P)\le\mu(P)\nu(P)+\sum_i\xi(P_i).
\end{equation}
\end{lemma}

\begin{proof}
Take $w=\mu(P)$, omitting the immediate case $w=0$.
Proposition~\ref{an:rank} gives a generic isomorphism from $T(w)$
to the direct sum of the indicated slot quotients. By neutrality
and \eqref{an:affine} its degree loss is the right side of
\eqref{an:gain}. We check how the row calculation of
\cite[(9.41)--(9.43)]{OA} and \cite[\S12.1]{NF} gives the required
lower bound on local cokernel lengths.

Fix $p$ and one evaluation. Round the heights down and refine the
bands modulo $L_p$. Bring all the level sets back to one strip of
length $L_p$ by powers of $(L_p,k_p)$ and take their common refinement,
also subdividing finely in time. The translates of a cell form a row.
Its nonempty positions in increasing order have the same $dt\,ds$
mass $m_0$, heights $a_i$ and factors $\eta_i=L_p\inf_{t\in I_i}e^t$
on the successive small bands $I_i$. Choose duration
$D\ge\sum_i\eta_i a_i$. A single choice at $p$ suffices for all
rows, evaluations and meshes by the support and height bounds.

Write $J_i(y,d)$ for the dual packet of that cell on a prefix of
duration $d$ at thickness $y$ in a common thick slot. It has length
$m_0yd$. By \eqref{an:packet} it fits in every later packet at
thickness $y+d/\eta_i$ on the same interval, including after any cut.
Put
\[
 S_i=\sum_{j>i}a_j,\qquad H_i=\sum_{j\le i}\eta_j a_j,\qquad
        l_i(y)=H_i-\eta_i(y-S_i).
\]
The segments $l_i$ on $[S_i,S_i+a_i]$ form a convex decreasing
polygonal line, since the slopes from left to right are the
$-\eta_i$ in reverse order. Let $\Omega$ be the region under it
in the first quadrant, and $W(r)$ its horizontal width at height
$r$, extended by zero above it. Every extended segment lies below
the polygonal line on its domain, and $l_i(0)\le D$.

For any finite sum of rectangles $J_i(y,d)$ with $d\le l_i(y)$,
project to the suffix after duration $r$. Each surviving rectangle
fits in the last packet at thickness
\[
                    y+(d-r)/\eta_i\le S_i+(H_i-r)/\eta_i\le W(r).
\]
The next suffix projection over a step $\Delta r$ loses at most
$m_0W(r)\Delta r$ by strict cutting. Upper sums bound the joint
length by $m_0\operatorname{area}(\Omega)$. In each individual
packet restrict to $y\le a_i$. The lengths of finite sums there
approach $m_0\int_0^{a_i}l_i(y)\,dy$ from below, by using on each
duration step the rectangle reaching its right endpoint with the
width of the clipped triangle there. Subtracting the joint bound
gives the defect
\[
 m_0\sum_i\int_0^{a_i}\big(l_i(y)-l_i(y+S_i)\big)\,dy
                            =m_0\sum_{i<j}\eta_i a_i a_j
\]
as a lower bound. Enlarging to $J_i(a_i,D)$ can only increase the
defect, since the increase of a sum is bounded by the sum of the
increases.

The rounded cells are quotients of the local targets. On duals the
row map factors through the sum of its packets by compatibility with
evaluation. Thus each defect bounds a kernel length from below and
the row kernels add directly in the domain. Passing to the limit in
mesh and rounding counts each forward pair exactly once, with weight
$L_pe^t$ at its earlier point. Bounded convergence gives the local
integral before expectation. It is measurable in $k_p$, so the
partitions themselves can be chosen at the individual evaluation.
Averaging and summing over the finitely many contributing primes
proves \eqref{an:gain} by \cite[Lemma~5.24]{OA}.
\end{proof}

\subsection{Polynomial means on a short band}

Fix $0<h<\log2$ sufficiently small. For $J=(a,a+h)$ take
$b=e^{-a/2}$ and $w_0=hb$. The following use of
\eqref{an:layers} keeps the cost of a high frequency modulation
logarithmic in the frequency.

\begin{lemma}\label{an:sample}
For any fixed finite list of real coordinate polynomials $v$ on
$S$ there are random regular profiles $Q_v$ on each $J$ and a common
$\epsilon>0$ with
\[
 0\le Q_v\le b\one_J,\qquad
 \E Q_v=b\one_J(1/2+\epsilon v),\qquad
                   \E C_{w_0}(Q_v)\ll 1 .
\]
For every partition into $n$ intervals $I$ and each outcome,
\begin{equation}\label{an:piece}
          \sum_I C_{w_0}(Q_v\one_I)
                       \le C_{w_0}(Q_v)+O_h(\log(2n)).
\end{equation}
\end{lemma}

\begin{proof}
For $Q_z=b\one_J[l(s)-z]_0^1$, \eqref{an:layers} multiplied by
$hb$ bounds the integral of $C_{w_0}(Q_z)$ over any fixed bounded
range by $O(he^ab^2)=O(1)$. Thresholds are measurable in rank
distance by monotonicity and continuity from the right of the
strict cuts. Thus the cost is measurable and the profiles are
regular almost everywhere. The full height and zero have bounded
cost by \cite[(6.2)]{OA}.

By polarization a coordinate polynomial is a sum of polynomials
in individual linear forms. On a given compact interval every
one variable polynomial $p$ has an exact representation
\[
                p(x)=c_0+\int_D[x-z]_0^1 q(z)\,dz
\]
for a polynomial $q$ on a fixed interval $D$ containing all the
$[x-1,x]$ in its interior. Indeed the derivative of the integral
is $\int_{x-1}^x q(z)\,dz$, a triangular operator with diagonal
one on polynomials, so it can be prescribed as $p'(x)$.
For each integral give equal small positive constant probability
densities to $[l-z]_0^1$ and $[-l+z+1]_0^1$. These two shapes add
to one and both use allowed affine tests. Split the remaining
probability equally between one and zero. The mean starts at
$1/2$. Add $\epsilon q(z)$ to the first density in each pair and
$\epsilon$ times the total constant to the probability of one,
correcting the total mass at zero. A common sufficiently small
$\epsilon>0$ works for the finite list and keeps the densities
bounded and nonnegative. Multiplying the chosen shape by $b\one_J$
proves the first assertions.

For \eqref{an:piece} use submodularity at width $w_0$. Replace
$Q_v$ by full height on one piece at a time, taking its join with
$b\one_I$. The meet is the previous restriction to $I$. Summing
the inequalities gives
\[
 \sum_I C_{w_0}(Q_v\one_I)-C_{w_0}(Q_v)
             \le\sum_I C_{w_0}(b\one_I)-C_{w_0}(b\one_J).
\]
By \cite[(6.2)]{OA} and \eqref{an:affine} each summand on the right
is $O_h(|I|(h+\log(2/|I|)))$. Concavity bounds the sum by
$O_h(\log(2n))$. All costs at this width are nonnegative.
In particular one can use just a selection of the pieces, and
$\xi$ on each selected piece is at most this cost, even when
\eqref{an:gain} uses a different total width.
\end{proof}

\subsection{The scalar contribution}

We need a bound along one sequence of truncations, independent of
the representation and the modulation. Put
$P_*(t,s)=e^{-t/2}\one_{(0,X)}(t)$ and
\begin{align*}
 G(X)&=\mu(P_*)\nu(P_*)-\mathcal R(P_*)\\
     &=8(\cosh(X/2)-1)-
          \sum_{p\in\mathcal P,\ j\ge1}L_p p^{-j/2}(X-jL_p)_+ .
\end{align*}

\begin{lemma}\label{an:scalar}
There are $C_0>0$ and $X_n\to\infty$ with $G(X_n)\le C_0X_n$.
\end{lemma}

\begin{proof}
For real $z>1/2$ direct integration gives
\begin{equation}\label{an:laplace}
 z^2\int_0^\infty e^{-zX}G(X)\,dX
 =\frac{2z}{z^2-1/4}
   +\frac{\zeta'}{\zeta}(1/2+z)
   +\sum_{p\notin\mathcal P}\frac{L_p}{p^{1/2+z}-1}
 =:A(z).
\end{equation}
The right side is analytic in a neighbourhood of every real
$z\ge0$. The two residues at $1/2$ cancel. For $1/2\le s<1$
the alternating series gives $(1-2^{1-s})\zeta(s)>0$, and for
$s>1$ the defining series is positive.

Take $C_0>\max(0,A(0))$. If the assertion failed,
$G(X)-C_0X$ would be positive on some tail $X\ge X_0$.
The Laplace transform of this tail continues analytically along
the positive real axis by \eqref{an:laplace}. It must converge
at every real $z>0$. Indeed if the abscissa of convergence
$\sigma_c$ were positive, take $\sigma_1>\sigma_c$ so close that
its Taylor disc contains a real $\sigma_2<\sigma_c$. At $\sigma_1$
differentiate under the integral, using convergence at a slightly
smaller real point. At $\sigma_2$ the Taylor series has nonnegative
terms
\[
 \frac{(\sigma_1-\sigma_2)^n}{n!}
 \int_{X_0}^\infty X^n e^{-\sigma_1 X}(G(X)-C_0X)\,dX.
\]
Monotone convergence gives convergence of the integral at
$\sigma_2$, a contradiction. Multiplying the tail transform by
$z^2$ and taking $z\downarrow0$ now gives $A(0)-C_0\ge0$, since
the initial segment contributes zero in the limit. This contradicts
the choice of $C_0$.
\end{proof}

\subsection{Modulation and inversion}

\begin{proof}[Proof of Theorem~\ref{an:main}]
Work first with a nontrivial visible irreducible $\pi$ of dimension
$d_\pi$. There is a unit $H$-fixed vector $v$ such that all
\[
                  F_d(Hk)=\langle v,\pi(k)d\rangle
\]
are coordinate polynomials. Indeed, any nonzero fixed vector gives
a copy of $\pi$ in $C(S)$ under right translation. Approximate a
nonzero member by a polynomial using Stone--Weierstrass, and project
onto this isotypic component by the character integral. A sufficiently
close approximation has nonzero projection, still in the finite
dimensional polynomial space spanned by its translates. In an
irreducible copy there, evaluation at $H$ is a nonzero $H$-fixed
functional by transitivity. Normalize its representing vector.
With inner products linear in the second argument, Schur
orthogonality gives
\begin{equation}\label{an:schur}
 \int_S F_d(s)\,ds=0,\qquad
 \int_S\overline{F_c(s)}F_d(sk)\,ds
                  =\frac{\langle c,\pi(k)d\rangle}{d_\pi}.
\end{equation}
The second identity follows by averaging the conjugates of $vv^*$.
Take $d$ in a fixed orthonormal basis and the normalized sums
$e_i+e_j$, $e_i+\mathrm i e_j$ for $i<j$.

Fix $\tau\in\R$ and $X\ge1$. For each $d$ use two trials, taking $A$
to be respectively the real and imaginary parts of
$e^{-\mathrm i\tau t}F_d(s)$. Write $A=d_1(t)v_1(s)+d_2(t)v_2(s)$,
where $v_1,v_2$ are the real and imaginary parts of $F_d$.
Divide $(0,X)$ into successive bands of length $h$, completing the
last before cutting it at $X$. Independently on each band draw the
five profiles from Lemma~\ref{an:sample} for $0,\pm v_1,\pm v_2$
using one common $\epsilon$. We construct a random profile $P$ with
\begin{equation}\label{an:mean}
                \E P=P_*(1/2+\epsilon A/4).
\end{equation}

Subdivide each band into $O_h(1+|\tau|)$ pieces $I=(a',b')$ with
$|\tau||I|\le1$. On each piece, independently of the profile draws,
choose among the following mutually exclusive options for $r=1,2$.
Use the signed $v_r$ with sign of $d_r(a')$ on all of $I$ with
probability $|d_r(a')|/4$. With density $|d'_r(y)|\,dy/4$ use
the signed $v_r$ with sign of $d'_r(y)$ on the suffix after $y$.
Use the profile for $0$ on the prefix and for any remaining
probability. The total assigned probability is at most
$(2+2|\tau||I|)/4\le1$. Integration reconstructs $A/4$ in the
variable part of the mean. The option for $0$ still has mean $b/2$.
Now draw one independent uniform $z\in[0,1]$ for the entire band
$(a,a+h)$, retaining the chosen profiles only where
$z<e^{-(t-a)/2}$ and setting them to zero elsewhere. This adds at
most one cut and changes the common factor $b$ to $e^{-t/2}$ in
the mean, proving \eqref{an:mean}. Endpoints have zero mass.
Apply \eqref{an:piece} to the common subdivision for each of the
five profiles. Summing their nonnegative costs bounds the sum of
the $\xi$ of the selected pieces from above, in expectation by
$O_\pi(\log(2+|\tau|))$ per band.

Apply \eqref{an:gain} to each realization before averaging.
Every shift is at least $\log 2>h$, so independent bands give
$\E\mathcal R(P)=\mathcal R(\E P)$. In $\E(\mu(P)\nu(P))$ only
pairs in one band require a correction. The mass and weighted
mass there are respectively $O_h(e^{-a/2})$ and $O_h(e^{a/2})$.
Thus the correction is $O_h(X)$ in total. The linear terms vanish
by \eqref{an:schur}. Write, for $\ell=jL_p$,
\[
 A_\ell=L_p p^{-j/2}\E_p\pi(k_p^j),\qquad
 B_\tau(X)=\sum_{\ell<X}(X-\ell)e^{-\mathrm i\tau\ell} A_\ell.
\]
Adding the two trials uses
$\Re z\Re w+\Im z\Im w=\Re(\bar z w)$ and \eqref{an:schur}.
The overlap in time has length $X-\ell$, and the constant part
of each trial is $P_*/2$. Consequently
\begin{equation}\label{an:oned}
 \frac{\epsilon^2}{16d_\pi}\Re\langle d,B_\tau(X)d\rangle
      \le \tfrac12 G(X)+O_\pi\big(X\log(2+|\tau|)\big).
\end{equation}

Take $X=X_n\ge1$ from Lemma~\ref{an:scalar} and form the finite
matrix measure
\[
 M_X=\sum_{\ell<X}(1-\ell/X)
                    (A_\ell\delta_\ell+A_\ell^*\delta_{-\ell}).
\]
Use $\widehat f(\tau)=\int e^{-\mathrm i\tau t}f(t)\,dt$.
Then $\widehat M_X(\tau)$ is Hermitian and \eqref{an:oned} gives
\[
 q_d(\tau)=\langle d,\widehat M_X(\tau)d\rangle
     =\frac{2}{X}\Re\langle d,B_\tau(X)d\rangle
     \le C_\pi\log(2+|\tau|).
\]
Take a nonnegative Schwartz function $k$ at least one on $[-1,1]$
with $\supp\widehat k\subset(-\log 2,\log 2)$, for example a
constant times the squared modulus of the Fourier transform of a
nonzero nonnegative smooth function supported sufficiently close to
zero. Since $M_X$ has no mass in this interval,
\[
                  \int_\R k(\tau-T)q_d(\tau)\,d\tau=0 .
\]
The weighted integral of the positive part is $O_\pi(\log(2+|T|))$,
so the same holds for the negative part. Polarizing with the finite
list of $d$ gives, uniformly along the sequence,
\begin{equation}\label{an:fourier}
         \int_{T-1}^{T+1}\|\widehat M_X(\tau)\|\,d\tau
                              \ll_\pi\log(2+|T|).
\end{equation}

Put $m_0=\lfloor x\rfloor$, $Y=\log(m_0+1/2)$ and
$\delta=1/(10m_0)$. Multiply $e^{t/2}$ by a fixed smooth cutoff
rising from zero to one between $(\log 2)/2$ and $\log 2$, and
by a rescaled smooth cutoff falling from one to zero between
$Y-\delta$ and $Y+\delta$. The latter interval contains no logarithm
of an integer. For this function $f$, the $L^1$ norms of $f,f'$
are $O(\sqrt x)$ and that of $f'''$ is $O(\sqrt x\,\delta^{-2})$.
Integration by parts gives
\[
           |\widehat f(\tau)|\ll\frac{\sqrt x}{1+|\tau|}
                                        (1+\delta|\tau|)^{-2}.
\]
Fourier inversion on the finite measure and \eqref{an:fourier} give
\[
 \left\|\int f\,dM_X\right\|
 =\left\|\frac1{2\pi}\int_\R\widehat f(-\tau)\widehat M_X(\tau)\,d\tau
                                                        \right\|
 \ll_\pi\sqrt x\sum_{n\ge0}\frac{\log(2+n)}{1+n}(1+\delta n)^{-2}
 \ll_\pi\sqrt x\log^2(2x).
\]
For fixed $x$ only a fixed finite set of positive atoms contributes.
Letting $X_n\to\infty$ removes the factors $1-\ell/X_n$ and proves
\eqref{an:powers} for $\pi$. Orthogonal direct sum gives the result
for $U$, since on its invariant subspace the action equals the
identity at every power. Taking traces and applying partial summation
with the weight $y^{-z}/\log y$ gives locally uniform convergence of
the exponent in \eqref{an:euler} on $\Re z>1/2$. Exponentiation
completes the proof.
\end{proof}

\subsection{Visibility for symplectic frames}

\begin{corollary}\label{an:rows}
For $K=\Sp(g)$ and the space of $r$ ordered orthonormal quaternionic
rows, $1\le r\le g$, under (i) of Theorem~\ref{an:main} the estimate
holds for every irreducible of highest weight $\lambda$ with
$\lambda_{2r+1}=0$, indexing by partitions padded by zeros. Thus
$\lceil g/2\rceil$ rows suffice for all representations. A single
row suffices for $\Sp(2)$.
\end{corollary}

\begin{proof}
Here $H=\Sp(g-r)$. Restriction from $\Sp(n)$ to $\Sp(n-1)$ gives
precisely the highest weights $\mu$ with
$\lambda_j\ge\mu_j\ge\lambda_{j+2}$ for $1\le j<n$, by
\cite[Lemma~2.4(1)]{KY} for the complex groups and restriction to
their compact forms. For $r<g$ the first part after $r$ steps is
at least $\lambda_{2r+1}$, and choosing $\mu_j=\lambda_{j+2}$ at
each step attains all lower bounds simultaneously. Thus an $H$-fixed
vector exists exactly in the stated range. For $r=g$ the stabilizer
is trivial. The row coordinates separate points and multiply linearly
under right translation, so Theorem~\ref{an:main} applies.
\end{proof}

For a product of such groups take the product of the stabilizers
and use tensor products. If the product $N$ is an open normal
subgroup of $K$ and $H\subset N$, it suffices that one constituent
of $\pi|_N$ have an $H$-fixed vector. On each sector $Hnu$ for a
fixed representative $u$ of $N\backslash K$, right multiplication
permutes sectors and acts by a fixed right translation in $n$.
The sector indicators and the row coordinates on each sector thus
satisfy the polynomial condition. This argument needs the simultaneous
projections and transport on $H\backslash K$.

For the surface row, \eqref{fr:transport} and \eqref{fr:threshold}
give the shift and the cost of the angular tests, with the band
length and thickness there denoted by $\ell,h$. The use of that
row requires transitivity as in (i). For the complete frame of
Proposition~\ref{ca:action} take $G=\Sp(g)\times\Sigma$ and the
faithful representation given by the ordinary complex representation
and the regular representation of the finite label group.
Proposition~\ref{ca:transport} gives algebraic eigenvalues on the
support at each retained prime, since at fixed $p$ the characteristic
polynomial belongs almost surely to a finite set, a closed condition.
Every label occurs by Chebotarev and the positive weights of the
places above $p$. Thus the change of coordinates in
\S\ref{an:actual} retains the label, and \eqref{an:powers} applies
to every representation of the actual $K$ before identifying its
invariant tensors.
\section{Two Frobenius tori on the same product}\label{gr:selection}

Let $A/\Q$ be the product on which the matrices are read. In applications
we take Weil restrictions, so this product includes every conjugate that
occurs in the descent. We may include the auxiliary CM elliptic curves
of Proposition~\ref{cy:group}, with their conjugates. We assume the
geometric factors belong to the list in \S\ref{cy:section}.
This list is stable under conjugation. Endomorphism algebras and the
unordered multiplicities on differentials transport algebraically.
For types I and II the connected $\ell$-adic monodromy group also
transports, by conjugating a field of definition and the action on
torsion. It is the full symplectic centralizer with homotheties.
By the inclusion in the Mumford--Tate group
\cite[Proposition~2.7]{GrZywina}, and the opposite bound from the
polarization and endomorphisms, equality holds for the conjugate too.

Use the covariant Tate module with arithmetic Frobenius. Its
Frobenius polynomial is the one for geometric Frobenius on $H^1$.

\subsection{The centralizer of the endomorphisms}
Write $D=\End^0_{\Qbar}(A)$ and index the entire geometric isotypic
parts of $A$ by $A_i$. Here $i$ runs through \emph{all} simple isogeny
classes in the product. Put
\[
  D_i=\End^0_{\Qbar}(A_i),\qquad E_i=Z(D_i),\qquad
  n_i^2=[D_i:E_i],\qquad m_i=\frac{2\dim A_i}{n_i[E_i:\Q]}.
\]
In particular $n_i$ already includes the multiplicity of the simple
factor. On the common complex space $V$ of dimension $2\dim A$, write
\begin{equation}\label{gr:blocks}
  V=\bigoplus_{j=(i,\tau)} M_j\otimes W_j,\qquad
  D_{\C}=\prod_j\End(M_j),\qquad
  \dim M_j=n_i,\quad \dim W_j=m_i.
\end{equation}
Here $\tau$ runs over all embeddings of $E_i$. The dimensions follow by
splitting the matrix algebras and using equality of the dimensions at
conjugate embeddings. We write $j^*=(i,\bar\tau)$.

Let $I$ consist of the real embeddings and let $J$ contain one index
from each pair of nonreal embeddings. The polarization gives
\begin{align}
 C=Z_{\Sp(V)}(D_{\C})
    &=\prod_{j\in I}\Sp(W_j)\ \times\prod_{j\in J}\GL(W_j),
       \label{gr:centralizer}\\
 \Delta:C&\longrightarrow(\C^\times)^J,\qquad
       u\longmapsto(\det u_j)_{j\in J},\qquad S=\ker\Delta=C^{\rm der}.
       \label{gr:delta}
\end{align}
Indeed on a real block of type I or II the positive involution on
the real matrix algebra is adjoint to a positive symmetric form.
The alternating form on that block is its tensor product with an
alternating form on $W_j$. On a nonreal pair the polarization pairs
the two spaces perfectly and the action on $W_{j^*}$ is dual to that
on $W_j$. For a CM simple factor $m_i=1$. For the imaginary quadratic
factors of Proposition~\ref{cy:group} it is $3$, $4$ or $5$.
All determinants in \eqref{gr:delta} are taken once on $W_j$.

Fix a finite Galois extension $L/\Q$ containing the fields of
definition of the decomposition and all endomorphisms, the normal
closures of the centers, $\mathrm i$, and any requested finite data.
Write $\Sigma=\Gal(L/\Q)$. At a good prime $v$ split completely in $L$,
choose a place above it. Write $\pi_v$ for the Frobenius endomorphism of
the reduction and $\pi_{v,i}$ for its restriction to the $i$th part in
the isogeny category. There are polynomials
\begin{equation}\label{gr:polynomials}
 P_{v,i}\in\OO_{E_i}[Z],\quad \deg P_{v,i}=m_i,\qquad
 M_{v,i}=\prod_{\tau:E_i\hookrightarrow\C}\tau P_{v,i}\in\Z[Z]
\end{equation}
such that $\tau P_{v,i}$ is the characteristic polynomial on $W_{i,\tau}$
before normalization. In fact, for $e\in E_i$ the rational number
$\Tr(e\pi_{v,i}^a\mid V(A_i))/n_i$ is the sum over $\tau$ of $\tau(e)$
times the corresponding power trace on $W_{i,\tau}$. Rationality and
independence of the auxiliary prime follow from the degree polynomial
of a rational endomorphism of the reduction, after clearing denominators.
The nondegenerate field trace pairing thus recovers one element of $E_i$
for each power trace. Newton's identities give the assertion, with
integrality following from that of the Frobenius roots.

\begin{proposition}\label{gr:primes}
There are distinct arbitrarily large good primes $p,r$ split completely
in $L$, with places chosen above them, having the following properties.
For $v=p,r$, all the roots listed in \eqref{gr:polynomials} with each
$\tau P_{v,i}$ used once are distinct and nonreal. No quotient of two
distinct roots is a root of unity. Each $M_{v,i}$ is irreducible over
$\Q$. Each $\tau P_{p,i}$ is irreducible over $L$ and each
$\tau P_{r,i}$ remains irreducible over
$L_p=L(\text{all roots of the }M_{p,i})$, where $L_p$ denotes this
field throughout the comparison of the two places. In particular,
\begin{equation}\label{gr:fields}
 \Q[\pi_v]=\prod_i E_i[\pi_{v,i}],\qquad
 [E_i[\pi_{v,i}]:E_i]=m_i,\qquad
 [L_p\,\lambda(E_i[\pi_{r,i}]):L_p]=m_i
\end{equation}
for every embedding $\lambda$ into $\C$. Each $E_i[\pi_{v,i}]$ is a CM
field. For every measured matrix $U_v$ at the chosen place satisfying
the local comparison of Proposition~\ref{ca:transport}, the identity component of
the complex Zariski closure of $\langle U_v\rangle$ contains a maximal
torus of the entire product $S$.
\end{proposition}

\begin{proof}
We make one choice with any prescribed finite Galois field $R\supset L$
as coefficient field. Enlarge the \emph{base} to a finite Galois field
$B/\Q$ containing $R$ and the connectedness field for $A$. We use
\cite[\S2.3, Propositions 2.2--2.4]{GrZywina}. Over $B$ the algebraic
monodromy group is connected reductive, its commutant is the geometric
endomorphism algebra after extension of scalars, the Galois image is
open in its local points, and the powers of Frobenius are Zariski
dense in a maximal torus at a density one set of places of $B$.
By Proposition~\ref{cy:group} the derived group over algebraically
closed coefficients is $S$. Removing or adjoining the scalar
similitudes does not change this derived group.

Choose an odd auxiliary prime $q$ split completely in $B$, away from
the ramification of all the $D_i$. Over $\Q_q$ the decomposition
\eqref{gr:blocks} is split and the derived group is the product in
\eqref{gr:delta} with factors $\Sp_{m_i}$ and $\SL_{m_i}$. This follows
over $\Q_q$ by the displayed descriptions of the forms and equality
after scalar extension. We claim that arbitrarily close to the identity
in this product one can make the characteristic polynomial on
\emph{every} $W_j$ irreducible over $\Q_q$.

For $\SL_m$, $m>1$, take a primitive element of the unramified extension
$F/\Q_q$ of degree $m$ and subtract its mean trace to obtain a primitive
element $b$ of trace zero. Multiplication by $\exp(q^t b)$ on $F$ has
determinant one and degree $m$ for $t$ sufficiently large, by the local
logarithm. The inverse transpose has the same irreducibility property.
For $\Sp_{2h}$ take instead the unramified extension $F$ of degree $2h$
with involution $\iota$ of order two. A primitive $b$ exists in its
$(-1)$-eigenspace. Indeed that space has dimension $h$, all proper
subfields have degree at most $h$, and the unique one of degree $h$ is
the fixed field. A finite union of proper subspaces cannot exhaust the
eigenspace. Multiplication by $\exp(q^t b)$ now preserves the
nondegenerate alternating form $(x,y)\mapsto\Tr_{F/\Q_q}(b x\iota(y))$.
Identify this form with the given one. Degree one needs no condition.

By openness the resulting simultaneous choice for large $t$ is in the
Galois image over $B$. Irreducibility persists on an open neighborhood,
for instance by Krasner's lemma. Since the conditions are invariant
under conjugation over $B$, Chebotarev in a finite quotient gives a
positive density of places of $B$ satisfying them. Intersect with the
density one set above and take places of residue degree one, omitting
the finitely many excluded primes. Their rational primes $v$ split
completely in $B$. Via the chosen embedding $R\hookrightarrow\Q_q$
every $\tau P_{v,i}$ is irreducible over $R$.

For the resulting Frobenius torus all weights in the $W_j$ are distinct,
within and across the blocks. Indeed on the derived group they are the
standard symplectic weights, the standard and dual weights of
$\SL_m$ for $m\ge3$, or trivial. The latter belong to the CM lines,
whose characters on the full torus are distinct by the commutant
statement and \eqref{gr:blocks}. A quotient of distinct weights cannot
take a torsion value on a dense generator of a connected torus. Moreover
each root $\alpha$ is paired with $v/\alpha=\bar\alpha$ at a distinct
weight, so no root is real.

The absolute Galois group permutes the embeddings of each $E_i$
transitively, and the subgroup over $R$ acts transitively on the roots
at each embedding. This proves irreducibility of $M_{v,i}$. The
Frobenius is semisimple, so the degrees of these pairwise coprime
polynomials give the first two assertions of \eqref{gr:fields}.
Indeed the image of $\Q[\pi_v]$ in the $i$th factor has dimension
$m_i[E_i:\Q]$, and the algebra generated over $E_i$ has dimension
at most $m_i$ over $E_i$ by \eqref{gr:polynomials}. The Chinese
remainder theorem separates the factors.
On each field complex conjugation at every embedding is
induced by $\pi_{v,i}\mapsto v/\pi_{v,i}$. Its fixed field is totally
real. Taking $R=L$ first and $R=L_p$ next gives the last assertion
of \eqref{gr:fields} as well.

Finally the intersection of the Frobenius torus with $S$ contains a
maximal torus of $S$, since the ambient connected group is the product
of its connected center and $S$. Adjoining a square root $z$ of the
similitude multiplier gives a finite cover of the Frobenius torus.
The closure of the chosen lifted powers surjects onto this torus and
has the full Lie algebra of the cover. On the derived torus directions
the differential of $(g,z)\mapsto z^{-1}g$ is the identity. Thus the
connected closure of the normalized powers still contains a maximal
torus of $S$. The comparison in Proposition~\ref{ca:transport} conjugates by an
element of $C$, which normalizes $S$. This proves the assertion for
$U_v$.
\end{proof}
\section{Two Frobenius graphs and jets at the origin}\label{or:main}

We compare the two places of Proposition~\ref{gr:primes} using the
columns of Proposition~\ref{nf:frame}. Both local calculations will
bound the generic rank of \emph{one} integral map. We can fix the
evaluation at the second place, since its calculation gives a lower
bound for rank. At the first place we need positive measure to control
the loss of rank on reduction.

Put $G=\dim A$, $G_i=\dim A_i$ for the full isotypic summands,
$F_{\nu,i}=E_i[\pi_{\nu,i}]$ and $M_\nu=\prod_i M_{\nu,i}$ in
\eqref{gr:fields}. Write $K$ for the closed group generated by the
supports of the labelled rotations. For $\nu=p,r$ use the sectors
of the specified places over $\nu$, with their conditional evaluation
probabilities. On these sectors the label is trivial and
\[
        \Pi_\nu=T_\omega(\pi_\nu)=\sqrt{\nu}\,U_{\nu,\omega}
\]
commutes with $D$. We often suppress $\omega$. By
Proposition~\ref{nf:coordinates} the matrices act in the same frame,
with the same projections belonging to the centre of $D_\R$.
In particular the polynomials on the individual $W_j$ in
\eqref{gr:blocks} are the ones in \eqref{gr:polynomials}, by
\eqref{nf:mixedtrace} and Newton's identities.

\begin{proposition}\label{or:commutant}
For every evaluation at $r$ in a set of full conditional measure,
almost every evaluation at $p$ gives
\begin{equation}\label{or:joint}
  \End_{\langle U_p,U_r\rangle}V=D_{\C}.
\end{equation}
The exceptional set at $p$ may depend on the evaluation at $r$.
The same pair works on all the $W_j$ and for all positive powers
of the two rotations, with the exponents chosen independently.
In particular
\[
                     \End_{K^\circ}V=D_{\C}.
\]
\end{proposition}

\subsection{A finite list of possible common operators}

There are no intertwiners between different $W_j$ even for $U_p$
alone, by disjointness of their spectra. Suppose $U_p,U_r$ preserve a
common proper nonzero complex subspace of $W_j$. Denote by $P$ the
projection on the entire summand $j$ if $\tau$ is real, and on the
sum of $j$ and $j^*$ otherwise. Denote by $P_i$ the projection
on the whole isotypic summand. Both belong to $D_\R$ and both are
real polynomials in either $\Pi_\nu$ by interpolation on the distinct
roots. We claim there is a quaternionic linear operator $E$,
commuting with $D$ and both rotations, supported on $P$, which is
nonscalar on $W_j$ and satisfies one of
\begin{equation}\label{or:types}
  E^*=E,\quad E^2=P
   \qquad\text{or}\qquad
  E^*=-E,\quad E^2=-P .
\end{equation}

In fact let $B$ be the orthogonal projection onto the common subspace,
repeated on $M_j$ and extended by zero. Write $B'$ for its conjugate
under the antiunitary defining the quaternionic structure on $V$.
This conjugation normalizes $D_\C$, fixes the rotations and sends the
summand $j$ to $j^*$. For nonreal $\tau$ take $E=2(B+B')-P$.
For real $\tau$, if $B+B'$ is nonscalar on $W_j$, take a nontrivial
spectral projection of its restriction to $P$, double it and subtract
$P$. Otherwise $B'=P-B$, since $B'$ is a projection and $B$ has
both eigenvalues on $P$. Now take $E=(B-B')/\mathrm i$.
This proves the claim.

For fixed $U_r$, there are only finitely many such $E$. On each
simple eigenspace in $W_j$ one has a value $1,-1$ or
$\mathrm i,-\mathrm i$, repeated on the entire multiplicity space.
Conjugate roots give conjugate values. Hence $E\in\R[\Pi_r]$.
Fix one candidate and also prescribe the table of its values on
the roots at $p$, respecting conjugation, nonscalarity on $W_j$
and the chosen case of \eqref{or:types}. We will prove that the event $\Omega$ at $p$ on
which this prescription holds has measure zero. This is a Borel
event, since each spectral projection is a polynomial in $\Pi_p$
on the given sector.

\begin{lemma}\label{or:interpolation}
On $\Omega$ one has
\begin{equation}\label{or:table}
 E=P\left(cI+\sum_{a=1}^k b_a f_a(\Pi_p)\right),
 \qquad f_a\in\Z[Z],\quad b_a\in L_p\cap\R,\quad k\ge1 .
\end{equation}
Here $c\in\Q$, $|c|<1$, and the data depend only on the table.
For an embedding $\lambda:F_{r,i}\hookrightarrow\C$ above $\tau$
write $e$ for the value of $E$ on the corresponding root. Then
\[
                       v=(b_1,\ldots,b_k,c-e)
\]
has linearly independent coordinates over $\lambda F_{r,i}$.
\end{lemma}

\begin{proof}
Interpolate at the $m_i$ roots of $\tau P_{p,i}$ by a polynomial of
degree $<m_i$. Averaging the coefficients over $\Gal(L_p/L)$ gives
the constant polynomial $c$ equal to the mean of the prescribed
values, by transitivity and $\mathrm i\in L$. In the first case of
\eqref{or:types} both signs occur, and in the second case the mean is
zero by conjugation. Subtract $c$. The remaining coefficients have
average zero. For real $\tau$ they are real. Otherwise take
$\delta_0\in\tau E_i$ nonzero and purely imaginary and replace each
coefficient $z$ by the two real numbers
\[
                 (z+\bar z)/2,\qquad (z-\bar z)/(2\delta_0).
\]
They still have average zero, since complex conjugation normalizes
$\Gal(L_p/L)$. From the resulting real numbers select a maximal
subset $b_1,\ldots,b_k$ independent over $\tau E_i$.
Expressing the coefficients in
this basis gives polynomials over $\tau E_i$. By \eqref{gr:fields}
their values at $\pi_{p,i}$ can be represented by rational polynomials
in $\pi_p$. Clear denominators, adjusting the $b_a$ by rational
factors. The equality on the conjugate block follows by conjugation.
Nonscalarity gives $k\ge1$.

Since $c-e\in L^\times$, averaging a relation over $\tau E_i$ first
kills its last coefficient, and the others then vanish by the basis
property. Finally $\lambda F_{r,i}$ and $L_p$ are linearly disjoint
over $\tau E_i$ by \eqref{gr:fields}. This preserves the asserted
independence.
\end{proof}

\subsection{An integral isogeny at the second place}

Put $n=k+1$, $d_*=\deg M_r$ and $Q=1-P_i$. Use $n$ ordinary
variables $z=(z_1,\ldots,z_n)$ of type $A$, with $z_n=y$, and set
\[
         F(z)=\sum_{a=1}^k b_a z_a+cy .
\]
For large integers $N$ put $T=N^2$ and take a rational
$t\in[N^{-2\delta},2N^{-2\delta}]$ for a fixed $\delta>0$ chosen below.

\begin{lemma}\label{or:rows}
There is an $n$ by $n$ matrix $\ell$ with entries in $\Z[Z]$,
of degrees $<d_*$ and coefficients $O(N)$, such that
$\ell(\pi_r)$ is an isogeny of $A_r^n$ on the special fibre and
\begin{equation}\label{or:estimate}
 \|\ell(\Pi_r)z\|^2\ll
       T\|P F(z)-Ey\|^2+t\|z\|^2+\sum_{a=1}^n\|Qz_a\|^2 .
\end{equation}
The constant is independent of $N$.
\end{lemma}

\begin{proof}
Put $F_r=F_{r,i}$ and $B_r=\prod_{i'\ne i}M_{r,i'}$.
In the product of $\C^n$ over one embedding from each conjugate
pair of $F_r$, including $\lambda$, take the full lattice
\[
           \Lambda=
      \left(B_r(\pi_{r,i})\Z[\pi_{r,i}]\right)^n .
\]
Let $S_N$ act by $N$ on the complex line $\C v$ at $\lambda$ and by
$N^{-\delta}$ on its orthogonal complement in the entire product.
For the real Euclidean pairing, dual lattice vectors are tuples of
embeddings of $w\in F_r^n$ of bounded denominator, since the pairing
is half the field trace of the Hermitian pairing. Write
$Z_0=\max(1,\max_{\lambda'}\|\lambda'w\|)$.
For a nonzero dual vector the number
$\sum_a v_a\overline{\lambda w_a}$ is nonzero by
Lemma~\ref{or:interpolation}. Clearing a fixed denominator and taking
the norm in a normal field containing $L_p$ and all the roots of
$M_r$, of degree $d_0$, bounds its absolute value below by
$\gg Z_0^{-d_0}$. Each other conjugate is $O(Z_0)$. Thus for
$0<\delta<1/d_0$ we have
\[
     \|S_N w\|\gg\max(N Z_0^{-d_0},N^{-\delta}Z_0)
        \ge N^{(1-d_0\delta)/(1+d_0)}.
\]
For bounded $Z_0$ we have also used discreteness.

For a Euclidean lattice $\mathcal L$ of dimension $a$, Minkowski's
second theorem applied to $\mathcal L$ and its dual gives
$\lambda_a(\mathcal L)\lambda_1(\mathcal L^*)\ll_a1$. Indeed the
covolumes cancel and each product of complementary successive minima
is at least one by the integral pairing. Apply this to
$\mathcal L=S_N^{-1}\Lambda$, whose dual is $S_N\Lambda^*$.
The image under $S_N$ of the unit ball eventually contains a real
basis from $\Lambda$. Among its members we can select $n$ rows
independent over $F_r$, as a proper $F_r$ subspace stays proper
after extension of scalars to $\R$ over $\Q$.

Represent each entry by $B_r$ times an integral polynomial of degree
$<\deg M_{r,i}$. The coefficients are $O(N)$ by the fixed inverse
of the embedding matrix. Add $M_{r,i}(Z)I_n$ and reduce modulo
the monic polynomial $M_r$. The result is invertible in
$M_n(\Q[\pi_r])$ since the new term vanishes on $A_i$ and is a
fixed invertible scalar on every other isotypic part, where the
first matrix vanishes. Clearing the inverse's denominators proves
the isogeny assertion. At $\lambda$ the rows have the form
$\alpha v+O(N^{-\delta})$, $|\alpha|\ll N$. The conjugate rows
give the conjugate estimate. At all other embeddings of $F_r$ the
rows are $O(N^{-\delta})$. Sum these bounds over orthogonal spectral
spaces, with each row acting identically on all copies. This proves
\eqref{or:estimate}.
\end{proof}

\subsection{One width for both places}

We explain how to realize \eqref{or:estimate} by admissible
comparisons of widths. A square $[x]$ uses a row of marks of one
type. A squared norm is the sum of such squares. We distinguish the
marks themselves from their values after substitution in the graph.
Use the orthonormal frame $q=(q_{A,1},\ldots,q_{A,G})$ from $M$ to $A$.
For each $z_a$ introduce $G$ independent elliptic inputs $u_a$,
one for each column. In a width the expression $qu_a$ means the
sum of the $G$ output marks. Put
\[
        U_P=q^{-1}Pq,\qquad U_E=q^{-1}Eq,\qquad U_Q=q^{-1}Qq .
\]
Realize the expressions $U_P F(u)-U_E u_n$ and $U_Q u_a$ on the
elliptic marks by expanding every quaternionic entry in the four
units. Use a separate unit edge with input $w_b$ for every required
term. Its input is to agree with a coordinate $u_{\iota(b)}$ of $u$.
Call the corresponding real combinations of the output marks
$V_0(w)$ and $V_a(w)$. After substitution $w_b=u_{\iota(b)}$ they
give the preceding expressions. The number $l=nG+\#\{b\}$ of
independent elliptic inputs is fixed.

Form the sums of squares
\begin{align*}
 S_1&=\sum_{a=1}^n\|z_a-qu_a\|^2+
       \sum_b\|w_b-u_{\iota(b)}\|^2+\|V_0(w)\|^2,\\
 S_2&=\sum_{a=1}^n\|V_a(w)\|^2 .
\end{align*}
Replacing the real coefficients in the $V$'s by rationals to
accuracy $N^{-2}$ gives $S_{1,N},S_{2,N}$. Let $Z$ denote the
list of ordinary marks $z$ and all the input and output marks of
the tests just described. Use the rational widths
\begin{equation}\label{or:widths}
 L_N=T S_{1,N}+S_{2,N}+t\|Z\|^2,\qquad B_N=C_0 T\|Z\|^2 ,
\end{equation}
where $C_0$ is a fixed integer large enough that $B_N-L_N$ is
positive definite. Write $\mathcal W$ for the neutral tests. At
$z=0$ the first two sums in $S_1$ control all $u,w$ since $q$
is an isometry. Thus the length for the principal block of $L_N$
on the tests alone is $\gg T^l$, by the quaternionic determinant.
At $B_N$ it is $(2C_0T)^l$.

At $r$ adjoin $s=n(d_*-1)$ auxiliary ordinary marks and impose the
fixed graph
\begin{equation}\label{or:rgraph}
          z'_{ab}=\pi_r^b z_a,\qquad 1\le b<d_* .
\end{equation}
Write $\widetilde\ell_j$ for the integral row on $z,z'$ representing
row $j$ of $\ell$ by these powers. Write $D_1\preceq D_2$ when
$D_2-D_1$ is a sum of positive semidefinite forms within each type,
modulo the relations of Lemma~\ref{nf:shift} after adjoining finitely many
forward edges. In this notation
\begin{equation}\label{or:positive}
             \sum_{j=1}^n[\widetilde\ell_j]\preceq C_1 L_N .
\end{equation}
Here $L_N$ is extended by zero to the auxiliary marks.

To verify this, one can use a row zero after substitution in either
slot of a bilinear expression. For a forward edge $b=Ra$ one can
discard $[b]-\nu'[a]$ where $R^*R=\nu'I$. Attach the edge to each
of a finite set of basis rows and to their pairwise sums. Polarization
now gives $(Rx,Ry)\equiv\nu'(x,y)$ for real combinations of the
basis rows. For $R=\Pi_r$ use the powers up through $d_*$, reducing
the last by $M_r$. Since $\Pi_r^*=r\Pi_r^{-1}$, this gives
$(Ux,y)\equiv(x,U^*y)$ for $U\in\R[\Pi_r]$. Consequently different
conjugate pairs of roots are orthogonal in these calculations and
a complex scalar on a pair multiplies a square by its squared modulus.
Thus every step proving \eqref{or:estimate} is a comparison of squares
modulo the allowed relations. It uses the projections on whole pairs.

It remains to control the right side of \eqref{or:estimate}. Write
\begin{align*}
 PF(z)-Ey
 &=PF(z-qu)-E(y-qu_n)+qV_0(w)\\
 &\quad+q\big(U_P F(u)-U_Eu_n-V_0(w)\big).
\end{align*}
The first two terms are bounded using $P^*P=E^*E=P$.
For the other terms use the unit edges and
$\|q x\|^2\preceq G\sum_j\|x_j\|^2$, which follows from the
individual column identities by Cauchy's inequality. The last
parenthesis is a bounded sum of unit images of $w_b-u_{\iota(b)}$.
The same calculation starting with
$Q(z_a-qu_a)+qV_a(w)+q(U_Qu_a-V_a(w))$ controls $Qz_a$.
Real combinations are made after attaching the edges on rational
basis rows. Rounding the coefficients costs at most
$O(TN^{-4})\|Z\|^2\ll t\|Z\|^2$. This proves \eqref{or:positive}
using only Frobenius, the four units and the columns in their
given directions.

At $p$ take the actual graph with $k$ outputs
\begin{equation}\label{or:pgraph}
                   z_a=f_a(\pi_p)y,\qquad 1\le a\le k .
\end{equation}
Use the same symmetric rigidified ample line $\Theta$ on $A$ as in
the measurement and put $\kappa=\chi(A,\Theta)$. At a divisible
level $h$ set $B=h^2$.
A mark $z$ denotes $[h]$ times its original variable. All graph
ideals and all jets below are taken in the original variables.
The normalization on each ordinary axis is $\kappa B^G$. With
thickness $\lfloor dB\rfloor$ in the model, write $\mathcal G_{p,d}$
for the residue graph tensored with $\mathcal W$. At an evaluation
in $\Omega$, Lemma~\ref{nf:thick} and Proposition~\ref{nf:coordinates}
give
\begin{equation}\label{or:small}
 |\mathcal G_{p,d}(L_N)|_\omega
   =\frac{d^{Gk}}{(Gk)!\,\kappa^k}
       \det_{\HH}\Phi_\omega(L_N)
   \ll d^{Gk} T^l t^{G_i} .
\end{equation}
Here $\Phi_\omega$ substitutes the graph and all test edges into
the width. Indeed, in the substituted width subtract from $u_a$
the value $q^{-1}z_a$ and from each $w_b$ the corresponding
coordinate of this value. The change is triangular with diagonal
one. At zero new inputs, $V_0$ vanishes by \eqref{or:table}, and
the $V_a$ vanish for $y\in P_i V$. The terms from rounding are
again $O(t)$ on bounded inputs. Thus in the new coordinates
$u',w',y$ the width is bounded above by a constant times
\[
 T(\|u'\|^2+\|w'\|^2)+t\|P_i y\|^2+\|Qy\|^2 .
\]
The quaternionic rank of $P_i$ is $G_i$, proving the stated exponent.

\subsection{One global map and its rank at the first place}

Fix a small rational $\epsilon>0$, independent of $N$, to be
specified below. Let $\mathcal V$ be the ordinary section functor
on $n$ axes together with $\mathcal W$. On a fixed sufficiently
divisible level choose generating sections $\xi_1,\dots,\xi_a$
of $B_N-L_N$. One can take $a$ at most one plus the dimension of
the product of the varieties carrying the marks, by taking general
sections of a very ample line. This bound is independent of $N$.
Choose them to generate also on the two models at $p$ and $r$.
Indeed on a high common level the ample difference has generating
sections on both geometric special fibres and their lifts are
unobstructed by ample vanishing. Choose tuples without common
zero over sufficiently large finite residue extensions, then
lift by unramified extension and approximation at the two places.
Generation is open and is preserved by pullback along the tower.
Make these choices for fixed $N$ before taking the tower limit. Use on each ordinary axis
the Taylor coefficient space $\mathcal J$ of total orders
$<\epsilon B$ at the origin in the original variable. It has length
$j_0=\epsilon^G/(G!\kappa)$ by counting monomials. Write $R_N$ for
the length of the generic image of the joint map
\begin{equation}\label{or:arrow}
 \mathcal U_N:\mathcal V(L_N)
   \xrightarrow{(\xi_j)}\mathcal V(B_N)^{\oplus a}
   \longrightarrow
    \left(\mathcal W(B_N)\otimes\mathcal J^{\otimes n}\right)^{\oplus a}.
\end{equation}
The second arrow takes jets only on the ordinary axes. On a test
factor a width in parentheses denotes its principal block.

We give the degree estimate for this choice of target. Use the
coordinate comparison for a fixed ample line in \cite[\S A.2]{WT}.
There the two directions of the comparison cost $O(\log^2(B+2))$
in logarithmic norm for fixed $N$, and one can work in model bases
at the two good primes. The line on an ordinary axis at $B_N$ is
$\Theta^{C_0TB}$.
Use parameters and a frame respecting the rigidification at the origin.
At the archimedean places take a polydisc of radius $c_*/T$.
The logarithm of the norm of the frame for this power varies by
$O(B)$ there, since the original smooth metric has bounded first
derivatives near the origin. Cauchy's inequality up to order
$\epsilon B$ costs $O_\epsilon(B\log(2T))$ in logarithmic norm.
At good finite places use the integral parameters on the formal
unit ball. At each remaining finite place a fixed smaller ball
suffices. Indeed the quotient of the pullback frame under $[2]$
by the fourth power frame is a unit of absolute value one near the
origin. Choose a ball preserved by $[2]$ and iterate the metric
identity. Boundedness of the logarithm on the ball forces the frame
norm to be one there. Coefficient extraction costs $O_\epsilon(B)$
at these places. Polynomial factors in the number of coefficients
give $o(B)$ in logarithmic norm.

Thus one can use a direct sum of coefficient lines with nonnegative
degree, with the model bases at $p,r$, enlarging the target unit balls
at the other places by the preceding bounds. Multiplication by each
fixed tower section costs $o(B)$, as its norm under pullback is
bounded for fixed $N$. Fixed denominators likewise disappear after
division by $B$. The ordinary model comparison gives the integral
arrow \eqref{or:arrow}, with neutral source. Its target has all
quotients of nonnegative degree and total degree
\begin{equation}\label{or:cost}
                            \ll T^l\log(2T),
\end{equation}
since $\mathcal W(B_N)$ is neutral of length $(2C_0T)^l$.
The integer rows at $r$ enter only in the local calculation below.

\begin{lemma}\label{or:upper}
If $\eta=\Pr_p(\Omega)>0$, measured in the original evaluation
probability, then for $H>0$ and $d=H+(n+1)\epsilon$,
\[
            \frac{R_N}{T^l}
       \ll d^{Gk}t^{G_i}+\frac{\log(2T)}{\eta H\log p}.
\]
\end{lemma}

\begin{proof}
Let $I$ be the ideal of \eqref{or:pgraph} in the model, including
the uniformizer. Near the origin write $\mathfrak m_a$ for the
ideal of the zero section on the $a$th original axis. As the graph
passes through the origin,
\begin{equation}\label{or:factor}
 I^{\lfloor dB\rfloor}
  \subset (p,\mathfrak m_1,\ldots,\mathfrak m_n)^{\lfloor dB\rfloor}
  \subset (p^{\lfloor HB\rfloor},
            \mathfrak m_1^{\epsilon B},\ldots,\mathfrak m_n^{\epsilon B})
\end{equation}
at sufficiently divisible levels. Hence on the entire interval of
duration $H\log p$ the jet map at $B_N$ factors through restriction
to the graph modulo $(I^{\lfloor dB\rfloor},p^{\lfloor HB\rfloor})$.
By naturality the joint map first restricts at $L_N$, then multiplies
by the $\xi_j$ on this graph.

Here are the details for this passage to a mixed width and a positive
duration. Start at separated positive diagonal widths. The line
restricts to an ample line on the reduced graph since the free axis
already has positive width. The graph in the special fibre has trivial
normal bundle of rank $Gk$, by the difference maps in
\eqref{or:pgraph}. The uniformizer and normal parameters are part
of a regular system of parameters. Thus
$(I^a:p^b)=I^{(a-b)_+}$. Filtering first by $p$ and then by normal
order gives copies of the ample restricted line. All higher
cohomology vanishes, including for the successive differences
when thickness is decreased. In particular the restriction maps,
the surjections decreasing thickness and the short exact sequences
splitting a duration are natural for the section action. Tensor with
the same tests and use Lemma~\ref{nf:extensionlemma} to extend the
diagrams to the positive widths in \eqref{or:widths}. This is the
naturality used in \eqref{or:factor}.

Let $F_\omega(d,H)$ be the resulting local length at $L_N$. The
colon identity and invariance under interval shifts give
\[
 F_\omega(d,H)=F_\omega(d,H')+
             F_\omega(d-H',H-H')\qquad(0<H'<H).
\]
It is nondecreasing in each argument. Floors change the normalized
length by zero, as a single layer has relative order $O(1/B)$
at fixed parameters. Subdivision into intervals with
$h'\log p=2^{-j}$ and a possible final shorter interval gives
$F_\omega(d,H)\le\lceil H/h'\rceil F_\omega(d,h')$. By
\cite[Lemma~9.21, \oasource{901}{901}{lines~44836--44840}]{OA},
\[
 \lim_{j\to\infty}\frac{F_\omega(d,h')}{h'\log p}
     =|\mathcal G_{p,d}(L_N)|_\omega .
\]
Indeed, at high diagonal widths these are the reductions of the
same model module modulo $I^{\lfloor dB\rfloor}$ on the shrinking
intervals, as in Lemma~\ref{nf:thick}. A fixed presentation as a kernel
between finite sums of high diagonal lines computes the value at
$L_N$ throughout, so the residue rule for kernels and tensor products
applies. This limit is taken at fixed $N,d,H$ and fixed evaluation.
Consequently
\[
     |\im\mathcal U_N[-H\log p,0]|_\omega
            \le H\log p\,|\mathcal G_{p,d}(L_N)|_\omega .
\]

The local image lies in the specialization of its saturated generic
image. Hence the integrand below is nonnegative. The kernel has
nonpositive degree and the saturated image has degree at most
\eqref{or:cost}. By the loss inequality and the mean formula
\cite[Lemma~5.24, (5.7), p.~496, and Theorem~6.66, p.~589]{OA},
\[
 \int_\Omega
    \left(H\log p\,R_N-|\im\mathcal U_N[-H\log p,0]|_\omega\right)
         \dd\Pr_p(\omega)\ll T^l\log(2T).
\]
Insert \eqref{or:small} and divide by $\eta H(\log p)T^l$.
\end{proof}

\subsection{A lower bound from the second place}

\begin{lemma}\label{or:lower}
For a sufficiently small fixed rational $\epsilon>0$ the map
\eqref{or:arrow} satisfies $R_N\gg T^l$ for all sufficiently large
$N$, with the implied constant independent of $N$.
\end{lemma}

\begin{proof}
Use \eqref{or:rgraph} in the original variables at the fixed evaluation
over $r$. For each input $z_a$ group its $d_*-1$ outputs into one
block of normal dimension $c_*=G(d_*-1)$ and model ideal $I_{r,a}$.
In the notation of Lemma~\ref{nf:thick} we use
\[
       I_r=\sum_a I_{r,a},\qquad
       \mathfrak a_u=\sum_a I_{r,a}^{\lfloor uB\rfloor},
             \qquad 0<nu<\epsilon .
\]
We choose $u$ for each $N$. Denote the residue section functor of
the quotient by $\mathfrak a_u$ by
$\mathcal V_u$. For a constant $C_4$ depending only on the fixed
graph and polarization, give every auxiliary axis width $c'=C_4u$.
Add $c'\sum_{a,b}[z'_{ab}]$ to $L_N,B_N$ to obtain $L'_N,B'_N$.

\smallskip
\noindent\emph{Cutting down to a finite scheme.}
Choose $G$ sections of $\Theta^{l_0}$ through the origin with finite
common zero scheme on the special fibre, taking a fixed sufficiently
high power. General hyperplanes through the origin in an embedding
suffice after a finite unramified extension. Lift them through the
zero section of the model by vanishing for a high twist of its ideal.
The lifts can be taken with algebraic coefficients, by lifting the
residue coordinates in a model basis.
Pull all $G$ sections back along each of the $n$ integral rows
$\widetilde\ell_j$ on the original variables and raise them to the power
$(n+2)\epsilon B$. These are local multiplication maps, integral on
the model and commuting with fixed section maps at every level.
The shifts in their Koszul complex subtract widths
\begin{equation}\label{or:shifts}
             D_J=(n+2)\epsilon l_0
                    \sum_{j=1}^n k_j(J)[\widetilde\ell_j],
        \qquad 0\le k_j(J)\le G .
\end{equation}
By \eqref{or:positive} choose $\epsilon$ so small that
$D_J\preceq L_N/2$ for every term and all sufficiently large $N$.
Thus $L'_N-D_J$ has a strict reserve
$L_N/2+c'\sum_{a,b}[z'_{ab}]$ in the criterion of Lemma~\ref{nf:shift}.
The auxiliary forward edges certifying this inequality are used only
to extend the section action.

On the reduced graph the common zero scheme is finite by
Lemma~\ref{or:rows}. At every common zero the $Gn$ equations are
a system of parameters in the regular local ring of the graph,
so even with the indicated powers they form a regular sequence.
The normal filtration and the uniformizer filtration give exactness
of the Koszul resolution on the thickening. At sufficiently large
diagonal widths all its terms have vanishing higher cohomology.
The bound for these widths can depend on $N$. Denote the last
quotient by $\mathcal R$ and the further quotient on the thickening
obtained by imposing the $n$ ordinary origin jets by $\mathcal P_0$.
The map $\mathcal R\to\mathcal P_0$ exists since the multipliers
belong locally at the origin to
\[
 (I_r,\mathfrak m_1,\ldots,\mathfrak m_n)^{(n+2)\epsilon B}
   \ \subset\
 \mathfrak a_u+\sum_{a=1}^n\mathfrak m_a^{\epsilon B}.
\]
The jets have no support elsewhere.

\smallskip
\noindent\emph{The actual residue quotient.}
We verify that the preceding exact sequences give the claimed
residue maps and lengths. In the completed local ring at a common
zero, let $t_1,\ldots,t_{Gs}$ be lifts of normal parameters for
the graph and let $\OO$ be the unramified coefficient ring, enlarged
to make the points rational. First divide the ambient model ring by
the $Gn$ multipliers. The result is finite free over
$\mathcal B=\OO[[t_1,\ldots,t_{Gs}]]$. Indeed the special quotient
modulo $(r,t_1,\ldots,t_{Gs})$ is finite, and lifts of a basis
generate by completeness. The multipliers together with these base
parameters are a system of parameters in a regular local ring.
They form a regular sequence in any order, so the finite module has
full depth over the regular ring $\mathcal B$ and is free.

Now truncate $\mathcal B$ by the sum of the $\lfloor uB\rfloor$th
powers of the ideals generated by $r$ and the normal parameters
of each individual block. The last Koszul quotient is free over the resulting
Artin ring. At the origin we can take the parameters on the original
free axes together with the normal parameters as coordinates. Thus
$\mathcal P_0$ is free over the same Artin ring with basis the monomials
of degree $<\epsilon B$ on each free axis. The surjection splits as
a module map over this ring and its kernel is free as well. We use
the splitting only to count elementary divisors. For a monomial in
the $Gs$ normal parameters let $j$ be the maximum of its $n$ block
degrees. If $j<\lfloor uB\rfloor$ it contributes an elementary
divisor of exponent $\lfloor uB\rfloor-j$. The fraction
of exponents $\le bB$ is $O_u(b+1/B)$. Thus the residue construction
of Lemma~\ref{nf:thick} applies to the three terms and their natural maps.
In particular it gives
\begin{equation}\label{or:zero}
                  |\mathcal P_0|
                  =\frac{u^{Gs}}{(c_*!)^n\,\kappa^s}\,j_0^n .
\end{equation}
For the Koszul complex itself, exactness modulo $r$ follows by
the same regular sequence on each normal layer. The maps form a
complex in the residue category and their ranks are at least their
normalized ranks modulo $r$. The term lengths are the normalized
dimensions modulo $r$, giving exactness there as well.

The finite ordinary quotients and the kernel have all the generating
Koszul sequences. Their lengths after adjoining $\mathcal W$ at a
positive mixed width depend only on its test block. To see this, on
separated widths use the finite support and the external product
formula, first on a high diagonal tail and then by the Euler
polynomial. On a positive mixed width increase the ordinary block
by $xI$ for $x\ge0$. A separated width with test block increased
by $\alpha I$ and ordinary block sufficiently large dominates it,
for any rational $\alpha>0$, by the Schur complement. Hence by
Lemma~\ref{nf:positive} the polynomial in $x$ is bounded and
nonnegative on the positive half line and is constant. For $x$ large
the analogous separated lower bound with the test block decreased
by $\alpha I$ also holds. Let $\alpha\downarrow0$.

Apply the shifted complex argument of Lemma~\ref{nf:shift} to the
Koszul resolution tensored with $\mathcal W$ and to the surjection
onto $\mathcal P_0$ with its kernel. For the finite terms the
augmentation in that argument is exact by their generating Koszul
sequences at all forward translates, as just verified. The other
terms satisfy \eqref{nf:admissible}. The differentials are given on the
high diagonal tail by the natural model maps. For each fixed $N,u$
the row powers varying with the level commute with every fixed
tower section, which is the naturality needed in that assertion.
The reserves in \eqref{or:shifts} and positivity for the finite
quotients therefore give
\begin{equation}\label{or:finite}
 \begin{split}
 (\mathcal V_u\boxtimes\mathcal W)(L'_N)
    &\twoheadrightarrow(\mathcal P_0\boxtimes\mathcal W)(L'_N),\\
 |(\mathcal P_0\boxtimes\mathcal W)(L'_N)|
    &\gg u^{Gs} T^l .
 \end{split}
\end{equation}
The last bound uses \eqref{or:zero} and the test block estimate
following \eqref{or:widths}.

\smallskip
\noindent\emph{Returning to the ordinary source.}
We need a surjection onto the \emph{first} term of \eqref{or:finite}
at the indicated width. The cost of imposing the fixed graph is
linear in $u$, with constant independent of the rows of $\ell$.
Indeed, for a reduced graph ideal $\mathcal I$ in one block and
product polarization $H_0$ on that block, choose $b$ so that
$\mathcal I(bH_0)$ is generated by sections. The graded resolutions
in the proof of Lemma~\ref{nf:thick} subtract at most $bm+O(1)$
copies of $H_0$ in degree $m$. Their external product handles the
sum of the block ideals at all degrees $m\le\lfloor uB\rfloor$
arising in the uniformizer filtration. Thus any starting diagonal
coefficients exceeding $bu$ by a fixed positive amount suffice for
the surjection. Its kernel has all the generating Koszul sequences
by termwise exactness on these widths and their forward translates.

Fix an integer $C_4>4b+4$, then choose rational $u$ with
$0<nu<\epsilon$ and $C_4u<t/4$. Start at ordinary widths $t/2$
on the original axes and $c'/2$ on the auxiliary axes. Both exceed
$bu$. The difference up to $L'_N$ still permits a small positive
diagonal on the tests followed by a positive definite increment.
Thus external product with the tests and positive completion in
Lemma~\ref{nf:extensionlemma} give a surjection
\[
    \mathcal V(L_N)\otimes\mathcal H_{\rm aux}(c')
             \twoheadrightarrow
                    (\mathcal V_u\boxtimes\mathcal W)(L'_N),
       \qquad |\mathcal H_{\rm aux}(c')|=(C_4u)^{Gs},
\]
where we have restricted the source to the residue category at $r$.

Pull back the same sections $\xi_j$ to the additional axes. Their
joint multiplication on the target of \eqref{or:finite} is injective
into the sum of the corresponding values at $B'_N$, since the
generators give a subbundle inclusion and the extension is left
exact. At $B'_N$ the ordinary variables and
the tests separate. Each composite first takes the ordinary jets
on the $n$ axes and then imposes the auxiliary graph truncation.
Indeed this factorization is the quotient by the sum of the two
ideals. It commutes with multiplication by $\xi_j$ by naturality,
first on the diagonal tail and then by the common extension.
Hence the composite factors through the residue image of
\eqref{or:arrow} tensored with $\mathcal H_{\rm aux}(c')$.
That image has length at most $R_N$ by specialization through the
saturated image. We conclude that
\[
                     u^{Gs}T^l\ll (C_4u)^{Gs}R_N .
\]
Cancelling $u^{Gs}$ gives the required bound, even though $u$
was allowed to depend on $N$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{or:commutant}]
Fix an evaluation over $r$ with the local comparisons above and fix
one of its candidates $E$ and a table at $p$. If $\eta>0$, then
Lemmas~\ref{or:upper} and \ref{or:lower} applied to the same
\eqref{or:arrow} give
\[
       0<c_1\le \frac{R_N}{T^l}
         \ll (H+(n+1)\epsilon)^{Gk}N^{-2\delta G_i}
                    +\frac{\log(2T)}{\eta H\log p}.
\]
Take $H=N^{\delta G_i/(Gk)}$ and let $N$ tend to infinity. Both
terms tend to zero. Thus every such event is null. The fixed sector
has positive mass, so the events are also conditionally null.

There are finitely many tables, candidates and blocks. All the tests
needed for a fixed comparison can be made on the given evaluation
spaces. More explicitly, the powers of Frobenius used in the graphs
are bounded in number and the widths, ordinary rows and tower
sections used for the arrows have rational or algebraic data.
The real coefficients in the proofs of positivity are identities
after substitution. Only their rational approximations occur in
\eqref{or:widths}. At each integer $N$ fix these approximations
first, take the auxiliary thickness $u_N$ rational in the
permitted range, and use the displayed choice of $H$ only on
this sequence. Thus one may retain the countable family of
actual diagrams on a common set of full measure, including when
the candidate at $r$ varies. In a strong extension the old diagram
still reads the same $U_\nu$ on each lift, and the evaluation
probabilities push forward by \cite[Theorem~6.66]{OA}. The bad pairs
are detected just by the rank of the two simultaneous commutation
equations on $\End_{\C}V$. Thus the conclusion for the measured
matrices also descends to their original laws. No joint law at
different primes is required.

It follows that for almost every such $p$ evaluation the two
rotations act irreducibly on each $W_j$. This is automatic on
a line. Disjointness of the spectra on distinct $W_j$ and Schur's
lemma give \eqref{or:joint}. Every positive power of either rotation
has exactly its original eigenspaces by Proposition~\ref{gr:primes}.
Thus taking powers preserves the joint commutant. The rotations can
be chosen in their supports, and the compact matrix group $K$ has
finitely many components. Taking powers into $K^\circ$ gives
$\End_{K^\circ}V\subset D_\C$. Conversely the label on $K^\circ$
is trivial, so it acts trivially on $D$ by conjugation.
\end{proof}

\begin{remark}\label{or:smallrank}
For a simple surface with geometric endomorphism ring $\Z$ the two
conjugate pairs of roots give two nonscalar self-adjoint sign choices
and four choices of complex structure at $r$. For a simple threefold
with that ring the counts are six and eight. In both cases $P=P_i=1$
when the variety is taken alone. For a real block of size $m_i=2h_i$
one can take $k\le h_i-1$ in the self-adjoint case and $k\le h_i$
in the skew-adjoint case. Indeed after subtracting the mean in
Lemma~\ref{or:interpolation}, the element in
$F_{p,i}\otimes_{E_i,\tau}\R$ belongs to the trace zero part of the
fixed subspace of conjugation, or to the negative eigenspace,
respectively. These spaces have the stated dimensions over $E_i$.
Expanding in an $E_i$ basis before choosing the $b_a$ gives the
bounds. In a product one uses the same two sectors for all these
choices and for the complex blocks. The ordinary axes carry the
entire product throughout.
\end{remark}

\section{Determinants and the averages on finite components}\label{gr:section}

Retain the product, the labels $\Sigma$ and the groups $C,S$ of
\S\ref{gr:selection}. Recall from \S\ref{tr:comparison} that the
kernel of the label on $\mathcal N$ is $C$. Let $K$ be the closed
compact group generated by the supports of the measured pairs
$(U_p,a)$, as in Theorem~\ref{an:main}(ii). Let $\mathcal G$ be the
complex Zariski closure of the pairs
\begin{equation}\label{gr:galois}
  (z^{-1}\rho_\ell(\sigma),\sigma|_L),\qquad
  \sigma\in\Gal(\Qbar/\Q),\qquad z^2=\chi_\ell(\sigma),
\end{equation}
where $\rho_\ell$ acts on the Tate module over $\Q_\ell$ and
$\chi_\ell$ is the cyclotomic character. Use both choices of $z$ and
the common symplectic identification after passage to complex
coefficients. In even degree $2c$ the scalar is exactly the twist by
$c$. Both groups lie in $\mathcal N$ and map onto $\Sigma$, by the
local comparison in Proposition~\ref{ca:transport}, the positive mass of the
places over a retained prime, and Chebotarev. Put
\[
         N=\ker(K\to\Sigma),\qquad
         H=\ker(\mathcal G\to\Sigma).
\]
The use of $H$ allows finite components even over the field of
definition of the endomorphisms.

\begin{lemma}\label{gr:derived}
The complex Zariski closure of $K^\circ$ contains $S$.
\end{lemma}
\begin{proof}
Write $P$ for that closure. It is connected and contained in $C$.
Every element of $K$ has a positive power in $K^\circ$, since a
compact matrix group has finitely many components. Thus
Proposition~\ref{gr:primes} gives a maximal torus $T_S$ of $S$
inside $P$. By Proposition~\ref{or:commutant} we have $\End_{K^\circ}V=D_{\C}$.
Taking a matrix corner in \eqref{gr:blocks} and using complete
reducibility for the compact group, we find that each $W_j$ is
irreducible under $P$.

Under $T_S$ the nonzero weight spaces of $\Lie C$ are the individual
root spaces of the factors of $S$, each of dimension one. Hence
$\Lie P$ contains every such space on which it has a nonzero
projection. Fix one standard module of dimension greater than one.
Make a directed graph on its weights with an edge $\mu\to\nu$
if the root space of $\nu-\mu$ in $\Lie P$ carries the $\mu$-line
nontrivially to the $\nu$-line. The reachable set from any vertex
spans an invariant subspace, since the zero weight part acts
diagonally. Connectedness of $P$ and irreducibility give a directed
path between every ordered pair.

In the standard modules here, the difference of any two distinct
weights is a root. For the symplectic group the weights are
$\pm e_i$, with the opposite pair giving the long root $\pm2e_i$.
For the special linear group the differences are $e_i-e_j$.
Along a path without repeated vertices, every partial sum of
successive differences is therefore a root. The bracket of two
root spaces whose roots sum to a root is the whole root space of
the sum. Taking successive brackets gives every root space of this
factor, supported on the factor alone. Together with $\Lie T_S$
these spaces give $\Lie S\subseteq\Lie P$, proving the lemma.
\end{proof}

\begin{proposition}\label{gr:kernel}
We have $\overline N^{\,\mathrm{Zar}}=H$ in $C$.
\end{proposition}
\begin{proof}
Both subgroups contain $S$, by Lemma~\ref{gr:derived} and
Proposition~\ref{cy:group}. Passing to finite index and normalizing
by a scalar leave the connected derived group unchanged. Thus each
subgroup is the full inverse image of its determinant image under
\eqref{gr:delta}. Closed algebraic subgroups of $(\C^\times)^J$,
including disconnected ones, are determined by the characters
trivial on them. Indeed distinct restricted characters are linearly
independent as functions on a group, so one can group the monomials
in each vanishing Laurent polynomial by equal restrictions.

For $b\in\Z^J$ put
\[
    \theta_b(u)=\prod_{j=(i,\tau)\in J}(\det u_j)^{b_j},\qquad
    w(b)=\sum_{j=(i,\tau)\in J}m_i b_j .
\]
Triviality of $\theta_b$ on $N$ is equivalent to triviality on the
supports at the retained primes split completely in $L$, even after
deleting a fixed finite set. For the nontrivial implication, extend
$|\theta_b-1|^2$ on $N$ by zero on the other labels. This continuous
function on $K$ is a sum of matrix coefficients. Indeed use the
determinants on the fixed corners of \eqref{gr:blocks}, their complex
conjugates for negative powers on the unitary matrices, and the
indicator of the identity label. By \eqref{an:powers} its weighted
prime average tends to its Haar average. The terms with exponent at
least two contribute $O(\sqrt{x}\log^2(2x))$ before division by $x$.
If the function vanishes on the indicated supports, its integral
is zero, hence it vanishes everywhere.

Consequently, if $\theta_b$ is trivial on $N$, comparison at every
such split prime $p\ne\ell$, at every place over it, gives
\begin{equation}\label{gr:characters}
   \prod_{j=(i,\tau)\in J}
      \big((-1)^{m_i}\tau P_{p,i}(0)\big)^{b_j}=p^{w(b)/2}.
\end{equation}
The left side belongs to $L$. Odd $w(b)$ would put $\sqrt p$ in
$L$ for infinitely many distinct primes, which is impossible.
For even $w(b)$ the corresponding product of unnormalized
$\ell$-adic determinants times $\chi_\ell^{-w(b)/2}$ is a continuous
character on $\Gal(\Qbar/L)$. It is trivial by Chebotarev. More
explicitly, in any finite quotient coming from a Galois extension
of $\Q$ containing $L$, each element over the identity of $L$ is
represented by a Frobenius at a suitable place over a split prime.
The choice of place in \eqref{gr:characters} gives the specified
element and hence density in $\Gal(\Qbar/L)$. This proves triviality
on $H$, since both square roots now give the same character and the
identity label is open and closed. Conversely a character trivial on
$H$ is trivial at the split primes by the local comparison, hence on
$N$ by the Haar argument. This proves the proposition.
\end{proof}

In particular the calculation allows repeated imaginary quadratic
fields. On the connected group of \eqref{cy:fibre}, if two chosen
determinants are $\lambda^{a_i}$ and $\lambda^{a_j}$ for the same
CM line, then their powers of exponents $a_j$ and $a_i$ agree.
They can also satisfy relations with characters of other CM factors.
Equation~\eqref{gr:characters} tests all these relations on the
\emph{whole} kernel of the label, including any finite characters.
One can keep every auxiliary CM curve in the product and take the
image on the desired summands afterwards. In particular forgetting a
curve projects the joint determinant group.

\begin{theorem}\label{gr:comparison}
Let $\Sigma'\le\Sigma$ and let $W$ be a finite dimensional algebraic
representation of the inverse image of $\Sigma'$ in $\mathcal N$.
For $a\in\Sigma'$ choose $k_a\in K$ and $g_a\in\mathcal G$ with
label $a$. With probability Haar measure on $N$ we have
\begin{equation}\label{gr:branch}
 \int_N\Tr(nk_a\mid W)\,\dd n
       =\Tr(g_a\mid W^H).
\end{equation}
The right side is the average over the fibre of $a$ in any
compact form of $\mathcal G$ meeting every
component. In particular, for the inverse images $K'$ and
$\mathcal G'$ of $\Sigma'$,
\[
                        \dim W^{K'}=\dim W^{\mathcal G'} .
\]
\end{theorem}
\begin{proof}
By Proposition~\ref{gr:kernel} the spaces $W^N$ and $W^H$ coincide.
The subgroup $H$ is normal in $C$, since it contains $C^{\rm der}$.
Thus $C$ preserves this common space. Both label kernels act trivially
there, so the two actions on it factor through $\Sigma'$.

For each $a$ choose a retained prime and place giving that label.
The measured pair and the normalized Tate pair there are conjugate
by an element of $C$ by Proposition~\ref{ca:transport}. The conjugator preserves
$W^H$, so their traces on it coincide. These traces depend only on
$a$ in the respective actions. Integrating over $N$ inserts the
projection onto $W^N$, proving \eqref{gr:branch}. The same projection
argument in a compact form uses the Zariski density of its label
kernel in $H$. Finally average over $\Sigma'$. The proof allows a
different conjugator at each label, including labels that permute
the simple classes, their embeddings or their multiplicity spaces.
\end{proof}

To distinguish all connected components one may include the
connectedness field of $A$ in $L$ at the outset. In that case
$H$ is connected. Indeed the ordinary monodromy group over $L$
is the product of the homotheties with the connected group of
Proposition~\ref{cy:group}. The latter contains $-1$ by the Hodge
circle, so dividing by either square root of the multiplier
gives precisely this connected group after taking Zariski closure.
\section{From one rational prime to the original field}
\label{ds:section}

We now use the comparison on components. The only projectors needed
for descent are the ones selecting a factor of a Weil restriction.
Their conjugates explain both the residue degrees and the occurrence
of the original field in the pole formula.

\subsection{A trace computation}

Let $K$ be a compact group and $K'$ an open subgroup. For a
finite dimensional representation $W$ of $K'$ write
$I=\Ind_{K'}^K W$. Use the left action on the cosets $K/K'$.
For $y\in K$ and a cycle $\mathcal O$ of $y$ on this set choose
$xK'\in\mathcal O$, put $f_\mathcal O=|\mathcal O|$ and set
$y_\mathcal O=x^{-1}y^{f_\mathcal O}x$. Then
\begin{equation}\label{ds:trace}
 \Tr I(y^a)=
   \sum_{\substack{\mathcal O\\ f_\mathcal O\mid a}}
       f_\mathcal O\Tr W(y_\mathcal O^{\,a/f_\mathcal O})
             \qquad(a\ge1).
\end{equation}
Indeed, take representatives $x,yx,\ldots,y^{f_\mathcal O-1}x$
on this cycle. The induced action sends each summand identically
to the next, except for the last map, which is $W(y_\mathcal O)$.
A power has a diagonal block only when it returns to the starting
summand. In that case every block is the same power of the return
map. Changing the first lift conjugates that map within $W(K')$.

\subsection{Descent of the measured representation}
\label{ds:measure}

Let $k$ be the field on which we want to count primes, $X/k$ an
abelian variety as in Theorem~\ref{in:main}, and $n\ge1$. We can
replace $k$ by any finite extension at the start. If $\dim X=0$,
the sole nonzero degree is zero and one may compute it on an
auxiliary elliptic curve over $k$. Suppose $\dim X>0$. Apply the
construction to
\[
                  A=\Res_{k/\Q}X.
\]
A polarization over $k$ induces the product polarization over $\Q$.
Enlarge the normal field $L$ in Section~\ref{tr:comparison} to
contain all the embeddings of $k$, all finite data needed in
Section~\ref{gr:selection}, and a field killing the finite
representation $\tau$ of $\Gamma_k$. Here $\Gamma_k=\Gal(\Qbar/k)$.
Put $\Sigma'=\Gal(L/k)$. Use $K',\mathcal G'$ as in
Theorem~\ref{gr:comparison} for this subgroup.

Let $e_0\in D$ be the projector of $A_{\Qbar}$ onto the copy of
$X$ belonging to the given embedding of $k$. It is fixed by
$\Sigma'$, so the following is an algebraic representation of the
whole inverse image of $\Sigma'$ in $\mathcal N$:
\begin{equation}\label{ds:W}
             W=\bigwedge\nolimits^r((e_0V)^{\oplus n})
                                     \otimes\tau^\vee.
\end{equation}
Use the finite label for the last factor. The dual there converts
arithmetic Frobenius to geometric Frobenius. Indeed, on the first
cohomology the action of geometric Frobenius is the transpose of
arithmetic Frobenius on the covariant Tate module. Exterior powers,
direct sums and tensor products preserve this trace identity on
all powers. On the Galois side in even degree $2c$, the normalized
representation in \eqref{ds:W} is the dual of
$H^{2c}(X^n)(c)\otimes\tau$ after extension of scalars. In odd
degree the two choices of square root in \eqref{gr:galois} differ
by a sign on $W$. Thus by semisimplicity and
Theorem~\ref{gr:comparison},
\begin{equation}\label{ds:fixed}
                   \dim W^{K'}=\dim W^{\mathcal G'}
                                =e_{r,\tau}.
\end{equation}

Apply \eqref{an:powers} to the induction of the orthogonal
complement of $W^{K'}$ in $W$. This induction has no fixed vector,
since an invariant section is determined by its value on the
identity coset and that value must be $K'$-invariant. All norms
here are for invariant Hermitian metrics. We identify the trace of
its $a$-th power before averaging at $p$.

Let $w$ be the selected place above $p$ and let $\sigma$ be
its arithmetic Frobenius on $L$. The cosets are identified with
$\Sigma/\Sigma'$. The $\sigma$-orbit of $x\Sigma'$ gives
$v=(x^{-1}w)|_k$ and has length $f_v=[\kappa(v):\F_p]$ at the
unramified primes. Indeed, the decomposition group of $w$ is
cyclic with generator $\sigma$, and the intersection with
$x\Sigma' x^{-1}$ is the decomposition group over $v$. Every $v$
above $p$ occurs once. By Proposition~\ref{ca:transport}, the power
$y^{f_v}$ on the $x$-copy has the same power traces as the true
normalized return. Indeed write $y=cT_wc^{-1}$ in the labelled
group, with $c\in C$. If $k_x\in K$ and $g_x\in\mathcal G$
lift the same label $x$, then
\[
 k_x^{-1}y^{f_v}k_x=(k_x^{-1}c g_x)
      (g_x^{-1}T_w^{f_v}g_x)(k_x^{-1}c g_x)^{-1}.
\]
The element $k_x^{-1}c g_x$ belongs to $C$ and commutes with
$e_0$. Hence the traces on the selected summand agree, also
after taking further powers and inserting the twist. The normalization
on the return is $p^{-rf_v/2}=q_v^{-r/2}$.

Writing $b(v,j)=\Tr T_{v,r,\tau}^j-e_{r,\tau}$ as in
\eqref{in:normal}, formula \eqref{ds:trace} now gives
\begin{equation}\label{ds:weight}
 (\log p)\Tr I(y^a)
   =\sum_{\substack{v\mid p\\ f_v\mid a}}
           (\log q_v)\, b(v,a/f_v),
 \quad I=\Ind_{K'}^K(W\ominus W^{K'}).
\end{equation}
The right hand side is independent of the evaluation. For each
$v$ the reindexing $a=f_v j$ changes $p^a\le x$ into $q_v^j\le x$.
This proves \eqref{in:powers} after taking traces and summing.
Changing the retained set by finitely many good places costs
$O(\log(2x))$, because the normalized eigenvalues have modulus one.
Terms with $j\ge2$ cost $O(\sqrt x\log(2x))$ by the elementary
Chebyshev bound over $\Q$ and $[k:\Q]<\infty$. Partial summation
then gives \eqref{in:primes}.

\subsection{Poles and cycles}

For $\Re s>1$ the logarithm of the quotient in
\eqref{in:unit} is
\[
     \sum_{v\notin S}\sum_{j\ge1}
        \frac{b(v,j)}{j q_v^{js}}
     =\int_{2^-}^{\infty}\frac{t^{-s}}{\log t}\,\dd B(t),
  \qquad
     B(t)=\sum_{\substack{v\notin S,\ j\ge1\\q_v^j\le t}}
                (\log q_v)b(v,j).
\]
Order the terms by $q_v^j$. By \eqref{in:powers}, integration by
parts makes the right hand side locally uniformly convergent on
$\Re s>1/2$. Exponentiation supplies the single-valued holomorphic
unit claimed there. As $\zeta_k^S$ has a simple pole at $1$, this
proves the assertion on orders. Applying Theorem~\ref{cy:main} in
degree $2c$ identifies the exponent for the trivial twist with the
rank of the cycles over $k$. The isomorphism in \eqref{cy:iso}
also proves that the homological and numerical ranks are equal.

For clarity, in passing from an analytic estimate for powers to
the strong Tate conjecture the use of algebraic cycles enters
precisely in this last identification. Information on invariant
multiplicities alone would leave this step open.
\subsection{The joint law in a prescribed Frobenius class}
\label{ds:joint}

We spell out a distributional consequence since it retains the
correlations among all the factors. Let $X_1,\ldots,X_b$ be
abelian varieties over $k$ such that $X=\prod_i X_i$ satisfies
Theorem~\ref{in:main}. For a finite Galois extension $F/k$ let
$\Delta=\Gal(F/k)$. On the covariant Tate modules form the
complex Zariski closure
\[
 \mathcal J=\overline{\left\{\left(
     (z^{-1}\rho_{\ell,i}(\sigma))_{i=1}^b,\sigma|_F\right):
           \sigma\in\Gamma_k,\ z^2=\chi_\ell(\sigma)\right\}}^{\,\mathrm{Zar}}.
\]
Write $J$ for a compact form meeting every component, with
probability Haar measure. For $u=((u_i),a)$ write $P(u)$ for the
tuple of coefficient vectors of $\det(1-Tu_i)$. Use $P_v$ for the
tuple obtained with arithmetic Frobenius on the Tate modules
divided by $\sqrt{q_v}$, or equivalently with geometric Frobenius
on $H^1$. The label $a_v$ is arithmetic Frobenius in $\Delta$,
up to conjugacy. Include all places ramified in $F$ in $S$.

\begin{corollary}\label{ds:conditional}
Let $C_0$ be a conjugacy class in $\Delta$ and let $\Phi$ be
a fixed complex polynomial on the coefficient vectors. Put
\[
      \mu_{C_0}(\Phi)=\frac{|\Delta|}{|C_0|}
              \int_J \one_{C_0}(a)\Phi(P(u))\,\dd u .
\]
Then
\begin{equation}\label{ds:law}
 \sum_{\substack{v\notin S,\ q_v\le x\\a_v\in C_0}}
       \big(\Phi(P_v)-\mu_{C_0}(\Phi)\big)
       \ll_{\Phi,X_i,F,k,S} \sqrt{x}\log(2x).
\end{equation}
In particular the joint coefficient vectors on these primes are
equidistributed for the image of conditional Haar measure.
\end{corollary}

\begin{proof}
Include $F$ in $L$ and let $e_i\in e_0De_0$ project onto $X_i$.
All these projectors are fixed by $\Sigma'$. Restricting the
normalized Galois representation in \eqref{gr:galois} to
$\Gamma_k$, taking the $e_i$ summands and retaining the label
on $F$ gives $\mathcal J$ as an algebraic image of $\mathcal G'$.
Indeed the subgroup with label in $\Sigma'$ is open and closed,
and the image of a homomorphism of algebraic groups is closed.
This also proves reductivity of its identity component. A compact
form can be obtained by taking the image of a compact form of
$\mathcal G'$ meeting all its components.

A coefficient of $\det(1-Tu_i)$ is, up to sign, the character of
an exterior power. Thus the function
$\one_{C_0}(a)(\Phi(P(u))-\mu_{C_0}(\Phi))$ is a complex linear
combination of characters of tensor products of exterior powers
and representations of the finite label. These representations
extend to the inverse image of $\Sigma'$ in $\mathcal N$ by
using the same projectors. On each of them the proof of
\eqref{ds:weight} applies verbatim, since its conjugator commutes
with each $e_i$. The constant subtracted in the prime sum for
each character is its Haar integral by \eqref{gr:branch}. The
linear combination of these constants vanishes, since the label
has uniform law. This proves \eqref{ds:law}.

The coefficients are real by reciprocal pairing of the unitary
eigenvalues. All tuples lie in a common compact real box by the
Weil bounds and compactness. Polynomial approximation there,
together with the prime ideal theorem in the chosen class,
gives the weak convergence.
\end{proof}
\section{Divisors in arbitrary dimension}\label{div:section}

We give a consequence for which one only has to identify the
commutant on the first cohomology. For choosing the two primes
we use the relative factorization theorem of S.~Chen. This avoids
a general Mumford--Tate hypothesis.

\begin{corollary}\label{div:any}
Let $X$ be any abelian variety of positive dimension over a number
field $k$, let $Y=X^n$, $n\ge1$, and put $d=\dim Y$. Then over $k$
and over every finite extension, \eqref{in:pole} holds in
codimensions $1$ and $d-1$. The estimates \eqref{in:powers} and
\eqref{in:primes} and the assertion about \eqref{in:unit} hold for
$r=2,2d-2$, with all the finite twists of \eqref{in:normal}.
In particular one can take $X$ to be a product of any finite list
of abelian varieties with arbitrary multiplicities.
\end{corollary}

\begin{proof}
Take $A=\Res_{k/\Q}X$ with its product polarization. The construction
with all $\dim A$ columns, Proposition~\ref{ca:action} and
Theorem~\ref{an:main}(ii) apply to this whole variety. Use the
label $\Sigma=\Gal(L/\Q)$, with $L$ large enough to contain $k$,
the fields of definition of the geometric endomorphisms, the
normal closures of their centres, $\mathrm i$ and the field of the
twist. At the outset choose $L$ large enough also for the
decomposition and connectedness conditions below.
Take $K$ as in Proposition~\ref{or:commutant}, $K'$ the
inverse image of $\Sigma'=\Gal(L/k)$ and $N$ the kernel of the label.
The labels are onto by Chebotarev and the positive masses of the
sectors.

In fact in every degree the argument of Section~\ref{ds:section}
already gives \eqref{in:powers}, \eqref{in:primes} and the assertion
about \eqref{in:unit} with $e_{r,\tau}$ replaced by
$m=\dim W^{K'}$ for $W$ in \eqref{ds:W}. Indeed the comparison of
local traces in \eqref{ds:weight} uses Proposition~\ref{ca:transport}
and commutation with $e_0$, and one subtracts $m$ before inducing.
These steps use no identification of the derived group. The pole
order at $s=1$ of $L^S(M,s+r/2)$ therefore determines $m$
independently of the realization. We now identify it in degree two.

\smallskip
\noindent\emph{The two primes.}
Over $L$ write $A\sim\prod_i B_i^{a_i}$ with $B_i$ absolutely simple and
pairwise geometrically nonisogenous. We require $L$ to include
the connectedness fields of $A$ and the $B_i$
\cite[\S2.3]{GrZywina}. Use \eqref{gr:blocks} and
\eqref{gr:polynomials}, which follow by splitting the endomorphism
algebras and taking field traces for arbitrary $D_i$. Put
$b_i^2=[\End^0_{\Qbar}B_i:E_i]$, so $n_i=a_i b_i$.
At a good place of $L$ of residue degree one, over $\nu$, the
Frobenius polynomial of $B_i$ is $M_{\nu,i}^{b_i}$.

For any fixed number field $R\supseteq L$ apply
\cite[Theorem~1.1]{divChen} to each $B_i/L$. Its hypothesis
$\mathrm{ZF}(\delta)$ holds with $\delta=1/32$ by
\cite[Theorem~1.1]{divCT}, which gives $\zeta_F(s)\ne0$ for every
number field $F$ when $\Re s>31/32$ and $s\ne1$.
Outside a set of density zero, $M_{\nu,i}$ is irreducible over $\Q$
and has exactly $[E_i:\Q]$ irreducible factors over $R$, since
$E_i\otimes_\Q R$ is a product of that many copies of $R$.
Consequently each $\tau P_{\nu,i}$ is irreducible over $R$.
Distinct roots of $M_{\nu,i}$ have nontorsion quotient. A real root
would force both $\sqrt{\nu}$ and $-\sqrt{\nu}$ to occur, which
is impossible.

By \cite[Theorems~1.1 and 1.3]{divChen} we may simultaneously require
the reductions of the $B_i$ to be powers of absolutely simple,
pairwise geometrically nonisogenous varieties. Indeed the
individual reductions are each isotypic by Theorem~1.1 there,
and the product has as many distinct simple classes as the number
of $B_i$ by Theorem~1.3. Uniqueness of the decomposition up to
isogeny forces all these individual classes to be distinct.
Thus even after
raising to any common positive power there can be no root shared
by two different $i$. A shared root would give a common simple
factor over the corresponding extension of the residue field by
the finite field isogeny theorem \cite[\S2.1]{GrZywina}.
All conditions hold together on a set of density one of places of
$L$. Degree one places suffice and their rational primes split
completely in $L$. Take $R=L$ to choose $p$ and then
$R=L(\text{all roots of the }M_{p,i})$ to choose $r\ne p$.
This gives all the polynomial assertions and \eqref{gr:fields}
by the same dimension argument as in Proposition~\ref{gr:primes}.

For Proposition~\ref{or:commutant} we need only these polynomial
and field assertions about the two primes. In particular the
argument with \eqref{or:types} works also in type III. On
$M_j\otimes W_j$ take the identity on $M_j$ times the orthogonal
projection on the proposed invariant subspace of $W_j$. The
quaternionic antiunitary on the \emph{whole} space normalizes
$D_\C$ and carries the $j$th block to the $j^*$th. Hence the
conjugated projection still commutes with $D_\C$, even when
the antiunitary acts on both tensor factors. In a real block,
if the two projections have scalar sum, this sum is the identity
because the first projection is proper and nonzero. Their
difference divided by $\mathrm i$ then gives the second operator
in \eqref{or:types}. For a nonreal pair the two projections have
disjoint supports, as before. The field comparison needed in
\eqref{or:table} follows from \eqref{gr:fields} for the chosen
embeddings. The proposition therefore gives
\[
              D_\C\subseteq\End_N V\subseteq \End_{K^\circ}V=D_\C .
\]

\smallskip
\noindent\emph{The alternating part.}
Let $U=(e_0V)^{\oplus n}$ and $D_Y=\End^0_{\bar k}Y$.
Cutting out the indicated summand and taking matrices gives
\[
              \End_N U=M_n(e_0D_\C e_0)=D_Y\otimes_\Q\C .
\]
The product polarization restricts to a nondegenerate alternating
form $\psi$ on $U$, invariant under $K'$. It identifies $U$ with
its dual. The form $\psi(x,fy)$ is alternating precisely when
$f^\dagger=f$, where $\dagger$ denotes the Rosati involution.
By Proposition~\ref{nf:coordinates} the action of $K'$ by conjugation
on $D_Y$ is the geometric action of its label. Thus in degree two
\[
              W^{K'}\simeq
     \big((D_Y^{\dagger=1}\otimes_\Q\C)\otimes\tau^\vee\big)^{\Sigma'} .
\]
Faltings's endomorphism theorem \cite{Faltings}, in the form
of \cite[Proposition~2.2]{GrZywina},
gives the same commutant on the Tate module over $L$. Dividing by
a scalar square root of the multiplier preserves the commutant and
makes $\psi$ invariant. The same computation on the Galois side
now gives $m=e_{2,\tau}$, using duality and semisimplicity as in
\eqref{ds:W}.

For the trivial twist the geometric self-adjoint space is the
rational N\'eron--Severi space, by
$\mathcal L\mapsto\lambda^{-1}\phi_{\mathcal L}$ for the polarization
$\lambda$ \cite[Proposition~17.2]{nfMilneAV}. The Kummer sequences
inject the geometric N\'eron--Severi group tensored with
$\overline{\Q}_\ell$ into $H^2(Y)(1)$, since the group is finitely
generated and $\operatorname{Pic}^0(Y_{\bar k})$ is divisible.
The dimension computation over $L$ shows that these classes exhaust
the invariants there. The invariant classes over $k$ are represented
by taking a finite field of definition and averaging by transfer.
If $d\ge2$, hard Lefschetz for the ample class
$\theta$ of the polarization gives
\[
          H^2(Y)(1)\xrightarrow{\ \cup\theta^{d-2}\ }
                          H^{2d-2}(Y)(d-1).
\]
Hence the normalized local traces and invariant dimensions agree
in the two degrees, also with the twist. For the trivial twist the
invariants in both degrees are represented by cycles over $k$.
Their mutual pairing is perfect by Poincar\'e duality and
semisimplicity, so the ranks modulo numerical equivalence equal the
two cohomological ranks. For $d=1$ use the degree isomorphism
$H^2(Y)(1)\simeq H^0(Y)$ and the origin. The entire proof applies
after replacing $k$ by any prescribed finite extension.
\end{proof}

\section{A middle pole of order 570}\label{ex:section}

Consider the smooth projective models over $\Q$ of
\[
        C_2:\ y^2=x^5-x-1,\qquad C_3:\ y^2=x^7-x-1
\]
and let $B_i=\operatorname{Jac}(C_i)$. Write
$X=B_2^3\times B_3^2$. We compute the pole predicted for $H^{12}(X)$
over every number field. This computation also illustrates why one
needs a joint estimate. Estimates for the two Jacobians separately
give no bound for the mixed terms in their exterior algebra.

The factor degrees of $x^5-x-1$ modulo $2,3$ are $(2,3)$ and $(5)$.
For $x^7-x-1$ they are $(7)$ and $(2,5)$, respectively. To verify
the table, the degrees of the gcd with $x^{p^j}-x$ for $j=1,2,3$
are $(0,2,3),(0,0,0)$ in the first case and $(0,0,0),(0,2,0)$
in the second. In the last case the remaining degree five is
irreducible, since the reduction is squarefree and has no further
factor of degree at most two. These computations follow by reducing
successive $p$-th powers using $x^{2i+1}=x+1$. Both Galois groups
contain a full cycle and a transposition. The conjugates of the
transposition by a full cycle give edges of a connected graph since
the degree is prime. Hence the groups are $S_5$ and $S_7$.

By \cite[Theorem~2.6]{Zarhin} the two connected derived groups are
the full symplectic groups. They have nonisomorphic simple Lie
algebras, so a connected subgroup projecting onto both is the full
product. Indeed the kernels of the projections give ideals, and a
proper subdirect product would give a common nonzero simple quotient.
Over any finite extension the identity component is unchanged.
The normalized action preserves both polarizations, acts diagonally
on repeated copies and is contained in this same product. Thus no
further component changes the answer.

For the standard representation $V$ of $\Sp_{2g}$ put
\[
 P_{g,m}(t)=\sum_{j=0}^{2gm}t^j
                  \dim(\bigwedge\nolimits^j V^{\oplus m})^{\Sp_{2g}},
 \quad
 c_d(t)=\sum_{a=0}^{m-|d|}
              \binom ma\binom m{a+|d|}t^{2a+|d|},
\]
where an empty sum is zero. Weyl integration on the compact form
gives
\begin{equation}\label{ex:det}
       P_{g,m}(t)=\det(c_{i-j}(t)-c_{i+j}(t))_{1\le i,j\le g}.
\end{equation}
In fact $c_d$ is the coefficient of $z^d$ in
$(1+tz)^m(1+tz^{-1})^m$. The character generating function on a
torus is the product of these Laurent polynomials in its $g$
variables. Multiply by the squared modulus of the Weyl alternant
$\det(z_i^j-z_i^{-j})$, take the constant term and divide by
$2^g g!$. Expanding the two determinants, simultaneous permutation
of the variables accounts for $g!$, and each remaining one-variable
constant term is $2(c_{i-j}-c_{i+j})$. This proves \eqref{ex:det}.

Here the coefficients of $t^{2c}$ are
\[
\begin{array}{c|rrrrrrr}
 c&0&1&2&3&4&5&6\\\hline
 P_{2,3}&1&6&21&28&21&6&1\\
 P_{3,2}&1&3&6&10&6&3&1
\end{array}
\]
and the odd coefficients vanish. The dimension of $H^{12}(X)$
is $\binom{24}{12}=2\,704\,156$. Its fixed part after twisting by
six has dimension
\[
             [t^{12}]P_{2,3}P_{3,2}
              =2(1+6\cdot3+21\cdot6)+28\cdot10=570 .
\]
Corollary~\ref{cy:small} gives this numerical cycle rank independently
of the prime estimates. By Theorem~\ref{in:main}
the partial $L$-function of $H^{12}(X)$ has a pole of order $570$
at $s=7$.

\par\bigskip
\begingroup
\small
\noindent\textsc{Version record.} On 21 December 2026 at 05:59:23~UTC,
Sectigo issued an RFC~3161 timestamp for the following SHA-256 digest
of the first draft PDF. See \texttt{anc/version-record.json} in the source archive for the signed response.\par
\smallskip
\noindent\texttt{98dd7c81e66820149c6cc9b62a9a24938d314c3a9b002c07e10823d601836f3f}\par
\endgroup

\clearpage
\pdfbookmark[1]{Version history and related work}{versions-and-related-work}
\begingroup
\begin{center}
 {\large\bfseries Version history and related work}\par
 \smallskip
 {\small 27 December 2026}
\end{center}

\noindent\textbf{Original drafts.}
The first draft stated Theorem~\ref{in:main} for all powers and
all codimensions, including geometric simple factors of dimension three.
The second clarified the estimates in Sections~9 and~12.
Sectigo issued the following RFC~3161 timestamps for the original PDFs.
The times are in UTC. Each digest is SHA-256.
\par\medskip
\noindent\textit{First draft}\hfill 21 December 2026, 05:59:23\par
\noindent{\small\texttt{98dd7c81e66820149c6cc9b62a9a24938d314c3a9b002c07e10823d601836f3f}}\par
\smallskip
\noindent\textit{Second draft}\hfill 23 December 2026, 08:07:22\par
\noindent{\small\texttt{f0dacf03771c45a2b6608258b942dc381c0950438e5095467abecaecc6b28ccf}}\par

\medskip
\noindent\textbf{Verification.}
The source archive includes \texttt{anc/version-record.json} with the
signed responses and digests for both original PDFs and their two source
archives. This submission adds the present note and was recompiled,
so its digest differs from those above. With Python, OpenSSL and
\texttt{certifi} installed, run the following command from the extracted
source directory to check all four signatures, times and digests offline.
\par\smallskip
\noindent\quad\texttt{python anc/verify\_timestamp.py}\par
\smallskip
\noindent To check original files against the signed digests, append
their paths to the command.

\medskip
\noindent\textbf{Related work.}
OpenAI, \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/paper.pdf}{\emph{The Birch and Swinnerton-Dyer conjecture
for abelian varieties over number fields}}, Paper~VII, 25~December~2026,
\href{https://github.com/openai/math/commit/5fb5af031f96140e0879663415a68e2969072960}{revision \texttt{5fb5af031f96}}.
Both PDF timestamps above precede the opening of
\href{https://github.com/openai/math/pull/11}{\texttt{openai/math} pull request~\#11}
on 27~December~2026 at 07:08:38~UTC.

\smallskip
Paper~VII's \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/build/main.tex\#L6121-L6137}{corollary on cohomology over number fields} identifies the pole order at $s=j+1$
for the good Euler factors of $H^{2j}$ of a smooth projective variety
over a number field with the dimension of the Galois invariants
in the semisimplification of $H^{2j}(j)$. For abelian varieties one
can take invariants directly. This gives the first equality in
\eqref{in:pole}.

Its \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/build/main.tex\#L6661-L6668}{corollary on numerical classes} assumes the rational Hodge conjecture in codimension
$\min(j,d-j)$ on the complex abelian variety of dimension $d$.
The \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/build/main.tex\#L6697-L6725}{example on products and their powers} verifies that hypothesis in all codimensions for
varieties geometrically isogenous to products of CM abelian varieties,
elliptic curves and abelian surfaces. Theorem~\ref{in:main} here
also allows geometrically simple threefolds without CM.
Section~\ref{cy:section} proves the required algebraicity of Hodge
classes on the mixed powers in this range.
\par
\medskip
\noindent\textbf{Partial formalization.}
Six Lean~4.36.0 modules check 61 auxiliary theorems on symplectic
intertwiners from mixed traces, almost everywhere orthogonality from
second moments, and trace and summation identities for descent.
The geometric construction, prime sum estimates and algebraicity of
cycles remain outside this formalization. The source and axiom audit
are available at the following revision.
\par\smallskip
\noindent{\small\href{https://github.com/mengxing2514/strong-tate-mixed-powers-lean/tree/8e41e950aec0c01de4e28e99cf694bc3d639f215}{\texttt{https://github.com/mengxing2514/strong-tate-mixed-powers-lean/tree/}}}\par
\noindent{\small\href{https://github.com/mengxing2514/strong-tate-mixed-powers-lean/tree/8e41e950aec0c01de4e28e99cf694bc3d639f215}{\texttt{8e41e950aec0c01de4e28e99cf694bc3d639f215}}}
\endgroup
\end{document}